\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amscd,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,needspace}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A proof of the Hausel--Rodriguez-Villegas conjecture},pdfauthor={Qiyue Tang},pdfsubject={Mixed Hodge polynomials of primitive-twisted GLn character varieties}}
\usepackage[margin=1.12in]{geometry}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbf{Q}}
\newcommand{\C}{\mathbf{C}}

\newcommand{\A}{\mathbf{A}}
\newcommand{\Gm}{\mathbf{G}_m}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\LL}{\mathbb{L}}
\newcommand{\TT}{\mathbf{T}}
\newcommand{\Th}{\vartheta}
\newcommand{\La}{\Lambda}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\MHM}{\operatorname{MHM}}
\newcommand{\MMHM}{\operatorname{MMHM}}
\newcommand{\MHS}{\operatorname{MHS}}
\newcommand{\MMHS}{\operatorname{MMHS}}
\newcommand{\HH}{\mathcal H}
\newcommand{\BB}{\mathcal B}
\newcommand{\MM}{\mathcal M}
\newcommand{\Ex}{\operatorname{Ex}}

\newcommand{\mon}{\mathrm{mon}}
\newcommand{\add}{\operatorname{add}}
\newcommand{\Red}{\mathsf R}
\newcommand{\Arr}{\operatorname{Arr}}
\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\pH}{{}^{p}\!\mathcal{H}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Tot}{\operatorname{Tot}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}

\newcommand{\fib}{\operatorname{fib}}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\Crit}{\operatorname{Crit}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Bun}{\operatorname{Bun}}
\newcommand{\Quot}{\operatorname{Quot}}
\newcommand{\Hilb}{\operatorname{Hilb}}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\wt}{\operatorname{wt}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\Exp}{\operatorname{Exp}}

\newcommand{\red}{\mathrm{red}}
\newcommand{\vir}{\mathrm{vir}}
\renewcommand{\ss}{\mathrm{ss}}
\newcommand{\sslash}{\mathbin{/\mkern-6mu/}}

\newcommand{\nil}{\mathrm{nil}}
\newcommand{\DR}{\mathrm{DR}}
\newcommand{\cS}{\mathscr{S}}
\newcommand{\cI}{\mathscr{I}}
\newcommand{\cJ}{\mathscr{J}}
\newcommand{\cP}{\mathscr{P}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\eps}{\varepsilon}
\newcommand{\into}{\hookrightarrow}
\newcommand{\xto}[1]{\xrightarrow{#1}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\title[A proof of the HRV conjecture]{A proof of the Hausel--Rodriguez-Villegas conjecture}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{November 13, 2026}
\begin{document}
\begin{abstract}
We prove the Hausel--Rodriguez-Villegas conjecture on the mixed Hodge polynomials of primitive-twisted $\GL_n$ character varieties.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
\label{sec:introduction}

Let $C$ be a smooth projective connected complex curve of genus $g\geq0$,
and write $K_C$ for its canonical line bundle.
For a positive integer $n$ and a primitive $n$th root of unity $\zeta$, set
\begin{equation}\label{eq:character-variety}
 \cM_{g,n}=
 \left\{(A_1,B_1,\ldots,A_g,B_g)\in\GL_n(\C)^{2g}:
       \prod_{j=1}^{g}[A_j,B_j]=\zeta I_n\right\}\sslash\GL_n(\C).
\end{equation}
Here $[A,B]=ABA^{-1}B^{-1}$ and $\sslash$ denotes the affine
geometric invariant theory quotient for simultaneous conjugation.
Put $N_n=(g-1)n^2+1$. For $g\geq1$, this twisted character variety
is smooth of complex dimension $2N_n$.
Its cohomology is of Hodge--Tate type \cite[Corollary 4.1.11]{HRV}.
We write $W$ for Deligne's weight filtration, use ordinary cohomology,
and set
\begin{equation}\label{eq:mixed-polynomial}
 H(\cM_{g,n};q,t)=
 \sum_{D,k}\dim\Gr^W_{2k}H^D(\cM_{g,n},\Q)\,q^kt^D.
\end{equation}

For a box $b$ of a partition $\lambda$, let $a_b$ and $l_b$ be its arm
and leg lengths, counting boxes to its right and below, respectively,
and put $h_b=a_b+l_b+1$. With $Q$ a formal rank variable, define
\begin{align}
 \mathcal H_{\lambda}(z,w)
 &=\prod_{b\in\lambda}
   \frac{(z^{2a_b+1}-w^{2l_b+1})^{2g}}
   {(z^{2a_b+2}-w^{2l_b})(z^{2a_b}-w^{2l_b+2})},\label{eq:hook-function}\\
 \Omega(Q;z,w)&=\sum_{\lambda}Q^{|\lambda|}\mathcal H_{\lambda}(z,w),\label{eq:omega}\\
 \overline H_n(z,w)&=(z^2-1)(1-w^2)[Q^n]\Log\Omega(Q;z,w).
 \label{eq:hrv-function}
\end{align}
The empty partition contributes $1$. Here $\mu$ denotes the M\"obius
function and $\Log$ is the plethystic
logarithm for the Adams operations
$\psi_d(Q,z,w)=(Q^d,z^d,w^d)$; explicitly,
\begin{equation}\label{eq:plethystic-log}
 \Log F=\sum_{d\geq1}\frac{\mu(d)}d
          \log F(Q^d;z^d,w^d).
\end{equation}

\begin{theorem}\label{thm:hrv}
For every $g\geq2$ and every $n\geq1$,
\begin{equation}\label{eq:hrv-main}
 H(\cM_{g,n};q,t)
  =(t\sqrt q)^{2N_n}
    \overline H_n\!\left(\sqrt q,-\frac1{t\sqrt q}\right).
\end{equation}
The expression on the right is independent of the choice of the
square root and is a polynomial in $q,t$.
\end{theorem}

\begin{corollary}\label{cor:hrv-all-genera}
For every $g\geq0$ and every $n\geq1$, the mixed Hodge polynomial
of $\cM_{g,n}$ is given by \eqref{eq:hrv-main}.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:hrv} treats $g\geq2$. If $g=0$, the empty
commutator product is $I_n$, so $\cM_{0,1}$ is a point and
$\cM_{0,n}$ is empty for $n>1$. The genus-zero identity
\cite[Theorem 4.3.1]{HRV} gives
\[
 \Log\Omega(Q;z,w)=\frac{Q}{(z^2-1)(1-w^2)}.
\]
Thus $\overline H_1=1$ and $\overline H_n=0$ for $n>1$.
Since $N_1=0$, these are exactly the required mixed Hodge
polynomials; the zero expression remains zero when $N_n<0$.

If $g=1$, one has $\cM_{1,n}\cong(\C^*)^2$
\cite[Theorem 2.2.17]{HRV}. The genus-one identity
\cite[Theorem 1.0.2]{CRV}, specialized at $u=1$, is
\[
 \Log\Omega(Q;z,w)
 =\frac{(z-w)^2Q}{(z^2-1)(1-w^2)(1-Q)}.
\]
Hence $\overline H_n(z,w)=(z-w)^2$ for all $n\geq1$.
Here $N_n=1$, and substitution gives
\[
 (t\sqrt q)^2
     \left(\sqrt q+\frac1{t\sqrt q}\right)^2
       =(1+qt)^2=H((\C^*)^2;q,t).
\]
\end{proof}

\subsection{Background and previous results}

Character varieties and Higgs moduli provide two algebraic structures
on the spaces arising from nonabelian Hodge theory. Hitchin introduced
the moduli of solutions of the self-duality equations on a Riemann
surface and its integrable system in \cite{HitchinSD,HitchinIS}.
Simpson developed the correspondence between Higgs bundles and local
systems in \cite{Simpson}. For $g\geq2$, in the primitive-twisted case the Betti
space \eqref{eq:character-variety} is diffeomorphic to the moduli of
stable $K_C$-Higgs bundles of rank $n$ and degree $d$, where
$\gcd(n,d)=1$ and $\zeta=\exp(2\pi\mathrm i d/n)$
\cite[\S2]{HT}.
The Hitchin map sends a Higgs bundle to the coefficients of its
characteristic polynomial. It is proper, and its generic fiber is a
Picard variety of fixed degree on a smooth spectral curve. Its perverse Leray filtration
provides a second grading on Higgs cohomology. On the Betti side,
Deligne's weight filtration records the mixed Hodge structure of the
affine character variety.

Hausel and Thaddeus related mirror symmetry for the $\operatorname{SL}_n$
and $\operatorname{PGL}_n$ Hitchin systems to stringy Hodge invariants
\cite{HT}. The mixed Hodge partition formula was announced in
Hausel's 2004 survey in the equivalent $\operatorname{PGL}_n$
normalization \cite[Conjecture 5.1]{HauselSurvey}. Hausel and
Rodriguez-Villegas developed it in their 2006 preprint, published
in 2008 \cite[Conjecture 4.2.1]{HRV}.
Their starting point was arithmetic: the character table of
$\GL_n(\mathbb F_q)$ gives point counts, and Katz's theorem in the
appendix converts polynomial counts into compactly supported
$E$-polynomials. The resulting partition sum suggested the
bigraded mixed Hodge formula. The two gradings in
\eqref{eq:mixed-polynomial} retain both cohomological degree and
weight. With compactly supported $E$-polynomials, Poincar\'e duality gives
\[
 E_c(\cM_{g,n};q)=q^{2N_n}H(\cM_{g,n};q^{-1},-1).
\]
Their paper also established the rank-two formula in arbitrary genus
and related the predicted symmetries to curious hard Lefschetz and
quiver invariants \cite[Theorem 1.1.3 and Sections 4--5]{HRV}.
Hausel, Letellier and Rodriguez-Villegas subsequently formulated a
Macdonald-polynomial extension for generic semisimple punctured
character varieties and proved its arithmetic and quiver-theoretic
specializations \cite[Conjecture 1.2.1 and Theorems 1.2.3, 1.3.1]{HLRV}.

The genus-zero and genus-one formulas are treated in
Corollary~\ref{cor:hrv-all-genera}. The genus-one identity, proved
using vertex operators in \cite[Theorem 1.0.2]{CRV}, also follows
from the Macdonald-polynomial Nekrasov--Okounkov formula
\cite[Theorem 1.3]{RW}. For any genus, the rank-one variety is
$(\mathbb C^*)^{2g}$ and its mixed Hodge polynomial is $(1+qt)^{2g}$.

Several general specializations were proved through arithmetic and
symmetric functions. Schiffmann counted geometrically indecomposable
vector bundles over finite fields and, for coprime rank and degree
in sufficiently large characteristic, stable Higgs bundles
\cite[Theorems 1.1 and 1.2]{Schiffmann}.
Mozgovoy and Schiffmann obtained formulas for twisted Higgs bundles
and type-$A$ quiver bundles \cite[Theorem 1.1 and \S7]{MozSchiff}.
Mellit proved the predicted Poincar\'e polynomial for the unpunctured
coprime moduli \cite[Theorem 1.1]{MellitHiggs}, and established the punctured
Poincar\'e formula through Macdonald polynomials and affine Springer
fibers \cite[Theorem 7.12]{MellitPoincare}. His integrality theorem for the
Hausel--Letellier--Villegas kernels controls the coefficients of the
symmetric-function series \cite[Corollary 7.2]{MellitIntegral}. His toric
stratifications establish curious hard Lefschetz for generic semisimple
character varieties \cite[Theorem 1.6]{MellitToric}. The distinction among the counting,
integrality, Poincar\'e, and full mixed Hodge statements is recorded in
\cite[Conjecture 4.5 and Theorems 4.6--4.8]{MellitSurvey}.

The relation between the two geometric gradings was formulated by
de Cataldo, Hausel and Migliorini as the $P=W$ conjecture. They proved
it in rank two for the groups $\GL_2$, $\operatorname{SL}_2$, and $\operatorname{PGL}_2$
\cite[Theorem 1.1.1 and \S4.4]{dCHM}. For coprime $\GL_n$ moduli in arbitrary rank, the theorem
was proved by Maulik and Shen \cite{MSPW} and by Hausel, Mellit,
Minets and Schiffmann \cite{HMMS}. Maulik, Shen and Yin obtained a
further proof through perverse filtrations and Fourier transforms
\cite[Theorem 0.4]{MSY}. With the normalized perverse filtration, $P=W$ identifies
$P_k$ with $W_{2k}=W_{2k+1}$ under nonabelian Hodge theory. The
remaining enumerative task is to calculate the dimensions in each
cohomological degree and each perverse degree of the Hitchin system.

The connection with curve counting predates these proofs of $P=W$.
Chuang, Diaconescu and Pan expressed the HRV partition sum as a refined
Gopakumar--Vafa expansion for a local Calabi--Yau curve and identified
its BPS multiplicities with the primitive multiplicities in the
relative Lefschetz decomposition of perverse graded Higgs cohomology
\cite{CDP}. Their construction used a proposed refined stable-pair
formula together with $P=W$. Chuang, Diaconescu, Donagi and Pantev
proposed a parabolic extension using refined invariants and Macdonald
polynomials \cite[\S1.2]{CDDP}. These works supply the enumerative origin of
the local-curve series used here. Monavari described the fixed stable-pair
loci by double nested Hilbert schemes and proved their Euler-characteristic
hook product \cite[Theorem 2.11, Proposition 3.1 and Corollary 3.2]{MonavariNested}.
He subsequently computed the $K$-theoretic local Donaldson--Thomas series
in arbitrary genus and degree and proved the local $K$-theoretic DT/PT
correspondence \cite[Theorem 1.1 and Corollary 1.8]{MonavariRefined}. Here we calculate the cohomological stable-pair
series in mixed Hodge modules, retaining the orientation maps, finite
symmetric actions, and cohomological grading.

\subsection{Proof of the formula}

We compute cohomological stable-pair invariants on
$X_1=\Tot_C(K_C\oplus\OO_C)$ in two ways. A positive quotient
$K_C\oplus\OO_C\twoheadrightarrow L$ relates $X_1$ to the split
threefold $X_0=\Tot_C(L\oplus K_CL^{-1})$. Both are described by
critical charts on the derived stack of surface pairs on
$\Tot_C L$. Section~\ref{sec:physical} constructs these charts and
compares their closed forms and orientations.
Sections~\ref{sec:comparison}--\ref{sec:hecke} construct the
comparison morphism over the positive Hitchin base. Elementary
modifications act on this morphism and its cofiber. Their commutator
is multiplication by the rank. After passing to the quotient by
contributions with at least two smaller positive ranks, the cofiber
is supported in a finite interval of Euler characteristics. The
commutator forces it to vanish.

Section~\ref{sec:source} computes the positive source using the
Hitchin support theorem, the smooth-stack integrality theorem, and
the relative Hilbert schemes of reduced spectral curves. A critical
calculation identifies its primitive contribution with the individual
perverse direct-image coefficients of the canonical Hitchin map.
Disjoint spectral packets and induction on rank then give the global
source identity. Its proof uses the comparison morphism and its
orientation constructed in the preceding sections.

Section~\ref{sec:fock} computes the same stable-pair series by two
torus actions. The fixed loci are Quot schemes of the dualizing
modules of monomial thickenings of $C$. The full attracting
filtrations give purity in every cohomological degree. Their indices
and finite permutation actions express the series through symmetric
powers of $C$ and the arms, legs, and hooks of partitions.
Throughout these calculations, $H^1(C,\Q)$ remains a Hodge structure.
In Section~\ref{sec:recovery}, purity separates the cohomological
degrees in the equality of Hodge classes, and $P=W$ identifies the
resulting dimensions with the coefficients of
\eqref{eq:mixed-polynomial}. Taking the weight character yields
\eqref{eq:hrv-main}.

\subsection{Notation and coefficients}

For the proof of Theorem~\ref{thm:hrv}, assume $g\geq2$ and put
$h=g-1$. Choose a maximal rank for the argument; every construction
below is coefficientwise in this finite rank range. Choose a line
bundle $L$ of sufficiently large even degree $\ell$ and sections
\begin{equation}\label{eq:positive-quotient}
 q_0=(a,b):\OO_C\oplus K_C\twoheadrightarrow L,
 \qquad A=K_CL^{-1}.
\end{equation}
Such sections exist without common zero for $\ell$ sufficiently
large. The extension class of
$0\to A\to\OO_C\oplus K_C\to L\to0$ is
$\alpha_q\in H^1(C,K_CL^{-2})$. The two threefolds
\begin{equation}\label{eq:physical-rows}
 X_0=\Tot_C(L\oplus A),\qquad
 X_1=\Tot_C(K_C\oplus\OO_C)
\end{equation}
have the volume forms induced by their determinant identifications
with $K_C$. Write
\begin{equation}\label{eq:rank-constants}
 B_r=\ell r^2,\qquad
 a_r=-hr-\frac{\ell r(r-1)}2,\qquad
 \alpha_r=\frac{a_r}{r},\qquad
 c_r=\alpha_r-\frac1{2r},\qquad N_r=hr^2+1.
\end{equation}
The symbol $a_r$ in \eqref{eq:rank-constants} is unrelated to an arm
length $a_b$.

For a line bundle $D$ on $C$, set
$\cA_r^D=\bigoplus_{j=1}^rH^0(C,D^j)$.
The Hitchin map records the coefficients of the characteristic
polynomial, using the same convention for all $D$.
Multiplication of monic spectral polynomials defines the finite
addition maps
\begin{equation}\label{eq:spectral-addition}
 \operatorname{add}:\prod_{\nu}\cA_{r_\nu}^D\longrightarrow\cA_r^D,
 \qquad \sum_\nu r_\nu=r.
\end{equation}
Their finiteness will also be proved directly below. We use
$\Exp_{\operatorname{add}}$ and $\Sym_{\operatorname{add}}$ for the
symmetric-power operations using these maps, including their actual
finite permutation projectors.

We write $\MHS$ for rational mixed Hodge structures,
$\MHM(Y)$ for rational algebraic mixed Hodge modules on $Y$, and
$\MMHM(Y)$ for their monodromic version; put
$\MMHS=\MMHM(\mathrm{pt})$. The symbol $t_0$ denotes classical
truncation, and $\IC_Y$ is the perverse-normalized intersection
complex. All six operations are derived. The notation $\omega_Y$ denotes the Hodge dualizing complex,
$\mathbb D$ denotes Verdier duality, and $\pH^i$ denotes perverse
cohomology. We use the perverse normalization of monodromic vanishing
cycles $\phi_f$. When taking
vanishing cycles and their products, we use the conventions of
\cite{DM}. Set
\begin{equation}\label{eq:tate-conventions}
 \TT=\Q(-1),\qquad \LL=\TT[-2],\qquad
 \Th^2=\TT,\qquad \La=\Th[-1].
\end{equation}
For every integer $m$, write $\TT^{m/2}=\Th^m$ and
$\LL^{m/2}=\La^m$.
The tensor product in $\MMHM$ is the monodromic convolution product.
The half-Tate object $\Th$ has even self-symmetry; $\La$ has odd
self-symmetry. Thus $\La^2=\LL$. We prove the relevant permutation
calculation in Section~\ref{sec:fock}. The intrinsic weights are
$\wt(\Th)=1$ and $\wt(\La)=0$. For a pure complex $K$ of weight
$w$, $\pH^i(K)$ is pure of weight $w+i$.

On the perverse hearts, the ordinary embedding
$I_Y:\MHM(Y)\to\MMHM(Y)$ is exact and fully faithful.
Its enhanced extension is symmetric monoidal; no derived full faithfulness is used. It has an exact fiber realization to
ordinary mixed Hodge modules on its image. We use this to return to
ordinary coefficients only after proving that the objects in question
belong to that image. All preceding products are formed in $\MMHM$.
If $K$ has bounded finite-dimensional cohomology, $[K]$ denotes its
alternating class in $K_0(\MHS)$ or $K_0(\MMHS)$, as appropriate.
Square brackets around a complex, such as $[P_i[-i]]$, always
retain its Hodge structure.

For a smooth moduli space, $\Q[d]$ denotes its constant Hodge module
normalized in complex dimension $d$. For an oriented critical moduli
space $Y$, $\Phi_Y$ is its normalized monodromic Donaldson--Thomas
coefficient. On a smooth zero-potential critical chart its value is
the corresponding constant object with the normalization
\eqref{eq:tate-conventions}. The construction and all orientation
maps used in this paper are given in Section~\ref{sec:physical}.

\subsection{Moduli and the two support categories}

A compactly supported stable pair on $X_i$ is a map
$\OO_{X_i}\to F$ with $F$ pure of dimension one and zero-dimensional
cokernel. Write $P_{r,\chi}(X_i)$ for its moduli space, where the
pushdown of $F$ to $C$ has rank $r$ and Euler characteristic $\chi$.
The framed stack used to compare stability chambers is the derived
stack of surface pairs on $S=\Tot_C(L)$, with its two additional
dual fields in the critical model. Its ordinary surface data are
\begin{equation}\label{eq:surface-data}
 (E,\Theta,s),\qquad
 \Theta:E\longrightarrow E\otimes L,\quad
 s:\OO_C\longrightarrow E.
\end{equation}
Here $E$ is a vector bundle. The additional fields, the relation
variable, and the coherent realization of its framing are described
in Section~\ref{sec:physical}. We use Euler slope
$\mu(E)=\chi(E)/\rk(E)$ and the Harder--Narasimhan filtration of
the $L$-Higgs pair $(E,\Theta)$. A cutoff $c$ means
$\mu_{\min}(E,\Theta)>c$. The symbol $\cP_{r,\chi}(c)$ denotes
the corresponding nonzero-section surface window.
The potential is
\begin{equation}\label{eq:quadratic-potential}
 g_q(E,\Theta)=\frac12
       \langle\alpha_q,\Tr(\Theta^2)\rangle.
\end{equation}
It factors through a function $g_{\cA}$ on $\cA_r^L$.

For a rank partition $\nu=(r_1,\ldots,r_s)$ of $r$, let
$\Sigma_\nu\subset\cA_r^L$ be the image of spectral addition.
There are two different Serre subcategories of perverse
monodromic mixed Hodge modules in the argument. The category $\cS_r$ consists of objects
whose simple constituents have strict supports among the
$\Sigma_\nu$. It includes the single rank-$r$ semistable unframed
coefficient. The category $\cI_r$ is the Serre subcategory generated by
\[
 {}^pH^j(D)\otimes\Th^m,\qquad j,m\in\mathbb Z,
\]
where $D$ runs through the finite-addition convolutions of the
framed and unframed coefficients occurring in the proper flag
correspondences, including exactly the indicated lower-rank
source-image factors of
Proposition~\ref{app:application:prop:generators}.
Every such convolution has at least two positive-rank factors,
all of rank less than $r$. No arbitrary further application of
the source vanishing-cycle functor is included in this definition.
Tensoring with $\Th^m$ is an exact autoequivalence of the perverse
heart and permutes this generating family. Thus $\cI_r$ is stable
under every constant half-Tate twist, including inverse twists.
This is a Serre generation by finite extensions and subquotients,
not an infinite direct sum over $m$. In particular $\cI_1=0$.
For either category $\cJ$ let $D_{\cJ}$ denote the complexes all of
whose perverse cohomology objects belong to $\cJ$.
These classes are stable under cohomological shifts. The specified
half-Tate stability of $\cI_r$ therefore also makes $D_{\cI_r}$
stable under tensoring with $\La^m=\Th^m[-m]$ for every integer $m$.

Direct images from the intermediate stacks can be unbounded on one
side. Statements about them are always made in a fixed perverse
degree. Grothendieck classes are taken only at bounded proper
stable-pair or Hitchin endpoints. A finite-type smooth presentation
gives a common lower standard bound on the ordinary pullbacks to its
\v Cech nerve. The $m$th totalization fiber has this bound increased
by $m$; therefore only finitely many levels contribute in any fixed degree.
On the finite-dimensional Hitchin base, the same observation gives a
finite Postnikov range for each fixed perverse degree of a finite
convolution.

\subsection{Established inputs}
For a sufficiently positive effective $L$, the positive Hitchin
support theorem and cohomological $\chi$-independence hold in the
derived category of mixed Hodge modules
\cite[Theorems 0.1 and 0.4]{MSChi}. The smooth-stack integrality
theorem of \cite[Theorem 10.2.7 and Lemma 10.2.9]{BDIKP}, with its commutative
cotangent orientation, applies to the fixed-slope positive Higgs
stack. Section~\ref{sec:source} verifies its hypotheses and fixes
the scalar stabilizer parameter.

The integral localization theorem of
\cite[Corollary 7.19 and Remark 7.20]{KPS} supplies the morphism for filtered
oriented $3$-Calabi--Yau objects. We use its chart-level monodromic
Hodge realization together with the specialization exchange of
\cite{Descombes}. The smooth descent and the comparison of
orientations are included below. The conductor transversality
criterion of \cite[Theorem 4.16(3)]{MSV} supplies smoothness of the
relative Hilbert schemes on the reduced positive spectral locus.

Finally, smooth semiprojective Higgs moduli have pure cohomology
\cite[Corollary 1.3.2]{HRVPurity}. The $P=W$ theorem for coprime
$\GL_n$ Higgs moduli is \cite[Theorem 0.2]{MSPW}.
The rational tautological classes have the Hodge types stated in
\cite{Shende}; together with tautological generation, they identify
the resulting weight pieces with Tate structures. These facts are
used only after the two stable-pair calculations and their comparison
have been proved.

\section{Critical models and their orientations}\label{phys:section}\label{sec:physical}

We first construct the comparison of coefficients used below.  All
determinants in this section are graded determinants.  Products of
determinants therefore include their Koszul commutativity maps.
The derived category of perfect complexes is used with its stable
enhancement, so that a fiber, a map of triangles, and their
compatibilities refer to the corresponding enhanced constructions.

\subsection{The framed critical model}

Let \(N\) be a rank-two bundle on \(C\), with a fixed identification
\(\det N=K_C\), and choose an exact sequence
\begin{equation}\label{phys:extension}
0\longrightarrow K_CL^{-1}\longrightarrow N
 \xrightarrow{q}L\longrightarrow0.
\end{equation}
Its signed extension class is denoted by
\(\alpha_q\in H^1(C,K_CL^{-2})\).  The sign is fixed by writing a
transition between local lifts of the quotient coordinate as
\(X_j=X_i-c_{ij}\Theta\), with \(c_{ij}\) representing \(\alpha_q\).
Put \(S=\Tot_C L\), with projection \(p:S\to C\). The map \(\Tot_C N\to S\) is the
\(K_S\)-torsor with class \(\alpha_q y\), where \(y\) is the
tautological section of the pullback of \(L\).

Let \(\cP_L\) be the derived stack of surface pairs
\(\OO_S\xrightarrow{s}G\), with \(G\) perfect and properly supported.
For a family over a derived parameter scheme \(T\), proper support
means support proper over \(T\), rather than only proper geometric
fibers. All restrictions and pushforwards below are derived. Write
\[
 J_G=\fib(\OO_S\to G).
\]
We work on the locus on which the ordinary sheaf \(G\) is finite over
\(C\).  It can then be described by its curve pushdown \(E\), the
endomorphism \(\Theta:E\to E\otimes L\), and its section.  The regular
function used on this stack is
\begin{equation}\label{phys:potential}
 g_q(E,\Theta,s)
 =\frac12\,\Tr_C\!\left(\alpha_q\Tr(\Theta^2)\right).
\end{equation}
Here \(\Tr_C:H^1(C,K_C)\to\C\) is Serre trace.  Formula
\eqref{phys:potential} defines a function on the derived stack as well:
use a Čech or Thom--Whitney representative of \(\alpha_q\) and the
universal trace.  Its derivative in a bundle and field direction
\((b,v)\) is \(\Tr_C(\alpha_q\Tr(\Theta v))\), since the additional
term \(\Tr(\Theta[b,\Theta])\) vanishes.

The physical enhancement of a stable pair on \(X=\Tot_C N\) is the
moduli of perfect complexes
\[
 I=\fib(\OO_Y\to F),\qquad I|_D\simeq\OO_D,
 \quad
 Y=\mathbf P_C(\OO_C\oplus N),\quad D=\mathbf P_C N.
\]
The boundary is framed by the indicated isomorphism. Whenever a
determinant trivialization is also used, its restriction agrees with
the determinant of this boundary framing, with the specified homotopy
of agreement. For rank-one objects on the formal locus in question,
boundary framing agrees with fixing the determinant: near \(\OO_D\),
the perfect-object stack is the derived Picard stack, and
\(R\Gamma(Y,\OO_Y)\to R\Gamma(D,\OO_D)\) is an equivalence.
The comparison of the two compactifications, including zero-source
objects and the actual finite source-frame diagrams, is made explicit
in Lemma~\ref{phys:rank-one-compactification} below. The stable-pair
locus is an open condition on the classical truncation.  Pure
one-dimensional sheaves in this locus have locally free curve
pushdown: a curve-torsion submodule would generate a
zero-dimensional submodule under the finite support algebra.

For the physical critical equivalences, orientations, and exact diagrams
used below, the source frame of each individual object is prescribed and is either
\(R=0\) or \(R=\OO_C\). Write \(\cP_{L,R}\) for the surface-pair
problem \(p^*R\to G\), with \(R\) fixed, and put
\(\cP_L=\cP_{L,\OO_C}\). The physical problem retains its specified
boundary identification with the pullback of this same \(R\).
All geometric direct sums in this section have total source rank at
most one: they combine unframed objects, or one framed object with
unframed objects. In an ordered physical flag there is at most one
nonzero source among the graded factors. The source maps, their
identifications, and their higher compatibilities are part of the
prescribed finite diagram in the ambient enhanced arrow category.
In particular, a map with identity on its nonzero source has cofiber
with zero source. The zero-source physical problem retains the full
unframed Hom complex; the scalar trace-fiber description and the
fixed-determinant comparison are used only for the rank-one diagonal.

Products of independently framed moduli stacks are ordinary product
stacks, each factor retaining its own prescribed source. Such a product
is not identified here with a physical object of source
\(\OO_C^{\oplus n}\). The separated-packet construction below has one
common \(\OO_C\) source and is its own gluing equivalence.
For the local algebra calculations we may still use arbitrary auxiliary
finite framing spaces and arbitrary rectangular matrices. Those
calculations do not enlarge the geometric source-frame range just
specified.

The auxiliary surface-arrow categories used in the meromorphic Hecke
presentations remain unrestricted in this respect: they may use the
fixed line source \(R_D\), its finite direct sums, and their ambient
cone presentations. This does not assert a higher-source-rank
physical critical or orientation comparison.

\begin{lemma}[The compactification comparison in the required frame range]
\label{phys:rank-one-compactification}
Let \(R=0\) or \(\OO_C\), with the prescribed finite source-frame
diagrams above. The boundary-framed physical problems on
\(Y=\mathbf P_C(\OO_C\oplus N)\), framed on \(D=\mathbf P_C N\),
and on \(\pi:Z=\mathbf P_S(V)\), framed on \(D_\infty\), are
naturally equivalent on the indicated coherent, finite-support locus.
Here \(0\to K_S\to V\to\OO_S\to0\) has class \(\alpha_qy\);
on the \(Z\)-side proper support means that
\(G_J=R\pi_*(J\OO_Z(-D_\infty))[1]\) has support proper over the
parameter scheme. The functors agree with restriction to the common
open \(X=\Tot_C N\), retain the specified boundary and source
diagrams, and are inverse on their actual derived mapping spaces.
They preserve finite exact diagrams and commute with derived base
change, including connective Artin dg bases. Products of independently
framed stacks use these functors separately on each factor.
\end{lemma}

\begin{proof}
All projectivizations in this proof use lines. Put \(A=K_CL^{-1}\),
\(B=\OO_C\oplus L\), and
\[
 \rho:\overline S=\mathbf P_C(B)\longrightarrow C,
 \qquad \lambda=\OO_{\overline S}(-1),
 \qquad \Sigma_\infty=\mathbf P_C(L).
\]
Let \(\overline V\subset\rho^*(\OO_C\oplus N)\) be the inverse
image of \(\lambda\subset\rho^*B\), and set
\[
 V'=\overline V\otimes\lambda^{-1},\qquad
 \mathcal A=\rho^*A\otimes\lambda^{-1},\qquad
 0\longrightarrow\mathcal A\longrightarrow V'
       \longrightarrow\OO_{\overline S}\longrightarrow0.
\]
The projection \(\lambda\to\OO_C\) trivializes \(\lambda\) on
\(S=\overline S\setminus\Sigma_\infty\); there this sequence is
the defining sequence of \(V\), with the same signed torsor class.
Notice that \(\mathcal A|_S=K_S\); we do not replace
\(\mathcal A\) by \(K_{\overline S}\).

\emph{The common blow-up.}
The incidence construction gives
\[
 \overline\pi:W=\mathbf P_{\overline S}(\overline V)
               =\mathbf P_{\overline S}(V')\longrightarrow\overline S,
 \qquad b:W=\operatorname{Bl}_{\mathbf P_C(A)}Y\longrightarrow Y.
\]
Indeed, after locally splitting \(\OO_C\oplus N\to B\), the
incidence equation is \(z_0v-z_1u=0\) in
\(\mathbf P^2\times\mathbf P^1\), the blow-up of the ideal
\((z_0,z_1)\). Let \(E\) be the exceptional divisor and put
\(F=\overline\pi^{-1}(\Sigma_\infty)\). Then
\[
 E\simeq\overline S,\qquad F\simeq D,\qquad
 E\cap F\simeq C,\qquad
 Z=W\setminus F,\qquad D_\infty=E\setminus F,
 \qquad b^*D=E+F.
\]
The map \(b|_F\) is the indicated isomorphism with \(D\);
\(b|_E\) is \(\rho:E\to\mathbf P_C(A)\simeq C\).
The two divisors meet transversely. If
\(\overline H=\OO_W(E)=\OO_{\mathbf P(V')}(1)\), the twists are
\[
 \OO_W(F)=\overline\pi^*\lambda^{-1},\quad
 b^*\OO_Y(1)=\overline H\,\overline\pi^*\lambda^{-1},\quad
 \overline H|_E=\mathcal A^{-1},\quad
 \overline H|_F=\OO_D(1)\otimes L.
\]
Also \(\xi:=\OO_E(E)=\rho^*A^{-1}\otimes\lambda\) is the
relative degree-minus-one line for the exceptional projective bundle.
All these descriptions persist after derived base change. In what
follows we work over an arbitrary derived parameter scheme \(T\)
and suppress its subscript. Sources and their prescribed maps are
pulled back from \(C_T\).

\emph{The forward functor and its support.}
For \(j:Z\hookrightarrow W\), define
\[
 \Phi(I)=j^*Lb^*I.
\]
Its frame on \(D_\infty\) is the pullback of the given frame on
\(D\) along \(D_\infty\to\mathbf P_C(A)\hookrightarrow D\).
Set \(J_W=Lb^*I\) and
\(\overline G=R\overline\pi_*(J_W\overline H^{-1})[1]\).
It is perfect. Proper derived base change along
\(\Sigma_\infty\hookrightarrow\overline S\), the frame
\(J_W|_F\simeq R_F\), and the last twist above give
\[
 \overline G|_{\Sigma_\infty}
 \simeq R(D\to C)_*
       (R_D\otimes\OO_D(-1)\otimes L^{-1})[1]=0.
\]
Thus the closed support of \(\overline G\) misses
\(\Sigma_\infty\). Since \(\overline S_T\to T\) is proper,
this support, regarded inside \(S_T\), is proper over \(T\).
Its restriction is \(G_{\Phi(I)}\). This proves the required
family-level support assertion.

\emph{Extension of the relative projective-line data.}
Write \(H=\overline H|_Z\). The relative diagonal and projective
bundle identities give, functorially for a framed \(J\) on \(Z\),
\[
 \begin{gathered}
 G=R\pi_*(JH^{-1})[1],\qquad
 U=R\pi_*(JH^{-2}K_S^{-1})[1],\\
 Q=GK_S^{-1},\qquad
 J\simeq\fib(\pi^*U\longrightarrow\pi^*G\,H).
 \end{gathered}
\]
The frame makes these data a map of triangles
\[
 \begin{CD}
 R_S @>>> U @>>> Q @>{e}>> R_S[1]\\
 @V{s}VV @VVV @V{\mathrm{id}}VV @V{s[1]}VV\\
 G @>>> GV^\vee @>>> Q @>{c_G}>> G[1].
 \end{CD}
\]
Equivalently the data are \(G,s,e\) and the specified homotopy
\(s[1]e\simeq c_G\). This is an equivalence of enhanced diagram
categories: the middle arrow is the map of fibers of that homotopy
square, and the diagonal kernel reconstructs \(J\). Applying the
two displayed coefficient-extraction functors to the reconstructed
fiber returns \(G,U\) and their arrow, with the same unit and
counit. These assertions use the actual diagonal resolution
\[
 0\longrightarrow H_1^{-1}H_2^{-1}\det(V)^{-1}
 \longrightarrow\OO_{Z\times_S Z}\longrightarrow\OO_{\Delta_Z}
 \longrightarrow0,
\]
not only its class.

Let \(K\subset S_T\) be the support of \(G\). Because \(K\to T\)
is proper and \(\overline S_T\to T\) is separated, \(K\) is
closed in \(\overline S_T\) and misses \(\Sigma_\infty\).
Descent on \(S_T\cup(\overline S_T\setminus K)\) extends \(G\)
uniquely by zero to a perfect \(\overline G\). If at least one
argument of an internal Hom is such a supported perfect complex,
that internal Hom is supported on \(K\); descent on the same
cover gives an equivalence of its full mapping spectra on
\(\overline S_T\) and \(S_T\).
Consequently \(s,e,c_G\) and their homotopy extend uniquely,
in the enhanced sense, after putting
\(\overline Q=\overline G\mathcal A^{-1}\) and using the
prescribed source \(R_{\overline S}\). For a finite source-frame
diagram take the union of the finitely many supports and apply
this assertion to all its cells. Source-to-source maps and their
cells remain the given maps over \(C_T\): no full-faithfulness
claim for \(\Perf(\overline S_T)\to\Perf(S_T)\) on arbitrary
source maps is needed. All other mapping spectra involved in
\((G,s,e,s[1]e\simeq c_G)\) have a supported argument; their
homotopy limits therefore extend the whole diagram, including
its higher compatibilities.

Let \(\overline U=\fib(\overline e)\), and use the extended map
of triangles to form
\[
 \mathsf E(J)=
 \fib(\overline\pi^*\overline U\longrightarrow
                 \overline\pi^*\overline G\,\overline H).
\]
Here the relative projective-line identities use
\(\det(V')=\mathcal A\): in particular
\(R\overline\pi_*\overline H^{-1}=0\) and
\(R\overline\pi_*\overline H^{-2}=\mathcal A[-1]\).
They give \(j^*\mathsf E(J)\simeq J\), with its frame.
The upper triangle frames \(\mathsf E(J)|_E\) by \(R_E\).
Off \(\overline\pi^{-1}K\) the same triangle, with
\(\overline G=\overline Q=0\), identifies \(\mathsf E(J)\)
with the prescribed source. It therefore supplies a frame on
\(F\). At \(E\cap F\) these are the same identification from
the same triangle with zero third term, including its homotopy;
the two boundary frames have not been chosen independently.

\emph{Descent through the blow-up.}
Khan's theorem for the actual stable category of perfect complexes
\cite[Theorem C; Remark 2.4]{KhanBlowup}, applied to the
codimension-two quasi-smooth center, gives
\[
 \Perf(W_T)=
 \left\langle Lb^*\Perf(Y_T),\;
 i_{E*}(\rho^*\Perf(C_T)\otimes\xi)\right\rangle,
 \qquad Lb^*\Perf(Y_T)={}^{\perp}
 i_{E*}(\rho^*\Perf(C_T)\otimes\xi).
\]
For every perfect \(M\) on \(C_T\), the frame just constructed
and \(R\rho_*\xi=0\) give
\[
 \RHom_W(\mathsf E(J),i_{E*}(\rho^*M\otimes\xi))
 \simeq\RHom_E(R_E,\rho^*M\otimes\xi)=0.
\]
Thus the actual adjunction counit
\(Lb^*Rb_*\mathsf E(J)\to\mathsf E(J)\) is an equivalence.
Define \(\Psi(J)=Rb_*\mathsf E(J)\); this is perfect since
\(b\) is proper and of finite Tor-amplitude. Restricting the
counit and the constructed \(F\)-frame along \(F\simeq D\)
gives its specified \(D\)-frame. Its pullback to \(E\) is the
original \(E\)-frame: they agree on \(E\cap F\simeq C_T\),
and \(\rho^*:\Perf(C_T)\to\Perf(E_T)\) is fully faithful on
all mapping spaces because \(R\rho_*\OO_E=\OO_C\).
This proves the required corner compatibility without invoking
descent for a closed cover by \(E\) and \(F\).

\emph{The two composites and exact diagrams.}
The blow-up counit and the diagonal-kernel counit give
\(\Phi\Psi(J)\simeq J\), preserving its frame. Conversely,
start with \(I\) on \(Y_T\). The coefficient
\(\overline G\) of \(Lb^*I\) above has derived restriction zero
on \(\Sigma_\infty\), so it is exactly the zero extension of
the coefficient of \(\Phi(I)\). The supported mapping-space
equivalences identify its whole triangle diagram with the
extended diagram. The diagonal unit therefore gives
\(\mathsf E\Phi(I)\simeq Lb^*I\). On \(F\), its constructed
frame and the original \(D\)-frame agree on \(E\cap F\),
so they agree on all mapping spaces by full faithfulness of
\((D\to C)^*\). The blow-up unit now gives
\(I\simeq\Psi\Phi(I)\). These are the units and counits of
the two enhanced equivalences just constructed; their triangle
identities supply the higher comparison cells.

Restriction, derived pullback, proper perfect pushforward, the
supported zero-extension functor, and the displayed fibers are
exact. Applying them to a finite exact diagram with its source
diagram consequently preserves that diagram, its mapping spaces,
and its cofibers. They send the prescribed source to itself and
send every perfect object properly supported in \(X_T\) to its
extension by zero on the other compactification. Thus they
preserve the physical extension-closure and its specified
coherent and stable-pair loci; on the surface side they retain
the same \(G\) and its finite-over-\(C\) condition.
All adjunctions and the relative diagonal commute with derived
base change \cite[\S2.1.5]{KhanBlowup}. For zero extension use
the pulled-back closed support, which remains proper; the same
open-cover construction proves base-change compatibility of
its mapping spaces and cells. Finite unions of supports give
the compatible comparisons between choices. The construction
therefore applies to entire derived families, not only their
geometric fibers or formal completions. No determinant
trivialization is used in this comparison.
\end{proof}

\begin{proposition}\label{phys:critical-equivalence}
For \(R=0\) or \(R=\OO_C\), the boundary-framed physical enhancement
is naturally equivalent, on the indicated locus, to
\(\Crit(\cP_{L,R},g_q)\). These equivalences are defined over
connective Artin differential graded algebras and retain maps and
their homotopies. They are compatible with the prescribed finite
exact diagrams and the direct sums whose total source rank is at
most one. Products of independently framed stacks use the product
of these equivalences, with each source retained separately.
\end{proposition}

\begin{proof}
Fix the prescribed source \(R\), put \(R_S=p^*R\), and set
\(J_{R,G}=\fib(R_S\xrightarrow{s}G)\). No deformation of
\(R\) is included. The diagonal-kernel unit and counit below
are natural in this fixed source and in every prescribed
source-frame diagram.
By Lemma~\ref{phys:rank-one-compactification}, it suffices to work
on the torsor compactification with the same specified source and
finite diagram. Write
\(\pi:Z=\mathbf P_S(V)\to S\), using the lines convention, where
\[
 0\longrightarrow K_S\longrightarrow V\longrightarrow\OO_S
 \longrightarrow0,\qquad H=\OO_Z(D_\infty).
\]
The projective bundle formulas give
\begin{equation}\label{phys:p1-identities}
 R\pi_*H=V^\vee,\qquad R\pi_*H^{-1}=0,\qquad
 R\pi_*H^{-2}=K_S[-1].
\end{equation}
The relative diagonal has resolution
\[
 0\longrightarrow
 H_1^{-1}H_2^{-1}\det(V)^\vee
 \longrightarrow\OO_{Z\times_S Z}
 \longrightarrow\OO_{\Delta_Z}\longrightarrow0.
\]
For a framed perfect object \(I\), define
\[
 G=R\pi_*(IH^{-1})[1],\qquad
 U=R\pi_*(IH^{-2}K_S^{-1})[1],\qquad
 Q=GK_S^{-1}.
\]
Applying this diagonal resolution and then tensoring by \(H\)
recovers
\begin{equation}\label{phys:diagonal-reconstruct}
 I\simeq\fib(\pi^*U\longrightarrow\pi^*G\,H).
\end{equation}
Adjunction identifies the arrow with \(U\to GV^\vee\).
Since \(H|_{D_\infty}=K_S^{-1}\), the framing identifies its
boundary restriction with \(U\to Q\).  Thus the framed object is
equivalently a map of triangles
\[
 \begin{CD}
 R_S @>>> U @>>> Q @>>> R_S[1]\\
 @V{s}VV @VVV @V{\id}VV @V{s[1]}VV\\
 G @>>> GV^\vee @>>> Q @>{c_G}>> G[1].
 \end{CD}
\]
If \(e:Q\to R_S[1]\) is the upper connecting map, the middle
arrow includes the specified homotopy \(s[1]e\simeq c_G\).
In graded cone models, order the summands as
\(U=R_S\oplus Q\) and \(GV^\vee=G\oplus Q\).
The off-diagonal entries of their differentials are respectively
\(e\) and \(c_G\). Write the middle arrow as
\[
 \begin{pmatrix}s&-\varphi\\0&\id\end{pmatrix}.
\]
Thus \(\varphi\) is a degree-zero cochain in \(\RHom_S(Q,G)\),
and \(e\) is a degree-one cochain in \(\RHom_S(Q,R_S)\).
The chain-map equations are
\begin{equation}\label{phys:homotopy-equations}
 d\varphi+se=c_G,\qquad de=0.
\end{equation}
Conversely these equations construct the upper triangle, its map to
the lower triangle, and the fiber \eqref{phys:diagonal-reconstruct}.
Both composites are the unit and counit of the displayed diagonal
kernel.  This also proves the assertion on mapping spaces and higher
homotopies, after every derived base change.

For \(R=0\), the same reconstruction has \(e=0\) and
\(U\simeq Q\); in particular it retains the full unframed
deformation complex. The tangent of \(\cP_{L,R}\) at a pair is
\(\RHom_S(J_{R,G},G)\). Surface duality with proper support identifies
its shifted cotangent with
\(\RHom_S(GK_S^{-1},J_{R,G}[1])\).
Consequently \eqref{phys:homotopy-equations} describes the derived
zero stack of the cotangent section \((c_G,0)\).
In the monic resolution
\[
 [\,p^*E\otimes L^{-1}\xrightarrow{y-\Theta}p^*E\,]
\]
multiplication by \(y\) is chain homotopic to multiplication by
\(\Theta\).  The torsor cocycle \(\alpha_q y\) therefore represents
the covector \(\Tr_C(\alpha_q\Tr(\Theta\,d\Theta))\), including
bundle directions by the trace identity preceding the proposition.
It is \(dg_q\). In a local splitting of the quotient,
$X:E\to E\otimes A$ is the transverse field, and
$\eps:E\to R\otimes K_C$ is the dual framing field.
In the geometric range \(R=0,\OO_C\), use the following dictionary.
The same formulas hold componentwise in the ambient matrix algebra
with an auxiliary frame \(\OO_C^n\), without enlarging the asserted
geometric moduli equivalence.
Write $\psi$ for the cotangent field dual to
$\Theta$, and $\rho_{\mathrm{cot}},\rho_{\mathrm{phys}}$ for
the relation generators in the cotangent and physical models.
With the cone and Serre conventions fixed explicitly below,
\begin{equation}\label{phys:dictionary}
 \psi=-X,\qquad e=-\eps,\qquad
 \rho_{\mathrm{cot}}=-\rho_{\mathrm{phys}}.
\end{equation}
The last sign follows from the first two: they negate the moment
expression, so they also negate its degree-minus-one relation
variable. To identify the reconstruction with the monad below, work on
\(z_1=yz_0\), and put \(u=z_0\), \(v=z_2\), and
\(P=y-\Theta\). We use the \v Cech differential
\((l_u,l_v)\mapsto l_v-l_u\), the residue normalization
\(1/(uv)\mapsto1\), and the alternating diagonal generator
\(u_1v_2-v_1u_2\). Thus the unshifted diagonal-kernel arrow is
\(v m_u-u m_v\), where \(m_u,m_v\) are multiplication by
\(u,v\) on its coefficient complexes. Rotating the diagonal
triangle to \(M\to\pi^*U\to\pi^*GH\) changes this sign:
\begin{equation}\label{phys:diagonal-arrow-normalized}
 \eta=u m_v-v m_u,\qquad \eta|_{D_\infty}=-m_u.
\end{equation}
We retain this minus sign in the identification \(U\to Q\).
The connecting map for
\(0\to\OO(-2)\xrightarrow{u}\OO(-1)\to\OO_{D_\infty}\to0\)
sends \(1\) to \(1/(uv)\) in these conventions. Consequently
the given projection frame of the monad induces the positive
source inclusion \(R\to U\). In cone coordinates for the
upper triangle, its connecting degree-one cochain is its
\(Q\)-to-\(R\) differential entry.

Use the ordered residue bases \(1/(u^2v),1/(uv^2)\) of
\(H^1(\OO(-3))\) and \(1/(uv)\) of \(H^1(\OO(-2))\).
Coefficient extraction for \(G\) gives
\[
 \begin{pmatrix}X&-1\\P&0\end{pmatrix}.
\]
The projection onto the first lower and second upper coordinates,
with inclusions \(a\mapsto(a,Xa)\) and \(b\mapsto(0,b)\), contracts the unit block
and gives \([E\xrightarrow{P}E]\).
For \(U\), also use the ordered residues
\(1/(u^3v),1/(u^2v^2),1/(uv^3)\) of \(H^1(\OO(-4))\).
The same extraction gives the local total complex
\(E^3\to E^4\oplus R\to E\), with
\begin{align*}
 \alpha_U(a,b,c)
   &=(Xa-b,\ Xb-c,\ Pa,\ Pb,\ \eps a),\\
 \beta_U(d_1,e_1,d_2,e_2,r)
   &=-Pd_1+Xd_2-e_2+sr,\qquad
 \gamma_U(a,b,c)=-\rho a.
\end{align*}
Here \(d\rho=XP-PX+s\eps\), so
\(\beta_U\alpha_U=(d\rho,0,0)\). Projection to \((a;d_2,r)\)
has the dg inclusion
\[
 a\longmapsto(a,Xa,X^2a)+\rho a\,e_2,\qquad
 (d,r)\longmapsto(0,0,d,Xd+sr,r).
\]
Here \(e_2\) in the inclusion denotes its middle coordinate vector.
The coefficient-degree-minus-one term \(\rho a\,e_2\)
cancels both the commutator discrepancy and the top ghost
entry. The kernel is contracted by three unit pivots. These
are calculations over the universal coefficient dg algebra.

On this reduced complex, \(m_u\) is the projection to the
monic complex, while \(m_v\) has diagonal \(X\), source
entry \(s\), and degree-minus-one entry \(\rho\).
Because the map \(U\to Q\) is \(-m_u\), the \(Q\) coordinate is the
negative of that monic coordinate. Thus the upper connecting
cochain is \(e=-\eps\), and the \(Q\)-part of the middle
arrow is \(-X-\rho\), while its source part is \(s\).
Writing \(\varphi\) for the negative of that \(Q\)-part
recovers exactly the convention
\(d\varphi+se=c_G\): on a splitting,
\[
 d(X+\rho)=PX-XP+d\rho=s\eps,\qquad se=-s\eps.
\]
The non-split diagrams glue by the same relative diagonal.

For the surface Serre identification use the monic-resolution
pairing \(\Tr(X\,\delta P)\), with its ordered normal residue
normalized to one. Since \(\delta P=-\delta\Theta\), the
cotangent coordinate is \(\psi=-X\); its section coordinate
is the already identified \(e=-\eps\). Hence the cotangent
moment expression is the negative of the physical one, and
\(\rho_{\mathrm{cot}}=-\rho_{\mathrm{phys}}\).
There is no further independent sign change after these
residue, diagonal, and cone normalizations have been fixed.

The diagonal and blow-up units and counits now identify the
monad with the image of this very diagram under the inverse
compactification functor. The comparison uses the universal
dg matrices, including their source entries and odd relation
entries, and is natural on rectangular Hom complexes and
finite source-frame diagrams. Thus the displayed full Hom
map \(\kappa\), restricted to \(r=0\) in the fixed-source
problem, gives the actual map on deformation
complexes for this same reconstruction functor.
This proves the claimed equivalence.
\end{proof}

For the split bundle \(L\oplus K_CL^{-1}\), the function is zero.
For \(N=K_C\oplus\OO_C\) and the fixed positive quotient \(q_0\),
it is the function \eqref{phys:potential}.  These two uses have the
same cone convention and the same dictionary
\eqref{phys:dictionary}.

\subsection{The full deformation complex and its trace}

We record a model that determines both the closed form and its
orientation in the geometric range \(R=0,\OO_C\). For the ambient
monad and rectangular Hom calculations alone we allow an arbitrary
auxiliary framing bundle \(R=\OO_C^n\); these algebraic calculations
assert no additional all-framing-rank moduli equivalence.
On a curve and bundle chart, write \(V_0\) for the
curve pushdown and \(W\) for the two normal directions, with
\(\Delta=\det W\).  The universal coefficient algebra has ordinary
coordinates \(\Theta,X,s,\eps\), and all matrix entries of an odd
coordinate \(\rho\), with
\[
 |\rho|=-1,\qquad d\rho=[\Theta,X]+s\eps.
\]
For homogeneous coefficients and homogeneous matrix maps we use
\((a\otimes f)(b\otimes h)=(-1)^{|f||b|}ab\otimes fh\).
On the relative projective plane, let \([z_0:z_1:z_2]\) be the
homogeneous coordinates, with \(D=(z_0=0)\).
The universal perfect complex has
terms
\[
 M^{-1}=V_0\Delta^{-1}\OO(-2),\quad
 M^0=(V_0\otimes W^\vee)\OO(-1)\oplus R,\quad
 M^1=V_0\OO
\]
and arrows
\begin{align}
 \alpha&=(z_0X-z_2,\;-(z_0\Theta-z_1),\;z_0^2\eps),\nonumber\\
 \beta&=(z_0\Theta-z_1,\;z_0X-z_2,\;s),\qquad
 \gamma=-z_0^2\rho:M^{-1}\longrightarrow M^1.
 \label{phys:monad}
\end{align}
The matrix degree of \(\gamma\) is two and its coefficient degree is
minus one.  Hence it is part of the total differential, and
\(d\gamma+\beta\alpha=0\).
Projection to \(R\) gives a framing on \(2D\): near \(D=(z_0=0)\)
the remaining two-variable Koszul complex is contractible, since
one of \(z_1,z_2\) is invertible.

For objects \(i,j\), the strict morphism model
\(\widetilde{\mathcal C}_{ij}\) has generators
\[
 (g,r)\ \text{in degree }0,\qquad
 (a,b,u,v)\ \text{in degree }1,\qquad
 w\ \text{in degree }2.
\]
The source and target types are
\(g,a,b,w:V_i\to V_j\), \(r:R_i\to R_j\),
\(u:R_i\to V_j\), and \(v:V_i\to R_j\), with the normal
twists in \eqref{phys:monad}.  Its differential is
\begin{align}
 D(g,r)&=(g\Theta_i-\Theta_jg,\ gX_i-X_jg,\
          gs_i-s_jr,\ r\eps_i-\eps_jg)
          -g\rho_i+\rho_jg,\nonumber\\
 D(a,b,u,v)&=aX_i-X_ja+\Theta_jb-b\Theta_i
                 +u\eps_i+s_jv,\qquad Dw=0.
 \label{phys:hom-differential}
\end{align}
The last two terms of \(D(g,r)\) belong to the relation slot.
Indeed, applying the second line to the four field entries gives
\(g([\Theta_i,X_i]+s_i\eps_i)
-([\Theta_j,X_j]+s_j\eps_j)g\), which is canceled by their
coefficient differential.

The map to monad morphisms sends \((g,r)\) to
\(\operatorname{diag}(g,g,g,r,g)\), a field to minus the
derivative of \eqref{phys:monad}, and \(w\) to the
lower-to-top entry \(-z_0^2w\).  Denote it by \(\kappa\).
Its field entries, in the order lower, middle, frame, top, are
\[
 (-z_0b,z_0a,-z_0^2v),\qquad
 (-z_0a,-z_0b,-u).
\]
The only product of positive-degree generators that can be nonzero is
\begin{equation}\label{phys:field-product}
 (a_2,b_2,u_2,v_2)(a_1,b_1,u_1,v_1)
 =w(-a_2b_1+b_2a_1-u_2v_1).
\end{equation}
Degree-zero products and their actions are ordinary rectangular
composition.  Equations \eqref{phys:hom-differential} and
\eqref{phys:field-product} follow by multiplication of the displayed
matrices.  Thus \(\kappa\) is a morphism of differential graded
categories.

\begin{lemma}\label{phys:monad-hom}
The morphism \(\kappa\) is a quasi-isomorphism on every universal
chart and after arbitrary derived base change.  The relative
boundary-framing complex is its subcomplex \(r=0\).
\end{lemma}

\begin{proof}
All entries in the matrix Hom complex have projective-plane twists
between \(-2\) and \(2\), whose higher cohomology vanishes.
At zero fields the monad is
\(\OO\otimes R\oplus i_*V_0[-1]\).
The Koszul resolution of the point \(i\) gives the four Hom blocks
\[
\begin{array}{c|c}
 \text{source and target} & \text{nonzero cohomology}\\ \hline
 i_*V_i[-1],\,i_*V_j[-1]&
 \Hom(V_i,V_j)\otimes\bigwedge^kW\quad(k=0,1,2)\\
 \OO R_i,\,i_*V_j[-1]&\Hom(R_i,V_j)\quad(k=1)\\
 i_*V_i[-1],\,\OO R_j&\Hom(V_i,R_j)\Delta\quad(k=1)\\
 \OO R_i,\,\OO R_j&\Hom(R_i,R_j)\quad(k=0).
\end{array}
\]
For the first block, differentiation of the two Koszul equations gives
the two exterior generators, and the lower-to-top map gives their
exterior product.  The two framing maps give respectively the
restriction and the top Koszul class.  Thus the displayed map
\(\kappa\) identifies every generator with the corresponding class
in this table.

Combine simultaneous dilation in the two normal directions with the
central \(V_0\)-gauge action.  Each of \(\Theta,X,s,\eps\)
has weight one, and \(\rho\) has weight two.
The cone of \(\kappa\) is a perfect equivariant complex on the
whole affine derived chart.  If its classical support were nonempty,
the positive dilation would put the origin in its closure.  Its
derived fiber at the origin is zero by the calculation above.
Derived Nakayama then makes that support empty.  This argument is
made before imposing a stability open, and its quasi-isomorphism
can subsequently be pulled back to any derived base.
Boundary restriction is exactly \((g,r)\mapsto r\), proving the
last assertion.
\end{proof}

Write \(\mathcal C_{ij}\) for \(r=0\).
For the ambient monad with arbitrary auxiliary framing rank, this
is the fiber of its entire boundary restriction. In the geometric
rank-one diagonal problem it is also the scalar trace fiber; in the
zero-source problem it is the full unframed Hom complex.

\begin{lemma}\label{phys:proper-trace}
The proper relative Serre trace on \(\mathcal C\) is the cochain
pairing
\begin{align}
 q_{\mathcal C}(g,w)&=q_{\mathcal C}(w,g)=\Tr(gw),\nonumber\\
 q_{\mathcal C}((a,b,u,v),(a',b',u',v'))
   &=-\Tr(ab'-ba')-\Tr(v'u)+\Tr(vu').
 \label{phys:raw-pairing}
\end{align}
The last two traces are taken on the respective framing spaces.
After the shift \(T=\mathcal C[1]\), it agrees under
\eqref{phys:dictionary} with the canonical critical pairing.
\end{lemma}

\begin{proof}
Let \(\pi\) be the projection from the relative projective plane
to its curve-and-bundle chart, and let \(\pi_D\) be its boundary
restriction. Put \(G_j=R\pi_*\RHom(M,M(-jD))\).
The second-order framing gives
\(G_2\simeq G_1\), because its boundary cone is
\(\operatorname{End}(R)\otimes R\pi_{D*}\OO_D(-D)=0\).
The pairing in question is the specific product
\[
 G_1\otimes G_1\simeq G_2\otimes G_1
 \longrightarrow G_3
 \xrightarrow{\Tr,\ \mathrm{Serre}}\Delta[-2].
\]
We compute its sign in the ordered cover
\((z_0\ne0,z_1\ne0,z_2\ne0)\).
Put \(x=z_1,y=z_2\), and order the five monad slots as
lower, middle one, middle two, frame, top.
At the origin the nonzero differential entries are
\[
 d_{21}=-y,\quad d_{31}=x,\quad
 d_{52}=-x,\quad d_{53}=-y.
\]
The contractions away from the point are
\[
 h_x=\frac{E_{13}-E_{25}}{x},\qquad
 h_y=-\frac{E_{12}+E_{35}}{y},
\]
where \(E_{ij}\) is the elementary matrix.
They satisfy \([d,h_x]=[d,h_y]=P_V\), the projector onto
the unframed summand.
Use the total differential
\(\delta_{\mathrm{\check Cech}}+(-1)^p[d,-]\) in Čech degree \(p\).
The two normal cocycles in \(G_1\) are
\(T=E_{31}-E_{52}\) and \(X=-E_{21}-E_{53}\).
A \(G_2\) lift of \(T\) has components
\[
 T/z_0,\qquad b_{01}=Th_x/z_0,\quad b_{02}=Th_y/z_0,
 \quad b_{12}=0,\qquad
 c_T=-h_x(b_{01}-b_{02}).
\]
Multiplication verifies
\([d,b_{0i}]=-T/z_0\),
\([d,c_T]+b_{01}-b_{02}=0\), and
\[
 \operatorname{str}(c_TX)=-\frac1{z_0xy}.
\]
For the section cocycle the corresponding components are
\[
 -E_{54}/z_0^2,\quad
 -E_{24}/(z_0^2x),\quad -E_{34}/(z_0^2y),\quad
 c_u=-E_{14}/(z_0^2xy).
\]
The dual section in \(G_1\) is \(v_1=-z_0E_{41}\), and
\(\operatorname{str}(c_uv_1)=-1/(z_0xy)\).
For the gauge class the top component of its lift is
\(c_g=-h_xh_y/z_0^2\); multiplication by the relation
\(-z_0E_{51}\) has supertrace \(+1/(z_0xy)\).
Here the supertrace is
\(-m_{11}+m_{22}+m_{33}+m_{44}-m_{55}\).
Reversing the two field factors reverses their sign, whereas reversing
gauge and relation does not.  The ordered projective Serre trace
sends \(1/(z_0xy)\) to \(+1\); this is the ordered residue convention
of \cite[Proposition 5.2.3]{NayakSastry}.
Tensoring these calculations with arbitrary rectangular Hom
spaces gives exactly \eqref{phys:raw-pairing}.

There is also a direct differential check.  If \(P\) is minus the
field pairing in \eqref{phys:raw-pairing}, cyclic trace gives
\(P(Dg,z)=\Tr(gDz)\).  For opposite gauge inputs \(g,h\), the
additional ghost terms cancel as
\[
 \Tr\bigl((-g\rho_i+\rho_jg)h
       +g(-h\rho_j+\rho_ih)\bigr)=0.
\]
These identities verify the cochain relation with all ghosts.

To see that the origin calculation determines the entire universal
pairing, assign generator degree \(i\) the section-module weight
\(-i\).  The target \(\Delta[-2]\) has degree two and weight
\(-2\).  A pairing cochain of degree \(-k\), with \(r\) ghosts and
ordinary polynomial degree \(n\), would satisfy
\[
 r=2+k-i-j,\qquad n+2r=2-i-j,
 \quad\text{hence}\quad n+r+k=0.
\]
For \(k>0\) there is no such cochain; for \(k=0\) only constants on
complementary generator degrees occur.  Finite semifreeness and
exact invariants for the reductive frame group justify this
calculation in derived Hom.  Thus the comparison and its descent
are fixed by the origin computation.  The resulting universal maps pull back to every test algebra.

Finally décalage, with \(s\) denoting suspension, gives
\(\omega(su,sv)=(-1)^{|u|}q_{\mathcal C}(u,v)\).
The tangent field form is consequently
\(\Tr(d\Theta\wedge dX)+ds\wedge d\eps\), the derivative of
\(-\Tr(X\,d\Theta)-\eps\,ds\).
For a coordinate of degree \(a\), the canonical raw cross pairing
of its cotangent generator with the base generator is
\((-1)^{a+1}(-1)^a=-1\) times evaluation.
The whole dual-half reversal in \eqref{phys:dictionary} therefore
matches the gauge--relation block as well.
\end{proof}

\subsection{Closed forms and the determinant square}

We specify the closed lift of the trace just calculated.
In the convention of \cite[Theorem 2.12]{PTVV}, the leading
component of \(\mathrm{Ch}_2\) is
\(\tfrac12\Tr(\mathrm{mult})\).  We therefore use
\begin{equation}\label{phys:closed-normalization}
 \omega_{\Perf}^{\Tr}=2\mathrm{Ch}_2.
\end{equation}
On \(Y\), the given volume has \(K_Y=\OO_Y(-3D)\).
For the geometric frame \(R=0\) or \(\OO_C\), the framed mapping
construction of \cite[Theorem 3.3]{Spaide}, with extra divisor \(D\),
applies: the lift of the specified framing from \(D\) to \(2D\) is
étale because
\(R\Gamma(D,\operatorname{End}(R_\partial)
\otimes\OO_D(-D))[1]=0\), where
\(R_\partial=(D\to C)^*R\).
Its framing isotropic path is zero, since the ideals of \(D\) and
\(2D\) multiply to zero on \(3D\).  The other path is the boundary
triangle \(K_Y\to\OO_Y\to\OO_{3D}\).
This constructs a closed \((-1)\)-shifted form whose leading
pairing is precisely the proper product in
Lemma~\ref{phys:proper-trace}.
The factor in \eqref{phys:closed-normalization} does not change the
coefficient \(1/2\) of \eqref{phys:potential}: the latter is its
quadratic primitive coefficient.

On the full ambient Hom complexes, let
\(\widetilde{\operatorname{pr}}:\widetilde{\mathcal C}_{ij}
\to\widetilde{\mathcal B}_{ij}\) be the projection retaining
\((g,r;a,u)\) and forgetting \(b,v,w\). The displayed differential
and composition formulas make this a dg functor. Its restriction
at \(r=0\) is
\(\operatorname{pr}:\mathcal C_{ij}\to\mathcal B_{ij}\).
This restriction respects the left and right actions of the full
ambient category; the prescribed source-frame maps remain in
that category. In the bimodule identities below, \(\operatorname{pr}(h)\)
means the full projection when \(h\) has a source-frame component.
Its kernel has \(b,v\) in degree one and \(w\) in degree two, and
has square zero by \eqref{phys:field-product}.  The pairing
\[
 (b,v),(a,u)\longmapsto\Tr(ba)+\Tr(vu),\qquad
 w,g\longmapsto\Tr(wg)
\]
identifies this kernel with
\(\mathcal B_{ji}^\vee K_C[-2]\).
Writing \(\langle-,-\rangle\) for this pairing, the two bimodule
identities are
\[
 \langle kh,b\rangle=\langle k,\operatorname{pr}(h)b\rangle,\qquad
 \langle hk,b\rangle=(-1)^{|h|(|k|+|b|)}
                         \langle k,b\operatorname{pr}(h)\rangle.
\]
Here \(k\) lies in the kernel and \(h,b\) are homogeneous
composable entries.
In generator degree two they are rectangular trace identities,
using \eqref{phys:field-product}; all other cases vanish.
Thus, after curve sections and Serre duality, there is a natural
paired triangle
\begin{equation}\label{phys:paired-triangle}
 B_{ji}^{\vee}[-3]\longrightarrow C_{ij}
 \longrightarrow B_{ij},\qquad
 B_{ij}=R\Gamma(C,\mathcal B_{ij}),\quad
 C_{ij}=R\Gamma(C,\mathcal C_{ij}).
\end{equation}
It extends entrywise to finite twisted sums and cones in that
ambient category, with their prescribed source-frame diagram, by
their block-matrix differentials. In particular it applies when a
cofiber is a finite-length sheaf.

Here normal dilation means the global scalar action \(n\mapsto un\) on
the rank-two bundle \(N\), with its induced action on the quotient \(L\).
It simultaneously scales \(\Theta\) and \(X\), and is compatible with
\(X_j=X_i-c_{ij}\Theta\).  Its geometric weights on
\((\Theta,X,s,\eps,\rho)\) are \((1,1,0,2,2)\), and \(g_q\) has weight
two.  In the affine contraction used in Lemma~\ref{phys:monad-hom}, we
also compose with the central \(V_0\)-gauge transformation
\(u\,\mathrm{id}_{V_0}\), leaving \(R\) fixed; this gives weights
\((1,1,1,1,2)\).  The volume transgression and the canonical critical
form both have weight two for the geometric action.  For the support
comparisons, the lifts
\((t,\theta,z)\mapsto(f(t),\theta/f'(t),z)\), with all coordinate
parameters retained, commute with this simultaneous normal dilation.

The leading pairing comparison of
Lemma~\ref{phys:proper-trace} extends to the full closed forms.
The leading homotopy \(h_0\) is taken from the universal enhanced trace
comparison.  For the critical equivalence, the equivariant universal
pairing comparison in Lemma~\ref{phys:proper-trace} is compatible with
changes of curve and bundle frames; after derived base change we use
its pullback.  For the supported equivalences below, the comparison
uses the multiplicative maps from supported full endomorphism
complexes to the boundary-twisted proper complexes, together with the
specified support units, counits, and volume-duality counits; the
inputs are then restricted to the boundary-relative deformation
complex, which is the scalar trace fiber on the rank-one diagonal.
These diagrams belong to the same restriction-and-gluing functor and
are formed over the entire parameter base.
More explicitly, on this common equivariant diagram put
\[
 \mathcal E_I=R\Gamma_ZR\mathcal Hom(I,I),\qquad
 \mathcal K_I=R\Gamma_Z\mathscr A_I,\qquad T_I=\mathcal K_I[1],
\]
taking \(H\)-invariants in the fixed problem. Let
\(J_j:\mathcal E_I\to\mathcal G_j
=R\Gamma R\mathcal Hom(I,I(-jD))\), and let
\(\tau:\mathcal G_3\to\OO[-3]\) be supertrace followed by the
specified volume-duality counit. The supported leading pairing is
\[
 q=\tau J_3\mu\,
     (\mathcal K_I\otimes\mathcal K_I\longrightarrow
      \mathcal E_I\otimes\mathcal E_I).
\]
The identity \(J_i(a)J_j(b)=J_{i+j}(ab)\) identifies it with the
boundary-twisted proper pairing. The support units and counits for
the same gluing functor \(\Psi\), together with the volume-duality
comparison, give a comparison cell \(q_A\Rightarrow\Psi^*q_B\)
in this enhanced parameter diagram. After suspension and graded
alternation this is the leading-form path \(\bar h_0\) in
\(F^2\DR/F^3\DR\), with
\(d_{\mathrm{int}}\bar h_0=\bar\delta\), where
\(\delta=\omega_A-\Psi^*\omega_B\).
Every parameter pullback pulls back this same composite and its
comparison cell, including the derivative of \(\Psi\).
Take its weight-two representative as the Hodge-degree-two component
of \(h_0\). Thus \(\delta-Dh_0\in F^3\DR\).
For the Euler field \(\mathcal E\), Cartan's formula gives
\begin{equation}\label{phys:cartan}
 H_0=h_0+\tfrac12\iota_{\mathcal E}(\delta-Dh_0)
 \in F^2\DR,\qquad DH_0=\delta.
\end{equation}
The output used below is this parameter-natural full closed-form
path with \(DH_0=\delta\). Its reduction modulo \(F^3\DR\) need
not equal the input \(\bar h_0\); the orientation square is proved
independently from the actual paired triangle.
This uses the full de Rham mixed complex.  In a formal presentation
with invariant ideal \(J\), the filtration
\(\prod_p J^{\max(m-p,0)}\Omega^p\) makes the operation continuous.
Construct \eqref{phys:cartan} on this common equivariant formal
diagram, with its transition maps, before restricting to a completion
along a selected moving section.

For a diagonal geometric object with \(R=0\) or \(\OO_C\), put
\(B=B_{ii}\). The half line is \(\det B\); its square is given by
\eqref{phys:paired-triangle}, duality, and the canonical critical
factor \((-1)^{\operatorname{vdim}\cP_{L,R}}
       =(-1)^{-\chi(B)}\) in
\cite[Example 3.20]{KPS}.
For \(R=\OO_C\) this is the factor for \(\cP_L\).
This defines the orientation used throughout the paper.
Apply the determinant functor from perfect complexes to graded
lines to this same enhanced exact Hom grid. Its construction through
K-theory sends the grid and its filtration simplices to the actual
line maps, associators, and higher finite-filtration cells
\cite[Sections 2.1--2.2 and Lemma 2.4]{KPS}. This gives compatibility
for the prescribed finite flags and direct sums of total source rank
at most one. Products of separately framed stacks carry the
external-product orientation, with each source retained separately.

\begin{proposition}\label{phys:orientation-square}
Let \(\Psi\) be the equivalence of
Proposition~\ref{phys:critical-equivalence}, or one of the supported
equivalences constructed below, and let \(M_A,M_B\) be the orientation
lines of its source and target. Its specified half-line comparison
\(\gamma:M_A\to\Psi^*M_B\) satisfies
\begin{equation}\label{phys:same-square}
 o_A=\det(d\Psi^*)\,o_B\,\gamma^{\otimes2},
 \qquad d\Psi^*:\Psi^*\mathbb L_B\longrightarrow\mathbb L_A.
\end{equation}
Here \(o_A,o_B\) are the orientation square maps and
\(\mathbb L_A,\mathbb L_B\) are cotangent complexes.
For the finite-modification comparisons of
Lemma~\ref{phys:supported-determinant}, this assertion first uses
the baseline-relative roots and quotient square maps defined there.
A common baseline is restored by its identity; distinct global
baselines require the separate point-unit choices below to compare
absolute coefficients. The core case is proved here; the supported
case is proved after its actual derivative has been constructed.
\end{proposition}

\begin{proof}
First consider Proposition~\ref{phys:critical-equivalence}.
Write its paired triangle as \(K\to C\to B\), with
\(h:K\xrightarrow{\sim}B^\vee[-3]\).
The cotangent triangle is
\[
 B^\vee[-1]\longrightarrow C^\vee[-1]
 \longrightarrow K^\vee[-1].
\]
Identify its last object with \(B[2]\) by the inverse of
\(h^\vee[-1]\), using the same shifted double-dual convention as
in \cite[Appendix B.1]{KPS}.
The physical and critical triangles have identical first arrows.
On the last term, the dual of the equality
\(h_{\mathrm{crit}}\Psi_K=h_{\mathrm{phys}}\), proved in
Lemma~\ref{phys:proper-trace}, is
\[
 \Psi_K^\vee[-1]h_{\mathrm{crit}}^\vee[-1]
 =h_{\mathrm{phys}}^\vee[-1].
\]
Consequently these are equivalent diagrams of fiber sequences.
Taking their graded determinants, and inserting the same critical
factor on both sides, proves \eqref{phys:same-square}.
This keeps the direction of the cotangent derivative.
For example, scaling \(h\) by \(c\) changes the raw square by
\(c^{\chi(B)}\), and negating the whole dual half changes its
derivative determinant by \((-1)^{\chi(B)}\); these are the same
factor for \(c=-1\).  Dualizing and shifting inverts the full determinant map.

For a prescribed finite exact diagram in the geometric source-frame
range above, apply this proof to the paired bimodule triangles
\eqref{phys:paired-triangle} on every entry of its double Hom grid.
Naturality of duality and determinant double-sequence coherence give
the asserted square for the resulting half-line map. Products of
separately framed diagrams use the external product of these maps.
The supported case and the identification of its full map with the
derivative of the specified \(\Psi\) are spelled out in
Lemma~\ref{phys:supported-determinant}.
\end{proof}

\subsection{The fixed positive quotient}

We compare this orientation with the canonical one for
\(N=K_C\oplus\OO_C\).
For two fixed even-degree quotients \(q_i:N\to L_i\), put
\(A_i=\ker q_i\), and assume their kernels are generically
transverse.  In the full deformation complex the dual-section
and relation terms form a common isotropic subcomplex \(J\).
Its orthogonal quotient is
\[
 J^\perp/J=\operatorname{End}(E)\otimes N[-1],
\]
and the two isotropic halves have quotients
\(\operatorname{End}(E)\otimes A_i[-1]\).
These are filtrations of paired complexes.

\begin{lemma}\label{phys:fixed-quotient}
The two orientation roots differ by
\(\mathcal C_{\mathrm{res}}^{\,r^2}\), where
\(\mathcal C_{\mathrm{res}}\) is one fixed quadratic line depending
only on the two quotients.  Choosing its quadratic trivialization
once gives a square-preserving comparison, compatible with the
prescribed flags, direct sums of total source rank at most one, and
external products of separately framed stacks. Its factors cancel
canonically between a finite modification and its same-rank baseline.
\end{lemma}

\begin{proof}
Refine the filtration by \(J\), the two isotropic halves, and
\(J^\perp\).  Determinant double-sequence coherence cancels the
common hyperbolic part of their squares.  The remaining ratio is the
Serre linking form on the fixed finite module
\(N/(A_0+A_1)\), of length
\(m=\deg L_0+\deg L_1-2(g-1)\).
Choose a local ordered frame with
\[
 A_1=\OO v_1,\quad
 A_0=\OO(uv_1+t^av_2),\quad
 v_1\wedge v_2=dt,
\]
where \(u\) is a unit.  Decomposing \(xv_2\) along these two lines
gives the linking form
\[
 b_{\mathrm{res}}(x,y)=\operatorname{Res}
              \frac{uxy\,dt}{t^a}.
\]
Adding an integral lift does not change the residue.  In the
basis \(1,t,\ldots,t^{a-1}\), its determinant is
\((-1)^{a(a-1)/2}u(0)^a\).
Tensoring with the trace form on \(\operatorname{End}(E)\)
gives
\[
 \det b_E
 =(-1)^{mr(r-1)/2}(\det b_{\mathrm{res}})^{r^2}.
\]
The length \(m\) is even, so the additional sign is one.
A change of frame acts by \(\operatorname{Ad}(g)\), whose
determinant over the finite support ring is one; its norm is also
one.  Thus this is an equality of quadratic line maps over
nonreduced bases, independent of \(E\) and of all its fields.
The difference of the critical factors has exponent
\(r^2(\deg L_1-\deg L_0)\), which is even.

For a permitted geometric direct sum, opposite cross-Hom blocks give
 the factor \(\mathcal C_{\mathrm{res}}^{2r_1r_2}\), contracted by
 its quadratic form. The interchange sign is
 \((-1)^{mr_1r_2}=1\).
The common determinant filtration gives coherence for further
allowed blocks and refinements. Separate framed factors retain
separate sources under external products. A modification and its
baseline have the same curve rank, so their factors cancel by
evaluation, including when the defect meets the residue divisor.
\end{proof}

\subsection{Support gluing and the derivative}

For the fixed-point calculation use the equivariant projection
\[
 q_K:K_C\oplus\OO_C\longrightarrow K_C,\qquad
 S_K=\Tot_C K_C.
\]
Transport the fixed positive-quotient orientation by
Lemma~\ref{phys:fixed-quotient}. Both quotient degrees are even,
and their kernels are generically transverse: otherwise the
component $\OO_C\to L$ of the positive quotient would vanish,
forcing a surjection $K_C\to L$ contrary to $\deg L>\deg K_C$.
The fixed quadratic
factor has exponent \(r^2\) and cancels between a modification
and its same-rank baseline. All Hom, section, support, and duality
maps below are equivariant for the torus \(H\) defined next.
Their determinant grids are taken weight by weight: weight zero
supplies the orientation of the fixed enhancement, and the moving
weights supply the localization index.

Here is the lift to the chosen orientation that will also be
used for the reference torus \(R\) of
\eqref{fock:second-torus}. The projection \(q_K\) is equivariant
for \(H\), and on the reference curve for \(H\times R\).
The universal surface pair, its fixed source, and
\[
 B_G=\fib\bigl(\RHom_{S_K}(G,G)\longrightarrow R\Gamma(S_K,G)\bigr)
\]
therefore form an equivariant perfect complex. The natural
linearization of \(\det B_G\), together with the equivariant
paired triangle and the Serre trace in the full threefold
complex, makes its orientation square equivariant. Volume invariance is used for this trace
pairing; the determinant of \(B_G\) supplies the separate
lift to the square root.
Give the fixed quadratic line
\(\mathcal C_{\mathrm{res}}\) of
Lemma~\ref{phys:fixed-quotient} the trivial torus action and
transport this linearization through the fixed
square-preserving comparison. This equips the already chosen
positive-quotient orientation with a lift of \(H\), and in
the reference problem of \(H\times R\). It does not require
the positive quotient itself to be equivariant.
Since \(H\) and \(R\) commute, taking \(H\)-invariants in
the paired triangle is \(R\)-equivariant. The localized
root is consequently \(\det(B_G^H)\), with its
\(R\)-equivariant square, as in the determinant calculation
below. Relative roots, the four-Hom maps and common-baseline
identities inherit these lifts.

At a rigid fixed baseline, and at a rigid common \(H,R\)-fixed
point after both localizations, the full fixed complex is acyclic.
Its canonical determinant trivialization is equivariant.
If a remaining torus acts on the oriented point root by a
character \(\xi\), equivariance of its square gives
\(\xi^2=1\). The character lattice of a torus has no torsion,
so \(\xi=1\). Hence the point isometries and the calibrated
point-unit maps chosen below are equivariant after their
constant pullbacks. This argument concerns the full fixed
complex and does not claim that the surface half is acyclic.

Let \(Z_\lambda\subset\Tot_C(K_C\oplus\OO_C)\)
be the monomial thickening specified by a partition \(\lambda\),
and let \(I_0=\fib(\OO\to\OO_{Z_\lambda})\).
Use the volume-preserving torus
\[
 H:(\theta,z)\longmapsto(a\theta,a^{-1}z).
\]
Consider a finite modification
\(0\to\OO_{Z_\lambda}\to F\to\widetilde T\to0\).
Ordinary \(H\)-fixed families of these modifications are identified
by curve duality with quotients of the dualizing module
\(\omega_{Z_\lambda}\), where
\(\omega_{Z_\lambda}=\Hom_C(\OO_{Z_\lambda},K_C)\).

Let two étale coordinate maps, over a smooth parameter scheme,
identify selected neighborhoods of the finite defect support with
neighborhoods on a reference curve.  Their normal lifts have the
form
\[
 (t,\theta,z)\longmapsto
 (f(t),\,\theta/f'(t),\,z),
\]
so they preserve \(dt\wedge d\theta\wedge dz\).
The coordinate maps on ordinary quotient schemes will be denoted by
\(\mathsf A,\mathsf B\).

\begin{lemma}\label{phys:support-gluing}
On the selected support branch there is a formal equivalence of the
specified \(H\)-fixed physical enhancements whose truncation is
\(\mathsf B\mathsf A^{-1}\) on every ordinary Artin base.
It is constructed on all connective Artin bases by restriction and
gluing with fixed determinant.
\end{lemma}

\begin{proof}
For a rank-one perfect object define
\[
 \mathscr A_I=\fib(R\mathcal Hom_Y(I,I)\xrightarrow{\operatorname{str}}\OO_Y).
\]
The identity has supertrace one, so this is the strict trace kernel
in a locally free model.
Near \(\OO_D\), the perfect-object stack equals the derived
Picard stack formally: derived Nakayama and Tor-amplitude zero
make the deformation an invertible module.
Moreover \(R\Gamma(Y,\OO_Y)\simeq R\Gamma(D,\OO_D)\).
The determinant and boundary restriction square therefore identifies
the boundary-framed formal problem with the fixed-determinant
formal problem, including all higher automorphisms.

If \(Z\) is the underlying finite defect support and \(U=Y-Z\),
the modification problem is
\begin{equation}\label{phys:modification}
 \bigl(\Perf(Y)\times_{\Pic(Y)}\{\det I_0\}\bigr)
 \mathop{\times}_{\Perf(U)\times_{\Pic(U)}\{\det I_0|_U\}}
 \{I_0|_U\}.
\end{equation}
It has deformation complex \(R\Gamma_Z\mathscr A_I\).
An étale map on the selected finite support is universally
injective and proper there, hence a closed immersion onto that
support.  Delete the other sheets over it.  This gives an
elementary distinguished square with the open complement.
Descent for \(\Perf\) and \(\Pic\) gives an equivalence of
\eqref{phys:modification} on the two sides.  Its inverse is the
Mayer--Vietoris homotopy fiber of the difference of restriction
maps; the same fiber on mapping complexes gives full faithfulness
and the higher cells \cite[Tag 08GS]{Stacks}.
For a connective dg base, the same homotopy fiber is taken in dg
modules; the differential and the full mapping complexes glue as well.
Perfection and invertibility are \'etale local, so this first glues
the enhanced $\Perf$ and $\Pic$ diagrams and then their specified
determinant fibers. This construction uses the open complement in
the derived ambient.

For the monomial baseline, its transverse ideal has scalar
endomorphisms, local \(\Ext^1\) equal to the Hilbert tangent
representation, and no higher local Ext, by the two-variable
Hilbert--Burch resolution.  The two tangent characters at a box
are \(a^{h_b}\) and \(a^{-h_b}\), by
\cite[Proposition 3.19]{NakajimaMore}; none is zero-weight.
After removing scalars, the \(H\)-invariant baseline complex on
the complement and its overlaps is therefore acyclic.
Curve sections and localization in curve points preserve these
characters.  For a square-zero extension of an Artin base, the
obstructions, choices, and all automorphisms for forgetting the
complement identification are shifts of this acyclic complex.
Induction over small extensions and the Postnikov tower proves
that forgetting it is a formal equivalence.

It remains to identify the ordinary map.  In an ordinary Artin
family, the curve pushdown \(E\) is locally free.
The monomial annihilator acts by zero away from the defect.
A local curve parameter, or its monic characteristic polynomial,
is a nonzerodivisor on the free curve module over an Artin ring.
The annihilator consequently acts by zero everywhere.
The section gives
\(0\to\OO_{Z_\lambda}\to F\to\widetilde T\to0\)
with base-flat finite cokernel.  Relative curve duality gives its
quotient of \(\omega_{Z_\lambda}\).
Selected-sheet pullback commutes with these operations and with
the section.  Hence the truncation is exactly
\(\mathsf B\mathsf A^{-1}\) on ordinary Artin families.
\end{proof}

\paragraph{Baseline roots and point units.}
On \(S_K\), set
\[
 B_G=\fib\bigl(\RHom_{S_K}(G,G)\to R\Gamma(S_K,G)\bigr),
 \quad M(G)=\det B_G,\quad M_H(G)=\det(B_G^H).
\]
The hook-character computation in the preceding proof makes the
full \(H\)-fixed physical complex of a monomial baseline acyclic.
It does not make its surface half
\(B_{G_0}^H\) acyclic. The resulting orientation of this rigid
point is a graded quadratic line
\[
 \mathbf o_0=(M_H(G_0),o_0),\qquad
 o_0:M_H(G_0)^{\otimes2}\xrightarrow{\sim}\C,
\]
where the target uses the canonical acyclic determinant of the full
physical cotangent complex. For a modification use the relative
orientation and its underlying root
\begin{equation}\label{phys:relative-root}
 \overline{\mathbf o}_G=\mathbf o_G\otimes\mathbf o_0^{-1},
 \qquad \overline M_H(G)=M_H(G)\otimes M_H(G_0)^{-1}.
\end{equation}
The inverse and the quotient square are formed in the groupoid of
graded orientations, with its evaluation and regrouping maps; in
particular the critical factor of \cite[Example 3.20]{KPS} remains
present. Write \(U_0\) for the normalized monodromic DT coefficient
of the oriented point \(\mathbf o_0\). Thom--Sebastiani identifies
the coefficient of \eqref{phys:relative-root} with
\(\overline\Phi_G=\Phi_G\otimes U_0^{-1}\).

For each fixed global baseline choose an algebraic isometry of
\(\mathbf o_0\) with the standard oriented point of the same
parity; it exists since \(o_0\) is nondegenerate over \(\C\).
Use the even-point unit and the odd-point unit \(a\) of
\cite[Section 7.8, (7.30)--(7.33)]{KPS}, with the odd--odd
orientation product \(1\boxtimes1\mapsto-\sqrt{-1}\) and the
normalization \((7.31)=\id_{\Q}\). This gives a chosen unit
\(\epsilon_0:U_0\xrightarrow{\sim}\Q\).
These are Hodge morphisms by the normalized point-chart calculation.
After trivializing its point orientation torsor, the even zero chart
gives \(\Q\); for the odd quadratic chart our conventions give
\[
 \phi_{x^2}^{\mathrm{mon}}(\Q_{\A^1})=\La,\qquad
 \Phi_{(\A^1,x^2)}=\La\otimes\La^{-1}=\Q.
\]
Thus the full normalized point objects have type \((0,0)\) and
trivial auxiliary monodromy, before taking Betti realization. The
rational calibrated unit is consequently a Hodge morphism between
these point objects. The algebraic isometry is chosen first;
\(\epsilon_0\) is not used to construct a half-line isometry.
For \(xy=z_1^2+z_2^2\), with
\(z_1=(x-y)/(2\sqrt{-1})\), \(z_2=(x+y)/2\), the compact
calibration is the one in \cite[Lemma 3.4]{Kinjo}:
the positive real product thimble projects with determinant \(+1\)
to the normal \(y\)-axis for \(x_!\). Projection to the other
axis has determinant \(-1\). We retain this axis and the product
calibrations in \cite[(4.6)--(4.7)]{KPS}.
All point choices are pulled back unchanged over support and
coordinate parameter spaces; products use these choices and the
specified odd--odd comparison and Thom--Sebastiani associativity
\cite[(4.21)]{KPS}. Graded permutation signs remain in the
determinant grids. The same convention will be used for other
isolated rigid fixed points.

For different global baselines the relative coefficient comparison
is converted to an absolute one by
\begin{equation}\label{phys:absolute-coefficient}
 \Phi_A\simeq\overline\Phi_A\otimes U_{A,0}
 \longrightarrow\Psi^*\overline\Phi_B\otimes U_{A,0}
 \xrightarrow{\,\id\otimes\epsilon_{B,0}^{-1}\epsilon_{A,0}\,}
 \Psi^*(\overline\Phi_B\otimes U_{B,0})\simeq\Psi^*\Phi_B.
\end{equation}
For a common baseline use its identity throughout. No comparison
of the absolute algebraic half lines on two different global
curves is inferred from the four supported terms or from these
coefficient units.

\begin{lemma}\label{phys:supported-determinant}
For the equivalence in Lemma~\ref{phys:support-gluing}, the four
supported Hom and section maps define an algebraic comparison
\(\overline\gamma:\overline M_{H,A}\to
\Psi^*\overline M_{H,B}\). Its square is
\eqref{phys:same-square} for the quotient square maps and the
derivative of that same equivalence. If the baseline is the same,
tensoring with its identity gives the absolute half-line comparison.
\end{lemma}

\begin{proof}
Write the surface modification triangle as \(G_0\to G\to T\).
Superscripts $H,+,-$ denote the invariant, positive-weight, and
negative-weight parts for $H$. The map is precomposition by the section.
For the paired triangle
\eqref{phys:paired-triangle}, the positive-weight part of the
physical cotangent complex has determinant
\[
 \det(\mathbb L_{\mathrm{phys}}^{>0})
       =\det(B_G^-)\otimes\det(B_G^+).
\]
The localization orientation
\(M(G)\otimes\det(\mathbb L_{\mathrm{phys}}^{>0})^{-1}\)
therefore identifies with \(M_H(G)\), using the graded regrouping
maps of \cite[Section 6.5]{KPS}. The double Hom grid is
\(H\)-equivariant before taking determinants. Its full determinant
identity is
\begin{equation}\label{phys:four-hom}
 \frac{M(G)}{M(G_0)}
 =
 \det\RHom(T,G_0)\otimes\det\RHom(T,T)
 \otimes\det\RHom(G_0,T)\otimes(\det R\Gamma T)^{-1}.
\end{equation}
Its comparison maps are supported adjunction on
\(\RHom(G_0,T)\), its Serre dual on \(\RHom(T,G_0)\),
the support-equivalence unit and counit on \(\RHom(T,T)\),
and composition of pushforwards on \(R\Gamma T\).
They are algebraic and compatible with base change.
Taking weight zero in each grid entry and then the ordered
determinant product defines \(\overline\gamma\) on the relative
lines \(\overline M_H\) of \eqref{phys:relative-root}.
The four terms supply no map between distinct baseline half lines.

The physical triangle is \(I_0\to I\to J\) with
\(J=\widetilde T[-1]\), since the cofiber of the map of source
sections is zero.  Represent \(I\) as the twisted sum with
differential
\[
 D_I=\begin{pmatrix}d_0&\kappa_0\\0&d_J\end{pmatrix}.
\]
For a degree-\(k\) endomorphism
\(M=\begin{pmatrix}a&b\\c&e\end{pmatrix}\), its differential has
blocks
\begin{align*}
 (\delta M)_{00}&=d_0a-(-1)^kad_0+\kappa_0c,\\
 (\delta M)_{0J}&=d_0b-(-1)^kbd_J
                    +\kappa_0e-(-1)^ka\kappa_0,\\
 (\delta M)_{J0}&=d_Jc-(-1)^kcd_0,\\
 (\delta M)_{JJ}&=d_Je-(-1)^ked_J-(-1)^kc\kappa_0.
\end{align*}
Graded cyclicity cancels the extension terms in the supertrace.
The strict trace kernel has a three-step filtration by the
upper-right block, the trace-zero upper triangular blocks, and
the whole kernel.  Its graded pieces are
\begin{equation}\label{phys:trace-filtration}
 R\mathcal Hom_Y(J,I_0),\qquad
 \mathscr A_{I_0}\oplus R\mathcal Hom_Y(J,J),\qquad
 R\mathcal Hom_Y(I_0,J).
\end{equation}
The middle identification sends \((a_0,e)\) to
\((a_0-\operatorname{str}_J(e)\id_{I_0},e)\).
The extension differential is retained in the filtered complex.

After supported sections and \(H\)-invariants, the baseline term
in \eqref{phys:trace-filtration} is acyclic and the other terms
are perfect with finite support, so their determinants are defined.
Restriction and gluing preserve the displayed
filtration.  Consequently its determinant map is the determinant
of the derivative of the functor in
Lemma~\ref{phys:support-gluing}.
To compare with the proper Hom grid, use the natural maps from
supported to proper sections on its surviving finite-support terms.
The possible trace-projector correction on \(\RHom(J,J)\) is
\(1-uv\), where \(u(1)=\id_J\) and \(v=\operatorname{str}_J\).
Since \(vu=\rk(J)=0\), the identity
\(\det(1-uv)=\det(1-vu)\) gives determinant one, even on
nonreduced bases.

The paired triangle \eqref{phys:paired-triangle}, applied to the
same exact arrow diagram, has surface halves
\[
 \RHom(T,G_0),\quad \RHom(T,T),\quad
 \fib(\RHom(G_0,T)\to R\Gamma T).
\]
Its full half determinant is \eqref{phys:four-hom}; its weight-zero
half determinant is the same formula with invariants in every
Hom and section term. Applying the proof of
Proposition~\ref{phys:orientation-square} to this grid, with the
baseline square divided out by graded evaluation, identifies the
square of \(\overline\gamma\) with the derivative determinant just
computed. The acyclicity used here concerns the full baseline
physical complex, not its surface half. The three full surface Hom
Euler pairings are zero,
and the section term has Euler characteristic
\(d=\operatorname{length}T\). If \(m_0,m_+,m_-\) are the Euler
changes of the half complex in weight zero, positive weights, and
negative weights, respectively, then
\[
 m_0+m_++m_-=-d.
\]
The fixed determinant square retains the dual-half reversal
\((-1)^{m_0}\). The moving weight pieces retain their corresponding
reversal factors; their product with the fixed factor is
\((-1)^d\). These factors are independent of the even residue
length in Lemma~\ref{phys:fixed-quotient}.
\end{proof}

\subsection{The comparison over the full parameter ring}

The preceding construction also compares the closed forms.
On full endomorphism complexes, stable Koszul local cohomology
gives the supported product. The boundary section is invertible
on the support. Denote the maps from supported sections to
\(R\Gamma\RHom(I,I(-jD))\) by \(J_j\). They satisfy
\(J_i(a)J_j(b)=J_{i+j}(ab)\).
Restricting the inputs to the trace kernel only after taking these
products gives the proper pairing of
Lemma~\ref{phys:proper-trace}.
The selected étale maps preserve the volume.  Their canonical
bundle maps and duality counits therefore compare this pairing
on the full moving family, including directions that move the
support.  The residue change-of-generators, localization, and
base-change identities in \cite[\S\S4,10]{NayakSastry} apply to
these counits.
Locally a monic characteristic polynomial in the curve coordinate,
together with high powers of the two normal coordinates, gives a
bounded flat stable Koszul (equivalently, \v{C}ech) model.  Lifting its coefficients to a connective
presentation gives the same construction after derived base
change.  Different lifts compute the same support functor and its
already defined duality counit.

Normal dilation gives both closed forms weight two.
Equation \eqref{phys:cartan} consequently constructs their full
closed homotopy on the common parameter diagram.
The following argument upgrades this statement to the particular
ordinary maps used in coefficient descent.

\begin{proposition}\label{phys:parameter-square}
On a neighborhood of the punctual locus, the maps
\(\mathsf A,\mathsf B\) identify the algebraic \(d\)-critical
sections and their baseline-relative orientations. They therefore
identify the baseline-normalized vanishing-cycle coefficients;
\eqref{phys:absolute-coefficient} compares the absolute coefficients
when the global baselines differ. The comparison holds over the
entire smooth moving-support and coordinate parameter space.
\end{proposition}

\begin{proof}
Here \(\mathsf A\) is the selected étale map to
\(Q_{\mathrm{ref}}\times B\), where
\(Q_{\mathrm{ref}}=t_0(\mathfrak P_{\mathrm{ref}})\) is the full
fixed reference Quot problem and \(B\) is the smooth
moving-support and coordinate parameter base. Its relative reference
enhancement is \(\mathfrak P_{\mathrm{ref}}\times B\).
For the maps \eqref{fock:coordinate-dnc}, relative formal
étaleness identifies the entire formal curve neighborhoods of
the distinguished sections with those in \(\A^1\times B\).
This includes finite modifications with infinitesimally moving
support cycles, without imposing the punctual-fiber equation.
Lemma~\ref{phys:support-gluing} supplies the
restriction-and-gluing lift on all connective Artin bases over
\(B\), identifying it with the unique derived étale lift of
\(\mathsf A\). At a reference point \(q_0\) and a parameter point
\(b_0\), its selected completion is
\(\widehat{\mathfrak P}_{\mathrm{ref},q_0}
 \widehat{\times}\operatorname{Spf}R\), where
\(R=\widehat{\OO}_{B,b_0}\simeq\C[[s_1,\ldots,s_e]]\).
Choose one minimal critical model over \(\C\) at \(q_0\)
and extend scalars:
\begin{equation}\label{phys:minimal-model}
 \mathcal A_R=R[[x_1,\ldots,x_m]][e_1,\ldots,e_m],
 \quad |e_j|=-1,\quad de_j=I_j(x)\in(x)^2.
\end{equation}
Put \(I=(I_1,\ldots,I_m)\subset R[[x_1,\ldots,x_m]]\).
The existence of such a model is the formal critical-chart
statement of \cite{BBJ}; it is chosen once over \(\C\).

Represent the two specified maps on cofibrant complete models,
calling the representatives \(\alpha,\beta\). Let
\(f_A,f_B\) be their chart potentials and \(\lambda_A,\lambda_B\)
the Liouville one-forms of their critical models. Set
\[
 F=\alpha^*f_A-\beta^*f_B,\qquad
 \ell_0=\alpha^*\lambda_A-\beta^*\lambda_B.
\]
The preceding closed homotopy makes
\(F-\ell_0+H_0\) closed in the full relative de Rham complex.
Its augmentation to \(R\) is zero: both potentials are normalized
to vanish on their reduced critical loci, and the moving section
is a critical family over the reduced ring \(R\).

Give \(x,e,d_{\DR}x,d_{\DR}e\) Euler degree one and \(R\)
degree zero.  On positive Euler degree \(v\),
\(\iota_{\mathcal E}/v\) contracts the augmented de Rham
differential.  The internal differential raises that degree, by
\eqref{phys:minimal-model}.  The perturbation series
\[
 h_{\mathcal E}(1+dh_{\mathcal E})^{-1}
\]
therefore converges in the combined adic and Hodge filtration
and contracts the full augmented complex.
The zero- and one-form components of a primitive satisfy
\[
 F=d\Psi_0,\qquad
 -\ell_0=d_{\DR}\Psi_0+d\psi_1.
\]
A degree-zero chart coordinate pulls back to a function of \(x\)
over \(R\); hence \(\ell_0\) has no \(d_{\DR}e_j\) component.
Degree constraints give
\[
 \Psi_0=\sum_jL_je_j,\qquad
 \psi_1=\sum_{i,j}M_{ij}e_i\,d_{\DR}e_j
       +\sum_{i,j,k}N_{ijk}e_ie_j\,d_{\DR}x_k.
\]
Comparing \(d_{\DR}e_j\) coefficients yields
\(L_j+\sum_iM_{ij}I_i=0\).  Consequently
\begin{equation}\label{phys:ideal-square}
 F=-\sum_{i,j}M_{ij}I_iI_j\in I^2
 \quad\text{in }R[[x]].
\end{equation}
This is a single identity over the full parameter ring.

For original charts with acyclic Hessian variables \(y\), put
\(J=(I,y)\).  A class modulo \(J^2\) has the form
\(f_0(x)+\sum y_af_a(x)\).
If its differential vanishes modulo \(J\), its
\(dy_a\) coefficients give \(f_a\in I\).
Thus \eqref{phys:ideal-square} detects equality in the original
charts, with their Hessian factors retained.
We spell out the passage from this relative calculation to the
absolute algebraic \(d\)-critical structures. The de Rham contraction
above is relative to \(R\), but its coefficients lie in the whole
ring \(R[[x]]\). Since the reference model was chosen over \(\C\),
the generators \(I_i(x)\) are independent of \(s_1,\ldots,s_e\).
Consequently \eqref{phys:ideal-square} also gives
\[
 \frac{\partial F}{\partial s_a}
   =-\sum_{i,j}\frac{\partial M_{ij}}{\partial s_a}I_iI_j\in I^2,
 \qquad
 d_{\C}F\in I\,\Omega^1_{R[[x]]/\C,\mathrm{cont}}.
\]
Here \(d_{\C}\) includes both the \(x\)- and the parameter
\(s\)-directions. In a product chart \((U\times B,f\circ\mathrm{pr}_U)\),
the absolute critical ideal is the extension of the critical ideal
of \(f\): the added parameter derivatives of this potential are
zero. After the selected formal identifications, these are the
common ideal \(I\), or \(J=(I,y)\) before removing the acyclic
Hessian variables. Thus the equality modulo \(I^2\), and its
already proved version modulo \(J^2\), is an equality in the
absolute critical-section quotient. It is stronger than equality
on the individual parameter fibers. The two sections exist
algebraically; faithful flatness of completion therefore proves
their equality on a neighborhood in the whole algebraic parameter
space.

The relative cdga \(\mathcal A_R\) itself is not the absolute
critical enhancement of this product chart. Writing
\(I_j=\partial f/\partial x_j\) in the chosen reference Darboux
model, the latter has the complete cdga
\[
 \mathcal A_R^{\mathrm{abs}}
   =R[[x_1,\ldots,x_m]][e_1,\ldots,e_m,
                              \eta_1,\ldots,\eta_e],
 \qquad |\eta_a|=-1,\quad d\eta_a=0,
\]
and the parameter part of its closed form is
\(\sum_a d_{\DR}s_a\,d_{\DR}\eta_a\).
Its cotangent complex contains the full parameter pair
\(\Omega_B^1\oplus T_B[1]\), with determinant \(K_B^{\otimes2}\).
In particular, there are \(e\) parameter obstruction directions
as well as \(e\) parameter tangent directions. With the graded
regrouping maps and the critical factor
\((-1)^{\dim U+e}\), the smooth-pullback orientation is exactly
\(\mathrm{pr}_U^*M\otimes K_B\). This follows also directly from
\cite[(3.18)--(3.19), (3.33)--(3.36)]{KPS}: their pointwise
canonical-line identification uses the square of the determinant
of the ordinary cotangent space, and adjoining the zero-Hessian
parameter pair gives its factor \(K_B^{\otimes2}\).
No absolute symplectic enhancement is inferred from
\(\mathcal A_R\) alone.

Work on the common algebraic source of \(\mathsf A,\mathsf B\),
and write \(h=\mathsf B\mathsf A^{-1}\) only for the specified
comparison on a selected completed branch. Algebraically, every
comparison below is between the two pullbacks along
\(\mathsf A\) and \(\mathsf B\); no algebraic inverse to a general
\'{e}tale map is asserted. The equality of their pulled-back
\(d\)-critical sections gives a canonical-line comparison \(K_h\)
on this common source, using the two \'{e}tale canonical-line
maps. We compare it with the existing algebraic half-line map.
At a closed point of the reduced locus, use the product
decomposition of the ordinary cotangent spaces.
Since \(h\) is over \(B\), its cotangent matrix has the form
\[
 d h^*=
 \begin{pmatrix}d h_{/B}^*&0\\c&\id_{\Omega_B}\end{pmatrix}.
\]
The entry \(c\), which need not vanish, records the variation
of the support and the coordinate map with the parameters.
It has no effect on the determinant. Under the pointwise
identifications \(\kappa\) and \(\kappa^{\mathrm{der}}\) in
\cite[(3.18), (3.24)--(3.25)]{KPS}, the square proved in
Lemma~\ref{phys:supported-determinant} is the square for
\(d h_{/B}^*\). Tensoring it with the identity on
\(K_B^{\otimes2}\) is therefore exactly the square for \(K_h\).
This accounts for the dual obstruction block as well: it is the
block dual to the parameter tangent block in the displayed
absolute critical model, not an omitted part of the relative
cdga. Both square maps are algebraic maps of lines on the
reduced locus, so equality at all closed points proves their
equality there. Hence
\[
 \overline\gamma^{\mathrm{abs}}
       =\overline\gamma\otimes\id_{K_B}
\]
is the oriented absolute \(d\)-critical comparison for this same
ordinary map \(h\). The Hessian factors are retained throughout.

These constructions also identify the actual coefficient arrows.
For \(\pi:Q\times B\to Q\), a product critical chart gives
\(\Phi_{Q\times B}=\pi^*\Phi_Q\otimes\La^{-e}\), with the
smooth-pullback orientation just described. Baseline normalization
uses the constant oriented point \(\mathbf o_0\), not a second
copy of the smooth-base orientation; thus its relative root is
\(\pi^*\overline M\otimes K_B\) and its coefficient is
\(\pi^*\overline\Phi\otimes\La^{-e}\).
Use the fixed graded evaluation and regrouping maps of
\eqref{phys:relative-root}; their compatibility with smooth
pullback is \cite[(3.27), (3.30), (3.36)]{KPS}.
The algebraic point isometries and their Hodge units
\(\epsilon_0\) were chosen before this pullback. They remain
constant, with the prescribed odd--odd comparison, so
\eqref{phys:absolute-coefficient} commutes with
\(\overline\gamma^{\mathrm{abs}}\) and introduces no new point
or parameter choice.

The formal maps used above are the pullbacks of the original
restriction-and-gluing diagram, and the half-line maps already
exist on that algebraic diagram. Its units, counits, determinant
regroupings and smooth-pullback maps commute with composition
and with base change. For a further smooth parameter change,
\(K_{B'}=g^*K_B\otimes K_{B'/B}\) and the associativity in
\cite[(3.19), (3.27), (3.36)]{KPS} gives the same orientation
map. The established algebraic identities pull back to arbitrary ordinary
test bases, including nilpotent ones. On finite-type coefficient
spaces, the coefficient arrows pull back as well; no smooth
critical-chart structure on the test base is required.
Functoriality of oriented vanishing cycles therefore gives the
claimed baseline-normalized comparison over the whole smooth
parameter space. Its restrictions to the punctual locus and to
the coordinate-deformation endpoints are restrictions of this
one algebraic coefficient map. The constant point units then
give the stated comparison of the absolute coefficients.
\end{proof}

\section{Monodromic coefficients and localization}\label{phys:mmhm-section}

The intermediate comparisons take place in monodromic mixed Hodge
modules.  We give the descent details needed for the stack
correspondences.  For an oriented critical chart \((U,f)\) the
normalized coefficient is
\[
 \Phi_{(U,f)}
 =\phi_f^{\mathrm{mon}}(\Q_U)\La^{-\dim U},
\]
tensored with its orientation torsor.  Vanishing cycles are
normalized to be perverse exact and to satisfy \(\phi_0=\id\).
All products in this formula are monodromic products.  The
ordinary Hodge category embeds exactly and symmetrically
monoidally in this category \cite[\S2.1]{DM}.

\subsection{An explicit coefficient projector}

Let \(\pi:V\times\A^1\to V\), and let \(B_V\) be the stable
geometrically monodromic Hodge category on \(V\times\A^1\).
The constants form the image of \(\pi^*\).
Since \(\id\to R\pi_*\pi^*\) is an equivalence, the functor
\begin{equation}\label{phys:projector}
 J_VF=\cofib(\pi^*R\pi_*F\to F)
\end{equation}
is the reflector onto \(\ker R\pi_*\).
Indeed, \(R\pi_*J_VF=0\), and for \(R\pi_*K=0\) adjunction
gives \(\operatorname{Map}(J_VF,K)\simeq
\operatorname{Map}(F,K)\).
Thus the quotient by constants is this explicit kernel.

This projector also identifies the heart.  If
\(j:\Gm\into\A^1\), \(i:\{0\}\into\A^1\), the triangle
\[
 \Q_{\A^1}\longrightarrow i_*\Q
 \longrightarrow j_!\Q_{\Gm}[1]
\]
and the change of coordinates \((u,v)\mapsto(u+v,u)\) give
\begin{equation}\label{phys:DM-projector}
 J_VF\simeq
 R(\id_V\times +)_*(F\boxtimes j_!\Q_{\Gm}[1]).
\end{equation}
The first map of the resulting triangle is exactly the counit
in \eqref{phys:projector}.
Equation \eqref{phys:DM-projector} is the perverse-exact projector
of \cite[\S2.1, Lemmas 2.1--2.6]{DM}.
Its image has the usual monodromic perverse heart.
Both formulas commute with smooth pullback, and membership in
the kernel is smooth local.  They therefore descend through the
ordinary smooth nerve of an Artin stack, using the Hodge
six operations of \cite{Tubach}.
The nilpotent and semisimple monodromy operators remain in this
construction, as do the Hodge and weight filtrations.

\subsection{Vanishing cycles on actual monodromic diagrams}

Ordinary-input vanishing cycles and their extension to monodromic
inputs have different constructions. Write \(\HH(Y)\) for the
enhanced ordinary Hodge category and \(\MM(Y)=\ker\pi_{u,*}\)
for the kernel model above. The ordinary embedding is the enhanced
exact functor \(I_Y=J_ui_{u,*}\), with its full faithfulness asserted
only on the perverse hearts. Let \(\Phi\) denote unshifted ordinary
vanishing cycles, so \(\Phi_0K=K[1]\). With independent auxiliary
variables \(u,v\), define
\begin{equation}\label{phys:enhanced-vc}
 V_f^v(K)=J_vj_{v,!}\Phi_{f/v}p_v^*K,\qquad
 E_f(F)=J_sa_{uv,*}V_f^v(F),\qquad s=u+v.
\end{equation}
The first formula takes ordinary input; in the second, the old
kernel representative \(F\) is an ordinary Hodge complex on
\(Y\times\A^1_u\). The old and new parameters remain independent
until addition. Appendix~\ref{app:monodromic} proves that \(E_f\)
is enhanced exact and perverse exact, with
\(E_0\simeq\id\) and \(E_fI_Y\simeq V_f\).
It supplies constant-monodromic-factor linearity, smooth pullback
exchange, arbitrary forward pullback exchange, and its specified
right mate. The right mate is invertible for the representable
proper maps used here; an arbitrary pullback exchange is not
inverted. These maps carry their composition and mate homotopies.
They preserve cohomologically constructible \(D^+\) on the
finite-type windows, with each fixed perverse degree handled by a
finite truncation.

Throughout the comparison argument, \(\phi_f\) on a monodromic
coefficient means this actual functor \(E_f\); on an ordinary
input it means \(V_f\), using \(E_fI_Y\simeq V_f\).
In particular the critical-chart coefficient at the start of this
section uses the ordinary-input construction. Applying \(E_f\)
to an existing finite enhanced diagram transports its maps,
square homotopies, paths, and higher simplices together.

\subsection{The integral localization map}

For a derived stack $X$, define the filtered and graded stacks by
\begin{equation}\label{phys:filtered-stacks}
 \operatorname{Filt}(X)=\operatorname{Map}([\A^1/\Gm],X),
 \qquad
 \operatorname{Grad}(X)=\operatorname{Map}(B\Gm,X).
\end{equation}
Restriction at zero and evaluation at one give
$\operatorname{Grad}(X)\xleftarrow{\operatorname{gr}}
\operatorname{Filt}(X)\xrightarrow{\operatorname{ev}}X$.
We use the component specified by the chosen integral grading.
For a one-parameter torus action $\mu$, write $X^\mu$ for the
fixed locus and $X^{\mu,+},X^{\mu,-}$ for the attracting loci
as the parameter tends to zero and infinity. Their limit and
evaluation maps are
\[
 X^\mu\xleftarrow{p^\pm}X^{\mu,\pm}
                   \xrightarrow{\eta^\pm}X.
\]
The auxiliary affine-line variable in \(\MMHM\) and a geometric
torus action on \(X\) impose different monodromicity conditions.
For a geometric action \(\mu\), write
\(\MM_{\mu\text{-}\mathrm{mon}}(X)\) for the constructible
coefficients whose kernel representatives on \(X\times\A^1_u\)
have locally constant rational cohomology along the \(\mu\)-orbits,
with \(u\) held fixed. This condition is imposed smooth locally
on the charts in use. A coefficient with descent to
\([X/\Gm]\), with trivial geometric action on \(u\), satisfies it.
Being an arbitrary object of \(\MMHM(X)\) does not suffice.

Define, on their usual constructible domains,
\[
 \operatorname{Loc}_\mu=(p^+)_*(\eta^+)^!,
 \qquad A_\mu=(p^+)_!(\eta^+)^*.
\]
On \(\MM_{\mu\text{-}\mathrm{mon}}(X)\), Braden's comparison gives
\[
 \operatorname{Loc}_\mu\simeq(p^-)_!(\eta^-)^*,
 \qquad A_\mu\simeq\operatorname{Loc}_{\mu^{-1}}.
\]
Here and in the smooth and specialization comparisons below,
these are the geometric-monodromic isomorphisms of
\cite[Definition 7.1, Proposition 7.2 and Theorem 7.7]{KPS},
applied on the finite-type algebraic-space charts and then
descended. The action \(\mu^{-1}\) has the same orbits.
The Hodge maps are formed from the Hodge adjunction and
base-change maps; the classical theorem tests their invertibility
after realization. The auxiliary projector commutes with these
maps. Bounded-below statements have the degreewise meaning fixed
above. The first functor is used for filtered-stack attachment,
and the second for compact attracting strata.
At a fixed point, the index convention is
\[
 I_\mu=
 \bigl(\rk^+H^0(T_X)-\rk^-H^0(T_X)\bigr)
 -\bigl(\rk^+H^{-1}(T_X)-\rk^-H^{-1}(T_X)\bigr),
\]
as in \cite[Definition 7.21]{KPS}.
For the surface-half model \eqref{phys:paired-triangle}, it is
\(\chi(B^-)-\chi(B^+)\).

\begin{lemma}[The critical-chart orientation torsor]\label{phys:critical-torsor}
Let $\mathcal R=(R,\eta,U,f,i)$ be an equivariant critical chart,
and let $o$ be the given graded orientation on $R$, with
$\dim U\equiv\deg o\pmod2$ as in the definition of its chart
torsor.  Thus
$f|_{R_{\mathrm{red}}}=0$; no vanishing on the smooth ambient $U$
is assumed.  There is a specified algebraic isomorphism of the
orientation torsors
\begin{equation}\label{phys:critical-torsor-map}
 \beta_{\mathcal R}:
 Q_{\mathcal R}^{o}|_{R^\mu}
 \xrightarrow{\sim}Q_{\mathcal R^\mu}^{o^\mu}.
\end{equation}
It commutes with equivariant smooth critical-chart pullback,
critical-chart comparisons, external products, and every finite
matching refinement used below, with the graded determinant
associators.  Its associated sign-local-system map is a Hodge
morphism with the same compatibilities.
\end{lemma}

\begin{proof}
All determinants, duals and evaluation maps in this proof are in
the symmetric monoidal category of graded lines of
\cite[Section 2.2]{KPS}.  Put $S=(R^\mu)_{\mathrm{red}}$ and, on
$S$, set
\[
\begin{gathered}
 E=\Omega_U|_S=E^0\oplus E^+\oplus E^-,\qquad
 C=[E^\vee\xrightarrow{\operatorname{Hess}(f)}E],\\
 D=\det(C^{>0}),\qquad M=\det(E^+\oplus E^-).
\end{gathered}
\]
Here $C$ is in degrees $[-1,0]$, and $D$ is the index line of
\cite[Section 6.3]{KPS}, including its specified chart identification.
For a vector bundle $F$, write
\[
 \epsilon_F:
 \det(F^\vee[1])
 \xrightarrow{\theta_{F^\vee}}
 \det(F^\vee)^\vee
 \xrightarrow{(\iota_F^\vee)^{-1}}
 \det(F)^{\vee\vee}
 \longrightarrow\det(F),
\]
using \cite[(2.6), (2.15)]{KPS}; the last arrow is the
\emph{graded} double-dual map.  Apply the determinant functor to
the actual fiber sequence
\[
 E^+\longrightarrow C^{>0}\longrightarrow(E^-)^\vee[1]
\]
and then apply $\epsilon_{E^-}$ to obtain $d_{\mathcal R}:D\to M$.
The determinant of $E=E^0\oplus(E^+\oplus E^-)$, followed by
evaluation, defines
\begin{equation}\label{phys:critical-root-map}
\begin{split}
 c_{\mathcal R}:K_U|_S\otimes D^\vee
 &\longrightarrow K_{U^\mu}|_S\otimes M\otimes D^\vee\\
 &\xrightarrow{\mathrm{id}\otimes(d_{\mathcal R}^\vee)^{-1}}
 K_{U^\mu}|_S\otimes M\otimes M^\vee
 \longrightarrow K_{U^\mu}|_S.
\end{split}
\end{equation}
The order of these arrows fixes its sign.

This is an isomorphism
$(o_R^{\mathrm{can}})^\mu\to o_{R^\mu}^{\mathrm{can}}$ for
the localization operation \cite[(6.71)]{KPS}.  Here is a
map-level verification valid for this general $f$.
The canonical square is $(-1)^{\dim U}$ times the determinant
square of $E\to C\to E^\vee[1]$
\cite[(3.32)--(3.33)]{KPS}.  The localization square uses the
shifted self-duality of $C$ in \cite[(6.10)]{KPS} and the
\emph{inverse} of $\xi_\mu: \det(C^0)\otimes D^{\otimes2}
\to\det(C)$, followed by graded evaluation.  In particular,
$(D^\vee)^{\otimes2}\to(D^{\otimes2})^\vee$ contributes
$(-1)^{\deg D}$.  Scale the Hessian to
$t\operatorname{Hess}(f)$ over the reduced space $S\times\A^1$.
All the displayed determinant arrows and their square maps
remain algebraic isomorphisms.  The ratio of the two proposed
square maps is a polynomial unit on every reduced affine chart
of $S$, hence is independent of $t$.  At $t=0$ the square is
the zero-potential determinant square on $U$, restricted to $S$;
it commutes by \cite[(6.12), (6.75) and Remark 3.36]{KPS}.
It therefore commutes at $t=1$ as well.  This uses (6.75) only
for the identically zero potential, within its printed hypothesis.
Equivalently,
\[
 o_{R^\mu}^{\mathrm{can}}\,c_{\mathcal R}^{\otimes2}
   =(o_R^{\mathrm{can}})^\mu.
\]
The family here consists of paired complexes on $S$; its
argument does not identify $R$ with the critical locus at $t=0$.

For a smooth ambient map $H:U_1\to U_2$ with $f_1=f_2H$,
use the determinant of
$H^*\Omega_{U_2}\to\Omega_{U_1}\to\Omega_H$ and the fiber
double sequences \cite[(6.13)--(6.15)]{KPS}.  These give the
actual smooth comparison of $D$ and commute with
\eqref{phys:critical-root-map}.  One can check the square by
the same Hessian scaling: at zero it is exactly the determinant
square \cite[(6.76)]{KPS}, with zero potentials.  Its
composition coherences are the determinant filtration
coherences \cite[(2.5), (6.29)]{KPS}.
For products, the map $K_U\boxtimes K_V\to K_{U\times V}$ is
the determinant of the direct sum.  Scaling both Hessians
verifies its orientation square and its compatibility with
$c$ by the zero-potential cases of
\cite[(3.37), (6.78)]{KPS}; all tensor regroupings are graded.
This also proves the unrestricted canonical-product comparison
used here, rather than applying (3.37) to nonzero potentials.

For completeness, fix any finite family of cuts on a common
matching chart.  On the simultaneous fixed locus, each
nonzero multiweight has all its nonzero coordinates of the same
sign.  Let $P$ be their common positive cone.  An ordering
$\pi$ partitions $P$ into the sets
\[
 P_j^\pi=\{w\in P:w_{\pi(1)}=\cdots=w_{\pi(j-1)}=0,
                         \ w_{\pi(j)}>0\}.
\]
The successive index lines are $\det(C^{P_j^\pi})$, and the
determinant of the actual direct-sum decomposition gives
\[
 a_\pi:\bigotimes_j\det(C^{P_j^\pi})
       \xrightarrow{\sim}\det(C^P).
\]
After the corresponding graded dual and evaluation maps, every
successive root comparison is the single map
\eqref{phys:critical-root-map} formed with $P$ and $-P$.
For two cuts this is the comparison (6.73): its mixed-sign
sector in (6.17)--(6.18) is absent on this chart.  For all
orders and parenthesizations the comparisons are
$a_\rho^{-1}a_\pi$, with the determinant associators, so their
composites telescope and their pentagon, braid and refinement
identities hold.  These are images of the same finite
filtration diagrams under the determinant functor, not
equalities of determinant classes.  Naturality of these diagrams
gives their compatibility with smooth maps and external products.

The remaining critical-chart comparison is quadratic
stabilization.  Keep its nondegenerate normal block fixed.
For $q=\sum_{i=1}^r x_i y_i$, with $x_i$ positive and $y_i$
negative, its positive complex is the acyclic complex
$[\langle\partial_{x_i}\rangle\to\langle dy_i\rangle]$.
The preceding fiber-sequence, shift and duality maps give
\[
 dx_1\wedge\cdots\wedge dx_r\wedge dy_r\wedge\cdots\wedge dy_1
 \longmapsto1,
\]
by the explicit determinant calculation
\cite[(7.16)--(7.17) and the following paragraph]{KPS}.
This is the chart comparison (4.9), and the corresponding
vanishing-cycle comparison is the compact Thom map of the
repelling $y$-axis.  Exchanging axes changes both maps by
$(-1)^r$ \cite[(4.6)--(4.10)]{KPS}.  The fixed normal block
uses the same canonical-product comparison on the two sides.
Equivariant \'etale comparison and
\cite[Theorem 3.31 and Proposition 3.32]{KPS} therefore give
the stated chart and smooth compatibilities.

Finally, $Q_{\mathcal R}^o$ parametrizes isomorphisms
$a:o_R^{\mathrm{can}}\to o|_R$.  Define the actual torsor map by
\[
 \beta_{\mathcal R}(a)=a^\mu c_{\mathcal R}^{-1}.
\]
For a finite \'etale $\mu_2$-torsor $p:Q\to S$ with involution
$\sigma$, its sign coefficient is the Hodge object
\[
 \mathcal L_Q=\operatorname{im}\left(
 \frac{1-\sigma}{2}:p_*\Q_Q^H\longrightarrow p_*\Q_Q^H\right).
\]
Applying this construction to $\beta_{\mathcal R}$ gives its
Hodge arrow.  On the repeller, the $\A^1$-contraction identifies
the restricted finite torsor with the pullback of its fixed
restriction, using the identity on the fixed section; this is
the finite-torsor form of the homotopy-invariance argument in
\cite[proof of Lemma 3.19]{KPS}.
Finite base change, the projection formula and
the contracted-product map for torsors carry the established
determinant diagrams to the same Hodge diagrams.  In the
direction $\Phi_{R^\mu}\to\operatorname{Loc}_\mu\Phi_R$,
the torsor arrow is $\mathcal L_{\beta_{\mathcal R}^{-1}}$.
Thus the signs and every finite compatibility are attached to
the specified maps.
\end{proof}

\begin{proposition}\label{phys:integral-localization}
For the oriented \((-1)\)-shifted symplectic stacks used here, the
integral map is an isomorphism in monodromic mixed Hodge modules
\begin{equation}\label{phys:integral-map}
 \zeta_X:
 \Phi_{\operatorname{Grad}(X)}\La^{-I_\mu}
 \xrightarrow{\ \sim\ }
 R\operatorname{gr}_*\operatorname{ev}^!\Phi_X.
\end{equation}
It is compatible with products, smooth pullback, and matching
refinements of an ordered finite flag.
For a scheme with a torus action preserving its $d$-critical
structure and the chosen orientation, the compact attracting version,
with the induced localized orientation on the fixed locus, is
\begin{equation}\label{phys:compact-attractor}
 (p^+)_!(\eta^+)^*\Phi_X
 \simeq\Phi_{X^\mu}\La^{I_\mu}.
\end{equation}
\end{proposition}

\begin{proof}
The stacks in use are covered by finite-type quotient charts,
are quasi-separated, and have affine stabilizers.
Their orientations and their product and flag maps are supplied
by \eqref{phys:paired-triangle} and
Proposition~\ref{phys:orientation-square}.
These are the stack hypotheses of
\cite[Corollary 7.19 and Remark 7.20]{KPS}.

We verify the geometric-monodromic hypothesis on the actual
inputs. A torus chart of a stack is a morphism
\(\bar q:[U/T]\to X\), with \(q:U\to X\) its composite.
Thus \(q^*F\), for any coefficient \(F\) on \(X\), already has
\(T\)-descent: it is the pullback of \(\bar q^*F\).
This applies to every one-parameter subgroup and to the
simultaneous flag tori. It is not an extra restriction on
the global input of the filtered-stack functor. For its
compact repelling presentation we use the natural stack
comparison of \cite[Proposition A.1 and Remark A.3]{KPS}
on these inputs, before constructing the smooth comparison
below.
The smooth-pullback orientation on \(U\) has root
\(q^*M_X\otimes K_{U/X}\). Both factors, its square map,
and their comparison on smooth refinements have the induced
\(T\)-linearizations. Indeed the first factor descends through
\(\bar q\), and the relative cotangent complex supplies the second;
the determinant and duality maps are natural. The critical sign
is constant on each numerical component. On a \(T\)-equivariant
critical chart the potential is \(T\)-invariant, its canonical
root is linearized, and the torsor of isomorphisms with the
specified root is an equivariant finite torsor.
Consequently the local normalized DT coefficient and the
smooth comparison with \(q^*\Phi_X\) are \(T\)-equivariant.
Use \cite[Definition 5.26, Proposition 5.27, Corollary 5.28,
(3.27), (3.35)--(3.36) and (4.11)--(4.14)]{KPS}.

Concretely, the HN and flag tori act on the universal diagram
by the block weights specified below. The prescribed source
has weight zero. Every full Hom and section complex, its
differential, trace and paired triangle is equivariant;
the potential is unchanged by block conjugation.
Taking the graded determinant therefore linearizes the actual
half line and its square, including the vacuum and the moving
determinants. Coarse regrading and matching refinements retain
this same descent data. On products, each framed source remains
separate. On the common smooth refinements and all their nerve
levels the pullback coefficient still descends through the
same torus quotient. If a splitting is used, work on the
equivariant torsor of splittings and descend the natural map;
a nonequivariant choice of a splitting is not used to infer
equivariance. Thus every occurrence of the compact repelling
presentation in the smooth comparison has its required input.

For clarity, equivariance is retained through all coefficient
constructions used in this verification. For an equivariant
map the six operations, external products, and their units,
counits and base-change maps may be formed on the quotient
stacks, in the constructible ranges stated above. Cones,
finite sums, perverse truncations and the actual commuting
finite-group projectors retain it. Give all auxiliary variables
\(u,v,s\) trivial geometric torus action. Then \(\pi_u,i_u,j_u\)
and \(s=u+v\) are equivariant, so \(J\), \(I\), and auxiliary
addition retain the same descent. If \(f\) is invariant,
\(f/v\) is invariant; smooth exchange for the action and
projection maps makes \(V_f\), and hence
\(E_f=J_sa_{uv,*}V_f^v\), equivariant, with its composition
cells. The HN potentials are invariant for the flag tori.
Hitchin maps are invariant for those tori, and spectral addition
is equivariant for the diagonal grading whenever that grading
is used. Constant half-Tate and point factors carry the trivial
geometric action; their auxiliary monodromy is retained.
These observations do not assert equivariance for an arbitrary
noninvariant function or a noninvariant open immersion.

We describe the mixed-Hodge construction of its map; this also
fixes the normalization.

On an equivariant critical chart $\mathcal R$, use the specialization exchange
constructed by units and counits in
\cite[Theorem 3.7, Proposition 6.2]{Descombes}.
Its staircase inverse follows from the adjunction triangle
identities.  Tensor it with the Hodge arrow
$\mathcal L_{\beta_{\mathcal R}^{-1}}$ of
Lemma~\ref{phys:critical-torsor}.
Its moving quadratic normalization is the compact Thom map
of the same repelling axis as in \cite[Theorem 7.9]{KPS};
the determinant calculation in that lemma retains its sign.
The scalar is checked on the normalized quadratic point, where
the constructed maps lie in the perverse heart.
All other maps are transformations in the Hodge six-functor system.

For a self-dual filtration, locally choose a splitting and write
\(q=q_{\mathrm{gr}}(1+N)\), with \(N\) filtration-raising and
self-adjoint.  The finite polynomial \((1+N)^{-1/2}\)
orthogonalizes it.  Orthogonal splittings form a torsor under
the filtration-raising orthogonal unipotent group, an iterated
affine-bundle torsor.  Pullback to it is fully faithful, since
its direct-image adjunction unit is an equivalence.
The constructed map and all its comparison squares descend
uniquely.  The interpolation \(\exp(t\log u)\) between
splittings has determinant one, so it contributes no orientation
character.

For smooth descent, let \(q:U\to X\) be an equivariant smooth chart
and let \(q_\mu:U^\mu\to X^\mu\) be its fixed-locus map.
Let the relative tangent of \(q\) have weight-zero, positive-weight,
and negative-weight ranks \(d_0,d_+,d_-\), and let
\(d=d_0+d_++d_-\).
For a smooth map \(h\) of relative dimension \(e\), purity is
\(h^!=h^*[2e](e)\). Applied to the fixed and attracting maps, it gives
\[
 q_\mu^*\operatorname{Loc}_X
 \simeq\operatorname{Loc}_\mu q^*[2d_-](d_-)
 =\operatorname{Loc}_\mu q^*\La^{-2d_-}.
\]
With normalized smooth pullback
\(q^\dagger=q^*\La^{-d}\), this becomes
\[
 q_\mu^\dagger\operatorname{Loc}_X
 \simeq\operatorname{Loc}_\mu q^\dagger
                  \La^{d_+-d_-}.
\]
We specify this comparison without using a purity transformation
for a general quasi-smooth map.  Use the compact repelling
presentation of \(\operatorname{Loc}\), and form the actual
Cartesian pullback
\[
 P_q=U^\mu\times_{X^\mu}X^{\mu,-},\qquad
 \pi_q=(p_U^-,q^-):U^{\mu,-}\longrightarrow P_q.
\]
Write \(r,s\) for its two projections.  We prove the geometric
assertion on classical truncations and finite-type chart
neighborhoods.  For a stack chart write
\(\bar q:[U/T]\to X\), so \(q:U\to X\) is representable and
smooth.  The relative tangent of \(U\to[U/T]\) is the torus
Lie algebra in weight zero.  Hence the nonzero weight parts
of \(L_{\bar q}|_U\) agree with those of the vector bundle
\(L_q\).  Fixing the graded lift removes the weight-zero
automorphisms.

Let \(S=\operatorname{Spec}A\to P_q\), initially with \(A\)
a finite-type \(\C\)-algebra, specify the actual filtered
target and its graded lift.  Use the inverse action to write
repellers as filtered maps.  For the split torus \(T\),
\(\operatorname{Filt}(BT)\to\operatorname{Grad}(BT)\) is an
equivalence: both classify a torus degree and a \(T\)-torsor
on the base, with the same grading map
\cite[Theorem 1.4.7]{HLTheta}.  Thus the fixed graded torsor
and its specified identification fix the filtered torsor.
Pulling back along the canonical torsor for the inverse
\(\mu\)-action identifies this relative lifting problem with
the displayed \(\pi_q\).  Let \(J_n\) be the space of lifts
over \([\operatorname{Spec}A[t]/(t^{n+1})/\Gm]\), with the
graded lift and the target map fixed; thus \(J_0=S\).
The relative deformation calculation in
\cite[(3.33)--(3.35)]{Descombes} makes
\(J_n\to J_{n-1}\) a torsor under the pullback of
\((T_q|_{U^\mu})_{-n}\).  Smoothness kills the obstruction,
and the nonzero weight relative cotangent is in degree zero,
so there are no relative automorphisms.  On a quasi-compact
fixed-chart neighborhood these bundles vanish for \(n>N\)
for a single \(N\).  The formal tower therefore stabilizes.

To identify this tower with actual filtered maps, use the
coherent completeness of \(\Theta_S\) along
\(B\Gm\times S\), and Tannaka duality
\cite[Proposition 5.18 and Corollary 2.8]{AHRLuna}.  Here \(\Theta_S\) is
excellent, and \(X\) and \([U/T]\) are Noetherian with affine
stabilizers.  The resulting equivalences of mapping groupoids
identify the relative Hom fiber with its compatible
infinitesimal fibers, including the specified
\(2\)-isomorphisms to the target and to the graded lift.
Thus the actual fiber of \(\pi_q\) is \(J_N\).
For the quasi-separated finite-type complex stacks with
affine stabilizers used here, \(\operatorname{Filt}\) and
\(\operatorname{Grad}\) are locally of finite presentation
\cite[Proposition 1.1.2]{HLTheta}.  The finite jet tower has
the same property and commutes with base change.  For an
arbitrary \(\C\)-algebra, descend the \(P_q\)-point, a
\(J_N\)-point and their specified \(2\)-isomorphisms together
to a finite-type subalgebra.  Taking the filtered colimit
therefore returns the same actual relative Hom fiber over
the original data.  All these constructions keep the full
parameter base.

Consequently \(\pi_q\) is locally a finite tower of affine
vector-bundle torsors, smooth of relative dimension \(d_-\).
No identification with a single vector-bundle torsor is used.
Affine homotopy invariance, smooth purity, and descent show
that the actual counit
\((\pi_q)_!(\pi_q)^!\to\id\) is an equivalence.
The displayed comparison is the inverse of
\[
 \operatorname{Loc}_\mu q^*\La^{-2d_-}
 \simeq r_!(\pi_q)_!(\pi_q)^*s^*(\eta_X^-)^*
                         \La^{-2d_-}
 \xrightarrow{\mathrm{pur},\,\epsilon_{\pi_q}}
 r_!s^*(\eta_X^-)^*
 \simeq q_\mu^*\operatorname{Loc}_X.
\]
Only the last isomorphism is Cartesian base change; the original
chart--attractor square need not be Cartesian.  For composable
smooth charts, \(\pi_{qh}=\widetilde{\pi_q}\pi_h\), where the
tilde denotes Cartesian pullback.  Transitivity of smooth
purity and of the counit therefore supplies the comparison
cell and all its composition coherences.

The indices obey \(I_U=I_X+d_+-d_-\), so both the shift and
Tate factor of the local map descend.
The common charts and their fixed overlaps are
\cite[Proposition 5.27, Corollary 5.28]{KPS}.
On every level \(p_m\) of their smooth nerve, the two ordinary
pullbacks are the same invertible shift and twist of perverse
heart objects.  Hence their mapping spaces have
\(\pi_r=\Hom(A,B[-r])=0\) for \(r>0\).
The smooth comparison squares, which are purity and
Beck--Chevalley squares, give equal maps on double overlaps.
Their compositions give the higher equalities.  The discrete
mapping spaces then descend the isomorphism and its inverse
through the full nerve.  Degeneracy compatibility is obtained
by pullback of these identities, without applying smooth purity
to a nonsmooth diagonal.

Fix a complete ordered flag $I_1,\ldots,I_s$ and its source
$R\in\{0,\OO_C\}$. If $R=\OO_C$, let $I_f$ be the unique
framed block and use the global prefix weights
$c_i^{(k)}=\mathbf 1_{i\leq k}-\mathbf 1_{f\leq k}$.
If $R=0$, use $c_i^{(k)}=\mathbf 1_{i\leq k}$; there is no
framing position. In the first case the framed block has weight
zero in every cut. Local cuts in
different coarse factors are first compared on the coarse
graded product.  If they are lifted to the original stack,
add coarse-block constants to obtain the restrictions of the
fixed global prefix weights; when a framed coarse block exists,
leave it fixed. On each unframed factor these constants are the coherent
reindexings \(T_c\) by \(\mathcal O(c)\) on \(\Theta\),
trivialized at evaluation one.  Their induced regrading
\(R_c\) on the graded endpoint satisfies
\[
 \mathrm{ev}_1T_c\simeq\mathrm{ev}_1,
 \qquad \operatorname{gr}T_c\simeq R_c\operatorname{gr}.
\]
Carry the endpoint map along \(R_c\) before pulling back
through the coarse filtration correspondence.  Matching is
then applied on this specified global-prefix component.
Thus no arbitrary zero extension of a local cut is used.
Write two resulting block weight systems as \(a_i,b_i\).
Every term of the full deformation complex
\eqref{phys:hom-differential} has a block-difference weight:
for $R=\OO_C$, the section and dual section use the framed block
as source and target; for $R=0$, these slots are zero. The full
unframed Hom complex, including its gauge, relation and ghost slots,
is retained, and these slots use the same source--target difference
as the field slots. Curve
sections preserve these weights and duality reverses both
signs.  Hence \((a_i-a_j)(b_i-b_j)\geq0\) checks matching
on the entire cotangent complex.
For finitely many cuts all nonzero coordinates of each
weight have the same sign.  Use their common torus $T=\Gm^n$.
Proposition~5.27 of \cite{KPS} supplies a $T$-equivariant
smooth chart at each graded point.  On classical truncations,
put $K=\ker(T_{U,u}\to H^0(T_{X,x}))$.  Torus semisimplicity
allows homogeneous relative smooth coordinates
$F:U\to K$ with $dF|_K=\id$.  Then $(q,F)$ is smooth near
$u$, so its zero fiber is still smooth over $X_{\mathrm{cl}}$
and has tangent representation $H^0(T_{X,x})$.
This performs the slice construction of \cite[Lemma 5.30]{KPS}
simultaneously for the same arbitrary finite torus.
Apply \cite[Proposition 3.29]{KPS} to obtain a minimal
$T$-equivariant critical chart.  Its ambient tangent
representation has the same weights.  After shrinking near
the fixed point, it is matching for every pair of chosen cuts.
Common smooth refinements are formed as in
\cite[Corollary 5.28]{KPS}.  At a point of the classical
overlap \(W=U_1\times_{X_{\mathrm{cl}}}U_2\), the equivariant
exact sequence is
\[
 0\longrightarrow H^{-1}(T_X)\longrightarrow T_W
 \longrightarrow T_{U_1}\oplus T_{U_2}
 \longrightarrow H^0(T_X)\longrightarrow0.
\]
Thus \(T_W\) is an extension of the indicated kernel by
\(H^{-1}(T_X)\).  Subquotients and extensions of the checked
matching representations remain matching.  Iterating this
argument handles higher overlaps.  Apply the same minimal
critical-chart construction to each
overlap, and use the equivariant critical comparisons of
\cite[Theorem 3.31 and Proposition 3.32]{KPS}.
These comparisons use the classical d-critical structures.

On this locus \cite[Proposition 5.24 and Proposition 6.4]{KPS}
identify both iterated repellers with the simultaneous
repeller.  For a common matching chart, the comparison map
\[
 \pi_q^{(2)}:U^{\mu_1,-;\mu_2,-}\longrightarrow
 U^{\mu_1,\mu_2}\times_{X^{\mu_1,\mu_2}}
                         X^{\mu_1,-;\mu_2,-}
\]
has two factorizations by Cartesian pullbacks of smooth maps.
Write $G_i(Z)=Z^{\mu_i}$, $F_i(Z)=Z^{\mu_i,-}$,
$F_{1|2}(Z)=G_2(Z)^{\mu_1,-}$, and let $G_{12}$ and $F_{12}$
denote the simultaneous fixed and repelling loci.  One
factorization is
\[
\begin{aligned}
 F_{12}(U)&\longrightarrow
 F_{1|2}(U)\times_{G_2(X)}F_2(X)\\
 &\longrightarrow
 G_{12}(U)\times_{G_{12}(X)}
 \bigl(F_{1|2}(X)\times_{G_2(X)}F_2(X)\bigr).
\end{aligned}
\]
Its arrows are pullbacks of $\pi_{q,\mu_2}$ and
$\pi_{q_{\mu_2},\mu_1}$; reversing the indices gives the
other factorization.  Both comparison composites are the
smooth trace of this same \(\pi_q^{(2)}\); equality follows
from counit composition and Cartesian base change.
For any finite set of cuts, use the canonical restriction
maps from the simultaneous filtered correspondence to each
ordered fiber product.  On the sign-coherent locus these
are isomorphisms by repeated matching base change as above;
their associativity is the coherence of the same limit
diagram.  Define \(\pi_q^{(n)}\) using these restriction maps.
Each ordered factorization is a succession of Cartesian
pullbacks of the one-cut smooth comparison maps.
The composition coherences for smooth purity, Cartesian
base change, and adjunction in the enhanced Hodge six-functor
system identify every composite with the counit of this
same \(\pi_q^{(n)}\), and supply all higher composition cells.  The specialization staircase commutes
with these units, counits and smooth-purity maps
\cite[Lemmas 3.14 and 6.3]{Descombes}.
Lemma~\ref{phys:critical-torsor} supplies the corresponding
finite-torsor Hodge diagrams for these general potentials,
including all finite matching refinements and external products.
Their graded determinant associators agree with those of the
common moving half in \eqref{phys:paired-triangle}.  External products are taken on the product stack, with each
source fixed at weight zero.  Their compatibility uses the
product correspondences, the specialization exchanges and
the same finite-torsor maps.  Thus products and matching
refinements use these specified Hodge maps.
No generalized pullable-square composition is used.
This proves \eqref{phys:integral-map}.
Using the inverse action changes the index sign and gives
\eqref{phys:compact-attractor}.
\end{proof}

\begin{lemma}\label{phys:closed-counit}
Suppose a filtered correspondence
\(G\xleftarrow{q}F\xrightarrow{p}U\) occurring in
\eqref{phys:integral-map} has classical evaluation a closed
immersion \(i:F_{\mathrm{cl}}\into U_{\mathrm{cl}}\).
Let \(h_U:U\to B\) and \(h_G:G\to B\) satisfy \(h_Up=h_Gq\).
Its induction map, formed from the adjoint
of \(\zeta\), is, after that isomorphism,
\[
 Rh_{U*}(i_*i^!\Phi_U\longrightarrow\Phi_U).
\]
Its cofiber is \(Rh_{U*}Rj_*j^*\Phi_U\), where \(j\) is the
complementary open immersion.
\end{lemma}

\begin{proof}
Put \(K_G=\Phi_G\La^{-I}\), and let
\(c:q^*K_G\to p^!\Phi_U\) be the adjoint of
\(\zeta:K_G\to Rq_*p^!\Phi_U\).
The triangle identity is
\(Rq_*c\circ\eta_q=\zeta\).
Consequently induction is the composite
\[
 Rh_{G*}K_G\xrightarrow{Rh_{G*}\zeta}
 Rh_{U*}Rp_*p^!\Phi_U
 \xrightarrow{Rh_{U*}\epsilon_p}Rh_{U*}\Phi_U.
\]
Here \(p_*=p_!\) because its classical map is the stated
closed immersion.  The last arrow is therefore its actual
counit.  The closed/open localization triangle proves the
cofiber assertion.  No properness of \(h_U\) is needed.
\end{proof}

\subsection{One-sided constructibility on finite-type windows}

We will apply the preceding operations on bounded finite-type stack
windows.  If \(V\to\mathcal X\) is a finite smooth atlas,
\(p_m:V_m\to\mathcal X\) its ordinary nerve, and
\(f_m:V_m\to B\) the maps to a finite-dimensional base, then a
common lower standard bound \(b\) for \(p_0^*K\) is a lower
bound for every \(p_m^*K\).
Ordinary pullback is standard \(t\)-exact and \(Rf_{m*}\)
preserves this lower bound.  For
\(C^m=Rf_{m*}p_m^*K\), the normalized term \(N^mC\) is a
retract of \(C^m\), and the totalization tower has fiber
\[
 \fib(\operatorname{Tot}_m C\to\operatorname{Tot}_{m-1}C)
 \simeq (N^mC)[-m]\in D^{\ge b+m}.
\]
Thus each fixed degree depends on a finite partial
totalization.  Those finite terms have constructible cohomology.
The finite amplitude difference between the standard and
perverse structures on \(B\) gives finite constructible perverse
cohomology and a one-sided bound.  In a specified output range,
finite convolutions can likewise be computed after a finite
Postnikov truncation.

\section{Harder--Narasimhan restrictions}
\label{sec:comparison}

We first construct the restriction maps that will be inverted in a
perverse quotient. All constructions in this section are made
separately on $X_0$ and $X_1$. The identification of either physical
moduli problem with its critical presentation, including its
orientation, is the one constructed in Section~\ref{sec:physical}.

\subsection{The framed heart and its numerical bounds}

Let $X=\Tot_C(N)$ be either threefold in
\eqref{eq:physical-rows}, and let
$Y=\mathbf P_C(\OO_C\oplus N)$ with infinity divisor
$D_\infty=\mathbf P_C(N)$. In the usual tilted heart on $Y$ consider
\begin{equation}\label{cmp:heart}
 \mathscr A_X=\langle\OO_Y,
       \operatorname{Coh}_{c,\leq1}(X)[-1]\rangle_{\mathrm{ex}}.
\end{equation}
The framing is an isomorphism along $D_\infty$, retained over the
test base. In framing rank one, the weak slope of a framed object
is a real parameter $t$. For every nonzero unframed coherent sheaf
$F$, define $\mu(F[-1])=\chi(F)/\rk_C(F)$ when $\rk_C(F)>0$,
and define $\mu(F[-1])=+\infty$ when $\rk_C(F)=0$. Weak semistability
means $\mu(J)\leq\mu(Q)$ for every exact sequence
$0\to J\to I\to Q\to0$.

The heart criterion applies because
$\operatorname{End}(\OO_Y)=\C$ and
\[
 \operatorname{Hom}(\OO_Y,F[-1])=0,
 \qquad \operatorname{Hom}(F[-1],\OO_Y)
       =\Ext^1_Y(F,\OO_Y)=0.
\]
The latter vanishing follows from codimension at least two and the
local-to-global Ext spectral sequence. Thus the heart criterion
of \cite[Proposition 3.6]{TodaPT} applies. To check noetherianity,
consider a chain of epimorphisms. Its nonnegative framing and curve
ranks eventually stabilize, so its remaining kernels are
zero-dimensional objects shifted by $[-1]$. The ordinary
$H^1$ sheaves form an eventually constant chain of quotients, after
which the $H^0$ sheaves form an ascending chain inside the fixed
reflexive hull of the first one. Coherence terminates this chain.
The corresponding decreasing-chain condition for weak
Harder--Narasimhan filtrations follows because a remaining nonzero
zero-dimensional quotient has slope $+\infty$. These are the two
chain conditions in \cite[Proposition 2.12]{TodaPT}.

The boundary framing also removes infinitesimal Picard directions.
For the projection $\pi:Y\to C$, relative projective-space
cohomology gives
\begin{equation}\label{cmp:boundary-trace}
 R\pi_*\OO_Y(-D_\infty)=0.
\end{equation}
This equality is preserved by derived base change. Hence the trace
deformation complex preserving the specified boundary
trivialization vanishes.

Write $\mathscr X_{r,\chi}(c)$ for the physical window whose
projected $L$-Higgs bundle is pure with minimum Euler slope greater
than $c$. Its nonzero-section open is denoted by
$\mathscr X_{r,\chi}^{\times}(c)$.

\begin{lemma}\label{cmp:cyclic-bound}
A compact cyclic structure sheaf $\OO_Z$ of positive curve rank $e$ satisfies
\[
 \chi(\OO_Z)\geq a_e.
\]
Every final $L$-Higgs Harder--Narasimhan quotient of its pushdown
is again the pushdown of a cyclic physical quotient. Consequently
its minimum Euler slope is at least $\alpha_e$.
If $1\leq e\leq r$ and $t>-1/r$, a $t$-semistable
framed factor of curve rank $e$ has pure projected bundle with
minimum Euler slope at least $\alpha_e$.
\end{lemma}

\begin{proof}
Write $\Hom_L$ for morphisms of $L$-Higgs bundles.
The negative line $A=K_CL^{-1}$ preserves the projected Higgs
filtration. At a strictly decreasing cut $E'\subset E$, the
off-diagonal transverse field lies in
$\Hom_L(E',(E/E')\otimes A)=0$. In the nonsplit row, two local
transverse lifts differ by a multiple of the projected field
$\Theta$; their off-diagonal blocks therefore agree. The vanishing
is global. The same argument applies to an equal-slope subobject
of a semistable factor.

Filter the cyclic module of $\OO_Z$ by monomials of total degree
at most $j$ in the two normal variables and saturate this
filtration on $C$. Let its positive successive ranks be
$r_0,\ldots,r_s$. They occur consecutively: a stage at which the
cyclic span stops growing is already preserved by both variables.
Thus $s\leq e-1$, $\sum r_j=e$, and
\[
 \sum_{j=0}^{s}jr_j\leq\frac{e(e-1)}2.
\]
Every line summand of $\Sym^j(N^\vee)$ has degree at least
$-j\ell$ in either row. A rank-$r_j$ quotient has degree at least
$-j\ell r_j$, and saturation increases degree. Therefore
\[
 \deg\pi_*\OO_Z\geq-\frac{\ell e(e-1)}2,
 \qquad \chi(\OO_Z)\geq-he-\frac{\ell e(e-1)}2=a_e.
\]
By the negative-line argument, a final Higgs quotient is a
physical quotient. A quotient of a cyclic structure sheaf is
another cyclic structure sheaf. Applying the preceding bound to
its rank $f\leq e$ gives slope at least
$\alpha_f\geq\alpha_e$.

The coherent projection of an object with
$H^0(I)=I_Z$ and $H^1(I)=Q$ is the exact sequence
\begin{equation}\label{cmp:projection-sequence}
 0\longrightarrow\pi_*\OO_Z\longrightarrow E_I
       \longrightarrow\pi_*Q\longrightarrow0.
\end{equation}
It follows by applying $R\pi_*(-D_\infty)[1]$ to the truncation
triangle and using \eqref{cmp:boundary-trace}. Finite-$t$
semistability forces $E_I$ to be pure. Indeed its maximal
zero-dimensional submodule lifts uniquely through the coherent
framing row because
$\Hom_S(TK_S^{-1},\OO_S)=\Ext^1_S(TK_S^{-1},\OO_S)=0$ on the
smooth surface $S=\Tot_C(L)$. The lift is preserved by the
field, and would give an unframed subobject of infinite slope.
If $Q$ has positive curve rank, its final positive-rank Higgs
Harder--Narasimhan quotient is a physical quotient by the
negative-line argument. It is a quotient of $I$ in the heart,
so its slope is at least $t$. This is the minimum finite Higgs
slope of $Q$, and its denominator is at most $e\leq r$.
Thus $t>-1/r$ makes every finite Higgs slope of $Q$ nonnegative.
If the cyclic term in \eqref{cmp:projection-sequence} has
positive rank $d\leq e$, its minimum slope is at least
$\alpha_d\geq\alpha_e$; if it has rank zero, purity makes it
zero. Since $\alpha_e<0$, the exact sequence gives the stated
bound.
\end{proof}

\paragraph{Range of the HN and wall comparisons.}
The windows are defined for every real $c$. In the HN-to-attractor
identifications and the HN and wall restriction comparisons below,
we assume $c\leq c_r$; the cutoff argument itself only needs
$c<\alpha_r$. The definitions of the windows and of the comparison
arrow impose no such restriction. The boundedness and finite-receiver
statements below also hold for an arbitrary fixed $c$.

A curve-rank-zero framed semistable factor at finite $t$ has zero
projected sheaf by purity. Its coherent row is therefore the
vacuum $\OO_Y$, of class $(1,0,0)$. Set $a_0=0$; the vacuum
has $\chi_0=0$, and no $\alpha_0$ or $c_0$ is used.
For a positive framed rank $e\leq r$ and $t>-1/r$, the lemma gives
\[
 \mu_{\min}(E_{\mathrm{fr}})\geq\alpha_e
       \geq\alpha_r>c_r\geq c.
\]
If the other graded factors are pure semistable unframed objects
with slopes greater than $c$, their direct sum and every extension
have pure projected Higgs bundle with minimum slope greater than
$c$, since these properties are extension closed. Thus the full
attracting fiber of these specified factors stays in the window.
This applies to positive chambers, the zero wall, and the immediate
negative chamber $-1/r<t<0$.

\subsection{Complete coherent flags}

Fix the source $R\in\{0,\OO_C\}$ and its prescribed finite
source-frame diagram, and put $R_S=p^*R$. The coherent row is
\begin{equation}\label{cmp:coherent-row}
 0\longrightarrow R_S\longrightarrow U
       \longrightarrow FK_S^{-1}\longrightarrow0,
\end{equation}
where $F$ is the surface coefficient of the physical object;
zero-dimensional torsion is allowed in $F$. The diagram
also includes the map $U\to FV^\vee$ inducing the identity of
$FK_S^{-1}$, with the source and triangle compatibilities of
Section~\ref{sec:physical}. For $R=0$ the row identifies
$U$ with $FK_S^{-1}$ and the entire source diagram is zero.

Here is the exact-heart and family compatibility used by the
receivers. On a geometric fiber the diagonal reconstruction is
$[\pi^*U\to\pi^*F H]$ in degrees zero and one, with boundary
restriction $R$. Since the reconstruction is perfect, the
fiberwise Tor-amplitude criterion makes it locally free of rank
$\operatorname{rk}R$ near infinity. Its $H^1$ is supported in
$\pi^{-1}\supp F$ and misses infinity, hence is finite over
$\supp F$ and has dimension at most one. Its $H^0$ is torsion
free: every associated component of the torsion of $\pi^*U$
is pulled back from $S$ and contains a complete projective-line
fiber, whereas the reconstruction is locally free near infinity.
For $R=0$ its $H^0$ is therefore zero. For $R=\OO_C$ it has
rank one; the determinants of the two rank-zero $F$ terms cancel,
so its determinant is trivial. Since $H^1$ has codimension at least
two, this gives $(H^0)^{\vee\vee}=\OO$ and $H^0=I_Z$ for a
compactly supported subscheme of dimension at most one. The
truncation triangle puts the reconstructed object in the
extension-closure of $\OO$ and compactly supported coherent sheaves
of dimension at most one shifted by $[-1]$ on this projective-line
compactification. Lemma~\ref{phys:rank-one-compactification}
transports the source and those compact sheaves to the original
compactification, hence identifies this heart with $\mathscr A_X$.
Conversely the coefficient-extraction functors
are concentrated in degree zero on $\OO$ and on every compactly
supported coherent sheaf shifted by $[-1]$; extensions therefore
give exactly coherent rows. This argument applies equally to the
split bundle and the nonsplit torsor. It does not require purity.

For a classical test base $T$, families in this heart are relative
perfect objects whose geometric fibers belong to the heart, with
the specified frame and proper support condition. Coefficient
extraction commutes with derived base change. Its relative perfect
coefficients have all geometric fibers concentrated in degree zero,
and are consequently $T$-flat coherent sheaves. Conversely a
$T$-flat $F$ and the exact row make $U$ flat and reconstruct a
family in the heart by the preceding fiber calculation. The
rank-one double-dual argument is used only on geometric fibers,
not on the possibly nonreduced total space. For connective Artin
dg bases use the same relative Tor-amplitude condition and the
same derived functors. The diagonal units and counits retain all
mapping spaces and source-diagram homotopies.

Applying the coefficient functors to a short exact sequence in
the relative heart gives termwise exact rows. Conversely, a
termwise exact sequence of such rows, with all terms and quotients
flat over the base, reconstructs the same exact triangle and hence
the corresponding exact sequence in the heart. This applies to
whole finite flags and commutes with arbitrary derived base change.
In the split case the classical rank-at-most-one equivalence is
\cite[Theorem 4.5.7]{TodaCat}, and the rank-one affine-base
statement is \cite[Corollary 4.5.9]{TodaCat}; the argument above
also supplies the zero-source and nonsplit cases required here.

\begin{lemma}\label{cmp:complete-receiver}
For a fixed source $R$, fixed graded Hilbert polynomials, and,
when $R=\OO_C$, a fixed position of the framing, compatible complete
coherent flags in
\eqref{cmp:coherent-row} have a representable projective evaluation
map to the middle object. The receiver includes nonsaturated
subobjects and torsion in the graded quotients.
When $R=0$, the source flag is identically zero and no framing
position is chosen.
\end{lemma}

\begin{proof}
Use the fixed compactification
$\overline S=\mathbf P_C(\OO_C\oplus L)$.
The compactly supported quotient $F$ extends by zero, as do its
field targets, and the source extends as
$R_{\overline S}\in\{0,\OO_{\overline S}\}$.
Form the product of the relative projective flag-Quot schemes of
the coherent terms. For the nonzero source its flag is zero before
the framing position and is all of $\OO$ afterwards; for the zero
source every source flag term is zero. Prescribe at each step
$P(U_j)=P(R_j)+P(F_jK_S^{-1})$.
Require preservation by every field arrow and by the row projection,
and containment of this framing by setting the composites to the universal quotient
sheaves equal to zero. These are closed incidence conditions.
For example, a common sufficiently positive twist on the bounded
flag-Quot family makes them zero entries of matrices between
base-change-compatible vector bundles.

The incidence conditions imply row exactness. Before the
framed step in the nonzero-source case, the flag term of $U$ has
support of dimension at most
one, so it intersects the torsion-free $\OO_{\overline S}$
trivially. Its map to the corresponding term of $FK_S^{-1}$ is
injective; the prescribed Hilbert polynomials make it an
isomorphism on every fiber. After the framed step, divide by the
contained $\OO$ and apply the same argument. Flatness of the flag
terms and quotients upgrades these fiberwise identifications to
exact rows after arbitrary base change.
For $R=0$, the ambient map $U\to FK_S^{-1}$ is an isomorphism.
At every step the incidence conditions give an injection of the
first flag term into the second; their equal prescribed Hilbert
polynomials make this a fiberwise isomorphism. The same flatness
argument identifies the two flags after arbitrary base change.

All changes from $R_{\overline S}$ are supported on $\supp F$.
Thus the boundary flag is the prescribed source flag, identically
zero for $R=0$. The resulting closed incidence
subscheme is projective over the middle object. Its field arrows
are induced by those of the middle diagram, including on a
nonsaturated inclusion.
\end{proof}

\begin{lemma}\label{cmp:finite-types}
For fixed $r,\chi,c$, a finite list of coherent receivers suffices
for the Harder--Narasimhan decomposition in a sufficiently large
positive chamber. A single chamber parameter can be chosen after
the complete receivers, including their torsion quotients, have
been formed.
\end{lemma}

\begin{proof}
Choose a rational $\alpha\leq\min(c,\alpha_r,0)$. If $E'$ is a
pure rank-$f$ subobject of the projected middle bundle, its
torsion-free quotient has Euler characteristic at least
$\alpha(r-f)$. Hence
\begin{equation}\label{cmp:prefix-bound}
 \mu(E')\leq\frac{\chi-\alpha(r-f)}{f},\qquad
 b=\max_{1\leq f\leq r}\frac{\chi-\alpha(r-f)}f.
\end{equation}
For $t>\max(b,0)$ the first factor is framed; an earlier
unframed factor would violate \eqref{cmp:prefix-bound}. Write its
class as $(1,e,\chi_0)$ and the successive unframed classes as
$(0,r_j,\eta_j)$. They satisfy
\begin{equation}\label{cmp:finite-list}
 \begin{gathered}
 a_e\leq\chi_0\leq\chi-\alpha(r-e),\qquad
 \eta_j>cr_j,\qquad
 \sum_jr_j=r-e,\qquad \chi_0+\sum_j\eta_j=\chi.
 \end{gathered}
\end{equation}
This is a finite list. The strict inequalities are retained in
the list; $\alpha$ is only a bounding device.

The projected window is bounded. Its Higgs Harder--Narasimhan
numerical list is finite, and successive slopes in the ordinary
bundle filtration of a semistable $L$-Higgs factor have gaps at
most $\ell$. In particular a rank-$f$ semistable Higgs factor of
Euler slope $\mu$ has underlying minimum degree slope at least
$\mu+h-(f-1)\ell$. The coherent extensions and compatible
arrows in \eqref{cmp:coherent-row} form finite-type families,
being represented by bounded perfect relative Hom complexes.
Form the projective receivers of
Lemma~\ref{cmp:complete-receiver} for the finite list
\eqref{cmp:finite-list}.

Their graded coherent sheaves form bounded families. For a common
large twist $k$, the length of a maximal zero-dimensional
subsheaf $T_0(G)$ is at most $h^0(G(k))$, uniformly bounded.
For each possible length, its possible positions are covered by
the relative Quot scheme with the complementary Hilbert
polynomial. This avoids requiring the maximal torsion subsheaf
itself to be flat in the family. Absorb torsion backwards in each
flag; each packet moves left through at most $r$ positive-rank
steps. Repeating the finite Quot construction still gives
bounded families. If $H$ is a pure Higgs subobject of
$G/T_0(G)$, then
\[
 \chi(H(k))\leq h^0(H(k))
       \leq h^0((G/T_0(G))(k))\leq h^0(G(k)),
\]
since $H^1(T_0(G))=0$. Thus all slopes occurring
after torsion absorption and Higgs refinement have a common upper
bound $b_{\mathrm{fl}}$.

Choose a generic $T$ above $b$, $b_{\mathrm{fl}}$, and the final
stable-pair thresholds for the finitely many framed classes.
These thresholds can be obtained directly: if
$t>\chi-a_r$, a positive-rank part of $H^1(I)$ would have Euler
characteristic at least $t$, contradicting
\eqref{cmp:projection-sequence} and Lemma~\ref{cmp:cyclic-bound}.
The remaining $H^1(I)$ is zero-dimensional, and
$\Ext^2(Q,\OO_X)=0$ on the smooth threefold lifts the truncation
triangle to an ordinary pair. Absence of zero-dimensional
subobjects makes its sheaf pure. Conversely the pure subobject
slopes of a bounded stable-pair family are uniformly bounded.
Thus $T$ is a stable-pair chamber simultaneously for every
receiver under consideration.
\end{proof}

\subsection{The closed-stratum counit}

Order the finite types first by increasing framed curve rank $e$,
then by decreasing anchored tail polygon, choosing a linear
extension of this order. Its vertices are
\[
 (e,\chi_0),\quad
 (e+r_1,\chi_0+\eta_1),\quad\ldots,\quad(r,\chi).
\]
The initial height $\chi_0$ is part of the polygon. Absorbing
torsion of length $d$ into the preceding flag member raises the
preceding vertex by $d$ and leaves later vertices fixed; this
includes the initial vertex. Higgs refinement replaces the
result by its concave majorant. If the framed prefix is
unstable, its first framed factor has smaller curve rank and is
earlier in the primary order. The uniform choice of $T$ ensures
that every unframed tail slope is less than $T$.

Call a displayed flag good if its first factor is $T$-semistable
and framed (the vacuum when $e=0$), and all remaining factors are
pure semistable unframed objects with strictly decreasing slopes
less than $T$ and greater than $c$. The cutoff assertion just proved
applies to all these factors. With this definition, every bad
displayed flag lies in an earlier true Harder--Narasimhan type.
Delete the union of the earlier proper
images and call the resulting open $U_\tau$. Its receiver has
exactly the good decreasing semistable flags. Conversely, a good
flag is the unique Harder--Narasimhan flag. This identifies the
open substacks, since an open substack is determined by its
geometric points. Evaluation is now proper and universally
injective. Its relative tangent is filtered by the forbidden
$\Hom$ groups between decreasing semistable factors, and these
vanish. It follows that evaluation is a representable closed
immersion
\begin{equation}\label{cmp:closed-hn}
 i_\tau:S_\tau\into U_\tau.
\end{equation}
Thus this closed substack represents families admitting the unique
relative flag, including over nonreduced bases.

Use $U_\tau$ also for the derived open of the physical window
with this classical truncation. Choose ordered integral weights
for this flag type, with weight zero on its unique framed piece.
Let $G_\tau$ be the product of the derived $T$-semistable framed
stack in class $(1,e,\chi_0)$ and the derived pure semistable
unframed stacks in classes $(0,r_j,\eta_j)$, with the decreasing
slopes fixed by the type. For $e=0$ the framed factor is the vacuum.
The cutoff bound above puts their direct sum in the physical
window. Its displayed flag is its Harder--Narasimhan flag of type
$\tau$, so the direct sum belongs to the current open $U_\tau$.
This supplies the map $G_\tau\to\operatorname{Grad}(U_\tau)$.
Using \eqref{phys:filtered-stacks}, define
\[
 \mathfrak F_\tau=\operatorname{Filt}(U_\tau)_{\tau}
       \mathop{\times}_{\operatorname{Grad}(U_\tau)}G_\tau,
 \qquad
 G_\tau\xleftarrow{q}\mathfrak F_\tau\xrightarrow{p}U_\tau.
\]
The framing at infinity stays fixed in this mapping-stack problem.
Every extension of the specified factors stays in the cutoff window
and has Harder--Narasimhan type $\tau$, hence lies in $U_\tau$.
Conversely, every flag in the complete receiver over $U_\tau$ is
good by the preceding deletion argument, so its graded factors
belong to this full product $G_\tau$.
Proposition~\ref{phys:critical-equivalence}, applied to universal
finite exact diagrams, identifies the remaining classical coherent
receiver with $t_0\mathfrak F_\tau$. Its derived exact-diagram
enhancement is $\mathfrak F_\tau$: the diagonal equivalence retains
the full mapping spaces and source homotopies, and the enhanced Rees
construction identifies these diagrams with the filtered mapping
stack \cite[Propositions 5.9 and 8.26]{KPS}. Purity and semistability
then select the same open subproblem, using their geometric-fiber
conditions. The chosen weights are realized by this Rees construction,
whose classical evaluation is
$t_0(p)=i_\tau$ in \eqref{cmp:closed-hn}.

Let $K_{G_\tau}$ denote the product DT coefficient with the moving
weight normalization in integral localization. The oriented localization map constructed in
Proposition~\ref{phys:integral-localization}, with the
specified specialization and smooth-trace comparisons, is
\begin{equation}\label{cmp:zeta}
 \zeta:K_{G_\tau}\xrightarrow{\sim}Rq_*p^!\Phi_{U_\tau}.
\end{equation}
The good product orientation is obtained from the same physical
orientation. Proposition~\ref{phys:orientation-square} identifies
its half-line maps with the canonical critical ones. On the
prescribed flag locus, its moving determinant and refinement maps
are the product and matching comparisons in the proof of
\cite[Proposition 8.34, (8.13)--(8.17)]{KPS}: both are obtained from
the same enhanced exact Hom grid and graded determinant functor.
External products retain the source of each factor separately.

\begin{lemma}\label{cmp:counit}
Let $h_{U_\tau}$ and $h_{G_\tau}$ be the spectral maps to
$\cA_r^L$, using spectral addition on the graded factors of
$G_\tau$.
After Hitchin direct image, the induction map of the good factor
coefficient is the closed-stratum costalk counit
\begin{equation}\label{cmp:costalk}
 Rh_{U_\tau,*}i_{\tau,*}i_\tau^!\Phi_{U_\tau}
       \longrightarrow Rh_{U_\tau,*}\Phi_{U_\tau}.
\end{equation}
Its cofiber is the direct image from the next open.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{phys:closed-counit} to
$G_\tau\xleftarrow{q}\mathfrak F_\tau\xrightarrow{p}U_\tau$,
with the localization map \eqref{cmp:zeta}.
The identities $h_{U_\tau}p=h_{G_\tau}q$ and
$t_0(p)=i_\tau$ identify its induction map with \eqref{cmp:costalk}.
For the complementary open immersion $j$, its cofiber is
$Rh_{U_\tau,*}Rj_*j^*\Phi_{U_\tau}$.
Products, refinements, and restrictions use these same units and
counits, so their comparison cells are retained.
\end{proof}

In the split row, apply the enhanced functor
$E_{g_{\cA}}$ of \eqref{phys:enhanced-vc} to the already
constructed flag, costalk, and restriction diagram. This
transports its maps and all comparison cells together. After
removing the single rank-$r$ vacuum term, each closed term is
a finite-addition product of at least two positive lower-rank
factors, or a retract of such a product. The normal dilation
makes its trace potential homogeneous of weight two. The
degree-two Kummer cover proves the nonzero-value local acyclicity
needed in Appendix~\ref{app:application},
Lemmas~\ref{app:application:lem:four}--\ref{app:application:lem:hom}.
Their object-level Thom--Sebastiani calculation, proper
finite-addition exchange, and constant-factor linearity put
the image of each such closed term in $D_{\cI_r}$, by
Proposition~\ref{app:application:prop:generators}.
This calculation proves membership of these objects; it does
not replace an arrow in the existing diagram or assert that
$E_{g_{\cA}}$ preserves all of $D_{\cI_r}$.

\subsection{Vacuum removal and finite wall transport}

For $i=0,1$, let $\mathscr X_{i,r,\chi}^{\times}(c)$ be the
physical nonzero-section window in the row $X_i$, with its map
$h_i$ to $\cA_r^L$. Set
\[
 W_{i,r,\chi}^{\times}(c)=R(h_i)_*
       \bigl(\Phi_{\mathscr X_{i,r,\chi}^{\times}(c)}\otimes\La^\chi\bigr).
\]
We suppress $i$ in assertions proved separately in both rows.
Let $R_{r,\chi}$ denote the corresponding stable-pair restriction,
with the same coefficient $\Phi\La^\chi$.

\begin{proposition}\label{cmp:restrictions}
For every $c\leq c_r$, the restriction to the stable-pair
chamber has cofiber in $D_{\cI_r}$. The same is true for restriction
to every generic $t>\max(\chi/r,0)$ and for the nested-window
restriction
\begin{equation}\label{cmp:rho}
 \rho_\chi(c_1,c_2):
 W_{r,\chi}^{\times}(c_1)\longrightarrow
 W_{r,\chi}^{\times}(c_2),\qquad c_1<c_2\leq c_r.
\end{equation}
For the full ordinary source, the analogous statements hold in
$D_{\cS_r}$, using the independent rank-$r$ positive unframed
support theorem and induction on the framed rank.
\end{proposition}

\begin{proof}
First use the single sufficiently large $T$ chosen in
Lemma~\ref{cmp:finite-types}. The complete receiver of the vacuum
subobject $\OO$ is the whole locus $s=0$. Its quotient is the
full unframed object, and the dual framing field is its extension
coordinate; it is retained. If the framing complex is
$[E^{-1}\to E^0]$ of ranks $a,b$, then $b-a=\chi$.
Giving the section weight $-1$ and its dual weight $+1$ yields
index $a-b=-\chi$, so the vacuum costalk is the unframed
coefficient with factor $\LL^{\chi/2}$.

Immediately before the type $(\OO,Q^{\ss})$, the complete
vacuum receiver pulls back to its entire fiber over the
semistable unframed quotient. Indeed every slope in every
complete quotient is less than $T$; an unstable quotient has an
earlier true refinement. Hence there is the restriction
square from the complete vacuum to its semistable part and from
the original window to this current open. Its vertical cofibers
are built from types splitting $r$ into at least two positive
ranks. Taking cofibers of the square removes precisely the
single rank-$r$ unframed term. The three-by-three lemma, followed
by the remaining costalk triangles, gives
\begin{equation}\label{cmp:large-vacuum}
 \cofib\bigl(W_{r,\chi}^{\times}(c)\to R_{r,\chi}\bigr)
       \in D_{\cI_r}.
\end{equation}

It remains to transport from $T$, keeping $c\leq c_r$.
The walls needed here, and later for the full source with
$t>-1/r$, have $\lambda\geq0$: a negative wall $\eta/f$, with
$1\leq f\leq r$, is at most $-1/r$.
At such a wall the two-step types have classes
\[
 (1,e,\chi_0),\ (0,f,\eta),\qquad
 e+f=r,\quad\eta=\lambda f,\quad\chi_0+\eta=\chi.
\]
There are finitely many such types. The complete coherent
receiver over a wall-semistable object already has a pure
$\lambda$-semistable unframed factor. For a subobject, every HN
slope is at most $\lambda$, and its average is $\lambda$.
For a quotient, each finite HN slope is at least $\lambda$, and
\[
 \lambda f=\chi(Q)
   =\operatorname{length}T_0(Q)+\sum_jf_j\mu_j
   \geq\operatorname{length}T_0(Q)+\lambda f.
\]
Thus torsion is absent and all slopes equal $\lambda$.

The framed factor is wall-semistable as well. In
$0\to J\to I\to Q[-1]\to0$, a high-slope subobject of $J$
is one of $I$, and a low-slope unframed quotient of $J$ gives,
after extension by $Q$, a low-slope quotient of $I$. For the
opposite order, a high-slope subobject of $J$ lifts to an
extension by $Q$ of high slope, and a low-slope quotient is
already a quotient of $I$. Conversely, intersections and images
of an arbitrary subobject in these diagrams show, by weighted
averages, that every extension of a $\lambda$-semistable framed
factor and a pure $\lambda$-semistable unframed factor is
wall-semistable. Their projected Higgs bundles, and all such
extensions, satisfy the cutoff bound above; for framed rank zero
use the vacuum. An adjacent unstable framed factor splits off
a positive-rank factor of slope $\lambda$ and has smaller
framed rank. On either side, order the residual framed ranks
increasingly and remove the images of the bad complete receivers.
On each remaining piece the ordered flag is the unique strict
Harder--Narasimhan flag for that adjacent generic parameter.
The properness and tangent-vanishing argument yielding
\eqref{cmp:closed-hn} therefore applies to that receiver.
Together with Lemma~\ref{cmp:counit}, it gives the two localization
sequences from the wall stack to the adjacent chamber opens.
Each chamber sequence uses its own ordered flag.  Their
transport is the restriction--octahedral composite; refinement
comparisons concern coarsenings of a single ordered flag.

If $\lambda>\max(\chi/r,0)$, the wall stack has no $s=0$
object: its vacuum subobject would have slope $\lambda$ and its
unframed quotient slope $\chi/r$. A rank-zero framed factor
would be the vacuum and would force $\lambda=\chi/r$.
Therefore both ranks are strictly between $0$ and $r$, so all
closed terms lie in $D_{\cI_r}$. The octahedral triangle transports
\eqref{cmp:large-vacuum} through the finitely many walls between
$t$ and $T$.

Two cutoffs $c_1<c_2\leq c_r$ contain the same stable-pair open,
by Lemma~\ref{cmp:cyclic-bound}. The restrictions have their
ordinary composite law. An octahedral triangle applied to their
common stable-pair restriction proves \eqref{cmp:rho}.
For the full source, the rank-$r$ unframed term is allowed in
$\cS_r$; every other term is in that category by smaller-rank
induction and finite addition. The same proof gives its stated
restriction property.
\end{proof}

For later induction, note that
\[
 c_e-c_r=\frac{(r-e)(\ell re-1)}{2re}>0\qquad(1\leq e<r).
\]
Consequently, for $c\leq c_r$, every lower-rank cutoff $c-d$
with $d\geq0$ satisfies $c-d<c_e$. Its comparison with its own
core uses the actual nested restriction
$\rho_{\chi'}(c-d,c_e)$ in rank $e$ and the octahedral triangle, where
$\chi'$ is that factor's Euler characteristic. This includes
the buffers $d=1,2$ used by the Hecke construction.
Also $t>-1/r$ implies $t>-1/e$ for $0<e<r$, so the same chamber
range propagates to every smaller framed rank. The rank-zero
framed factor is handled as the vacuum throughout.

\subsection{The comparison arrow and its endpoints}

Let $\cP_\chi(c)=\cP_{r,\chi}(c)$ be the derived surface
nonzero-section window and $h:\cP_\chi(c)\to\cA_r^L$ its
Hitchin map. Put
\[
 \Omega_{\cP}=\omega_{t_0\cP}\LL^{(\chi+B_r)/2},\qquad
 g=g_{\cA}\circ h.
\]
Let $\pi_g:\Crit(\cP,g)\to\cP$ be the projection from the
derived critical stack to the surface-pair stack.
The physical critical presentation supplies the local comparison
$\delta_{\cP}$, constructed in \eqref{cmp:ambient-counit} and
\eqref{cmp:counit-source-normalization}. The comparison arrow is
\begin{equation}\label{cmp:delta}
 \Delta_\chi(c):
 \phi_{g_{\cA}}Rh_*\Omega_{\cP}
 \xrightarrow{e_h}Rh_*\phi_g\Omega_{\cP}
 \xrightarrow{Rh_*\delta_{\cP}}
 R(h\pi_g)_*\Phi_{\Crit(\cP,g)}.
\end{equation}
Here $e_h$ is the right mate of the forward pullback
vanishing-cycle exchange. The map $h$
need not be proper. Define
\[
 \Sigma_\chi(c)=\Delta_\chi(c)\LL^{\chi/2},\qquad
 K_\chi(c)=\cofib\Sigma_\chi(c).
\]
The normalized split physical window is identified with an
ordinary coefficient by the single-window dimensional reduction
of Proposition~\ref{app:application:prop:dr}:
\begin{equation}\label{cmp:window-dr}
 \alpha_\chi(c):W_{0,r,\chi}^{\times}(c)
       \simeq I A_\chi^\times(c),\qquad
 A_\chi^\times(c)=Rh_*\omega_{t_0\cP_\chi(c)}
                       \LL^{\chi+B_r/2}.
\end{equation}
Here $B_r$ is even, so the displayed coefficient is ordinary.
Apply $E$ to $\alpha_\chi(c)$ and use $EI\simeq V$ to obtain
$\theta_\chi(c):E W_0^\times(c)\simeq V A_\chi^\times(c)$.
Constant-factor linearity identifies the normalized source of
$\Sigma_\chi(c)$ with $V A_\chi^\times(c)$. Thus precomposing
the original $\Sigma_\chi(c)$ with $\theta_\chi(c)$ gives the
actual arrow $E W_0^\times(c)\to W_1^\times(c)$, with the same
cofiber. Choose dimensional reduction once on a window containing
the finitely many surface-base opens in the argument, and restrict
that enhanced equivalence. All cutoff restriction maps then act
on this same arrow and its cofiber, with their composite cells.
The stable-pair condition is not assumed to be a surface-base
open; its restriction is the original physical one.

\begin{lemma}[The split framed reflection]\label{cmp:split-reflection}
Let $\mathscr X^t_{r,\chi}$ be the full $t$-semistable framed
stack on $X_0=\Tot_S(K_S)$, with its specified boundary framing.
The zero section is retained.
For finite $t$, derived duality induces an isomorphism over
$\cA_r^L$
\[
 \mathsf D:\mathscr X^t_{r,\chi}
       \xrightarrow{\sim}\mathscr X^{-t}_{r,-\chi}.
\]
It identifies the oriented Donaldson--Thomas coefficients of
Section~\ref{sec:physical}. Write
$h^t_{r,\chi}:\mathscr X^t_{r,\chi}\to\cA_r^L$
for the Hitchin map. If
\[
 \mathcal B^t_{r,\chi}
  =R(h^t_{r,\chi})_*
       (\Phi_{\mathscr X^t_{r,\chi}}\otimes\La^\chi),
\]
then the normalized identity is
\begin{equation}\label{cmp:normalized-reflection}
 \mathcal B^t_{r,\chi}
   \simeq \mathcal B^{-t}_{r,-\chi}\otimes\LL^\chi.
\end{equation}
For $0<\epsilon<1/r$, both intrinsic chamber stacks
$\mathscr X^{\pm\epsilon}_{r,\chi}$ are contained in the core
window $\mathscr X_{0,r,\chi}(c_r)$.
\end{lemma}

\begin{proof}
Let $\mathfrak M_{r,\chi}$ be the derived stack of properly
supported pure one-dimensional sheaves $F$ on $S=\Tot_C(L)$,
finite over $C$, whose curve pushdown has rank $r$ and Euler
characteristic $\chi$.  Purity and finiteness refer to the
geometric fibers.  Its universal sheaf is denoted by $\mathcal F$.
For the projection $p:S\times\mathfrak M_{r,\chi}\to
\mathfrak M_{r,\chi}$, put
\[
 \mathcal C=Rp_*\mathcal F,
 \qquad \mathcal E=\mathcal C^\vee.
\]
Since the curve pushdown is a vector bundle, $\mathcal C$ is
perfect of relative amplitude $[0,1]$, and $\mathcal E$ has
amplitude $[-1,0]$.  Define the two derived linear stacks
\begin{equation}\label{cmp:dagger-sharp-definition}
 \mathfrak P^\dagger_{r,\chi}
   =\operatorname{Spec}_{\mathfrak M_{r,\chi}}
          \operatorname{Sym}(\mathcal E),
 \qquad
 \mathfrak P^\sharp_{r,\chi}
   =\operatorname{Spec}_{\mathfrak M_{r,\chi}}
          \operatorname{Sym}(\mathcal E^\vee[1]).
\end{equation}
Their test-base descriptions are, respectively,
\[
 (F,s:\OO_{S\times T}\to F),
 \qquad
 (F,\eta:F\to K_S\boxtimes\OO_T[1]).
\]
These descriptions include the mapping spaces.  Relative duality for the proper
support supplies the second description and commutes with
derived base change.  One may form these stacks on the projective
surface $\overline S=\mathbf P_C(\OO_C\oplus L)$ and then
restrict to sheaves whose support misses its infinity divisor.
Thus they are the corresponding opens of the pair and dual-pair
stacks of \cite[\S4.4.1, Lemmas 4.4.1--4.4.2]{TodaCat}.

Write
\[
 D_SF=R\mathcal Hom_S(F,K_S)[1].
\]
On ordinary fibers it is $\mathcal Ext^1_S(F,K_S)$ and is pure.
The monic spectral resolution identifies its curve data with
$(E^\vee K_C,\Theta^{\mathsf t})$.  In particular it changes
$\chi$ to $-\chi$, preserves the characteristic polynomial,
and reverses the Euler slopes of the Higgs filtration.  Relative
Serre duality gives the base-change-compatible identity
\begin{equation}\label{cmp:framing-serre}
 Rp_*D_S\mathcal F\simeq\mathcal C^\vee[-1].
\end{equation}
It follows that $D_S$ identifies
$\mathfrak P^\sharp_{r,\chi}$ with
$\mathfrak P^\dagger_{r,-\chi}$: the dual-section map $\eta$
becomes the section $D_S\eta:\OO\to D_SF$.

The remaining step exchanges the two cotangent presentations
over the same $\mathfrak M_{r,\chi}$.  The physical pure
stack is the classical truncation of
$T^*[-1]\mathfrak P^\dagger_{r,\chi}$ by
Proposition~\ref{phys:critical-equivalence}.  The same coherent
diagram has a second projection to $\mathfrak P^\sharp_{r,\chi}$:
it retains the extension class of
\[
 0\longrightarrow\OO_S\longrightarrow U
       \longrightarrow FK_S^{-1}\longrightarrow0.
\]
Over this dual pair, its other datum is the map $U\to F$.
The tangent triangle and surface duality identify the latter
datum with the shifted cotangent fiber.  Thus both projections
describe the same classical physical moduli functor, including
families over nonreduced bases.  This is also the construction
of \cite[Proposition 4.4.3 and \S4.5.6]{TodaCat}.

Here is the required enhancement from that classical statement
to an oriented critical statement.  On a derived smooth chart
write $\mathfrak M=Z^{\mathrm{der}}(\sigma:Y\to V)$ and
$\mathcal E=[\mathcal E^{-1}\xrightarrow d\mathcal E^0]$.
The two shifted cotangent presentations have the common
critical chart
\[
 Z=\Tot_Y\bigl((\mathcal E^0)^\vee\oplus
                         \mathcal E^{-1}\oplus V^\vee\bigr),
 \qquad
 w(y,u,v,z)=\langle d(v),u\rangle+\langle\sigma(y),z\rangle.
\]
The resulting identification of classical truncations is the
natural one of \cite[Lemma 4.6.13]{TodaCat}; it is independent of the displayed presentation.  It also identifies
the $d$-critical sections, because both sections are represented
by this same function $w$.

The orientation comparison is global.  Put
$\mathscr K_{\mathfrak M}=\det\mathbb L_{\mathfrak M}$.
The relative cotangent triangles identify both orientation roots,
after pullback to the common physical stack, with
\begin{equation}\label{cmp:global-reflection-root}
 \mathscr K_{\mathfrak M}\otimes\det\mathcal E.
\end{equation}
For the sharp root use the graded determinant isomorphism
$\det(\mathcal E^\vee[1])\simeq\det\mathcal E$.
In the displayed chart this is exactly the same line
\[
 K_Y\det V\det\mathcal E^0(\det\mathcal E^{-1})^{-1}=K_Z
\]
for the two presentations.  If $a=\rk\mathcal E^{-1}$ and
$b=\rk\mathcal E^0$, their virtual dimensions are
$\operatorname{vdim}\mathfrak M+(b-a)$ and
$\operatorname{vdim}\mathfrak M-(b-a)$.  Hence their canonical
critical square signs agree.  The determinant comparison in
\eqref{cmp:global-reflection-root} therefore preserves the
orientation squares.
An acyclic refinement adds the same equation-variable hyperbolic
block on both sides; determinant contraction gives the same
root map and square map.  Smooth atlas changes contribute the
same atlas determinant on both sides.  These comparisons descend to the global determinant isomorphism.  The cotangent lift of $D_S$ carries
the canonical cotangent orientation by its cotangent derivative.
Together with Proposition~\ref{phys:orientation-square}, this
identifies the specified physical orientations.  Functoriality
of the oriented vanishing-cycle construction now identifies the coefficients.

We check the chamber opens.  On the split
curve chart a pure physical object has data
\[
 (E,\Theta,X,s,\varepsilon),\quad
 \Theta:E\to EL,\quad X:E\to EA,\quad
 s:\OO_C\to E,\quad\varepsilon:E\to K_C,
 \quad[\Theta,X]+s\varepsilon=0.
\]
With the usual shifted-dual signs the preceding reflection is
\begin{equation}\label{cmp:reflection-fields}
 (E,\Theta,X,s,\varepsilon)\longmapsto
 (E^\vee K_C,\Theta^{\mathsf t},X^{\mathsf t},
                   \varepsilon^{\mathsf t},-s^{\mathsf t}).
\end{equation}
On the universal coefficient differential graded algebra, the
odd relation generator and a gauge transformation transform as
\[
 \rho\longmapsto-\rho^{\mathsf t},\qquad
 g\longmapsto(g^{-1})^{\mathsf t}.
\]
Indeed the transformed moment expression is the negative transpose
of the old one, so this is compatible with
$d\rho=[\Theta,X]+s\varepsilon$ over every connective test
algebra. These are the local formulas for the derived duality
constructed above. Its square fixes $\Theta,X,\rho$ and negates
both framing fields, and is therefore identified with the identity
by the gauge transformation $-\operatorname{id}_E$.
Equivalently this is the duality $R\mathcal Hom_Y(I,\OO_Y)$
with its induced boundary framing; the coherent-diagram
comparison is \cite[Lemma 4.5.14]{TodaCat}.

An unframed subobject is an invariant curve submodule
$E'\subset E$ annihilated by $\varepsilon$; an unframed
quotient is an invariant quotient $E\twoheadrightarrow E''$
annihilating $s$.  To test semistability it suffices to use
pure quotients and saturated subobjects.  Indeed, removing the
zero-dimensional torsion from an unframed quotient lowers its
Euler slope, while saturation of an unframed subobject raises
its slope and preserves both field invariance and the condition
$\varepsilon|_{E'}=0$.  The complementary framed factor then
has pure curve pushdown.  Nonzero zero-dimensional subobjects
are excluded at every finite $t$.

Reflection exchanges these pure exact sequences, reversing
arrows, and sends their unframed Euler slopes $\mu$ to $-\mu$.
Thus the subobject inequality $\mu\leq t$ becomes the quotient
inequality $-t\leq-\mu$, and conversely.  This proves the
stability equivalence for every finite $t$.  Since stability
defines open substacks, the all-base isomorphism above restricts
to the asserted isomorphism of chamber moduli functors.  The
same classical chamber duality is stated in
\cite[Lemma 4.4.6]{TodaCat}.

Since $\Theta$ is transposed without a sign, reflection is over
the identity of $\cA_r^L$.  Ordinary direct image carries the coefficient isomorphism
to an isomorphism over this base.  Finally
$\La^\chi=\La^{-\chi}\otimes\LL^\chi$, which proves
\eqref{cmp:normalized-reflection}.  

It remains to justify the cutoff assertion.  The coherent
projection sequence \eqref{cmp:projection-sequence} applies to
every finite-$t$ semistable object.  Its cyclic term has minimum
Euler slope at least $\alpha_r$.  Every positive-rank HN
quotient of the other term has slope at least $t$.
For $t=\pm\epsilon$ and $0<\epsilon<1/r$, a finite such slope
with denominator at most $r$ is nonnegative whenever it is
at least $-\epsilon$.  Purity, the cyclic bound, and extension
closure therefore give $\mu_{\min}\geq\alpha_r>c_r$.
This proves containment for both complete intrinsic chamber stacks.
\end{proof}

\begin{lemma}\label{cmp:endpoints}
The core surface window is empty for $\chi<a_r$. There is a
constant $M_r$, independent of perverse degree, such that
$K_\chi(c_r)\in D_{\cI_r}$ for $\chi>rM_r$.
For the ordinary source modulo $\cS_r$, the upper vanishing
endpoint is instead $\chi>-a_r$.
\end{lemma}

\begin{proof}
Since $\ell$ is even, $\alpha_r$ is an integer. A rational
slope of denominator at most $r$ below $\alpha_r$ is at most
$\alpha_r-1/r$. Thus
$\mu_{\min}>c_r$ is equivalent to
$\mu_{\min}\geq\alpha_r$. If $\chi<a_r$, the average slope is
at most $\alpha_r-1/r<c_r$, so the whole core is empty. The
same lower bound applies to both vertices of \eqref{cmp:delta}.

A rank-$r$ semistable $L$-Higgs bundle has
\[
 \mu_{\min,\deg}(E)\geq\chi/r+h-(r-1)\ell.
\]
Consequently $H^1(C,E)=0$ when
$\chi/r>h+(r-1)\ell$. We also make the projective framing
threshold uniform in $\chi$. Fix an ample line bundle $\mathcal H$ of
degree one, as in \cite[\S2.7]{PToda}. For each
$q\in\{0,\ldots,r-1\}$ choose an integer $m_q$ such that the
Joyce--Song construction in class $(r,q)$ applies to sections
in $H^0(F\otimes\mathcal H^m)$ for every $m\geq m_q$.
Put $m_{\mathrm{JS}}=\max_qm_q$ and choose
\[
 M_r>\max\{h+(r-1)\ell,m_{\mathrm{JS}}+1\}.
\]
If $\chi>rM_r$, write $\chi=q+rm$ with $0\leq q<r$;
then $m\geq m_{\mathrm{JS}}+1$. Tensoring by $\mathcal H^{-m}$ identifies the
untwisted pairs of Euler characteristic $\chi$ with these
Joyce--Song pairs of Euler characteristic $q$. It shifts all
Euler slopes by $-m$, preserves the equal-slope condition, and
preserves the characteristic polynomial of the Higgs field.
This is an equivalence on families over the identity of
$\cA_r^L$. Thus $M_r$ is a geometric threshold independent of
perverse degree.
Consider a semistable physical object in the
immediate chamber $t=\chi/r+\epsilon$, $0<\epsilon<1/r^2$.
If its projected Higgs bundle $E$ were unstable, its highest Higgs
Harder--Narasimhan factor $H$ would satisfy $\mu(H)>\chi/r$.
The denominators are at most $r$, so $\mu(H)>t$. The preceding
bound, applied to the semistable bundle $H$, gives $H^1(C,H)=0$.
Serre duality then gives $\varepsilon|_H=0$ for the dual framing
$\varepsilon:E\to K_C$. The moment relation makes the
off-diagonal transverse field $H\to(E/H)A$ a Higgs morphism.
In the nonsplit row the local transverse lifts differ by a
multiple of $\Theta$, so their off-diagonal blocks agree.
Negativity of $A$ and the decreasing Higgs slopes force this
morphism to vanish. Thus $H$ is an unframed physical subobject
of slope greater than $t$, a contradiction.
Consequently $E$ is semistable, $H^1(C,E)=0$, and
$\varepsilon=0$. If $s=0$, the vacuum subobject and its full
unframed quotient would give $t\leq\chi/r$, a contradiction.
Thus $s\neq0$. The same negative-$A$ Hom vanishing preserves
every equal-slope subobject. The remaining framed stability
condition is the Joyce--Song condition: the nonzero section is
contained in no proper Higgs subbundle of the same slope.
Denote this pair space by $\cP^{\mathrm{JS}}$.
The ordinary pair stack is therefore the stable framed open.
The preceding tensor equivalence and
\cite[\S2.7, Definition 2.11 and (2.33)]{PToda} identify it
with a quasi-projective scheme whose map to the coarse
semistable Higgs moduli space is projective. Its forgetful map
to the Higgs stack is smooth because $H^1(E)=0$, and that stack
is smooth; framed stability kills stabilizers. Hence the pair
scheme is smooth. The coarse Hitchin map is proper, so its
Hitchin map is proper and its two critical presentations are
$T^*[-1]\cP^{\mathrm{JS}}$ and
$\Crit(\cP^{\mathrm{JS}},g)$ with the orientations of
Section~\ref{sec:physical}. On this open $\delta$ and the proper
exchange $e_h$ are isomorphisms. Proposition~\ref{cmp:restrictions}
then gives the upper endpoint for $K_\chi$.

The ordinary-source endpoint is needed only in the split row.
Use the full source, with the zero section retained, and work
modulo $\cS_r$.  Its restriction to a sufficiently large positive
chamber is an isomorphism in this quotient by
Proposition~\ref{cmp:restrictions}.  The same proper-receiver
argument transports it across every wall between that chamber
and $-\epsilon$, where $0<\epsilon<1/r$.  Here one permits
the rank-zero framed factor $\OO$ and its single rank-$r$
unframed complement.  The latter has allowed support by the
independent Proposition~\ref{source:unframed-support}; every
other framed factor has smaller rank and is covered by the
source induction.  At the zero wall the purity argument is
unchanged: if the unframed quotient has average zero, its
nonnegative finite slopes and its torsion length force all
slopes and that length to vanish.  All walls in this bounded
interval have the finite numerical lists and complete coherent
receivers constructed above.

Lemma~\ref{cmp:split-reflection} places both immediate chambers
in the core and identifies their normalized direct images by
\eqref{cmp:normalized-reflection}.  If $\chi>-a_r$, then
$-\chi<a_r$, so the whole positive immediate chamber in class
$-\chi$ is empty by the lower endpoint already proved.
Consequently $\mathcal B^{-\epsilon}_{r,\chi}=0$, and the
full ordinary source belongs to $D_{\cS_r}$.  This proves the upper source endpoint.
\end{proof}

\section{The Hecke relation on the comparison arrow}
\label{sec:hecke}

The next construction proves a degree-zero Weyl relation on the
whole arrow \eqref{cmp:delta}, including its square homotopy.
It will also supply the ordinary-source relation used to prove
support before any Hilbert-scheme calculation.

\subsection{Directed bounded presentations}

Fix a finite interval of Euler characteristics, including its two
neighboring values, and a core cutoff $c$. For $j=0,1,2$, choose nested
bounded smooth opens $\mathscr B_{\chi,j}$ of $\Bun_r(C)$.
The level-zero open contains the bundles of the core.
The level-one open contains the cutoff-$c-1$ core, level zero,
and every elementary neighbor of a level-zero target. Level two
contains the cutoff-$c-2$ core, level one, and every neighbor of
a level-one target. Each enlargement exists: elementary
modifications over a bounded family are parametrized by a
projective curve-Hecke scheme, whose image is bounded. The
directed edges run only from level two to one or from level one
to zero.

Choose a sufficiently large auxiliary divisor $D$ of degree $m$
after this finite system is fixed. On each $\mathscr B_{\chi,j}$,
let $E$ be the universal bundle and $\pi$ the universal-curve
projection. Relative Serre vanishing,
including evaluation at the active marks, makes
\begin{align*}
 V_\Theta&=\pi_*\mathcal End(E)L(D),&
 R_\Theta&=\pi_*(\mathcal End(E)L(D)|_D),\\
 V_s&=\pi_*E(D),&R_s&=\pi_*(E(D)|_D)
\end{align*}
vector bundles. The smooth ambient is
\begin{equation}\label{cmp:ambient}
 X_\chi=\Tot(V_\Theta\oplus V_s\oplus R_\Theta^\vee
                                   \oplus R_s^\vee),\qquad
 e=m r(r+1),\quad d_\chi=\chi+B_r+2e.
\end{equation}
Extend the functional $\alpha_q$ to a functional $\beta_D$ on
$H^0(L^2(2D))$. With residue-dual coordinates $\xi,\eta$, its
function is
\begin{equation}\label{cmp:ambient-function}
 F_\chi=\langle\operatorname{res}\Theta,\xi\rangle
       +\langle\operatorname{res}s,\eta\rangle
       +\tfrac12\beta_D(\Tr\Theta^2).
\end{equation}
Let $S_\chi$ be the residue-zero locus, retaining the dual
variables. Delete only the closed bad part of $S_\chi$ for the
specified cutoff. Thus every nonzero-residue point remains in
the ambient. For \eqref{cmp:delta} also take the nonzero
meromorphic-section open; on $S_\chi$ it is exactly the
nonzero holomorphic-section condition.

For a Higgs elementary modification
$0\to E_-\to E_+\to Q_x\to0$,
\begin{equation}\label{cmp:hecke-slope}
 \mu_{\min}(E_+)-1\leq\mu_{\min}(E_-)
                                  \leq\mu_{\min}(E_+).
\end{equation}
Extend a pure quotient of $E_-$ to $E_+$ and remove its torsion
to prove the first inequality; take the image of $E_-$ in a
minimum-slope quotient of $E_+$ to prove the second. The change of
Euler characteristic is at most one.
Near $D$ the modification is an isomorphism. Hence residues
agree at both ends: either both are zero or neither is. In the
former case \eqref{cmp:hecke-slope} supplies one unit of cutoff
buffer; in the latter every ambient cutoff accepts the point.
The section inclusion is an inclusion of vector bundles with
line quotient, so its inverse image of the upper zero section
is the lower zero section over every base.

It follows that each one-step space is the full inverse image
of its target window along its proper arm. Properness is
preserved by this base change. The directed bundle opens ensure
that the source is in the required preceding level. In a
two-step word ending at $(\chi,0)$, both possible middle
objects lie in level one and every initial object lies in level
two. The operators are iterated in the quotient category using
these three levels.

\subsection{Choices over the whole marked curve}

The auxiliary divisor can be chosen in a family over all of
$C_x\times C_y$, including the diagonal. On the relative curve
$C_t$ put
\[
 D_{\mathrm{mark}}=\Gamma_x+\Gamma_y,
 \qquad
 K=\omega_{C_t/(C_x\times C_y)}(D_{\mathrm{mark}})
                  \otimes\OO_{C_x\times C_y}(-\Delta_C).
\]
In an étale coordinate the expression
\begin{equation}\label{cmp:mark-trivialization}
 \frac{(x-y)\,dt}{(t-x)(t-y)}
\end{equation}
trivializes $K$ along the full Cartier divisor
$D_{\mathrm{mark}}$. Here $x-y$ is the local basis of the
invertible ideal of $\Delta_C$. Under coordinate change $f$,
write $f[u,v]=(f(u)-f(v))/(u-v)$ for the divided difference,
extended to $f[u,u]=f'(u)$ on the diagonal. The ratio is
$f[x,y]f'(t)/(f[t,x]f[t,y])$, equal to one modulo both graph
ideals. Their intersection in the universal smooth
three-variable ring is their product; the identity therefore
holds on the doubled divisor as well. Swapping the marks changes
\eqref{cmp:mark-trivialization} by $-1$.

A large even power $K^{2k}$ consequently has a symmetric
prescribed unit on $D_{\mathrm{mark}}$. Sections extending
that unit form an affine-vector-bundle torsor. Their zero
divisors are finite flat and disjoint from both graphs, over
arbitrary base rings. Extensions $\beta_D$ form a second
affine torsor. Denote the resulting smooth parameter space by
$T\to C_x\times C_y$. Full frames along $D$ are handled
separately by their action groupoid.

In a local lattice chart the modification is
$D_x=\operatorname{diag}(t-x,1,\ldots,1)$.
Transport the full frame by $D_x|_D$, which is invertible.
Then the two residues and their dual coordinates agree exactly.
The intertwining equation $\Theta_+D_x=D_x\Theta_-$ also gives
\[
 (t-x)^2\bigl(\Tr\Theta_+^2-\Tr\Theta_-^2\bigr)=0.
\]
The graph parameter is a relative non-zero-divisor, so it
cancels even over a nonreduced base. Thus the trace potentials
and characteristic polynomials agree on the entire curve.
Both words have the same function and the same
residue-zero ideal.

\subsection{The two derived words}

All stacks in this subsection are relative to the auxiliary parameter
space $T$, while it is present. Put $S_D=\Tot_C L(D)$ and let
$p:S_D\to C$ be its projection. The section source is the line bundle
\begin{equation}\label{cmp:section-source}
 R_D=p^*\OO_C(-D),\qquad
 \RHom_{S_D}(R_D,F)=\RHom_C(\OO_C(-D),p_*F).
\end{equation}
Let $\mathfrak P_D$ be the derived stack of properly supported perfect
spectral objects whose classical fibers are length-one sheaves. Its
classical truncation is $P_D=S_D\times B\Gm$; a point records a
support $(x,\lambda)$ and a line $\ell$. Denote its truncation map
by $\iota_D:P_D\to\mathfrak P_D$.

In the stable category $\operatorname{Fun}(\Delta^1,\Perf(S_D))$,
let $\mathfrak H^{\mathrm{der}}_{\chi,D}$ classify exact triangles
\[
 (R_D\to F_-)\longrightarrow(R_D\to F_+)
                           \longrightarrow(0\to Q),
\]
whose source map is $\id_{R_D}$, whose endpoint curve pushdowns are
bundles of Euler characteristics $\chi,\chi+1$ in the prescribed
bounded opens, and whose last term lies in $\mathfrak P_D$.
The cofiber functor defines $c_Q:\mathfrak H^{\mathrm{der}}_{\chi,D}
\to\mathfrak P_D$. Define the one-step stack by
\begin{equation}\label{cmp:hecke-derived-definition}
 \mathfrak H_{\chi,D}
 =\mathfrak H^{\mathrm{der}}_{\chi,D}
       \mathop{\times}\limits^{\mathbf R}_{\mathfrak P_D}P_D.
\end{equation}
The point map to $P_D$ specifies the support on the curve.
Restrict it to the active $x$-graph over $T$, and denote the resulting
stack by $\mathfrak H_{\chi,x}$; use the analogous restriction for $y$.
These graphs avoid $D$, so the endpoints identify their data along $D$.
In $\mathfrak H_{\chi,x}$ we include the common dual-residue coordinates
as smooth factors. Choosing one full frame and transporting it to the
other endpoint gives the full-frame atlas, denoted by a tilde below.
Restrict the proper target window and take its full inverse image.

The cotangent triangle of \eqref{cmp:hecke-derived-definition} is
\begin{equation}\label{cmp:hecke-cotangent}
 \mathbb L_{\mathfrak P_D}|_{\mathfrak H_{\chi,D}}
 \longrightarrow
 \mathbb L_{\mathfrak H^{\mathrm{der}}_{\chi,D}}|_{\mathfrak H_{\chi,D}}
       \oplus\mathbb L_{P_D}|_{\mathfrak H_{\chi,D}}
 \longrightarrow\mathbb L_{\mathfrak H_{\chi,D}}.
\end{equation}
Its first component is the cotangent map of the specified cofiber
functor. The following calculation identifies this map on the
obstruction line.

The stack $\mathfrak H_{\chi,D}$ is smooth. To compute the
obstruction map, use a local lattice chart. The arrow-field
differential is
\[
 (B_-,B_+)\longmapsto D_xB_--B_+D_x.
\]
Its $(i,j)$ image is the ideal generated by the corresponding
diagonal entries of $D_x$. Every entry is surjective except
$(1,1)$, whose cokernel is the line $\OO/(t-x)$ tensored by the
Higgs line. For the spectral resolution $w-\Theta$, the cone
of an arrow has differentials
\[
 E_-\xrightarrow{(w-\Theta_-,-D_x)}E_-\oplus E_+
       \xrightarrow{(D_x,w-\Theta_+)}E_+.
\]
Contracting the $r-1$ unit entries of $D_x$ leaves the Koszul
resolution of $(t-x,w-\lambda)$. Replacing a local extension
$\lambda(t)$ by $\lambda(x)$ is a column operation since their
difference is divisible by $t-x$. Under this contraction, the
remaining arrow obstruction is its evaluation modulo $t-x$,
the top obstruction class of the exterior point. Intrinsically this
is the isomorphism
\[
 \operatorname{End}(\ell)\otimes T_xC\otimes L(D)_x
       \xrightarrow{\sim}\Ext^2_{S_D}(Q,Q)
       =\operatorname{End}(\ell)\otimes
                     \bigwedge^2T_{(x,\lambda)}S_D.
\]
It is the derivative of $c_Q$, identified by the Koszul contraction.
Since $P_D\to\mathfrak P_D$ induces isomorphisms in tangent
degrees $-1,0$, the tangent fiber of
\eqref{cmp:hecke-cotangent} removes this obstruction without adding
a tangent direction. The remaining field and section complexes
have no $H^1$ by the choice of $D$, including evaluation at the
mark, and are vector bundles. This proves smoothness. The map
exists globally as the derivative of $c_Q$; the local calculation
therefore commutes with coordinate changes and derived base change. The $r-1$ flag dimensions cancel the $r-1$
field-preservation conditions, leaving one-step dimension
$d_\chi$ at a fixed mark.

Let $X_{\chi,j,T}$ denote the meromorphic ambient at bundle level
$j$, including the parameter space $T$. Suppressing only $D$ and the
bundle levels in the next display, define the two words by
\begin{equation}\label{cmp:hecke-words}
 W_+=\mathfrak H_{\chi,x}
          \mathop{\times}\limits^{\mathbf R}_{X_{\chi+1,T}}
                                      \mathfrak H_{\chi,y},\qquad
 W_-=\mathfrak H_{\chi-1,y}
          \mathop{\times}\limits^{\mathbf R}_{X_{\chi-1,T}}
                                      \mathfrak H_{\chi-1,x}.
\end{equation}
They are the upper and lower diagrams
\[
 E_1\longrightarrow U\longleftarrow E_2,
 \qquad E_1\longleftarrow J\longrightarrow E_2
\]
in the stable arrow category, with identity maps on the source
$R_D$. Let $\mathfrak D$ be the marked endpoint graph, on which
the marks and complete endpoints agree.

For the upper word form $J=E_1\times_U^{\mathbf R}E_2$.
The square is bicartesian and its source is $R_D$. It has canonical
cofiber identifications
\[
 \cofib(J\to E_1)\simeq\cofib(E_2\to U)=Q_y,\qquad
 \cofib(J\to E_2)\simeq\cofib(E_1\to U)=Q_x.
\]
The stable pushout recovers $U$. Finite limits and colimits supply
the inverse functors and their unit and counit on every connective
base, including mapping spaces and higher homotopies. These
identifications commute with the maps to
$\mathfrak P_D\times\mathfrak P_D$ after transposing the labels.
They consequently commute with the base change from $P_D\times P_D$
in \eqref{cmp:hecke-derived-definition}.

On a geometric fiber, failure of surjectivity of
$U\to Q_x\oplus Q_y$ forces coincident quotient directions, hence
coincident marks and complete endpoints, including fields, sections,
and frames. Conversely, a torsion submodule of the lower pushout on a
geometric fiber injects into both exterior quotients and has the same
consequence. Off $\mathfrak D$, the upper kernel and lower pushout
are therefore curve bundles on every geometric fiber. The curve-bundle
condition is open relative Tor-amplitude and is tested on geometric
fibers. Thus the two functors restrict to inverse equivalences of the
required derived open stacks off $\mathfrak D$.

Their mutual collision obstruction is retained. Its local
complex is
\begin{equation}\label{cmp:collision-koszul}
 \Hom(\ell_x,\ell_y)\otimes
 \left[\OO\xrightarrow{(u,v)^t}\OO^2
            \xrightarrow{(-v,u)}\OO\right],
 \quad u=y-x,\quad v=\lambda_y-\lambda_x.
\end{equation}
The standard Koszul contractions apply on $u\ne0$ or $v\ne0$;
the complex is retained at $u=v=0$.

\subsection{A proper carrier and its supported class}

Choose the degree of the full frame on $D$ large enough that
\begin{equation}\label{cmp:full-frame}
 H^0(C,\mathcal Hom(E,F)(-D))=0
\end{equation}
for every ordered pair in the finite bounded families. This
depends only on the degree, so holds uniformly for the moving,
possibly nonreduced divisor. The full framed endpoints are
separated algebraic spaces. To see the separatedness assertion,
extend a generic framed isomorphism over a DVR after multiplying
by a minimal power $\tau^m$ of the uniformizer. If $m>0$, its
special fiber vanishes on $D$ and contradicts
\eqref{cmp:full-frame}; hence $m=0$. Its determinant is a
section of a degree-zero line, nonzero on $D$, and therefore
nowhere zero on the special fiber. It is an isomorphism, and
uniqueness follows from torsion-freeness over the DVR.
Fields and sections extend compatibly for the same reason.
Universally, for underlying bundles of the same rank and Euler
characteristic, the prescribed frame extends precisely when its
boundary class in $R^1\pi_*\mathcal Hom(E,F)(-D)$ vanishes.
The vanishing of $R^0$ makes the extension unique, and the fiberwise
determinant argument makes it an isomorphism over any base.
The full framed ambient is an open in the vector bundle
\eqref{cmp:ambient} over this separated framed-bundle space.
Its diagonal is therefore closed, including the compatibility equations
for fields, sections, and dual coordinates; its stabilizers are trivial.

In the framed product of the initial level-two and final
level-zero endpoints over $T$, take the scheme-theoretic closed
union $\widetilde Z$ of the two word images and the marked
graph $\widetilde{\mathfrak D}$. A word is proper over its
final endpoint; its map to the product is proper because the
initial endpoint is separated. Each image, their union, and
the graph are therefore proper over the final endpoint.
Quotient by the common diagonal frame group
$G=\operatorname{Res}_{D/T}\GL_r$:
\[
 Z=[\widetilde Z/G],\qquad
 \mathfrak D=[\widetilde{\mathfrak D}/G].
\]
The right map $b:Z\to X_{\chi,0,T}$ is representable proper,
as is checked after the final frame atlas. The parameter $T$ is
retained in both endpoints and in this proper pushforward. The
intrinsic maps and homotopies will descend along $T\to C\times C$
before the proper curve trace is applied. The graph
$\mathfrak D$ is smooth of dimension
$q=d_\chi+\dim T-1$. Smooth descent applies to $G$, including its unipotent part.
The equalities of functions and residue coordinates descend to
the scheme-theoretic images and their union. If $a$ is the
left map, then on the carrier itself
\begin{equation}\label{cmp:carrier-identities}
 a^*F_{\mathrm{initial}}=b^*F_{\mathrm{final}},
 \qquad a^{-1}S_{\mathrm{initial}}
                    =b^{-1}S_{\mathrm{final}}
\end{equation}
as functions and closed schemes.

\paragraph{Applying the finite binary comparison to the actual words.}
Fix the common divisor family $D/T$ constructed above, and put
\[
 f_D=mr^2,\qquad t=\dim T,\qquad d=d_\chi,\qquad q=d+t-1.
\]
A tilde denotes a full frame along $D$.  The two instances of
Lemma~\ref{app:finite-binary} have initial and final endpoints
$\widetilde X_{\chi,2,T}$ and $\widetilde X_{\chi,0,T}$.
For the upper word, their correspondence spaces are
$\widetilde{\mathfrak H}_{\chi,x}$ and
$\widetilde{\mathfrak H}_{\chi,y}$, with middle endpoint
$\widetilde X_{\chi+1,1,T}$.
For the lower word they are
$\widetilde{\mathfrak H}_{\chi-1,y}$ and
$\widetilde{\mathfrak H}_{\chi-1,x}$, with middle endpoint
$\widetilde X_{\chi-1,1,T}$.
On each edge the correspondence is the full inverse image of its
right target window.  The cutoffs are $c-2,c-1,c$ in that order.

Here all five framed objects are smooth pure-dimensional
finite-type algebraic spaces.  Indeed, over the curve-Hecke
$\mathbb P^{r-1}$-bundle, field preservation imposes $r-1$
independent linear conditions, while the section belongs to
$H^0(E_-(D))$.  Uniform evaluation vanishing makes these spaces
vector bundles.  The cofiber obstruction calculation in
\eqref{cmp:hecke-cotangent} identifies the actual derived
definition with this smooth space; it is not merely a calculation
of its classical truncation.  The residue-dual variables and full
frames are common smooth factors.  All these spaces are smooth
over $T$.

Both orientations of the Hecke arm are proper.  Over a fixed upper
endpoint, the flags are the invariant hyperplanes containing the
section value; over a fixed lower endpoint, they are invariant
lines.  Each is a closed subscheme of a projective bundle.
The slope buffer, equality of residue coordinates, and equality
of the two zero-section inverse images show that the prescribed
windows introduce only the stated proper-target base changes.
Condition~\eqref{cmp:full-frame} gives the separatedness of the
framed endpoints proved above, including the middle endpoint
required by Lemma~\ref{app:finite-binary}.

The absolute dimensions, including the retained parameter and
frame, are
\[
\begin{array}{c|cc}
 & \widetilde W_+ & \widetilde W_-\\ \hline
 \dim U & d+t+f_D & d-1+t+f_D\\
 \dim V & d+t+f_D & d-1+t+f_D\\
 \dim M & d+1+t+f_D & d-1+t+f_D\\
 \dim(V\times_{\C}U) & 2d+2t+2f_D & 2d-2+2t+2f_D\\
 \operatorname{vdim}(U\times_M^{\mathbf R}V)
     & q+f_D & q+f_D .
\end{array}
\]
Thus the framed classes and binary paths lie in degree $q+f_D$.
The index $q$ is the unframed index, obtained only after descent.
If one instead uses the product over $T$, both its dimension and
the corresponding diagonal codimension decrease by $t$.

For this descent, $G=\operatorname{Res}_{D/T}\GL_r$ is the open
invertibility locus in the rank-$mr^2$ vector bundle
$\operatorname{Res}_{D/T}\operatorname{Mat}_r$.  It is smooth even
when $D$ is nonreduced.  At degree $k$ of its full nerve,
\[
 \operatorname{vdim}\widetilde W_k=q+(k+1)f_D,\qquad
 \rho_k^*(\omega_W\LL^q)
   \simeq\omega_{\widetilde W_k}\LL^{q+(k+1)f_D}.
\]
The face maps are common smooth parameter changes, composed with
frame-action isomorphisms.  The full-nerve clause of
Lemma~\ref{app:finite-binary} therefore applies, including its
degeneracy coherences.  No full faithfulness of a single frame
atlas is asserted.

The bicartesian functors above preserve the outer endpoints,
the section source $R_D$, and the two maps to
$\mathfrak P_D$, with their labels transposed.  Hence they commute
with the actual base change from $P_D\times P_D$.
Away from the marked endpoint graph, their new middle curve
pushdown is a bundle.  The buffer conditions put it in the
required level-one window.  They therefore give an equivalence
of the two actual derived words over $Z\setminus\mathfrak D$.
This includes the locus of coincident spectral points with
distinct quotient directions; the collision complex is retained
there.

Apply the finite binary lemma to each framed word, then descend.
Concatenate its path from the first literal convolution to its
intrinsic absolute class, the identification supplied by the
derived equivalence, and the inverse path for the second word.
After proper pushforward this is a specified path between the
restricted convolutions in $\operatorname{BM}_q(Z\setminus
\mathfrak D)$.  Localization consequently gives a point of
$\operatorname{BM}_q(\mathfrak D)$ lifting their difference
together with that nullhomotopy.

The graph is smooth of dimension $q$, so its underlying mapping
space is
\[
 \operatorname{Map}(\Q,R\Gamma(\mathfrak D,\Q)).
\]
It is discrete, with one rational scalar per connected component.
This assertion is used only for the graph in its dimension.
Neither the mapping spaces of the derived words nor general
Borel--Moore mapping spaces are asserted to be discrete.

On the dense source open where $\Theta(y)$ is regular semisimple
and every eigencomponent of $s(y)$ is nonzero, the lower word is
empty.  The upper word has one branch for each eigenline.  On its
$j$th branch the equation is
\begin{equation}\label{cmp:eigenline-equation}
 (y-x)s_j(y)=0,
\end{equation}
with second factor a unit.  Thus, with both marks still moving, the framed branch is
smooth of dimension $q+f_D$, equal to its virtual dimension.
The positive smooth normalization of the finite binary lemma
gives multiplicity $+1$.  The eigenline cover is finite
\'etale of degree $r$.  Evaluation surjectivity makes this open
meet every component of the graph.  On that open the carrier is
the graph itself, so the calculation determines the supported
lift, including its scalar, without any ambiguity from the
complement.  We obtain
\begin{equation}\label{cmp:bm-relation}
 [W_+]-[W_-]=r[\mathfrak D]
       \quad\text{in }\pi_0\operatorname{BM}_q(Z),
\end{equation}
with the specified path between the literal convolutions.
The path from the computed supported lift to $r[\mathfrak D]$
is unique because the graph mapping space is discrete.

The next subsection carries this specified path, including the
supported map and square homotopy, to the comparison arrow and
its cofiber.

\subsection{Lifting the class to the entire arrow}

Let $X\xleftarrow a Z\xrightarrow bY$ be such a carrier with
$b$ proper and $X,Y$ smooth. If $d=\dim X$, dualizing purity
and proper adjunction give
\begin{align}\label{cmp:bm-map}
 \operatorname{BM}_q(Z)
 &\simeq\operatorname{Map}(a^*\omega_X,
                     b^!\omega_Y\LL^{q-d})\nonumber\\
 &\simeq\operatorname{Map}(b_*a^*\omega_X,
                                  \omega_Y\LL^{q-d}).
\end{align}
Pushing a class properly inserts the pullback unit followed
by the proper counit. Thus \eqref{cmp:bm-map} represents the
original convolution maps and their binary paths.

Let $i_X:S_X\into X$ and $i_Y:S_Y\into Y$ be the residue-zero
inclusions, and put $\Gamma_X=i_{X,*}i_X^!$ and
$\Gamma_Y=i_{Y,*}i_Y^!$. Write $K_X,K_Y$ for the ambient dualizing
normalizations, absorbing the indicated Tate factors. Put
$A_0=b_*a^*\Gamma_XK_X$ and $A_1=b_*a^*K_X$.
By \eqref{cmp:carrier-identities}, $A_0$ is supported on $S_Y$.
The mapping spectrum of squares to
$\Gamma_YK_Y\to K_Y$ is
\begin{equation}\label{cmp:arrow-coreflector}
 \operatorname{Map}(A_0,\Gamma_YK_Y)
 \mathop{\times}\limits^h_{\operatorname{Map}(A_0,K_Y)}
 \operatorname{Map}(A_1,K_Y).
\end{equation}
The first map to the base is an equivalence, since $\Gamma_Y$
is the coreflector to supported objects. Consequently
\eqref{cmp:arrow-coreflector} projects equivalently to
$\operatorname{Map}(A_1,K_Y)$. Its inverse produces the
supported map and its square homotopy with contractible choice.
It is additive and preserves the binary composition paths.

Write $\phi_X,\phi_Y,\phi_Z$ for vanishing cycles of the common
function on the three spaces, and $a_0,b_0$ for the restrictions
of $a,b$ to its zero fibers.
Apply vanishing cycles to the entire square. Its source is
$\phi_X\Gamma_XK_X$. The critical
correspondence uses
\[
 b_{0,*}a_0^*\phi_XK_X\longrightarrow
 b_{0,*}\phi_Za^*K_X\xrightarrow{\sim}
 \phi_Yb_*a^*K_X\longrightarrow\phi_YK_Y.
\]
The first exchange is used only in its forward direction; only
the proper exchange along $b$ is inverted.

In the residue presentation, let $V$ be the smooth ambient,
$S=V|_{t_0\cP}$, $i:S\into V$, and $p:S\to t_0\cP$ the
dual-residue vector bundle. Use $\mathscr D_\chi=\omega_V\LL^\chi$.
The supported arrow is
\begin{equation}\label{cmp:ambient-counit}
 \phi_F(i_*i^!\mathscr D_\chi)\longrightarrow\phi_F\mathscr D_\chi.
\end{equation}
Both vertices are supported on $S$, because derivatives in the
dual residue variables are the residue equations. The source
identification uses
\[
 i^!\omega_V=\omega_S=p^*\omega_{t_0\cP}\LL^{-e},
 \qquad\phi_{p^*g}p^*\simeq p^*\phi_g,
 \qquad\id\simeq Rp_*p^*.
\]
If $d_0=B_r+2e$, its pushdown is
\begin{equation}\label{cmp:counit-source-normalization}
 Rp_*\phi_{p^*g}i^!\mathscr D_\chi
 =\phi_g\omega_{t_0\cP}\LL^{\chi-e}
 =\phi_g\Omega_{\cP}\LL^{\chi/2}\LL^{-d_0/2}.
\end{equation}
Its target is
$R\pi_{g,*}\Phi_{\Crit(\cP,g)}
 \LL^{\chi/2}\LL^{-d_0/2}$.
Thus \eqref{cmp:ambient-counit} is the local $\delta$ in
\eqref{cmp:delta}, with the same common factor at both
vertices. Closed base change identifies its supported
correspondence with the ordinary $\omega_{t_0\cP}$
correspondence, followed by the specified constant normalization.
The symbol $\Omega_{\cP}$ itself can contain a half Tate factor
when $\chi$ is odd. Equivalently, apply ordinary-input $V_F$ to
the displayed counit with $\mathscr D_\chi=\omega_V\LL^\chi$,
then push down and multiply by the integral factor
$\LL^{B_r/2+e}$. This gives exactly the normalized source
$V_g\omega_{t_0\cP}\LL^{\chi+B_r/2}$ and normalized target
of $\Sigma$, as in Appendix~\ref{app:application}.

Finally the nonproper exchange $e_h$ is the right mate of the
forward pullback exchange. If $h:X\to B$ and $h_0:X_0\to B_0$
are the maps before and after the zero fiber, then on $K$ the mate is
\[
 \phi_Bh_*K\longrightarrow h_{0,*}h_0^*\phi_Bh_*K
 \xrightarrow{\operatorname{Ex}_h}
 h_{0,*}\phi_Xh^*h_*K\longrightarrow h_{0,*}\phi_XK.
\]
The outer maps are the pullback unit and counit. Composition of
forward exchanges and the adjunction triangle identities determine
its composition homotopies. For the ordinary action of a
correspondence $u$, use those same homotopies in
\[
 T(u):h_{X,*}K_X\xrightarrow{\eta_a}
 (h_Xa)_*a^*K_X=h_{Y,*}b_*a^*K_X
                   \xrightarrow{u}h_{Y,*}K_Y,
\]
its mate identities give
\[
 e_{h_Xa}=(h_{X,*}e_a)(e_{h_X}a_*),\qquad
 e_a\phi_X(\eta_a)=a_*\operatorname{Ex}_a(\eta_a\phi_X).
\]
They identify the square for $e_h$ with the square already
obtained for the local $\delta$. The complete diagram has rows
\[
 \phi_{g_{\cA}}Rh_*\Omega\longrightarrow
 Rh_*\phi_g\Omega\longrightarrow R(h\pi_g)_*\Phi,
\]
and includes the two square homotopies. Composing the horizontal
arrows is an exact functor on enhanced diagram categories.
It takes \eqref{cmp:bm-relation} to a relation on precisely
$\Delta$, and then on its cofiber.

\subsection{Independence of the auxiliary presentation}

Appendix~\ref{app:stabilization} constructs the comparison of supported
arrows and Hecke cells that transports our finite relation path.
We give its geometric data and application below.

For $D'=D+A$, work on a common full $D'$-frame, with $A$ avoiding
the active mark of the operator. The principal-parts sequences
for $\mathcal F_E=\mathcal End(E)L\oplus E$ have the common quotient
\[
 W=\pi_*(\mathcal F_E(D')|_A),\qquad
 k=\rk W=\deg(A)r(r+1),
\]
and their quotient residue differential is $\id_W$. This holds
also for intersecting or nonreduced divisors, and for the
field-preserving flag sheaves. In the notation of that appendix,
there is an intrinsic regular inclusion $i:C=(c=0)\hookrightarrow X'$
of codimension $k$ and an affine-bundle torsor $p:C\to X$ of
rank $k$. They satisfy $F'|_C=p^*f$ and $S'=i(p^{-1}S)$.
Both squares for each actual Hecke arm are Cartesian; the
closed squares are transverse, and both prescribed right arms
are proper. Uniform vanishing is imposed on the finite endpoint
and flag families together.

Put $K'=\omega_{X'}\LL^\chi$ and $K=\omega_X\LL^\chi$.
The construction starts with the existing nested support tower
\[
 \Gamma_{S'}K'\longrightarrow\Gamma_CK'\longrightarrow K'
\]
and its counit-composition simplex. Apply $E_{F'}$ and
$\Red_X=\LL^k p_{0,*}i_0^*$. Closed proper exchange,
smooth exchange and the affine-bundle unit identify the first
two vertices with $E_f\Gamma_SK\to E_fK$. The last arrow
therefore defines an actual map
\[
 \nu_X:E_fK\longrightarrow\Red_X E_{F'}K'
\]
before any test of its invertibility. Locally the potential is
$f+\langle c,\zeta\rangle$. The dual of
\cite[Proposition 2.13(7)]{DM}, with positive-weight axis
$\zeta$, tests precisely this support counit; the critical
support identifies its $i_0^!$ and $i_0^*$ versions.
Lemma~\ref{app:stab:nu-equivalence} proves that $\nu_X$ is an
equivalence. Its inverse and the same tower simplex give an
equivalence of the whole supported comparison arrows.

Theorem~\ref{app:stab:naturality} supplies the comparison cell
for the actual creation and removal correspondences. Its
ordinary part is the transverse zero-section deformation
$c=tv$, with its localization, coordinate and Thom cells.
After applying $E$, arbitrary left arms use forward exchange;
only the proper right mate is inverted. Nonproper $p_*$ base
change is inverted only on the stable class generated by
$p^*$-coefficients and coefficients with $p$-proper support.
The two classes cover the three tower vertices and are preserved
by both Hecke orientations and their finite words. Pasting with
the actual unit--exchange--counit formula for $e_h$ compares
the complete $\Delta$ arrows and their cofibers.

The raw normal support-counit scalar is $(-1)^k$ in the
prescribed Thom orientation. Since $k=\deg(A)r(r+1)$ is even,
the scalar is $+1$; the factor $\LL^k$ also cancels the change
of the common source normalization. This calibrates the
already constructed arrow comparison. The comparison cells
come from the nested tower and its functorial transformations.

Successive enlargements use counit composition, the same
restricted base changes, and affine-bundle units. Changes of
potential extensions are realized on common finite principal-part
jets by dual-residue translations; residue syzygies provide the
function-preserving interpolation between expressions.
Full frames descend on the entire action nerve with its
smooth-purity factors. On fixed intrinsic endpoint objects,
the affine parameter torsors have fully faithful pullback on
mapping spectra, so the transported relation path descends.
For a previous one-point divisor and the two-point family,
compare each individual operator using their sum, which need
only avoid that operator's active mark. Descend those step
comparisons first and then compose on $C\times C$.

For bounded-open or cutoff refinements, restrict the proper
target and take its full inverse image. If a further source
excision is needed, delete the proper image of its bad closed
inverse image; that image misses the target residue support.
Supported open excision preserves the entire tower and its
Hecke cells. The resulting operators and restriction squares
are the fixed intrinsic ones. We retain the path transported
from the common presentation; no comparison of paths obtained
by independently rerunning the binary construction is needed.

\begin{proposition}\label{cmp:weyl-relation}
There are degree-zero creation and removal morphisms on the
arrows $\Sigma_\chi(c)$,
\[
 E_\chi^c:\Sigma_\chi(c-1)\longrightarrow\Sigma_{\chi+1}(c),
 \qquad
 F_\chi^c:\Sigma_{\chi+1}(c-1)\longrightarrow\Sigma_\chi(c),
\]
natural for the cutoff restrictions, with relation
\begin{equation}\label{cmp:weyl-buffer}
 F_\chi^c E_\chi^{c-1}
   -E_{\chi-1}^c F_{\chi-1}^{c-1}
      =r\rho_\chi(c-2,c).
\end{equation}
The same holds on $K_\chi(c)$ and on the normalized full
ordinary source
\begin{equation}\label{cmp:ordinary-source}
 \mathcal A_\chi(c)=Rh_*
       \omega_{t_0\cP_{r,\chi}^{\mathrm{all}}(c)}
       \LL^{\chi+B_r/2},
\end{equation}
where the zero section is allowed.
\end{proposition}

\begin{proof}
At a fixed mark creation has target
$\Sigma_{\chi+1}\LL^{-1}$; removal already has degree zero.
Indeed the ambient dimensions in \eqref{cmp:ambient} and
\eqref{cmp:bm-map}, together with the common factor
$\LL^{-d_0/2}$ in
\eqref{cmp:counit-source-normalization}, give these twists.
The class relation on $C_x\times C_y$ is therefore
\[
 f_\chi^c(y)e_\chi^{c-1}(x)
 -e_{\chi-1}^c(x)f_{\chi-1}^{c-1}(y)
 =r\rho_\chi(c-2,c)\boxtimes\operatorname{cl}(\Delta_C).
\]
Fix $y$ and integrate the moving mark $x$ by the proper trace
of the whole curve
$R\Gamma(C,\Q)\to\LL$. It cancels $\LL^{-1}$ and sends
$\operatorname{cl}(y)$ to $1$. This gives
\eqref{cmp:weyl-buffer}. The graph term is the inclusion of
the level-zero endpoint into level two, so its action is the
restriction $\rho$. Naturality follows by proper target base change and
the preceding supported excision. The enhanced cofiber functor
gives the same relation on $K_\chi$.

For the ordinary source use the same smooth meromorphic
ambient with $s=0$ allowed. The regular-semisimple open used in
\eqref{cmp:eigenline-equation} is still dense in every
component. Apply the coreflector but not vanishing cycles.
Its pushed coefficient is
$\omega_{t_0\cP}\LL^{\chi-e}$, differing from
\eqref{cmp:ordinary-source} by the single common factor
$\LL^{-B_r/2-e}$. This cancels on every edge. The same trace
gives the ordinary-source relation, without requiring the
holomorphic pair stack itself to be smooth.
\end{proof}

\subsection{Finite-band vanishing}

\begin{lemma}\label{cmp:weyl-nilpotence}
Let $V=\bigoplus_{a\leq\chi\leq b}V_\chi$ in a
$\Q$-linear abelian category. If degree-zero morphisms $E,F$
raise and lower $\chi$ and satisfy $[F,E]=r\id$ for an integer
$r>0$, then $V=0$.
\end{lemma}

\begin{proof}
$E$ is nilpotent, and
$[F,E^m]=\sum_{j=0}^{m-1}E^j[F,E]E^{m-1-j}
=mrE^{m-1}$. Starting with $E^m=0$ and decreasing $m$ gives
$\id=0$.
\end{proof}

\begin{theorem}\label{cmp:comparison}
For every $r,\chi$ and $c\leq c_r$, the cofiber of the
original comparison arrow \eqref{cmp:delta} belongs to
$D_{\cI_r}$.
\end{theorem}

\begin{proof}
Fix a perverse degree $j$, and let
$q_r:\MMHM(\cA_r^L)\to\MMHM(\cA_r^L)/\cI_r$
denote the Serre-quotient functor on the perverse heart. Proposition~\ref{cmp:restrictions} makes every
cutoff restriction an isomorphism. Use its unique
inverse to transport the operators in
Proposition~\ref{cmp:weyl-relation} to
\[
 V_\chi=q_r\pH^jK_\chi(c_r).
\]
Restriction naturality makes their relation $[F,E]=r\id$.
Lemma~\ref{cmp:endpoints} leaves a finite characteristic band,
independent of $j$. Lemma~\ref{cmp:weyl-nilpotence} gives
$V_\chi=0$ for all $\chi$. All cutoffs follow by their actual
restrictions. Only the finite band and its adjacent values
were needed for the three directed bundle levels; iteration
of $E$ now occurs inside the quotient category.
This proves $K_\chi(c)=\operatorname{cofib}\Sigma_\chi(c)\in
D_{\cI_r}$. Since $\Sigma_\chi(c)=\Delta_\chi(c)\La^\chi$,
exactness of the constant twist gives
\[
 \operatorname{cofib}\Delta_\chi(c)
   =K_\chi(c)\otimes\La^{-\chi}\in D_{\cI_r},
\]
using the half-Tate stability specified in the definition of
$\cI_r$. This includes odd and negative Euler characteristics.
\end{proof}

\begin{theorem}\label{cmp:source-support}
Every perverse constituent of the normalized split stable-pair
direct image belongs to $\cS_r$.
\end{theorem}

\begin{proof}
We work in the perverse category $\MMHM$ and prove by
induction on $r$, simultaneously for all $\chi$, the support assertion
for every full window,
$c\leq c_r$, and for the actual complete chamber and wall
coefficients with $t>-1/r$. Dimensional reduction, with the zero
section retained, identifies the full window with
$I\mathcal A_\chi(c)$; it is compatible with cutoff restriction
by Proposition~\ref{app:application:prop:dr}. The chamber and wall
coefficients, including $\mathcal B^t_{r,\chi}$, retain their
physical definitions. They are not asserted to be ordinary or
to come from surface-base opens. The rank-zero framed factor
is the vacuum. The positive unframed factors have
allowed supports by Proposition~\ref{source:unframed-support}.
In the full-source Harder--Narasimhan restrictions, every smaller
framed-rank factor has allowed supports by this induction. For
$e<r$, the interval $t>-1/r$ is contained in $t>-1/e$; nested
cutoff restriction compares a lower-rank factor at cutoff $c$
with its own core. Finite spectral
addition sends the concatenated partition supports to the
corresponding $\Sigma_\nu$. The only one-factor rank-$r$
unframed term is exactly the independent positive input.
Thus source restrictions are isomorphisms in the quotient by
$\cS_r$. The lower empty endpoint and the source reflection
of Lemma~\ref{cmp:endpoints} leave the band
$[a_r,-a_r]$. Apply the ordinary-source relation of
Proposition~\ref{cmp:weyl-relation}, transported by the actual
exact functor $I$ and the full-window equivalence, and
Lemma~\ref{cmp:weyl-nilpotence} in each perverse degree of
$\MMHM/\cS_r$. Reflection acts on the physical
$\mathcal B^t_{r,\chi}$ of Lemma~\ref{cmp:split-reflection}.
This proves support for the full core source, and nested
restriction gives it for every $c\leq c_r$.

For $t>-1/r$, the slope-denominator argument of
Lemma~\ref{cmp:split-reflection} and the cyclic bound place the
complete chamber and wall stacks inside the core. Their restrictions
from the full window are successive closed-stratum costalk triangles
from the proper-receiver wall argument in the proof of
Proposition~\ref{cmp:restrictions}. Each closed term has either
a smaller positive framed rank, or the framed vacuum and a rank-$r$
unframed factor. The former is covered by the induction hypothesis;
the latter by Proposition~\ref{source:unframed-support}. Finite
addition and the Serre property place every closed term in
$D_{\cS_r}$. The triangles therefore give support for these chamber
and wall coefficients, completing the induction.
Dimensional reduction identifies the ordinary source
\eqref{cmp:ordinary-source} with the split physical coefficient.
Taking a sufficiently large positive chamber gives the stable-pair
assertion.
\end{proof}

\begin{corollary}\label{cmp:pt-difference}
Let $R_{0,r,\chi}$ and $R_{1,r,\chi}$ be the normalized
stable-pair direct images from $X_0$ and $X_1$. Then
\begin{equation}\label{cmp:bounded-pt-difference}
 [R_{1,r,\chi}]-[\phi_{g_{\cA}}R_{0,r,\chi}]
                         \in K_0(\cI_r).
\end{equation}
\end{corollary}

\begin{proof}
Choose $c\leq c_r$ and use the actual zigzag
\[
 E R_{0,r,\chi}\ \longleftarrow\
 E W_{0,r,\chi}^{\times}(c)
 \xrightarrow{\ \Sigma_\chi(c)\theta_\chi(c)\ }
 W_{1,r,\chi}^{\times}(c)\ \longrightarrow\ R_{1,r,\chi}.
\]
The first arrow is $E$ of physical restriction. Its closed
terms lie in $D_{\cI_r}$ by
Proposition~\ref{app:application:prop:generators}. The middle
arrow is the original normalized comparison after the source
identification \eqref{cmp:window-dr}, and the last arrow is
physical target restriction. Their cofibers lie in
$D_{\cI_r}$ by Theorem~\ref{cmp:comparison} and
Proposition~\ref{cmp:restrictions}. Thus the arrows are
isomorphisms in every perverse quotient. The stable-pair
endpoints are bounded proper direct images by
Proposition~\ref{fock:properness}, and $E$ is perverse exact.
The Serre localization sequence gives
\eqref{cmp:bounded-pt-difference}. This is the bounded endpoint
argument of Theorem~\ref{app:application:thm:zigzag}; no class
of an unbounded window is taken.
\end{proof}

\section{The positive source identity}
\label{sec:source}

We first compute the split stable-pair coefficient on $X_0$.
Let $h_{0,r,\chi}:P_{r,\chi}(X_0)\to\cA_r^L$ be the positive
spectral map, and set
\begin{equation}\label{source:R-L}
 R^L_{r,\chi}=R(h_{0,r,\chi})_*
                  (\Phi_{P_{r,\chi}(X_0)}\otimes\La^\chi).
\end{equation}
Dimensional reduction and the ordinary-source argument of
Theorem~\ref{cmp:source-support} put every perverse cohomology object of
\eqref{source:R-L} in $\cS_r$.

Choose any Euler characteristic $\chi_*$ coprime to $r$. Write
$M_L(r,\chi_*)$ for the smooth stable positive Higgs moduli space,
and let $h_L:M_L(r,\chi_*)\to\cA_r^L$ be its Hitchin map. Put
\begin{equation}\label{source:positive-perverse}
 P_i^L=\pH^iR(h_L)_*\Q_{M_L(r,\chi_*)}[B_r+1].
\end{equation}
This Hodge module is independent of $\chi_*$ by
\cite[Theorem 0.4]{MSChi}.
Define
\begin{equation}\label{source:b-gamma}
 b_r=\frac{\ell r(r+1)}2-rh,\qquad
 \gamma_r=1+rh+\frac{\ell r(r-1)}2.
\end{equation}
Thus $\dim\cA_r^L=b_r$, $\gamma_r$ is the arithmetic genus of a
rank-$r$ spectral curve, and $b_r+\gamma_r=B_r+1$.
Let $x$ be the formal variable recording Euler characteristic.

\begin{theorem}\label{source:positive-formula}
For every $j$, the perverse cohomology
$\pH^j R^L_{r,\chi}$ is an ordinary pure Hodge module of weight $j$.
Write $[R^L_{r,\chi}]$ for the alternating sum of these ordinary
perverse classes. In the coefficientwise completed Grothendieck
group of mixed Hodge modules on the positive Hitchin bases,
\begin{equation}\label{source:positive-series}
 \begin{split}
 1+\sum_{r\geq1,\chi}Q^rx^\chi[R^L_{r,\chi}]
 =\Exp_{\operatorname{add}}\!\left(
  \sum_{r\geq1}Q^r\sum_i\sum_{u,v\geq0}
  x^{i+1+u+v}
  [P_i^L[-i-1-2v]\otimes\TT^{v-B_r/2}]
 \right).
 \end{split}
\end{equation}
Only $u,v$ are constrained to be nonnegative; $i$ runs through the
finite perverse range in \eqref{source:positive-perverse}.
The exponential includes the derived symmetric-group actions.
\end{theorem}

\subsection{The unframed input and its hypotheses}

We begin with the unframed support statement used in
Section~\ref{sec:comparison}.

\begin{proposition}\label{source:unframed-support}
For any fixed Euler slope, every individual perverse direct-image
coefficient of the split semistable unframed moduli stack has strict
supports among the spectral-addition images $\Sigma_\nu$.
The rank-$r$ primitive is the positive coarse intersection complex,
whose proper Hitchin direct image is independent of the Euler
characteristic as an object of $D^b\MHM(\cA_r^L)$.
\end{proposition}

\begin{proof}
Fix an Euler slope $\mu$ and let
\[
 \mathfrak N_\mu=\{0\}\sqcup
   \coprod_{r>0,\,\chi/r=\mu}
             \mathfrak M_L^{\ss}(r,\chi).
\]
We apply the smooth linear-stack integrality theorem
\cite[Theorem 10.2.7]{BDIKP} to this stack and verify its hypotheses.

The objects are compactly supported pure sheaves on
$S=\Tot_C(L)$, or equivalently $L$-Higgs bundles on $C$.
Semistable objects of slope $\mu$ form an abelian category. For
example, if the image of a morphism between two such objects were
not saturated, saturation would strictly raise its slope, while the
quotient inequality for the source gives slope at least $\mu$.
This contradicts semistability of the target. Kernels, images,
cokernels, and extensions therefore remain in the same category.
Direct sum and the scalar action are its coherent operations.

For two objects $E,F$ in this category, the deformation complex is
\[
 R\Gamma\bigl(C,[\mathcal Hom(E,F)
       \longrightarrow\mathcal Hom(E,F)\otimes L]\bigr).
\]
Riemann--Roch and surface duality give
\begin{equation}\label{source:euler-ext}
 \chi_S(E,F)=-\ell\rk(E)\rk(F),\qquad
 \Ext_S^2(E,F)=\Hom_S(F,E\otimes A)^\vee=0.
\end{equation}
The second equality uses $\deg A<0$ and semistability at the same
slope. Hence $\mathfrak N_\mu$ is smooth and its numerical Euler
pairing is symmetric.

We also check the stronger pointwise orthogonality condition.
At a closed polystable point write
$E=\bigoplus_j S_j\otimes V_j$, where the $S_j$ are pairwise
nonisomorphic stable objects of ranks $r_j$. Then
\[
 \dim\Ext_S^1(S_i,S_j)=\delta_{ij}+\ell r_ir_j.
\]
The stabilizer is $\prod_j\GL(V_j)$. The opposite summands
$\Hom(V_i,V_j)\otimes\Ext^1(S_i,S_j)$ and
$\Hom(V_j,V_i)\otimes\Ext^1(S_j,S_i)$ have equal multiplicity
and admit an invariant symmetric cross-pairing, using the trace
pairing on the two Hom spaces. For $i=j$, use trace on
$\operatorname{End}(V_i)$ and any nondegenerate symmetric form on
the multiplicity space. The gauge summands are orthogonal by the
same trace pairing. Thus the stabilizer representation is
pointwise almost orthogonal in the sense of \cite{BDIKP}.

The semistable spectral Quot construction supplies a good moduli
space $p:\mathfrak N_\mu\to M_\mu$, with affine diagonal.
At fixed $(r,\chi)$ the stack is of finite type: consecutive
ordinary Harder--Narasimhan slopes of a semistable $L$-Higgs bundle
differ by at most $\ell$, which bounds the underlying bundles.
Direct sum is quasi-compact. Indeed a decomposition over a fixed
family is a tuple of complementary idempotents in its relative
endomorphism space; the idempotent equations are closed, and at a
fixed target rank there are only finitely many numerical
decompositions. For each fixed finite character-support face, the
graded-object stack is a finite product of these eigensheaf stacks.
Its total-object morphism is therefore quasi-compact. This is the
facewise finiteness condition of \cite[\S 2.3.7]{BDIKP}.
The perfect cotangent complex has finitely many weights on each
such face. The theorem is locally finite in the numerical
components. We keep the union over all ranks when applying it, so
that the stack remains closed under direct sum.

The torus Chern parameters can be chosen on the stack itself.
For $p_0\in C$, the line $\det(E|_{p_0})$ has scalar weight $r$;
its rational Chern class divided by $r$ restricts to the generator
of $H^2(B\Gm,\Q)$. On a special graded face, the nonzero
eigensheaf characters form a basis of the rational character
space. The corresponding determinant lines, with their rational
rank normalizations, therefore give a basis of torus parameters.
Finite automorphisms of the face permute these lines. For a
general nondegenerate face they only form a spanning set;
see \cite[\S2.4.4 and Corollary 9.1.4]{BDIKP}.

By \cite[Proposition 2.9]{MSChi}, the rank-$r$ stack is smooth
irreducible of dimension $B_r$ and its coarse space is irreducible
of dimension $B_r+1$, for every $\chi$. On the dense smooth
spectral locus, the stack is the relative Picard stack and has
exactly the scalar stabilizer. Scalar rigidification is generically
an isomorphism onto the coarse moduli space. The BPS identification
in \cite[Corollary 7.2.4 and Theorem 10.2.7]{BDIKP} consequently
identifies the primitive with the coarse intersection complex,
also when $(r,\chi)$ is not coprime.

Let $\eta=(r,\chi)$ run through the nonzero numerical components
with $\chi/r=\mu$, let $M_\eta$ be their coarse moduli spaces,
and let $\Sym_{\oplus}$ denote the symmetric-power operation
formed using direct sum. Put
$\IC^{\vir}_Y=\IC_Y\otimes\Th^{-\dim Y}$.
The following isomorphism is taken in the category of monodromic
mixed Hodge complexes with constructible cohomology that are
locally bounded below, as in \cite[\S\S5.1--5.2 and
Theorem 10.2.7]{BDIKP}. Its coefficients are considered in one
fixed perverse degree at a time. The theorem gives the
cohomological induction isomorphism
\begin{equation}\label{source:cohi}
 \Sym_{\oplus}\!\left(
   \bigoplus_{\eta\neq0}\IC^{\vir}_{M_\eta}
         \otimes H^*(B\Gm)_{\vir}\right)
       \xrightarrow{\sim} Rp_*\IC^{\vir}_{\mathfrak N_\mu},
 \quad
 H^*(B\Gm)_{\vir}
       =\La\otimes\bigoplus_{v\geq0}\TT^v[-2v].
\end{equation}
It is formed from the lowest-perverse primitive inclusion, the
specified Chern parameters, and the smooth Hall induction maps.
It supplies object-level support. The
primitive normalized by scalar rigidification differs from the
unnormalized first perverse coefficient by its half-Tate factor.

In the split physical threefold the unframed critical stack is
$T^*[-1]\mathfrak N_\mu$. Negativity in
\eqref{source:euler-ext} makes the ordinary transverse field zero;
the derived statement follows from the physical model in
Section~\ref{sec:physical}. Its half/dual-half triangle identifies
the fixed orientation with the cotangent orientation. Numerical
symmetry and \cite[Lemma 10.2.9]{BDIKP} make this orientation
commutative. Dimensional reduction gives
\[
 \pi_*\Phi_{T^*[-1]\mathfrak N_\mu}
   =\omega_{\mathfrak N_\mu}\otimes\LL^{B_r/2}
   =\IC^{\vir}_{\mathfrak N_\mu}.
\]
Since $\mathfrak N_\mu$ is smooth, this is the zero-function
critical chart. The critical and smooth induction maps agree by
\cite[\S\S 6.2.3 and 8.1.7]{BDIKP}.

The coarse Hitchin maps are proper. Spectral addition is finite,
as proved below, and coarse direct sum is finite as well: its
composite with the Hitchin map is proper, while a polystable
object has only finitely many allocations of its Jordan--H\"older
multiplicities among a fixed list of summands. Properness and
quasi-finiteness give finiteness. Finally
\cite[Theorem 0.4]{MSChi} identifies the positive coarse Hitchin
direct image of $\IC$ with the full-support intermediate
extensions of the exterior-power spectral variations,
independently of $\chi$, in $D^b\MHM$.
Applying the proper Hitchin pushforward to \eqref{source:cohi}
therefore gives supports among the $\Sigma_\nu$ arising from
numerical decompositions at the fixed Euler slope.
At each fixed perverse degree only finitely many degrees of the
torus factors contribute. The single rank-$r$ unframed
coefficient belongs to $\cS_r$.
\end{proof}

\subsection{Finite spectral addition and reduced spectral curves}

\begin{lemma}\label{source:finite-addition}
For every line bundle $D$ on $C$ and every rank partition
$\nu=(r_1,\ldots,r_s)$ of $r$, spectral addition
$\prod_j\cA_{r_j}^D\to\cA_r^D$ is finite.
For $D=L$ with the positivity fixed above, its image
$\Sigma_\nu$ is irreducible and has a dense locus of reduced
nodal curves with smooth irreducible components of the specified
ranks. The number of cross-component nodes and the codimension
of this image are both
\begin{equation}\label{source:cross-nodes}
 e_\nu=\ell\sum_{i<j}r_ir_j.
\end{equation}
\end{lemma}

\begin{proof}
For an arbitrary $D$, give a coefficient of degree $j$ weight $j$.
Spectral addition is
equivariant for these positive gradings. Its fiber over the origin
is supported at the origin: over $\C(C)$ a product of monic
polynomials equal to $t^r$ has every factor a power of $t$.
Let $R$ be the positively graded source coordinate ring and
$f_1,\ldots,f_m$ the pullbacks of target coordinates. The quotient
$R/(f_1,\ldots,f_m)$ is finite-dimensional. Choose homogeneous
lifts of a basis. Induction on degree, subtracting a linear
combination of these lifts and then writing the remainder in
$\sum_j f_jR$, proves that the lifts generate $R$ as a module
over $\C[f_1,\ldots,f_m]$. This proves finiteness with the full
scheme structure of the fiber retained.

In particular, $D=K_C$ gives finite spectral addition on the
canonical Hitchin bases, with the full scheme structure retained.

For the chosen finite rank range and sufficiently positive $L$,
the monic coefficient systems generate the first jets needed to
choose smooth spectral curves, pairwise transverse intersections,
and no triple intersections. These conditions are open and
nonempty by the corresponding incidence conditions in the
coefficient spaces. A smooth spectral curve is connected: its
structure algebra has the filtration with graded terms
$\OO_C,L^{-1},\ldots,L^{-(r_j-1)}$, so its global functions are
$\C$. It is therefore irreducible. Distinct generic factors
produce a reduced nodal union. Two factors of ranks $r_i,r_j$
intersect in $\ell r_ir_j$ points. The source of addition is
irreducible; its generic fiber only orders equal-rank factors.
Using \eqref{source:b-gamma} gives
$b_r-\sum_jb_{r_j}=e_\nu$ and proves the assertions.
\end{proof}

Let $U_r^{\red}\subset\cA_r^L$ be the reduced spectral open.

\begin{lemma}\label{source:restriction-injection}
Restriction to $U_r^{\red}$ is injective on $K_0(\cS_r)$.
Finite spectral addition of external intersection complexes,
followed by rational finite-group projectors, has no strict
supports other than the corresponding image supports.
\end{lemma}

\begin{proof}
A finite morphism is small onto the image of any irreducible
support. The pushforward of an intersection complex is the
intermediate extension of its generically finite pushforward
local system; no constituent is supported only on a smaller
boundary. External products and finite projectors preserve this
assertion, by taking simple perverse constituents.
By Lemma~\ref{source:finite-addition}, every support allowed in
$\cS_r$ meets $U_r^{\red}$. A simple object restricts to a
nonzero simple object and is recovered by Hodge intermediate
extension. Distinct simple objects therefore have distinct
restrictions. Finite-length Grothendieck groups are free on
their simple classes, which proves injectivity.
\end{proof}

\begin{lemma}\label{source:hilbert-reduction}
On $U_r^{\red}$ the split stable-pair problem is the relative
Hilbert scheme of length
\begin{equation}\label{source:hilbert-length}
 m=\chi+\gamma_r-1.
\end{equation}
For $m<0$ the Hilbert scheme is empty. For $m\geq0$ it has
smooth total space of dimension $b_r+m=B_r+\chi$. Its normalized coefficient in
\eqref{source:R-L} is $\Q[B_r]\otimes\TT^{-B_r/2}$.
\end{lemma}

\begin{proof}
For a reduced spectral curve $D$, a physical stable-pair sheaf is
a rank-one torsion-free $D$-module $F$ with a transverse
$A$-valued endomorphism. If $\nu:\widetilde D\to D$ is the
normalization, then
$\mathcal End_D(F)\into\nu_*\OO_{\widetilde D}$.
Every normalization component is finite of positive degree over
$C$. Since $\deg A<0$, one obtains
$\Hom_D(F,F\otimes A)=0$.
This also holds over an arbitrary ordinary base $T$. Let $G$ be
the spectral sheaf on $S_T=\Tot_{C\times T}(L)$, with locally free
curve pushdown $E$. Write $p_T:S_T\to C\times T$ and
$\pi_T:C\times T\to T$. The monic resolution
\[
 [p_T^*(E\otimes L^{-1})\xrightarrow{y-\Theta}p_T^*E]
       \longrightarrow G
\]
computes derived Hom on the smooth relative surface. It identifies
the proper relative complex with
\begin{equation}\label{source:surface-hom}
 R(\pi_Tp_T)_*R\mathcal Hom_{S_T}(G,G\otimes p_T^*A)
 \simeq R\pi_{T,*}
  [\mathcal End(E)\otimes A
       \xrightarrow{[\Theta,-]}
       \mathcal End(E)\otimes A\otimes L].
\end{equation}
The two terms on the right have degrees $0,1$. Since they are
vector bundles on the proper smooth relative curve, this is a
perfect complex of Tor-amplitude in $[0,2]$, compatible with
derived base change. Its degree-zero cohomology on every
geometric fiber is the Hom group just shown to vanish. The
fiberwise Tor-amplitude criterion therefore improves the interval
to $[1,2]$. Pullback to any ordinary base preserves this interval,
so the transverse field is uniquely zero in families. Surface duality for the Gorenstein spectral
curve identifies the remaining stable pair with a length-$m$
subscheme, giving \eqref{source:hilbert-length}.

The smoothness criterion follows from conductor transversality.
Write $p:S\to C$ for the projection. Let $\mathfrak c_D$ be the
conductor and $\mathcal N$ the normal line of $D$ in $S$.
Finite duality and adjunction give
\[
 \mathfrak c_D\otimes\mathcal N
  =\nu_*(\omega_{\widetilde D}\otimes\nu^*K_S^{-1}),
 \qquad
 H^1(D,\mathfrak c_D\otimes\mathcal N)^\vee
       =H^0(\widetilde D,\nu^*K_S)=0.
\]
Here $K_S=p^*A$ is negative on each component.
The monic equation gives
$\mathcal N=p^*L^r|_D$ and
$H^0(D,\mathcal N)=\bigoplus_{j=1}^rH^0(C,L^j)$.
Thus the Hitchin tangent directions surject onto the
conductor quotient. Equivalently, the image of the local
Kodaira--Spencer map is transverse to the conductor subspace
$V_\delta$ in the local $T^1$ space, namely the support of the
equigeneric tangent cone in \cite[\S4, (4.4)]{MSV}.
The all-length criterion
\cite[Theorem 4.16(3)]{MSV}, valid also for reducible locally
planar curves, proves smoothness of every relative Hilbert scheme
on this open. At a nodal curve the conductor equals the
Jacobian ideal, so $V_\delta=0$ and the local Kodaira--Spencer
map surjects onto the direct sum of the node $T^1$ spaces.
It therefore gives independent node-smoothing parameters.

The dimension $B_r+\chi$ equals the virtual dimension of the
quasismooth surface-pair model, so its restriction here is the
smooth model. The split physical critical model is its oriented
shifted cotangent. Dimensional reduction gives
$\Q[B_r+\chi]\TT^{-(B_r+\chi)/2}$; multiplication by
$\La^\chi$ leaves $\Q[B_r]\TT^{-B_r/2}$, as asserted.
\end{proof}

\subsection{The Hodge calculation at a nodal stratum}

We give the local calculation retaining the Hodge variation and
the finite permutation action. Let $S_\nu$ be a smooth dense
nodal stratum in $\Sigma_\nu$. Labeling its components, nodes,
and branches gives a finite \'etale cover, and every construction
retains the deck action. Let $G$ be the dual graph, $J$ its edge set, and
$V$ the weight-one variation of the smooth normalization
family. For a graph $H$ set
\[
 A_H=H^1(H,\Q)\oplus H_1(H,\Q)\otimes\TT,
 \qquad
 B_H=H^0(H,\Q)\oplus H_0(H,\Q)\otimes\TT.
\]
The graph spaces include their permutation and branch-reversal
actions. For a subset $I\subset J$, let $E_I$ be its signed
oriented-edge representation and $P_I$ its unoriented
permutation representation. Put
\begin{equation}\label{source:edge-character}
 \epsilon_I=\det(E_I)^\vee\otimes\det(P_I).
\end{equation}
When $I$ is not deck-invariant, a sum over its orbit means the
induced object from its stabilizer. Write
$\wedge_{-y}W=\sum_j(-y)^j[\wedge^jW]$.

\begin{lemma}\label{source:cks-image}
Let $H_{\mathrm{sm}}=R^1\pi_{\mathrm{sm},*}\Q$ be the
weight-one variation of the smooth spectral family
$\pi_{\mathrm{sm}}$. Let $H_{\lim}$ denote its limiting mixed
variation on the product of the frame torsors of the node-smoothing
lines. The associated-graded data displayed below, and hence the
Grothendieck class used here, descend to $S_\nu$. Its associated
weight graded is
\begin{equation}\label{source:limiting-hodge}
 \Gr^WH_{\lim}=H^1(G,\Q)\oplus V
                        \oplus H_1(G,\Q)\otimes\TT.
\end{equation}
For $I\subset J$ and $p=|I|$, view the product of monodromy
logarithms $N_I$ as a map into the $\TT^p$-twisted target.
Its image on $\wedge^jH_{\lim}$ is zero unless deleting $I$
preserves the connected components of $G$. In the latter case
its weight-graded image is
\begin{equation}\label{source:cks-image-formula}
 \det(E_I)^\vee\otimes\TT^p\otimes
       \wedge^{j-p}(V\oplus A_{G\setminus I}).
\end{equation}
Consequently, if $\IC_0$ denotes intermediate extension
normalized to agree with the unshifted variation on the smooth
locus, then
\begin{equation}\label{source:cks-series}
 \sum_j(-y)^j[\IC_0(\wedge^jH_{\mathrm{sm}})|_{S_\nu}]
   =\wedge_{-y}V\,K_G(y),
 \quad
 K_G(y)=\sum_{\substack{I\subset J\\
             \pi_0(G\setminus I)=\pi_0(G)}}
       (y\TT)^{|I|}\epsilon_I\wedge_{-y}A_{G\setminus I}.
\end{equation}
These are identities of Hodge classes with their deck actions.
\end{lemma}

\begin{proof}
Normalization and nearby cycles give
\eqref{source:limiting-hodge} as a weight-graded statement.
For an oriented edge $e$, write $a_e\in H^1(G)$ for its coedge.
On the graded exterior algebra, $N_e$ is wedge multiplication
by $a_e$ followed by contraction against the corresponding
functional on $H_1(G)$, with its target Tate twist. The
contractions vanish on $H^1(G)$ and on $V$. For an ordering
$I=\{e_1,\ldots,e_p\}$, their ordered composition gives
\[
 N_I=(-1)^{p(p-1)/2}
       (a_{e_1}\wedge\cdots\wedge a_{e_p})\wedge
                \iota_{a_{e_1}}\cdots\iota_{a_{e_p}}.
\]
Dependent coedges make this operator zero. The graph
chain sequence identifies independence with
$\pi_0(G\setminus I)=\pi_0(G)$. For independent coedges,
extend them to a basis and use a dual basis of cycles. The
image contains all selected coedges and no selected dual
cycle; the remaining exterior factor is
$V\oplus A_{G\setminus I}$. This description is canonical:
changing a lift from the quotient by the selected coedges
changes it by a term killed by wedging all those coedges.
The selected wedge supplies $\det(E_I)^\vee$ and the target
supplies $\TT^p$. Strictness of monodromy for the weight and
Hodge filtrations identifies the associated graded of its
image with this image on the associated graded. This proves
\eqref{source:cks-image-formula} without splitting the limiting
mixed variation.

The normal-crossing Hodge hypercube has in cochain degree $p$
the sum of these images tensored by $\det(P_I)$. This second
determinant records the ordering of smoothing coordinates.
It cancels the permutation sign in $\det(E_I)^\vee$, while
retaining branch reversal. Setting $j=k+p$, the exterior and
cochain signs give $(-y)^{k+p}(-1)^p=y^p(-y)^k$.
This proves \eqref{source:cks-series} on a product chart.

To justify the relative Hodge statement when smoothing lines
are nontrivial, specialize first to the normal bundle
of $S_\nu$ in an affine neighborhood in $\cA_r^L$.
Let $K$ be the pertinent intermediate-extension complex, $i$ the
closed stratum inclusion, and $i_0$ the normal-bundle zero section.
Construct specialization on this algebraic deformation space
using algebraic pullback, extension across the punctured deformation
parameter, and nearby cycles. These operations are available in
algebraic mixed Hodge modules by
\cite[(4.2.2) and \S\S4.3--4.4]{SaitoMHM}. The closed
subfamily $S_\nu\times\A^1$ gives the forward nearby-cycle
pullback comparison
\[
 i_0^*\operatorname{Sp}(K)\longrightarrow i^*K.
\]
One may construct this arrow explicitly by applying specialization
first to the adjunction unit $K\to i_*i^*K$. Proper nearby-cycle
exchange for the closed subfamily identifies
$\operatorname{Sp}(i_*i^*K)$ with $i_{0,*}i^*K$; adjunction for
$i_0$ then gives the displayed arrow in the algebraic Hodge category.
On its generic fiber the coefficient is pulled back from $i^*K$,
so the target is identified by the constant-family nearby-cycle
map. Rational realization identifies this actual algebraic Hodge
morphism with the zero-section comparison in
\cite[\S\S2.30--2.31]{SaitoMHM}; it is an isomorphism there,
and conservativity proves the Hodge comparison is an isomorphism.
Thus the analytic presentation of those sections is used to
verify the constructed map, not to change coefficient categories.
After labeling, pull back to the product of the frame torsors
of the smoothing lines. The normal bundle is then a literal
product with $\A^{|J|}$. Indeed, the independent node-smoothing
parameters of Lemma~\ref{source:hilbert-reduction}, together with
$\operatorname{codim}S_\nu=|J|$, identify the normal bundle with
the sum of these smoothing lines. Locally the nodal equations are
$x_ey_e=t_e$. Stratified local triviality of the marked normalization
and of the curve away from its nodes shows that the rational
intersection complex, and then its specialization, has locally
constant cohomology on every canonical coordinate stratum.
After the common perverse shift, the specialized object therefore
belongs to $\MHM_{\mathrm{nc}}(\A^{|J|}\times S)$ on the frame cover
$S$. The normal-crossing description
\cite[Theorems 4.3, 4.5 and Proposition 4.8]{Wildeshaus}
retains $F,W,N,\mathrm{can},\mathrm{Var}$ and the
coordinate-order compatibility. On an overlap
$t'_e=u_et_{\sigma(e)}$, logarithmic coordinate change acts
by exponentials of $N_e$. Each logarithm lowers the untwisted
weight by two, so its action on the weight graded is the
identity apart from the recorded graph permutation and the
transition of $V$. The same holds on every graded
image by strictness. Thus the displayed Hodge-graded terms
descend and determine the Grothendieck class of the limiting
mixed variation. Finite labeling descent
is kept equivariant throughout.
\end{proof}

\begin{lemma}\label{source:hilbert-node}
Let $\pi_m$ be the relative length-$m$ Hilbert scheme
over $S_\nu$ and set
$\mathcal Z_G(y)=\sum_{m\geq0}y^m[R(\pi_m)_*\Q]$.
Then
\begin{equation}\label{source:graph-hilbert}
 \mathcal Z_G(y)=\wedge_{-y}V
       \sum_{I\subset J}(y\TT)^{|I|}\epsilon_I
          \frac{\wedge_{-y}A_{G\setminus I}}
               {\wedge_{-y}B_{G\setminus I}}.
\end{equation}
Equivalently, if $\tau$ runs over partitions of the graph
vertices obtained as connected components after deleting
edges, and $J_\tau$ is the set of edges between its blocks,
then
\begin{equation}\label{source:graph-grouped}
 \mathcal Z_G(y)=\wedge_{-y}V
     \sum_\tau(y\TT)^{|J_\tau|}\epsilon_{J_\tau}
       \frac{K_{G\setminus J_\tau}(y)}
            {\wedge_{-y}B_{G\setminus J_\tau}}.
\end{equation}
\end{lemma}

\begin{proof}
The punctual Hilbert scheme of length $m\geq2$ at a node is
a chain of $m-1$ projective lines. To see the components,
write the completed node ring as $\C[[x_0,y_0]]/(x_0y_0)$.
For $1\leq i\leq m-1$ the ideals
\[
 (u x_0^{m-i}+v y_0^i,\ x_0^{m-i+1},\ y_0^{i+1}),
                  \qquad [u:v]\in\mathbf P^1,
\]
give one component. The endpoint monomial ideals identify
successive components. Conversely the lowest pure powers
of $x_0,y_0$ in a colength-$m$ ideal leave at most one
relation between the two branches, which gives exactly
these ideals and their endpoints. Its $H^0$ is constant and
its $H^2$ is $\TT$ times the permutation representation on
those lines. Branch reversal reverses the chain; its action
on the top class of a fixed middle component is $+1$.
For the branch character $\epsilon$, with $\epsilon^2=1$,
the resulting series is
\[
 P(y)=\frac1{1-y}+\frac{\TT y^2}{1-y^2}
      +\frac{\TT(1+\epsilon)y^3(1+y)}{(1-y^2)^2}.
\]
Multiplication gives the identity
\begin{equation}\label{source:punctual-ratio}
 P(y)(1-y)(1-\epsilon y)=1-\epsilon y+\TT y^2.
\end{equation}
It remains valid in families: the components may be projective
line bundles, but their relative $H^0,H^2$ and the intersection
sections give the same variations. For an orbit of $d$ nodes
under a deck transformation, with accumulated branch sign
$\epsilon$, the corresponding elementary equality is
\begin{equation}\label{source:node-orbit}
 (1-\epsilon y^d)(1-\epsilon\TT^dy^d)
       +\epsilon\TT^dy^d
          =1-\epsilon y^d+\TT^dy^{2d}.
\end{equation}
This is a polynomial identity using only $\epsilon^2=1$.

Stratify the Hilbert scheme by the lengths at its nodes and
the lengths on its smooth complement. Evaluate this stratification
with compact-support pushforward; properness of the total Hilbert
map then identifies it with the required direct image. Write $W=\Q^{V(G)}$
for the vertex permutation variation. The normalization
Macdonald series is
$\wedge_{-y}V/\wedge_{-y}(W\oplus W\TT)$.
Removing the two preimages of a node multiplies this by
$(1-y)(1-\epsilon y)$, and its punctual Hilbert factor is
$P(y)$. Hence each node contributes the numerator in
\eqref{source:punctual-ratio}. Expand that numerator as
$(1-\epsilon y)(1-\epsilon\TT y)+\epsilon\TT y$.
For a graph $H$ on the same vertex set, its chain sequence
and the dual sequence give
\[
 0\longrightarrow H_1(H)\longrightarrow E_H
   \longrightarrow W\longrightarrow H_0(H)\longrightarrow0,
 \qquad
 [A_H]-[B_H]=[E_H\oplus E_H\TT]-[W\oplus W\TT].
\]
The edge representation is orthogonally self-dual, so this
identity includes the dual cochain sequence as written.
Expanding over the selected node set $I$ now yields
\eqref{source:graph-hilbert}. Formula
\eqref{source:node-orbit} checks the expansion on every
node orbit with every finite deck action. Characters detect
only the finite graph representations here; the common
factor $\wedge_{-y}V$ remains the Hodge variation.
To group the terms, write
uniquely $I=J_\tau\sqcup I'$, where $\tau=\pi_0(G\setminus I)$
and $I'$ does not change the components of
$G\setminus J_\tau$. Substitution of
\eqref{source:cks-series} yields \eqref{source:graph-grouped}.
This argument includes loops, multiple edges, and disconnected
normalizations.
\end{proof}

\subsection{Purity and reconstruction of the source}

\begin{proof}[Proof of Theorem~\ref{source:positive-formula}]
On $U_r^{\red}$, Lemma~\ref{source:hilbert-reduction} gives
a proper direct image of a smooth constant complex of weight
zero. It is therefore pure. The weight pieces of the global
perverse coefficients still belong to $\cS_r$. Any piece
with the wrong weight restricts to zero on $U_r^{\red}$,
hence is zero by Lemma~\ref{source:restriction-injection}.
The same argument using simple intermediate extensions shows
that these pure coefficients are ordinary Hodge modules.
Thus every $\pH^j R^L_{r,\chi}$ is globally ordinary and pure
of weight $j$. This defines the ordinary class in the statement;
no lift of an arbitrary derived diagram is inferred from it.

We now recover the perverse pieces on the reduced open.
Before the normalization of
Lemma~\ref{source:hilbert-reduction}, the length-$m$ Hilbert
direct image of $\Q[b_r+m]$ has perverse-degree-$i$ piece
pure of weight $b_r+m+i$. On a strict support of codimension
$e$, its generic variation has weight and unshifted degree
\begin{equation}\label{source:weight-separation}
       \wt=m+i+e,\qquad \text{shift }[-m-e-i].
\end{equation}
Descend through the finite collection of supports by
dimension. On a dense nodal stratum of a remaining support,
the larger-support pieces have already been identified.
Their restrictions are given by
Lemma~\ref{source:cks-image}. Subtract them in
\eqref{source:graph-grouped}. The remainder is the
normalization Hilbert term of length $m-e$, with factor
$\TT^e\epsilon_J[-2e]$. Its cohomological degree
$k=m-e+i$ has weight $k+2e=m+i+e$ and total shift
$[-k-2e]=[-m-e-i]$, exactly as in
\eqref{source:weight-separation}. Distinct $i$ have distinct
weights. Equality of the full variation classes consequently
gives equality in each perverse degree, including its sign.
Polarizable pure variations are semisimple; therefore their
classes determine their isomorphism types. Hodge intermediate
extension recovers the corresponding perverse summands.

On a smooth connected spectral curve the Macdonald summand
of exterior degree $j$ is
\[
 \wedge^jH^1[-j-2v]\otimes\TT^v,
       \qquad m=j+u+v,\quad u,v\geq0.
\]
The positive Hitchin support theorem identifies
$P_i^L$ with the intermediate extension of
$\wedge^{\gamma_r+i}H^1[b_r]$.
Setting $j=\gamma_r+i$ and
$\chi=m-\gamma_r+1$ gives precisely the primitive
\[
 x^{i+1+u+v}
       P_i^L[-i-1-2v]\otimes\TT^{v-B_r/2}.
\]
For a spectral partition $\nu=(r_1,\ldots,r_s)$,
\eqref{source:cross-nodes} gives
\begin{equation}\label{source:normalization-cancellation}
 B_r-2e_\nu=\sum_jB_{r_j},\qquad
 \gamma_r-1-e_\nu=\sum_j(\gamma_{r_j}-1).
\end{equation}
Thus the cross-node normalization is exactly the product
of the lower-rank normalizations. Exchanging equal-rank
components of rank $d$ reverses branches at $\ell d^2$
nodes. This sign is $+1$ since $\ell$ is even. The
node-ordering determinants have already canceled in
\eqref{source:edge-character}; the remaining action is the
ordinary derived symmetric action, with its Koszul signs.
The supportwise computation is therefore the right-hand
side of \eqref{source:positive-series} on $U_r^{\red}$.

Both sides have perverse constituents in $\cS_r$: on the
left by Theorem~\ref{cmp:source-support}, on the right by
finite addition and Lemma~\ref{source:restriction-injection}.
That lemma extends the equality globally. In fixed rank and
Euler characteristic the perverse range and the solutions
for $u,v$ are finite, as are the rank partitions. All
operations are consequently coefficientwise finite. The
usual equivariant filtration of tensor powers of a short
exact sequence, followed by the exact rational invariant
projector, shows that these symmetric operations are
well defined on the indicated Grothendieck groups.
\end{proof}

\section{The scalar critical primitive}
\label{sec:scalar}

The algebraic map of spectral bases used below is independent
of any choice of Euler characteristic.

\begin{lemma}\label{source:scalar-base-embedding}
For every positive rank $r$, the map on characteristic coefficients
\begin{equation}\label{source:scalar-base-map}
 f_r:\cA_r^{K_C}\times\A^1\longrightarrow\cA_r^L,
       \qquad (\theta,\lambda)\longmapsto b\theta+a\lambda
\end{equation}
is a closed immersion over every ordinary base.
\end{lemma}

\begin{proof}
Choose a zero $p$ of the nonzero section
$b\in H^0(C,LK_C^{-1})$. Positivity guarantees its
existence, and \eqref{eq:positive-quotient} gives
$a(p)\neq0$. Evaluation of the trace function $\Tr(b\theta+a\lambda)$
at $p$, divided by $ra(p)$,
recovers $\lambda$. After subtracting the scalar
$a\lambda$, the degree-$j$ coefficient belongs to
$b^jH^0(C,K_C^j)\subset H^0(C,L^j)$.
These are closed linear conditions after a polynomial
coordinate change, and multiplication by $b^j$ has a
linear inverse on its image. This proves that
\eqref{source:scalar-base-map} is a closed immersion
over every ordinary base.
\end{proof}

For the critical-coefficient calculation, assume $(r,\chi_*)=1$. Write
$M_L=M_L(r,\chi_*)$ and $M_K=M_{K_C}(r,\chi_*)$.
Let $h_K:M_K\to\cA_r^{K_C}$ be the canonical Hitchin map.
Its perverse
coefficients are
\begin{equation}\label{source:canonical-perverse}
 P_i^K=\pH^iR(h_K)_*\Q_{M_K}[2N_r].
\end{equation}
They include every strict support of the canonical Hitchin map.

\begin{proposition}\label{source:scalar-primitive}
For the closed immersion $f_r$ of
Lemma~\ref{source:scalar-base-embedding} and the potential
$g_{\cA}$ in \eqref{eq:quadratic-potential}, one has
\begin{equation}\label{source:scalar-vanishing}
 \phi_{g_{\cA}}P_i^L
  \cong(f_r)_*(P_i^K\boxtimes\Q_{\A^1}[1])
                  \otimes\TT^{(B_r-2N_r)/2}.
\end{equation}
The right-hand side is ordinary; its auxiliary semisimple
and nilpotent monodromies are respectively $1$ and $0$.
\end{proposition}

\subsection{The critical scheme on arbitrary ordinary bases}

The derived critical-stack identification
\cite[Theorem 5.6 and Proposition 5.7]{KM}, restricted to
the semistable locus as in \cite[Proposition 3.6]{KK},
uses the function
\begin{equation}\label{source:trace-potential}
 g(E,\Phi)=\frac12\langle\alpha_q,\Tr(\Phi^2)\rangle
                      =g_{\cA}\circ h_L.
\end{equation}
Its ordinary objects are commuting fields
$(E,\theta,z)$ on $\Tot_C(K_C\oplus\OO_C)$, with
$\Phi=b\theta+az$. The sufficiently positive choice of
$L$ in the fixed rank range ensures the required stability
restriction. We record why this gives the full critical
scheme, including nonreduced test bases.

At a geometric point coprimality makes the local-threefold
object stable. Its commuting endomorphism $z$ is scalar by
Schur's lemma. A subbundle is then invariant under both
fields precisely when it is $\theta$-invariant. Hence
$(E,\theta)$ is a stable canonical Higgs bundle on each
geometric fiber.

Let $T$ be an arbitrary ordinary base for such a family and
$\pi:C\times T\to T$. The relative perfect complex
\begin{equation}\label{source:relative-schur}
 \mathcal C_T=R\pi_*
  [\mathcal End(E)\xto{[\theta,-]}
                  \mathcal End(E)\otimes K_C]
\end{equation}
has the two sheaves in degrees $0,1$. Identity and normalized
trace split off $R\pi_*[\OO_C\to K_C]$, with zero
differential. On every geometric fiber, the trace-free
summand $\mathcal C_T^0$ has $H^0=0$ by stability and
$H^2=0$ by canonical Higgs Serre duality. Its only possible
cohomology is therefore in degree one. Perfection and the
fiberwise Tor-amplitude criterion give amplitude $[1,1]$:
locally it is one vector bundle, of rank $2h(r^2-1)$, in
degree one. The formation of \eqref{source:relative-schur}
commutes with derived ordinary base change, so the trace-free
$H^0$ remains zero over every ordinary base. Consequently
\begin{equation}\label{source:scalar-all-bases}
 z=\lambda\id_E,\qquad
 \lambda=\frac1r\Tr(z)\in\Gamma(T,\OO_T).
\end{equation}
Here $\pi_*\OO_{C\times T}=\OO_T$ is used to identify
the scalar. The perfect-base-change and amplitude facts
are the standard criteria recorded in
\cite[Tags 0A1G, 0G99 and 0656]{Stacks}.
Conversely, a stable canonical Higgs family and a scalar
$\lambda$ give the required commuting family. These
constructions are inverse on objects and morphisms and
commute with base change.

The scalar gerbe is the same in both descriptions. Fix $p_0\in C$
and choose integers $u_0,v_0$ with $u_0\chi_*+v_0r=1$. The line
\[
 \mathcal D_E=(\det R\pi_*E)^{u_0}
                     \otimes(\det E|_{p_0})^{v_0}
\]
has scalar weight one and neutralizes the stable
$\Gm$-gerbe. Since the projection changes neither $E$
nor this line, it neutralizes the same gerbe on both sides.
The classical critical scheme on the smooth coarse space
is therefore
\begin{equation}\label{source:critical-scheme}
 Z:=t_0\Crit(g:M_L\to\A^1)\cong M_K\times\A^1.
\end{equation}
One can see the scheme structure directly on a local
neutral chart $U\times B\Gm$. The critical cdga has
degree-$(-1)$ generators $\xi_j$ with
$d\xi_j=\partial_jg$, and a degree-$(-2)$ scalar Lie
generator with zero differential. Its degree-zero
cohomology is $\OO_U/(\partial_jg)$. The scalar Lie
direction adds no degree-zero equation or coordinate.
Thus \eqref{source:critical-scheme} identifies the
gradient ideal.
The extra $\A^1$ in that equation parametrizes the commuting
scalar $\lambda$.

\subsection{The normal Hessian and its determinant root}

The entire scheme $Z$ lies in $g^{-1}(0)$. Indeed Higgs
scaling has weight two on $g$, so $dg(\mathrm{Eu})=2g$
puts $g$ in its critical ideal. The smooth critical scheme
\eqref{source:critical-scheme} has dimension $2N_r+1$ in
the smooth space $M_L$ of dimension $B_r+1$. Its normal
bundle $\mathcal N$ has even rank
\begin{equation}\label{source:normal-rank}
 c=B_r-2N_r=(\ell-2h)r^2-2.
\end{equation}
The kernel of the usual Hessian $H_g=d^2g$ is the tangent
space of the critical scheme. Thus
$H_g:\mathcal N\to\mathcal N^\vee$ is an isomorphism.
For the stabilization convention of \cite[Theorem 5.1(ii)]{BBDJS},
write $q_{\mathcal N}=\tfrac12H_g$ for the quadratic term of $g$
on the normal bundle. This is a nondegenerate section of
$\operatorname{Sym}^2\mathcal N^\vee$; for $g=\sum z_i^2$ it is
$\sum dz_i\otimes dz_i$.

Choose a section of $L$ with reduced divisor $D$ and fix
bases in the residual lines at its points. For a spectral
sheaf $\widetilde E$, the monic resolution and
$0\to\OO_C\to L\to L|_D\to0$ give, functorially in
families,
\begin{equation}\label{source:canonical-determinant}
 \begin{split}
 \det\RHom_S(\widetilde E,\widetilde E)
 &=\det R\Gamma\mathcal End(E)\otimes
       \bigl(\det R\Gamma(\mathcal End(E)\otimes L)\bigr)^{-1}\\
 &=\bigotimes_{p\in D}
       \det(\mathcal End(E_p)\otimes L_p)^{-1}.
 \end{split}
\end{equation}
The determinant of $V\otimes V^\vee$ is canonically
trivial: the factors $(\det V)^r$ cancel with their duals.
Equivalently, $\det\operatorname{Ad}(g)=1$ is a
polynomial identity on $\GL_r$, valid over every base.
With the fixed divisor section and residual bases,
\eqref{source:canonical-determinant} gives a nowhere-vanishing
section, functorial in $E$, of the smooth positive canonical bundle.
The scalar Lie generator trivializes the relative
determinant of its gerbe, so the section descends to
$k_L\in\Gamma(M_L,K_{M_L})$. This is also the
determinant construction of \cite[Proposition 3.8]{KK}.

Let $\omega_K$ be the canonical Higgs symplectic form.
On $Z$ use
$k_Z=(\omega_K^{N_r}/N_r!)\wedge d\lambda$.
The cotangent sequence for $Z\into M_L$ gives an actual
trivialization
\[
 \delta=k_L|_Z/k_Z\quad\hbox{of }\det\mathcal N^\vee.
\]
Consequently
\begin{equation}\label{source:hessian-unit}
 \det(q_{\mathcal N})=u_Z\delta^{\otimes2},
          \qquad u_Z\in\Gamma(Z,\OO_Z)^\times.
\end{equation}

The units in \eqref{source:hessian-unit}
are constant. The coprime canonical Hitchin space is smooth
of pure dimension $2N_r$; its Hitchin morphism is proper and
flat of relative dimension $N_r$ and has connected geometric
generic Jacobian fiber \cite[\S 2.2]{CHM}. These facts
also exclude vertical components: smooth irreducible
components are open and closed, and their images under a
proper flat morphism are closed and open in the connected
base. Each would meet the generic fiber, whose connectedness
permits only one. Hence $M_K$ is integral. Its finite Stein
algebra is generically the base algebra and lies in its
function field; normality of the affine Hitchin base gives
\[
 (h_K)_*\OO_{M_K}=\OO_{\cA_r^{K_C}},\qquad
 \Gamma(M_K\times\A^1,\OO)^\times=\C^\times.
\]
Choose a constant square root of $u_Z$ and put
$s_Z=\sqrt{u_Z}\,\delta$. Let $j:Z\into M_L$ be the actual
closed immersion. Under the cotangent determinant isomorphism
$\rho_j:K_Z\otimes\det\mathcal N^\vee\xrightarrow{\sim}j^*K_{M_L}$,
the map $\alpha_j=\rho_j(\id\otimes s_Z)$ satisfies
$\alpha_j^{\otimes2}=J_j$, where $J_j$ is the square map in
\cite[Definition 5.2, (5.9)]{BBDJS}. It therefore trivializes
that theorem's principal double cover, compatibly with base change.
Apply \cite[Theorem 5.4(a),(d) and \S2.10]{BBDJS} directly to
$j:(Z,0)\into(M_L,g)$: both ambient schemes are smooth,
$g\circ j=0$, and $j$ identifies their classical critical schemes.
This actual algebraic embedding gives the full coefficient isomorphism
\begin{equation}\label{source:morse-coefficient}
 \phi_g\Q_{M_L}[B_r+1]
       \cong j_*\Q_Z[2N_r+1]\otimes\TT^{c/2},
       \qquad j:Z\into M_L.
\end{equation}
The even normal rank gives semisimple monodromy $+1$,
and the quadratic model has zero nilpotent monodromy.
Changing the constant square root changes this
isomorphism by a global sign and does not change the
Hodge object. The physical determinant maps supply compatibility
with products.

\subsection{Pushforward and the scalar shift}

Proper vanishing-cycle exchange for $h_L$, followed by
\eqref{source:morse-coefficient}, gives
\eqref{source:scalar-vanishing} on taking perverse
cohomology. External product with $\Q_{\A^1}[1]$
and the finite map $f_r$ are perverse exact.
This proves Proposition~\ref{source:scalar-primitive}.
In particular, the positive primitive in
\eqref{source:positive-series}, after vanishing cycles
and restriction to $\lambda=0$, becomes
\begin{equation}\label{source:nil-primitive}
 x^{i+1+u+v}P_i^K[-i-2v]\otimes\TT^{v-N_r}.
\end{equation}
The shift $[1]$ of the scalar line is retained in this
formula. The Tate exponent is
$v-B_r/2+(B_r-2N_r)/2=v-N_r$.

\section{Scalar packets and the global physical identity}
\label{sec:packets}

Write
\begin{equation}\label{source:R-K}
 R^K_{r,\chi}=R(h_{1,r,\chi})_*
              (\Phi_{P_{r,\chi}(X_1)}\otimes\La^\chi),
\end{equation}
where $h_{1,r,\chi}$ is the positive spectral map defined
by $\Phi=b\theta+az$. The endpoint properness used here
is established independently in Proposition~\ref{fock:properness}.
Corollary~\ref{cmp:pt-difference} gives
\begin{equation}\label{source:comparison-error}
 [R^K_{r,\chi}]-[\phi_{g_{\cA}}R^L_{r,\chi}]
                  \in K_0(\cI_r).
\end{equation}

Let $C_{r,\chi}$ denote the coefficients of
\begin{equation}\label{source:candidate}
 \begin{aligned}
 &1+\sum_{r,\chi}Q^rx^\chi[C_{r,\chi}]\\
 &\quad=\Exp_{\operatorname{add}}\!\left(
  \sum_{r\geq1}Q^r\sum_i\sum_{u,v\geq0}
   x^{i+1+u+v}
  \left[(f_r)_*(P_i^K\boxtimes\Q_{\A^1}[1])\right.
       \right.\\[-1mm]
 &\hspace{52mm}\left.\left.
       [-i-1-2v]\otimes\TT^{v-N_r}\right]\right).
 \end{aligned}
\end{equation}
Coefficientwise, this expression uses the actual symmetric projectors
on bounded monodromic Hodge complexes and then their classes in the
completed Grothendieck group. We will prove
$[R^K_{r,\chi}]=[C_{r,\chi}]$ by induction on rank.

\subsection{Detection of the comparison error}

Rescaled evaluation at $p$ defines
$\operatorname{ev}_{p,r}:\cA_r^L\to\operatorname{Pol}_r$, the affine space
of monic degree-$r$ polynomials. Let $T_r$ be the
single-root locus for $\operatorname{ev}_{p,r}$ and let
$U_r=\cA_r^L\setminus T_r$. On a physical object,
$\operatorname{ev}_{p,r}$ is the characteristic polynomial of $z$.

\begin{lemma}\label{source:error-detection}
Every simple support in $\cI_r$ meets $U_r$, and
\begin{equation}\label{source:error-injection}
 K_0(\cI_r)\longrightarrow K_0(\MMHM(U_r))
\end{equation}
is injective.
\end{lemma}

\begin{proof}
The lift of $a$ in the extension
\eqref{eq:positive-quotient} gives $\alpha_qa=0$.
Consequently scalar translation preserves the function:
\[
 g(\Phi+at\id)-g(\Phi)
   =t\langle\alpha_q,a\Tr\Phi\rangle
       +\frac{rt^2}2\langle\alpha_q,a^2\rangle=0.
\]
The corresponding physical action is $z\mapsto z+t$.
It preserves invariant subbundles, slopes, sections,
coherent flags, and the determinant orientations constructed
from $E$. Thus it acts on the coefficient objects
used to generate $\cI_r$.
The action on any allowed constant half-Tate twist is the identity
on its constant factor. Tensoring with $\Th^m$ is an exact
autoequivalence, so every simple constituent of a twisted generator
is a half-Tate twist of an untwisted simple constituent, with exactly
the same strict support. It is therefore enough to check the
untwisted convolutions below.

Each simple support of such an object is translation
invariant. To justify this without choosing an equivariant
structure on each simple, take the finite collection of
supports of one dimension. The image of $\mathbf G_a\times Z$
for an irreducible member $Z$ is irreducible and lies in
their finite union. It contains $Z$ at the identity and
has no larger dimension, so it is contained in $Z$.
Inverse translation gives equality.

Every untwisted convolution in the generating family has
at least two positive-rank factors. For any points of
their invariant simple supports, their evaluated spectra
are finite nonempty sets. Translate the factors independently.
Outside finitely many affine hyperplanes in the translation
parameters, those sets are disjoint. The image support
therefore meets $U_r$. Finite pushforward of an external
intersection complex has only its image support, by
Lemma~\ref{source:restriction-injection}. Every simple in $\cI_r$
thus restricts nontrivially to $U_r$. Intermediate
extension recovers it, and distinct simples have distinct
restrictions. The free bases of simple classes give
\eqref{source:error-injection}. The exclusion of the
single rank-$r$ unframed factor from $\cI_r$ is essential
at precisely this step.
\end{proof}

\subsection{The physical product over coprime packets}

\begin{lemma}[Excision for separated scalar packets]
\label{source:packet-excision}
Work on an ordinary coprime factorization chart for the
characteristic polynomial of $z$, and fix an allocation of the
Euler characteristic to its factors. The B\'ezout decomposition
of a stable pair is induced by an equivalence of the formal
physical enhancements on all connective Artin bases. Under this
same equivalence the closed Calabi--Yau form is the sum of the
forms of its packets, with the original trace normalization
$2\operatorname{Ch}_2$. Consequently the ordinary decomposition
map preserves the algebraic $d$-critical sections.
\end{lemma}

\begin{proof}
Use the projective compactification $Y$ and its boundary framing
from Section~\ref{sec:physical}. At a point of the factorization
chart let $Z_1,\ldots,Z_s\subset Y$ be the disjoint compact curve
supports of its packets. The baseline on their complement is
$\OO_Y$. Put
\[
 U_0=Y\setminus\bigcup_i Z_i,
 \qquad U_i=Y\setminus\bigcup_{j\ne i}Z_j.
\]
The $U_i$ cover $Y$, and $U_i\cap U_j=U_0$ for $i\ne j$.
They contain the boundary divisor. These constructions also
work relatively: on the coprime chart the resultants are units,
so the packet supports remain disjoint over the entire ordinary
base. In a connective Artin deformation the corresponding open
derived subschemes are determined by these underlying open sets.

Keep the fixed determinant and the boundary framing with their
determinant compatibility. More precisely, use the homotopy fiber
\begin{equation}\label{source:compatible-boundary-fiber}
 \mathfrak D(Y,D_\infty)=
 \fib_{(\OO_Y,\OO_{D_\infty},\mathrm{id})}
 \left(\Perf(Y)\longrightarrow
   \Pic(Y)\mathop{\times}\limits^h_{\Pic(D_\infty)}
                                      \Perf(D_\infty)\right),
\end{equation}
where the map is determinant together with restriction. An object
has a determinant trivialization $\tau$ and a boundary framing
$\sigma$, with the specified compatibility
$\det(\sigma)=\tau|_{D_\infty}$. Near $\OO_{D_\infty}$,
determinant identifies the formal perfect-object problem with the
Picard problem. The projective bundle formulas give
$R\Gamma(Y,\OO_Y)\simeq R\Gamma(D_\infty,\OO_{D_\infty})$.
Thus the compatible fiber is the original boundary-framed formal
enhancement. On $U_0$, near $\OO_{U_0}$, derived Nakayama and
Tor-amplitude zero likewise identify every perfect deformation
with an invertible object, whose determinant is itself.
Its compatible fixed-determinant fiber is contractible,
including all higher automorphisms and the overlap trivialization.

Descent for $\Perf$ and $\Pic$ on the displayed open cover now
splits the formal problem as a product. Explicitly, restrict $I$
to $U_i$ and glue it to $\OO_Y$ on $Y\setminus Z_i$ using the
canonical trivialization on $U_0$; call the result $I_i$.
Conversely glue the restrictions of the $I_i$ to the $U_i$.
The two gluing constructions are inverse, because every overlap
problem is the contractible one just identified. Their homotopy
fibers on mapping complexes give the unit, counit, and higher
compatibilities on every connective Artin base. The determinant
trivializations, boundary framings, and their specified compatibility
are retained in each homotopy fiber product. On ordinary families this construction is exactly the
B\'ezout decomposition of the target and of its section; the
framing source stays the specified $\OO$. Thus it induces the
particular algebraic decomposition map in the statement.
The ordinary stable-pair condition is preserved on each packet,
so the equivalence restricts to the physical formal enhancements.

For the closed-form comparison use the strict trace kernel
$\mathscr A_I$ from Lemma~\ref{phys:support-gluing}.
On $U_0$ the supertrace is the identity of $\OO_{U_0}$, so
$\mathscr A_I|_{U_0}=0$. Excision therefore gives, compatibly
with the derivative of the preceding gluing functor,
\[
 R\Gamma(Y,\mathscr A_I)
  \simeq\bigoplus_iR\Gamma_{Z_i}(Y,\mathscr A_I)
  \simeq\bigoplus_iR\Gamma(Y,\mathscr A_{I_i}).
\]
To compute traces, products are first taken in the full
endomorphism complexes and only then restricted to these
trace-kernel inputs. A cyclic word whose inputs belong to
different supports has support in their empty intersection and
is canonically zero. A word supported on $Z_i$ is identified,
by the restriction and localization units, with the same word
for $I_i$. The duality counit used for the volume trace is
natural for these open restrictions and supported excision.
The identity respects the cyclic trace constructions, their mixed
differentials, and their negative-cyclic homotopies. This finite direct sum over the support components commutes
with Hodge completion.

Equivalently, the canonical identifications with $\OO$ off
the supports give relative perfect-object classes. The category
of perfect objects supported on the disjoint union is the
product of the categories supported on the $Z_i$. Apply the
spectrum-valued Chern character of
\cite[Theorem 6.5 and Remark 6.7]{HSS} first to the restriction
diagram $\Perf(Y)\to\Perf(U_0)$ of unital rigid symmetric
monoidal categories, after every connective Artin base change.
The relative homotopy fibers are
\[
 \mathcal K_A=\fib\bigl(K(Y_A)\to K(U_{0,A})\bigr),\qquad
 \mathcal H_A=\fib\bigl(HC^-(Y_A)\to HC^-(U_{0,A})\bigr).
\]
The character is taken over $\C$, retaining the test-base directions
in the completed mixed complex. It induces
$\mathcal K_A\to\mathcal H_A$ with the specified complement
trivializations and spectral additivity homotopies. All restriction
and gluing functors of a finite refinement form one diagram;
applying $K$, relative fibers, and this natural character gives
its higher comparison cells. On the source side, localization
of nonconnective $K$-theory identifies this fiber with
$K(\Perf_Z(Y_A))$, where $Z=\bigcup_i Z_i$
\cite[Theorem 5.25 and \S5.3]{HSS}
\cite[Theorem 2.9]{KhanK}.
Indeed $Y_A$ is a quasi-compact, quasi-separated derived scheme
with an ample line bundle, hence is absolutely perfect
\cite[Example 1.41(i) and Lemma 1.48]{KhanK}.
Under the finite decomposition of the supported category,
the $i$th component is the relative class determined by $I_i$
and the same specified complement trivialization, by restriction
to $U_i$ and excision. On the target side, localization of the
mixed complex \cite[Sections 1.5, 1.12 and 2.4]{Keller}
identifies the relative fiber with the supported mixed-complex
construction. Applying the character to this finite support
decomposition gives the homotopy
\[
 \operatorname{Ch}(I)-\operatorname{Ch}(\OO_Y)
   =\sum_i\bigl(\operatorname{Ch}(I_i)
                      -\operatorname{Ch}(\OO_Y)\bigr)
\]
in the relative negative-cyclic complex. The relative class is
defined by its trivialization on the open complement, and the
cyclic words above represent its supported trace. The constant object
$\OO_Y$ has no positive-degree form in the moduli directions.
The fixed boundary and volume transgression of
$2\operatorname{Ch}_2$ is linear. Hence the very gluing
equivalence constructed above pulls back the closed form to
the sum of the packet forms, with all its higher Hodge
components.

The passage from a $(-1)$-shifted symplectic enhancement to its
$d$-critical section is functorial for these equivalences;
in critical charts it is the canonical section determined by
the closed form, as in \cite[\S3.3, (3.10) and Theorem 3.23]{KPS}.
The description by differential forms and the critical-ideal
quotient commutes with completion of the local chart rings.
Here we complete the entire algebraic factorization chart at
a closed point, allowing all packet and base parameters to vary
in its Artin test objects. Differential forms on these completions
mean the continuous completions of the algebraic de Rham and
mixed complexes. The preceding formal equivalence
therefore compares the completions of the two existing
algebraic $d$-critical sections under the specified ordinary
B\'ezout map. Their pullbacks agree on the completion of the
whole parameter space.
Faithful flatness of completion detects their equality in the
coherent critical-section quotient $\OO/I^2$, hence gives
their algebraic equality on the chart. The algebraic
determinant line maps used below can be checked by the same
completion argument. The construction is natural in the full
parameter base and under refinement of the coprime factors.
\end{proof}

\begin{lemma}\label{source:packet-product}
Over a base carrying a coprime factorization of the
characteristic polynomial of $z$, the physical stable-pair
coefficient factors into its scalar-packet coefficients
with one common framing object. With the normalization
$\La^\chi$, this factorization is compatible with
refinement and with the ordinary derived permutation
action. It holds over all ordinary bases of that
factorization chart.
\end{lemma}

\begin{proof}
If $P(t)=\prod_jP_j(t)$ with pairwise invertible
resultants, B\'ezout identities produce polynomial
idempotents in $z$. They split $E=\bigoplus_jE_j$,
both fields, and the section. The construction is
functorial over the base, including nilpotent bases.
It decomposes the target of the map
$\OO\to\bigoplus_jF_j$, preserving its single framed source.

Put $S_K=\Tot_C(K_C)$ and let $G_j$ be the surface
projection of $F_j$. Let $T$ be the factorization base and let
$\pi_S:S_K\times T\to T$, $\pi_X:X_1\times T\to T$
be the projections. For two distinct packets set
\[
 C_{ij}=R\pi_{S,*}R\mathcal Hom_{S_K\times T}(G_i,G_j),
 \qquad A_{ij}=z_j(-)-(-)z_i:C_{ij}\to C_{ij}.
\]
The B\'ezout identity contracts the sheaf-level monic
resolution, so $A_{ij}$ is an equivalence of the entire
perfect complex. Thus
\begin{equation}\label{source:cross-contraction}
 D_{ij}:=\fib(A_{ij})
       =R\pi_{X,*}R\mathcal Hom_{X_1\times T}(F_i,F_j)
\end{equation}
is canonically contractible in every degree.

We describe the orientation map explicitly. For the
surface framing half use the determinant of
\[
 \fib\bigl(R\pi_{S,*}R\mathcal Hom_{S_K\times T}(G,G)
                         \longrightarrow R\pi_{S,*}G\bigr).
\]
Its filtration under $G=G_1\oplus G_2$ has the two
framed diagonal terms and the off-diagonal terms
$C_{12},C_{21}$. The filtration retains the section
differential coupling these terms. Surface duality identifies
$C_{21}=C_{12}^\vee[-2]$, and the physical paired
triangle of Section~\ref{sec:physical} identifies
$D_{21}=D_{12}^\vee[-3]$ with the same trace form.
Over the coprime factorization chart, write $\mathfrak P$ and
$\mathfrak P_j$ for the formal physical enhancements of the total
object and its $j$th packet. Let
$\Psi:\mathfrak P_1\times\mathfrak P_2\to\mathfrak P$ be the
gluing equivalence inverse to B\'ezout decomposition.
The product denotes the coprime open in the absolute packet-moduli
product, completed in all deformation and parameter directions.
The relative Hom complexes above are evaluated on the test base $T$.
Let $M,M_j$ be their surface-half determinant lines and
$o,o_j$ their orientation square maps.
The graded determinant double-triangle identity gives
\[
 \Psi^*M\simeq(M_1\boxtimes M_2)\otimes\det D_{12}.
\]
The canonical acyclic trivialization
$\tau_{12}:\det D_{12}\to\OO$ is represented by the graded
determinant $\det A_{12}$ under
$\det D_{12}=\det C_{12}\otimes(\det C_{12})^{-1}$.
The root comparison in the direction of
Proposition~\ref{phys:orientation-square} is therefore
\[
 \gamma_{12}=(\id\otimes\tau_{12})^{-1}:
 M_1\boxtimes M_2\longrightarrow\Psi^*M.
\]
The cross summand of the cotangent complex is
\[
 D_{12}^{\vee}[-1]\oplus D_{21}^{\vee}[-1]
       \simeq D_{12}^{\vee}[-1]\oplus D_{12}[2].
\]
Each summand has determinant $\det D_{12}$, and the derivative
contracts the cross determinant by $\tau_{12}^{\otimes2}$.
In a local free presentation this is the graded comparison for
the cross Hessian
\[
  \begin{pmatrix}0&A_{12}^{\mathsf t}\\ A_{12}&0\end{pmatrix}.
\]
The cohomological shifts are those inherited from $C_{12}$.
The possible cross-block sign is $(-1)^{\chi(C_{12})}=1$,
by the even Euler characteristic in \eqref{source:packet-euler-parity} below.
Consequently
\begin{equation}\label{source:packet-orientation-square}
 o_1\boxtimes o_2
 =\det(d\Psi^*)\circ\Psi^*o\circ\gamma_{12}^{\otimes2},
 \qquad
 d\Psi^*:\Psi^*\mathbb L_{\mathfrak P}
       \longrightarrow\mathbb L_{\mathfrak P_1\times\mathfrak P_2}.
\end{equation}
Lemma~\ref{source:packet-excision} identifies the original
algebraic $d$-critical sections for this same gluing map.
The paired determinant comparison above is its derivative
comparison, with the algebraic root $\gamma_{12}$ and square
\eqref{source:packet-orientation-square}.
Consequently it identifies the original oriented
vanishing-cycle coefficients.

Refining into more packets uses direct sums of the same
cross complexes. Exact-filtration coherence of graded
determinants and their canonical acyclic trivializations
give all regrouping maps. The common-source terms can also be
seen directly in \eqref{phys:hom-differential}. Put
$B_{ij}=\theta_j(-)-(-)\theta_i$ on its field slots.
On an ordinary stable pair the off-diagonal relation is
$-A_{ij}a_{ij}+B_{ij}b_{ij}+s_jv_i$. Use the changes
\[
 \begin{split}
 a'_{ij}&=a_{ij}-A_{ij}^{-1}B_{ij}b_{ij}
                       -A_{ij}^{-1}(s_jv_i),\\
 u'_j&=u_j+\sum_{i\ne j}(A_{ij}^{-1}b_{ij})s_i.
 \end{split}
\]
They are unitriangular. Since $A_{ij}$ commutes with $B_{ij}$,
they separate the cross gauge and relation blocks. The opposite
operators are their negative trace adjoints; cyclicity of trace
then cancels the two source corrections in
\eqref{phys:raw-pairing}. Thus these changes have determinant one
on the chosen half and preserve the trace pairing. Their regular
coefficients on the coprime chart are obtained by differentiating
the same B\'ezout projectors and their action on the section.
They compute the derivative comparison above. The common gluing
diagram therefore gives product coherence over the whole chart.

Finally, Riemann--Roch gives
\begin{equation}\label{source:packet-euler-parity}
 \chi(C_{ij})=-2hr_ir_j,\qquad
 \kappa_j:=\chi\!\left(
   \fib(\RHom_{S_K}(G_j,G_j)\to R\Gamma G_j)\right)
       =-2hr_j^2-\chi_j\equiv\chi_j\pmod2.
\end{equation}
The opposite cross contractions have even parity. The
raw oriented DT interchange has the extra character
$(-1)^{\kappa_i\kappa_j}$. For raw degrees $p,q$,
after the normalization its exponent is
$pq+\kappa_i\kappa_j+\chi_iq+\chi_jp$.
The ordinary derived exchange of the shifted degrees
has exponent $(p+\chi_i)(q+\chi_j)$. These agree
modulo two. The fixed positive-quotient orientation
comparison is the same paired determinant comparison
in Section~\ref{sec:physical}; its opposite residue
blocks have even length and contribute no additional
permutation character. Hence the normalized packet
factorization has exactly the derived symmetric action.
\end{proof}

\subsection{Stratified descent and induction}

\begin{theorem}\label{source:target-formula}
For every rank and Euler characteristic,
\begin{equation}\label{source:physical-equality}
             [R^K_{r,\chi}]=[C_{r,\chi}].
\end{equation}
Thus \eqref{source:candidate} is the full monodromic
Hodge class identity for the original physical
stable-pair coefficients on $X_1$.
\end{theorem}

\begin{proof}
First apply the additive ordinary-input vanishing-cycle map
to the ordinary $K_0$ identity \eqref{source:positive-series}.
For its left side, perverse exactness and $EI\simeq V$ give
\[
 [E R^L_{r,\chi}]
   =\sum_j(-1)^j[V(\pH^jR^L_{r,\chi})].
\]
The perverse objects on the right are ordinary by the positive
source theorem; an ordinary derived lift of $R^L$ is unnecessary.
Spectral addition is finite and the trace potential is additive.
Higgs scaling and its degree-two Kummer cover give the required
nonzero-value local acyclicity. Proper exchange and the
heart-level symmetric Thom--Sebastiani comparison of
Proposition~\ref{app:application:prop:sym} therefore intertwine
the actual rational finite-group projectors. Equivariant tensor
filtrations extend this statement to shifts and virtual classes,
with their Koszul signs.
Proposition~\ref{source:scalar-primitive} now identifies
the result with \eqref{source:candidate}. In particular,
\eqref{source:comparison-error} becomes
\begin{equation}\label{source:candidate-error}
              [R^K_{r,\chi}]-[C_{r,\chi}]
                           \in K_0(\cI_r).
\end{equation}

Suppose \eqref{source:physical-equality} is known in
all smaller positive ranks. Stratify $U_r$ by the
multiplicities of its distinct evaluated roots. For
a multiplicity partition
$\nu=(r_1,\ldots,r_s)$, $s\geq2$, denote the stratum
by $\mathscr R_\nu$ and its ordered-root cover by
$p_\nu:\widetilde{\mathscr R}_\nu\to \mathscr R_\nu$.
This is a finite \'etale torsor under the group
$G_\nu$ permuting roots of equal multiplicity.
These covers are used separately on the root-multiplicity strata.

On $T_d$ the unique root is the regular trace
coordinate $\lambda$. Let
\[
 W_\nu=\{(x_1,\ldots,x_s)\in\prod_jT_{r_j}:
                         \lambda_i\neq\lambda_j\ (i\neq j)\}.
\]
Spectral addition with the ordered roots defines a
finite map $v_\nu:W_\nu\to\widetilde{\mathscr R}_\nu$.
It is the closed coefficient-matching locus in a
base change of the finite addition map; its image
can be proper. Proper base
change and Lemma~\ref{source:packet-product} give
the $G_\nu$-equivariant expression
\begin{equation}\label{source:packet-descent}
 p_\nu^*(R^K_{r,\chi}|_{\mathscr R_\nu})\cong
 (v_\nu)_*\!\left(
   \bigoplus_{\sum_j\chi_j=\chi}
    \left.\boxtimes_j(R^K_{r_j,\chi_j}|_{T_{r_j}})
      \right|_{W_\nu}\right).
\end{equation}
Every Euler-characteristic allocation is retained,
including summands permuted by $G_\nu$.

The coefficients $C_{r,\chi}$ have the same expression. Each of their
primitive factors lies on one scalar by
\eqref{source:scalar-vanishing}; grouping its symmetric
powers according to distinct scalar roots gives
\eqref{source:packet-descent} with $C$ in place of
$R^K$. This uses the induction identity for
finite symmetric projectors and keeps the within-root
stabilizers. Equalities within a repeated-root packet
are used on reductions, which determine the Hodge modules.

The induction hypothesis is an equality of full
Grothendieck classes, and this is sufficient here.
The tensor power of a short exact sequence has a
finite equivariant filtration whose graded terms
are induced tensor products of the subobject and
quotient. Degree shifts carry their sign
representations. Thus tensor and symmetric powers
preserve the lower-rank equalities with the full
$G_\nu$ action. Rational finite invariants are exact,
so these equalities descend through $p_\nu$.
Finite closed/open localization combines the root
strata and gives equality on all of $U_r$.
By \eqref{source:candidate-error} and
Lemma~\ref{source:error-detection}, the equality
holds globally. The initial rank has $\cI_1=0$,
which starts the induction.

All expressions are finite in each $(r,\chi)$.
Indeed stable pairs and the coefficients $C_{r,\chi}$
vanish for $\chi<a_r$; for a rank partition,
\[
 \sum_ja_{r_j}-a_r
                  =\ell\sum_{i<j}r_ir_j\geq0.
\]
Hence every $\chi_j$ in \eqref{source:packet-descent}
is bounded below and, with fixed sum, bounded above.
There are finitely many partitions and perverse
indices, completing the coefficientwise argument.
\end{proof}

\subsection{Restriction to the original nil coefficient}

Let $J_r=\operatorname{ev}_{p,r}^{-1}(t^r)\subset\cA_r^L$ and let
$N_{r,\chi}\subset P_{r,\chi}(X_1)$ be its
inverse image. It is the characteristic-nil locus
of $z$. Its coefficient is the restriction of the
original ambient coefficient,
\begin{equation}\label{source:nil-coefficient}
 K_{r,\chi}=
     \Phi_{P_{r,\chi}(X_1)}|_{N_{r,\chi}}
                         \otimes\La^\chi.
\end{equation}

The closed inclusion of this characteristic-nil locus is
\(H\)-equivariant. The orientation lift constructed using
\(q_K\) therefore makes \(K_{r,\chi}\) geometrically
\(H\)-equivariant, since it is an ambient restriction
tensored with a constant factor. No d-critical structure
or intrinsic DT coefficient on \(N_{r,\chi}\) is asserted.
The later compact localization is applied to the ambient
coefficient and its entire attracting schemes; their
identification on reductions in Section~\ref{sec:fock}
retains precisely this restriction.

The map $h_{K,\nil}$ records the canonical field
$\theta$. On reductions,
$h_{1}|_{N_{r,\chi}}=f_r|_{\lambda=0}\circ h_{K,\nil}$;
simultaneous triangularization of commuting $\theta,z$
proves this equality on geometric points, hence on
the reduced schemes. Hodge modules and their six
operations are unchanged by nilpotent thickenings.
Properness in Proposition~\ref{fock:properness} gives
the required proper base change.

\begin{corollary}\label{source:nil-identity}
Put $R^\nil_{r,\chi}=R(h_{K,\nil})_*K_{r,\chi}$.
In the coefficientwise completed Grothendieck group
of monodromic Hodge modules on the canonical Hitchin
bases,
\begin{equation}\label{source:nil-series-relative}
 \begin{split}
 1+\sum_{r,\chi}Q^rx^\chi[R^\nil_{r,\chi}]
  =\Exp_{\operatorname{add}}\!\left(
    \sum_{r\geq1}Q^r\sum_i\sum_{u,v\geq0}
       x^{i+1+u+v}
       [P_i^K[-i-2v]\otimes\TT^{v-N_r}]
                          \right).
 \end{split}
\end{equation}
After compact integration, if
\[
 Z_\nil(Q,x)=1+\sum_{r,\chi}Q^rx^\chi
                  [R\Gamma_c(N_{r,\chi},K_{r,\chi})],
\]
then
\begin{equation}\label{source:primitive-logarithm}
 [Q^r]\Log Z_\nil(Q,x)
    =\frac{x\TT^{-N_r}}{(1-x)(1-x\TT)}
        \sum_i(-x)^i[R\Gamma_c(\cA_r^{K_C},P_i^K)].
\end{equation}
Once the ordinary nil cohomology theorem
\ref{fock:nil-theorem} is proved, this last equality
is also an equality in the completed $K_0(\MHS)$.
\end{corollary}

\begin{proof}
Under finite addition, the reduced inverse image of
$J_r$ is the product of the lower $J_{r_j}$. Over a
field, each monic factor of $t^r$ is a power of $t$;
this suffices for the assertion about reductions.
Restrict
\eqref{source:candidate} by proper base change,
use \eqref{source:nil-primitive}, and identify its
closed image with the canonical Hitchin base.
This gives \eqref{source:nil-series-relative} with
the ambient restriction \eqref{source:nil-coefficient}.

Compact integration commutes with these external
products, finite proper addition, and finite
projectors. The plethystic logarithm extracts the
primitive. Summing $u,v\geq0$ gives
$x/((1-x)(1-x\TT))$ and the shift $[-i-2v]$
gives $(-1)^i$, proving
\eqref{source:primitive-logarithm} in $K_0(\MMHS)$.
The scalar primitives are ordinary by
Proposition~\ref{source:scalar-primitive}; the nil
cohomology is ordinary by Theorem~\ref{fock:nil-theorem}.
Let $e$ be the inclusion of $1$ in the auxiliary affine line,
and let $\overline J$ be the representative functor from the
monodromic quotient to $\ker R\pi_*$ constructed by the
projector in Section~\ref{phys:mmhm-section}. If
$i:\{0\}\into\A^1$ and $j:\Gm\into\A^1$, the ordinary
object $i_*F$ has representative
$F\boxtimes j_!\Q_{\Gm}[1]$ in this model. Hence
$e^*\overline J[-1]$ sends it back to $F$.
The monodromic condition gives local constancy on $\Gm$,
so the shifted fiber functor is exact, as in \cite[\S 2.1]{DM}.
For these two ordinary endpoints it is therefore a
left inverse to the ordinary embedding. It proves
injectivity of the induced map on their Grothendieck
groups and returns the equality to $K_0(\MHS)$.
The multiplicative operations take place in $\MMHM$,
and the exact fiber functor recovers the two ordinary endpoints.
\end{proof}

\section{The fixed loci and their cohomology}
\label{sec:fock}

We now compute the second endpoint of the comparison. Throughout this
section $X=X_1=\Tot_C(K_C\oplus\OO_C)$, with fiber coordinates
$(\theta,z)$ and the volume-preserving action
\begin{equation}\label{fock:antidiagonal}
 H:\ (\theta,z)\longmapsto(u\theta,u^{-1}z).
\end{equation}
Retain the characteristic-nil locus $N_{r,\chi}$ and its ambient
coefficient $K_{r,\chi}$ from \eqref{source:nil-coefficient}.

For a partition $\lambda$, denote by $Z_\lambda$ the monomial
thickening of the zero section with basis $z^i\theta^j$ indexed by
the boxes $(i,j)$ of $\lambda$, using zero-based row and column indices.
Put
\begin{equation}\label{fock:dualizing-module}
 \omega_\lambda=\Hom_C(\OO_{Z_\lambda},K_C),\qquad
 D_{\lambda,d}=\Quot^{H}_{Z_\lambda}(\omega_\lambda,d).
\end{equation}
Here $\omega_\lambda$ is the dualizing module of $Z_\lambda$.
The integer $a$ is the $H$-localization index relative to the
baseline pair $\OO_X\to\OO_{Z_\lambda}$.
It is locally constant on $D_{\lambda,d}$.
Write $D_{\lambda,d,a}$ for its pieces,
$f_{d,a}:D_{\lambda,d,a}\to\Sym^d C$ for the support map, and
\begin{equation}\label{fock:relative-object}
 L_{\lambda,d}=\bigoplus_a Rf_{d,a,*}
           \bigl(\Phi_{d,a}\otimes\La^a[d]\bigr).
\end{equation}
Here the enhancement and $\Phi_{d,a}$ are inherited from the fixed
problem for physical stable pairs. Write $U_{C,\lambda}$ for its
baseline point coefficient and retain the unit $\epsilon_{C,\lambda}$
fixed in Section~\ref{sec:physical}. Local comparisons first use
$\Phi_{d,a}\otimes U_{C,\lambda}^{-1}$ and then restore the absolute
coefficient by \eqref{phys:absolute-coefficient}. The identification
with a Quot scheme in \eqref{fock:dualizing-module} concerns its truncation.

For integers $r_b\geq0$, indexed by $b\in\lambda$, set
\begin{gather}
 d(\mathbf r)=\sum_bh_br_b,\quad R(\mathbf r)=\sum_br_b,\quad
 A(\mathbf r)=\sum_b(a_b+1)r_b,\quad
 L(\mathbf r)=\sum_bl_br_b,\label{fock:occupancy}\\
 e_b=l_b-a_b-1,\qquad E(\mathbf r)=\sum_be_br_b,\qquad
 C_{\mathbf r}=\prod_{b\in\lambda}\Sym^{r_b}C.
 \nonumber
\end{gather}
The map
\begin{equation}\label{fock:finite-support-map}
 \mu_{\mathbf r}:C_{\mathbf r}\longrightarrow\Sym^{d(\mathbf r)}C,
 \qquad (D_b)_b\longmapsto\sum_bh_bD_b
\end{equation}
is finite: it is proper and has only finitely many allocations of each
support multiplicity in a fiber.

\begin{theorem}\label{fock:relative-theorem}
The complex $L_{\lambda,d}$ is pure of intrinsic weight $d$.
For each $k$ there is a noncanonical isomorphism of pure perverse
monodromic Hodge modules
\begin{equation}\label{fock:perverse-formula}
 \pH^k L_{\lambda,d}\simeq
 \bigoplus_{\substack{d(\mathbf r)=d\\R(\mathbf r)-2A(\mathbf r)=k}}
  (\mu_{\mathbf r})_*\Q_{C_{\mathbf r}}[R(\mathbf r)]
                   \otimes\Th^{E(\mathbf r)}.
\end{equation}
Equivalently, the following identity holds in the full Grothendieck
group with its symmetric-power operations:
\begin{equation}\label{fock:relative-series}
 \sum_{d\geq0}v^d[L_{\lambda,d}]
 =\Sym_{\operatorname{add}}\!\left(
   \sum_{b\in\lambda}v^{h_b}(\delta_{h_b})_*\Q_C
                       \otimes\Th^{e_b}[2(a_b+1)]\right),
\end{equation}
where $\delta_j:C\to\Sym^j C$ sends $p$ to $jp$.
\end{theorem}

\begin{theorem}\label{fock:nil-theorem}
For positive curve rank $r$, write $\norm{\lambda}^2=\sum_i\lambda_i^2$ and
$d_\lambda=\chi+h\norm{\lambda}^2$. For every $j$ there is a
noncanonical isomorphism of ordinary pure Hodge structures
\begin{equation}\label{fock:nil-cohomology}
 H_c^j(N_{r,\chi},K_{r,\chi})\simeq
 \bigoplus_{\substack{\lambda\vdash r\\d_\lambda\geq0}}
 \ \bigoplus_{d(\mathbf r)=d_\lambda}
 H^{j-2L(\mathbf r)}(C_{\mathbf r},\Q)(-L(\mathbf r)).
\end{equation}
The weight of each summand is $j$. The auxiliary monodromy is the
identity and its nilpotent part is zero.
\end{theorem}

\subsection{The fixed functor}

The support of a compact pure one-dimensional sheaf on $X$ is finite
over $C$: it is proper and affine over $C$, and a fiber cannot contain
a positive-dimensional proper subscheme of an affine plane. Its
pushdown is a vector bundle, since curve torsion would give a
zero-dimensional subsheaf. The fiberwise vector-bundle criterion gives
the same assertion for flat Artin families.

The section of a stable pair fixes its equivariant structure uniquely.
At the generic point of $C$ it is cyclic, also over an Artin base by
Nakayama's lemma. Its annihilator is a point of
$\Hilb^r(\A^2)^H$. Each difference-weight summand of
$\C[\theta,z]$ is a rank-one module over $\C[\theta z]$.
An $H$-homogeneous ideal of finite colength is supported at the
origin, so each such summand is a power submodule in $\theta z$.
This gives the monomial ideals indexed by partitions.
Let $t_1,t_2$ be the geometric tangent characters of $(z,\theta)$.
At a partition ideal the two tangent characters attached to a box
are \cite[Proposition 3.19]{NakajimaMore}
\begin{equation}\label{fock:hilbert-hook-tangent}
 t_1^{-l_b}t_2^{a_b+1},\qquad
 t_1^{l_b+1}t_2^{-a_b}.
\end{equation}
For $(t_1,t_2)=(u^{-1},u)$ their weights are $h_b,-h_b$.
Thus the fixed tangent is zero. A local Artinian ring with
$\mathfrak m/\mathfrak m^2=0$ is the ground field, so this fixed
Hilbert scheme is reduced. On each connected Artin base, the
generic annihilator is consequently one constant partition ideal.

Every element of this ideal annihilates the pushdown after passing to
the generic point of $C$. Multiplication by a nonzero curve function
is injective on a vector bundle over an Artin base. Hence it
annihilates the whole sheaf. We obtain
\begin{equation}\label{fock:pair-extension}
 0\longrightarrow\OO_{Z_\lambda}\longrightarrow F
      \longrightarrow Q\longrightarrow0.
\end{equation}
The quotient is finite and flat over the base, by the fiberwise
injection criterion applied to the two curve bundles. Curve duality
sends \eqref{fock:pair-extension} to a length-$d$ quotient of
$\omega_\lambda$. Conversely, the kernel of a finite flat quotient
of $\omega_\lambda$ is a curve bundle and duality recovers
\eqref{fock:pair-extension}. These operations commute with base
change. They identify the fixed moduli functor with
\eqref{fock:dualizing-module} on all ordinary Artin bases, with the
physical enhancement retained as specified above.

Use $\mathbf P^1$ as a reference curve and restrict the support of
the defect to its affine coordinate $t$. The second volume-preserving
torus is
\begin{equation}\label{fock:second-torus}
 R:\ (t,\theta,z)\longmapsto(vt,v^{-1}\theta,z).
\end{equation}
The dualizing module has a basis
\begin{gather*}
 M=\bigoplus_{(i,j)\in\lambda}\C[t]e_{ij},\qquad
 \theta e_{ij}=e_{i,j-1},\qquad ze_{ij}=e_{i-1,j},\\
 \wt_{H,R}(t)=(0,-1),\qquad
 \wt_{H,R}(e_{ij})=(j-i,-j-1).
\end{gather*}
The last $-1$ is the dualizing $K_C$ factor. On this affine reference
problem let $T_3=(\Gm)^3$ scale $(z,\theta,t)$ independently.
The subgroup $H\times R$ is its volume-preserving subtorus, and
$T_3/(H\times R)$ is the residual one-dimensional torus.
A $T_3$-fixed kernel has the form
$\bigoplus t^{m_{ij}}\C[t]e_{ij}$, where the nonnegative heights
$m_{ij}$ weakly increase to the right and down.

\begin{lemma}\label{fock:fixed-reduced}
The common $H,R$-fixed points of the length-$d$ Quot scheme are the
finitely many such height arrays of total size $d$. Their physical
fixed tangent complexes are acyclic, and their normalized coefficients
are $\Q$.
\end{lemma}
\begin{proof}
An invariant Quot tangent map $K\to M/K$ must have the form
\begin{equation}\label{fock:quot-tangent}
 t^{m_{ij}}e_{ij}\longmapsto
 \sum_kc_{ij,k}t^{m_{ij}-k}e_{i+k,j+k},
 \qquad 0\leq m_{ij}-k<m_{i+k,j+k}.
\end{equation}
For $k\leq0$ the displayed inequality contradicts monotonicity.
For $k>0$ apply $\theta$. Every target term remains nonzero after
this operation: its new box lies in $\lambda$ and its height is at
least $m_{ij}$. Thus the coefficient propagates to column $j-1$.
At column zero the source has zero $\theta$-image whereas every
target still survives; the coefficient is zero. Induction on $j$
proves $\Hom(K,M/K)^{H,R}=0$.

A common fixed quotient is supported at $d[0]$ and is killed by
$t^d$, by Cayley--Hamilton. It lies in a projective finite-module
Quot fiber. The residual torus has a limit there, which is monomial.
A nonconstant residual orbit would have positive-dimensional closure
through this limit, contradicting the vanishing of its fixed tangent.
This proves the classification and reducedness.

Differentiating the Artin-family identification above identifies the
invariant tangent with $\Ext^1(I,I)_0^{H,R}$. Stability kills the
trace-free $\Ext^0$, and proper-support Calabi--Yau duality kills
the invariant $\Ext^2$ and $\Ext^3$. The derived fixed tangent is
therefore acyclic. For $d=0$ the same assertion follows before taking
curve cohomology: the trace-free local self-Ext complex of the
partition ideal has only the nonzero hook characters in
\eqref{fock:hilbert-hook-tangent}. At each such rigid point, the
point-chart calculation and calibrated point-unit convention of
Section~\ref{sec:physical} identify its normalized coefficient with
$\Q$. This does not assert acyclicity of the surface half or derive
an absolute point unit from the four-Hom ratio.
\end{proof}

\subsection{Closed attracting filtrations and punctual purity}

We use the compact form of oriented hyperbolic localization. For a
torus action $\mu$, write $i^+:Y^+\to Y$ and $p^+:Y^+\to Y^0$.
With the orientation from Section~\ref{sec:physical}, it is
\begin{equation}\label{fock:compact-localization}
 p^+_!(i^+)^*\Phi_Y\simeq\Phi_{Y^0}\otimes\La^{I_\mu}.
\end{equation}
Here $I_\mu$ is the index of
Proposition~\ref{phys:integral-localization}, namely
\[
 (\rk^+H^0T_Y-\rk^-H^0T_Y)
       -(\rk^+H^{-1}T_Y-\rk^-H^{-1}T_Y).
\]
This is the localization theorem for the inverse action in the
convention $p_*\eta^!$ of \cite{KPS}. On a smooth zero-potential chart the index is
$d_+-d_-$. Compact contraction contributes $\La^{2d_+}$, the ambient normalization
contributes $\La^{-d_0-d_+-d_-}$, and the fixed normalization is
$\La^{-d_0}$. Their quotient is exactly the exponent in
\eqref{fock:compact-localization}. The chart maps, orientation
torsors, and their descent in $\MMHM$ were fixed in
Sections~\ref{sec:physical} and~\ref{phys:mmhm-section}.

\begin{lemma}\label{fock:closed-filtration}
Let $Y$ be a finite-type separated $\Gm$-scheme, let $V$ be an
affine representation of strictly positive weights, and suppose that
$Y\to V$ is proper and equivariant. If $Y$ has a linearized ample
line bundle, it has a finite closed filtration whose differences are
entire attracting schemes over open-and-closed unions of fixed
components. The identification of each difference with its attracting
functor holds on arbitrary ordinary bases; it does not assert that
every family of points of $Y$ admits a limit.
\end{lemma}
\begin{proof}
A power of the ample line gives a relative projective embedding.
Choose homogeneous generators of the finite equivariant module
defining it. Their free cover yields a closed equivariant embedding
$Y\into\mathbf P(W)\times V$ for a finite-dimensional representation
$W$. Order its distinct weights $w_1<\cdots<w_s$ and intersect $Y$
with
$\mathbf P(\bigoplus_{w\geq w_i}W_w)\times V$.
These intersections form a descending closed filtration.
In the $i$th difference, the weight-$w_i$ projective coordinates
generate the unit ideal and the lower coordinates vanish. The
extension of the orbit is explicitly
\begin{equation}\label{fock:orbit-extension}
 ([v_w],v)\longmapsto([t^{w-w_i}v_w],t\cdot v).
\end{equation}
It lies in $Y$ over every ordinary ring: each defining equation
vanishes after inverting $t$, and $R[t]\to R[t,t^{-1}]$ is injective.

Conversely, take an equivariant extension with limit in the
weight-$w_i$ fixed block. Locally on its base a weight-$w_i$
coordinate is nonzero at zero. The inverse image of the complement
of its invariant projective chart is closed, invariant, and disjoint
from zero. Any nonzero geometric orbit in it would specialize to
zero, so it is empty. In this chart a coordinate of relative weight
$k$ is a polynomial $a(t)$ satisfying $a(st)=s^ka(t)$. Comparing
coefficients over $R[t,s,s^{-1}]$ gives $a(t)=t^ka(1)$ for $k\geq0$
and $a(t)=0$ for $k<0$. Thus the extension is exactly
\eqref{fock:orbit-extension}. Separatedness gives uniqueness.
The intersections of the fixed locus with the distinct projective
weight blocks are open and closed. This proves the assertion.
\end{proof}

For the Quot problem on $\A^1$, let $p(t)$ be the characteristic
polynomial of the support. A quotient is killed by $p(t)$ and is
therefore a quotient of the vector bundle $M/p(t)M$. Stability of the
kernel under $t,\theta,z$ is a closed incidence condition in the
rank-$d$ quotient Grassmannian. On that locus, for the universal
quotient $Q$, impose every coefficient of
$\det(s-t|_Q)=p(s)$. These are closed equations over every ordinary
base. Taking the closed $H$-fixed subscheme and the open-and-closed
index-$a$ pieces preserves projectivity. Consequently the support
map to $\Sym^d\A^1$ is projective. The monomial basis supplies a
linearization; the base weights are $1,\ldots,d$.

Pure polarizable monodromic Hodge modules are semisimple. One can see
this directly in the weight-stable Serre quotient defining
$\MMHM$ \cite[Section 2.1, Definition 2.7]{DM}: a pure quotient
object of weight $w$ has the pure ambient lift $\Gr^W_w M$.
The latter is semisimple \cite[(4.5.3)]{SaitoMHM}, and its image
under an exact Serre quotient remains semisimple. This also splits the
same-weight extensions used in the punctual purity argument.

Lemma~\ref{fock:closed-filtration} and
Lemma~\ref{fock:fixed-reduced} apply. Each compact attracting layer
has coefficient $\La^{I_R}$, whose only cohomology has degree and
intrinsic weight $I_R$. In the localization long exact sequence the
boundary maps go between pure weights differing by one, and hence
vanish. Strictness of weights gives
\begin{equation}\label{fock:affine-purity}
 H_c^j(D_{\lambda,d,a}(\A^1),\Phi_{d,a})
       \text{ is a sum of copies of }\Th^j.
\end{equation}

The untwisted coefficient \(\Phi_{d,a}\) is monodromically
Verdier self-dual. The \(R\)-equivariant square root
\(\det(B_G^H)\) constructed above, with the transported
square map and equivariant point units, gives an
\(R\)-equivariant normalized DT coefficient on the reference
fixed enhancement. The affine support open and its index-\(a\)
pieces are invariant, and the support map \(f\) is equivariant.
Thus the proper direct image \(Rf_*\Phi_{d,a}\), including
its kernel representative with auxiliary variable fixed,
is geometrically \(R\)-equivariant. Apply the positive-base
contraction of \cite[Lemma 6]{Braden} to this
direct image. Proper base change then identifies ordinary
cohomology with the cohomology of its punctual fiber at $d[0]$,
with the restricted ambient coefficient. If $D_{\mathrm{punct}}$
denotes that fiber, these identifications are
\[
 R\Gamma(D_{\mathrm{punct}},\Phi_{d,a}|_{D_{\mathrm{punct}}})
 \simeq R\Gamma(D_{\lambda,d,a}(\A^1),\Phi_{d,a})
 \simeq R\Gamma_c(D_{\lambda,d,a}(\A^1),\Phi_{d,a})^\vee.
\]
Thus degree $j$ on the punctual fiber is dual to compact degree
$-j$. Formula~\eqref{fock:affine-purity} makes it a sum of $\Th^j$.

\subsection{Indices and the diagonal hook identity}

We compute the index in arbitrary shape. Let $L_c$ be the number of
boxes of content $c=j-i$. Index rows from zero and extend the
partition by $\lambda_i=0$ for $i\geq\ell(\lambda)$. Put
\begin{equation}\label{fock:maya}
 \mathcal B_\lambda=\{\lambda_i-i-1:i\geq0\},\quad
 \sigma(c)=\begin{cases}1&c\in\mathcal B_\lambda,\\-1&c\notin\mathcal B_\lambda,
             \end{cases}\quad
 d_c=\sum_{j-i=c}m_{ij}.
\end{equation}
Use geometric tangent characters $(t_1,t_2,t_3)$ for $(z,\theta,t)$.
Their restrictions to $H,R$ are
$(u^{-1},uv^{-1},v)$, so a monomial
$t_1^{d_1}t_2^{d_2}t_3^{d_3}$ has lexicographic weight
$(d_2-d_1,d_3-d_2)$.
Set
\begin{gather*}
 \kappa=t_1t_2t_3,\quad \mathsf Z_\lambda=\sum_{(i,j)\in\lambda}t_1^{-i}t_2^{-j},\\
 \mathsf Z_m=\sum_{(i,j)\in\lambda}\sum_{\alpha=1}^{m_{ij}}
                   t_1^{-i}t_2^{-j}t_3^\alpha.
\end{gather*}
The bar inverts characters. Put
$P=(1-t_1)(1-t_2)(1-t_3)$. The three-variable Koszul resolution
gives $\chi(A,B)=\overline A BP$ on finite-support differences.
For the stable-pair class $I=\OO-F$, expansion of
$-\chi(I,I)_0$ gives
\[
 V(F)=F-\kappa\overline F-PF\overline F.
\]
Indeed, the trace-free part removes $\chi(\OO,\OO)$, while
$\chi(\OO,F)=F$ and Serre duality gives
$\chi(F,\OO)=-\kappa\overline F$.
The baseline and modified characters are
\[
 F_0=\frac{\mathsf Z_\lambda}{1-t_3^{-1}},\qquad F=F_0+\mathsf Z_m.
\]
Subtracting before evaluating characters gives
\[
 V(F)-V(F_0)=\mathsf Z_m-\kappa\overline{\mathsf Z_m}
 -P\bigl(F_0\overline{\mathsf Z_m}+\overline{F_0}\mathsf Z_m
                         +\mathsf Z_m\overline{\mathsf Z_m}\bigr).
\]
Use $(1-t_3)F_0=-t_3\mathsf Z_\lambda$ and
$(1-t_3)\overline{F_0}=\overline{\mathsf Z_\lambda}$ to obtain the finitely
supported character
\begin{align}\label{fock:virtual-character}
 v_m={}&\mathsf Z_m-\kappa\overline{\mathsf Z_m}\\[-2mm]
 &-(1-t_1)(1-t_2)
 \bigl(-t_3\mathsf Z_\lambda\overline{\mathsf Z_m}
       +\overline{\mathsf Z_\lambda}\mathsf Z_m+(1-t_3)\mathsf Z_m\overline{\mathsf Z_m}\bigr).
 \nonumber
\end{align}
Every term is a finite-support difference of Hom complexes.
On $H\times R$, Calabi--Yau duality writes the virtual tangent as
$\Ext^1-(\Ext^1)^\vee$ after removing automorphisms.
Let $\sgn_{\mathrm{lex}}(\omega)$ be the sign of the first nonzero
coordinate of $\omega$, and zero at $(0,0)$. If $c_\omega$
is the coefficient of the weight $\omega=(\omega_1,\omega_2)$
in $v_m$, the changes from the baseline indices are therefore
\begin{align*}
 I_{H,R}(m)-I_{H,R}(0)
   &=\tfrac12\sum_\omega c_\omega\sgn_{\mathrm{lex}}(\omega),\\
 I_H(m)-I_H(0)
   &=\tfrac12\sum_\omega c_\omega\sgn(\omega_1).
\end{align*}
The zero-$H$ part supplies $I_R$, so $I_{H,R}=I_H+I_R$.
In the calculation below all indices are measured relative to the
baseline. Abbreviate $\sgn(D,e)=\sgn_{\mathrm{lex}}(D,e)$ and define
\begin{align*}
 A(D,e)={}&\sgn(D,e)-\sgn(D-1,e)\\
         &-\sgn(D+1,e-1)+\sgn(D,e-1).
\end{align*}
It vanishes outside $D=-1,0,1$; at these
three values it equals, respectively,
$-1-\sgn(e-1)$, $\sgn(e)+\sgn(e-1)$, and $1-\sgn(e)$.
For a legal height increase at $(i,j)$, put $\alpha=m_{ij}+1$,
$c=j-i$, and $q=t_1^{-i}t_2^{-j}t_3^\alpha$.
Replacing $\mathsf Z_m$ by $\mathsf Z_m+q$ in \eqref{fock:virtual-character} gives
\begin{align*}
 \Delta v={}&q-\kappa\overline q\\
 &-(1-t_1)(1-t_2)
 \bigl[-t_3\mathsf Z_\lambda\overline q+\overline{\mathsf Z_\lambda}q
 +(1-t_3)(q\overline{\mathsf Z_m}+\mathsf Z_m\overline q+1)\bigr].
\end{align*}
Pair opposite weights in the half-sign evaluation. For the box
$(l,k)$ put $D=k-l-c$ and $e=\alpha+j-k$. Its baseline contributes
$-A(D,e)$, and its occupied levels contribute
\[
 \sum_{\beta=1}^{m_{lk}}
   \bigl(-A(D,e-\beta)+A(D,e-\beta+1)\bigr)
   =A(D,e)-A(D,e-m_{lk}).
\]
The term $q-\kappa\overline q$ contributes
$\sgn(-c,\alpha+j)$, and the constant term $-P$ contributes $1$.
Adding these contributions gives
\begin{equation}\label{fock:index-increment}
 \Delta I=\sgn(-c,\alpha+j)+1
   -\sum_{(l,k)\in\lambda}A(k-l-c,\alpha+j-k-m_{lk}).
\end{equation}
On diagonal $c$, columns below, equal to, and above $j$ contribute
$2,1,-2$. On diagonal $c+1$, only columns above $j$ contribute,
each $2$; on diagonal $c-1$, only columns below $j$ contribute,
each $-2$. These statements include the endpoint signs $0,1$ and
follow from the legal-increment inequalities for southeast and
northwest heights. If $s=\min(i,j)$, the four counts are
$s,L_c-1-s,L_{c+1}-s-\mathbf1_{c<0},s+\mathbf1_{c>0}$.
Thus the sum in \eqref{fock:index-increment} is
\begin{equation}\label{fock:kernel-sum}
 1+2(L_{c+1}-L_c)+2\mathbf1_{c=0}.
\end{equation}
Counting row endpoints gives
$L_c-L_{c+1}=\mathbf1_{c\in\mathcal B_\lambda}-\mathbf1_{c<0}$.
Since $\alpha+j>0$, \eqref{fock:index-increment} reduces to
$\Delta I=\sigma(c)$.

Restricting \eqref{fock:virtual-character} to $H$ kills its quadratic
term in $\mathsf Z_m$. A legal increment has difference
$F_c(u)-F_c(u^{-1})$, with
\[
 F_c(u)=u^{-c}\bigl(1-(1-u^{-1})(1-u)\overline{\mathsf Z_\lambda}\bigr).
\]
The kernel $2\sgn(D)-\sgn(D-1)-\sgn(D+1)$ is supported at
$D=-1,1$ with values $-1,1$. Therefore
\begin{align}
 \Delta I_H&=\sgn(-c)+L_{c-1}-L_{c+1}
       =\tfrac12\bigl(\sigma(c-1)+\sigma(c)\bigr),\nonumber\\
 I_H&=\tfrac12\sum_cd_c\bigl(\sigma(c-1)+\sigma(c)\bigr),\quad
 I_R=\tfrac12\sum_cd_c\bigl(\sigma(c)-\sigma(c-1)\bigr).
 \label{fock:two-indices}
\end{align}
The first index is constant on each graded-dimension component.
Passing from compact affine cohomology to punctual cohomology changes
$I_R$ to $-I_R$. After the factor $\La^a[d]$ in
\eqref{fock:relative-object}, the punctual exponent and degree are
\begin{equation}\label{fock:punctual-indices}
 J=I_H-I_R=\sum_cd_c\sigma(c-1),\qquad \text{degree}=J-d.
\end{equation}

We use the diagonal-trace rim-hook identity
\cite[Theorem 0.2 and Section 6]{Sulzgruber}. In the present notation
it asserts that reverse plane partitions are enumerated, with their
individual diagonal sums, by independently repeated rim hooks. The
hook of a box of content $c$, arm $a$, and leg $l$ occupies the
diagonal interval $[c-l,c+a]$. That interval contains $l+1$ Maya
members and $a$ nonmembers; its right endpoint is a member and the
preceding left endpoint is a nonmember. Hence
\begin{equation}\label{fock:hook-index}
 \sum_{v=c-l}^{c+a}\sigma(v-1)=l-a-1=e_b,
 \qquad e_b-h_b=-2(a_b+1).
\end{equation}
Equations \eqref{fock:punctual-indices}--\eqref{fock:hook-index}
and the already proved punctual purity determine a noncanonical
isomorphism of the punctual graded Hodge object with the symmetric
object on the generators
\begin{equation}\label{fock:punctual-generators}
 v^{h_b}\Th^{e_b}[2(a_b+1)],\qquad b\in\lambda.
\end{equation}
The intrinsic weight $k+d$ separates degree $k$ before any global
symmetric-power operation is taken.

\subsection{Moving support and finite symmetric actions}

The punctual calculation must descend with its Hodge structure and
its finite permutation actions. Let $x,y$ be two \'etale
coordinates on an open set $U\subset C$. On a neighborhood $V$ of
the diagonal in $U_t\times U_p$, discard the other sheets of the
two \'etale equivalence relations. Then
\[
 X=x(t)-x(p),\qquad Y=y(t)-y(p)=Xv(t,p),
\]
where $v$ is a unit. Over $B=U_p\times\A^1_s$ form
\begin{equation}\label{fock:coordinate-dnc}
 W=\Spec\bigl(\OO(V)[s,\tau]/(X-s\tau)\bigr),
 \qquad \upsilon=\tau v(t,p).
\end{equation}
It has two \'etale maps to $\A^1_\tau\times B$ and
$\A^1_\upsilon\times B$. At $s=1$ they are the original coordinate
maps; at $s=0$ their ratio is the linear change
$\upsilon=(dy/dx)(p)\tau$. Cotangent lifting preserves the relative
threefold volume and the transverse monomial module. More explicitly,
write $\upsilon=f(\tau)$ and $\gamma=f'(\tau)$. The induced dualizing-module
map sends
\[
 e_{ij}^{(\upsilon)}\longmapsto\gamma^{j+1}e_{ij}^{(\tau)},
 \qquad \theta_{\upsilon}=\gamma^{-1}\theta_{\tau}.
\]
It intertwines both transverse operators, since the $\theta_{\upsilon}$-image
of the displayed vector is $\gamma^je_{i,j-1}^{(\tau)}$, and the $z$-image
is $\gamma^{j+1}e_{i-1,j}^{(\tau)}$. These are unit changes of bases over
every ordinary base and after every finite coordinate truncation.
For a fixed $d$, the support-cycle fiber $d$ times the distinguished
section is the constant punctual Quot scheme over $B$. This holds on
arbitrary ordinary bases, including nonreduced ones. To check the
full fiber equations for $d>0$, let $Q$ be the finite locally free rank-$d$
quotient over a commutative $\C$-algebra $R$, and let $T$ denote
the action of a section coordinate. The fiber is defined by
$\det(u-T)=u^d$. Newton identities give
$\operatorname{tr}(T^k)=0$ for $1\leq k\leq d$, and
Cayley--Hamilton gives $T^d=0$, hence the same trace vanishing for
all $k\geq1$. A coordinate change fixing the section has the form
$f(t)=t\,v(t)$ with $v(0)$ a unit, and can be truncated modulo $t^d$.
Every positive power of $f(T)$ is a linear combination of positive
powers of $T$. Its traces therefore vanish, and Newton identities
give $\det(u-f(T))=u^d$. The truncated formal inverse of $f$ gives
the inverse construction with the same property. These operations
are natural under base change and identify the entire
characteristic-coefficient fiber, not only its geometric points.
For $d=0$ the assertion is tautological. Formal \'etaleness now
identifies the two punctual Quot functors over $B$.

The supported fixed-determinant gluing construction in
Proposition~\ref{phys:parameter-square} applies to these two maps. On the
completed parameter ring
$R=\C[[p-p_0,s-s_0]]$ its reference branch is constant.
The full-parameter calculation there gives equality of the two
potentials modulo the square of the common critical ideal, for these
same maps. Its algebraic four-Hom map on the relative roots has
square equal to the determinant of the same cotangent derivative.
Faithful flatness therefore identifies the existing baseline-relative
oriented critical structures over $B$. Tensor this map with
$\id_{K_B}$ to retain the smooth-base factor. Both coordinate maps
use the same reference baseline, whose comparison is the identity;
comparison with a different global curve uses the separate units
in \eqref{phys:absolute-coefficient}.

Proper pushforward of the punctual comparison gives a map between
pullbacks of one punctual cohomology complex over $U\times\A^1$.
Pullback from $U$ is fully faithful, by the affine-line cohomology
adjunction. The two endpoint maps are equal. At $s=0$ this is the
linear coordinate action. The relative orientation map, with the
identity on this common baseline, gives an action over $\Gm$.
Its induced maps on cohomology
objects are morphisms of constant variations. They equal the identity
at $1$, and hence everywhere on the connected group. Thus all moving
coordinate transitions are identity on the punctual Hodge variations.

On an ordered configuration space the finite defect decomposes
canonically by support idempotents, also over nilpotent bases:
$T=\bigoplus_iT_i$. Use a single baseline $G_0$ and the triangles
$G_0\to G_i\to T_i$. Put
\[
 M(G)=\det\fib\bigl(\RHom_{S_K}(G,G)
                         \longrightarrow R\Gamma(S_K,G)\bigr).
\]
Use the equivariant surface and transported orientation of
Lemma~\ref{phys:supported-determinant}. The following grid is
\(H\)-equivariant before taking determinants. Its weight-zero
part compares the fixed orientations; its moving parts supply
the index and permutation factors below.
The supported Hom and section triangles give the line map
\begin{equation}\label{fock:baseline-factorization}
 M(G)M(G_0)^{-1}\simeq
       \bigotimes_i\bigl(M(G_i)M(G_0)^{-1}\bigr).
\end{equation}
The cross complexes $\RHom(T_i,T_j)$ vanish canonically for $i\ne j$;
the volume trace splits by the same idempotents. Taking weight zero
before determinants gives the comparison of relative oriented roots,
with the determinant functor's regrouping maps. The merge morphism is
\'etale on the labeled branch, since the idempotents lift uniquely
over infinitesimal extensions. If there are $n$ packets, the resulting
coefficient comparison on that branch, before removing the baseline, is
\begin{equation}\label{fock:coefficient-factorization}
 \Phi_G\simeq
 \left(\boxtimes_{i=1}^n\Phi_{G_i}\right)
                   \otimes U_{C,\lambda}^{\otimes(1-n)}.
\end{equation}
Apply the fixed unit $\epsilon_{C,\lambda}$ to this remaining point
factor. Thom--Sebastiani associativity and
$(1-k)+\sum_{i=1}^k(1-n_i)=1-\sum_i n_i$ make this compatible
with regrouping into $k$ groups of $n_i$ packets.
Across distinct global baselines use their separate units
as in \eqref{phys:absolute-coefficient}, including the specified
odd--odd and compact Thom calibrations. These coefficient maps do
not assert an isometry between absolute algebraic baseline roots.
The baseline point coefficient is even as a Hodge object, regardless
of the grading of its half line; its unit introduces no permutation
character. The relative graded signs are retained in the calculation
below. The ordered-configuration variations are consequently
constant; their cohomology still retains the topology of the
configuration space.

We check the symmetry used in their descent. In the $J$-model of
monodromic Hodge modules, let $r(x)=x^2$, let
$\iota(x)=-x$ be its deck involution, and put
\[
 \Th=e_-r_*\Q_{\A^1}[1],\qquad
 e_-=(1-\iota)/2.
\]
Its global cohomology vanishes. For $k\ge1$, its $k$th convolution
power is the full-sign summand of
$(\sum x_i^2)_*\Q_{\A^k}[k]$. A smooth quadratic fiber retracts
equivariantly onto $S^{k-1}$; its vanishing cohomology has determinant
character. A coordinate permutation has its sign on this cohomology,
and the shifted $[1]$ factors have the same Koszul sign. The product
is $+1$. The inverse image of a small disk about zero contracts
equivariantly to the origin, so the full-sign summand has zero stalk
there. On the punctured line its only cohomology is a rank-one local
system shifted by $[1]$. Thus it is a perverse object of the form
$j_!\mathcal L[1]$. Rational realization is faithful in this heart. This proves that $\Th$ is even and $\La$
is odd, as stipulated in \eqref{eq:tate-conventions}.

For a relative defect packet, let $m_0,m_+,m_-$ be the Euler
changes $\chi(B_G^\bullet)-\chi(B_{G_0}^\bullet)$ in weights zero,
positive, and negative. The four-Hom comparison gives
\begin{equation}\label{fock:packet-parities}
 m_0+m_++m_-=-d,\qquad
 a=m_--m_+,\qquad
 \kappa=m_0+2m_+,\qquad \kappa+a=-d.
\end{equation}
The graded orientation exchange contributes parity $\kappa$.
After the normalization $\La^a[d]=\Th^a[d-a]$, the extra exchange
exponent for two packet colors is
\[
 \kappa_i\kappa_j+(d_i-a_i)(d_j-a_j)
       =2d_id_j+2a_ia_j.
\]
For repeated packets the remaining exponent is
\begin{align*}
 \kappa-a^2+d^2
 &=m_0(m_0+1)+2m_++2m_0(m_++m_-)+4m_+m_-.
\end{align*}
Both are even for all integer Euler ranks. The permutation group
relations themselves come from determinant and Thom--Sebastiani
coherence. The odd finite-defect correction $(-1)^d$ is
multiplicative and has ratio one under exchange and refinement.
Thus the finite symmetric actions are the ordinary derived actions
on \eqref{fock:punctual-generators}. In particular both charge twists
$F_d\mapsto F_d\otimes\Th^{-d}$ and
$F_d\mapsto F_d\otimes\Th^d[-2d]$ are symmetric monoidal.

Form these local Thom--Sebastiani products on the raw
perverse DT coefficients, retaining the baseline point factors in
\eqref{fock:coefficient-factorization} until applying their fixed
units, before restriction to a closed support stratum or pushforward.
Their values are heart objects, or a common
shift after the displayed normalization. Their mapping spaces
are therefore discrete. The determinant comparisons and the
heart-level permutation argument in
Appendix~\ref{app:application} give the actual finite
actions and group relations there; restriction and pushforward
then carry those actions. Choose local critical functions vanishing
on their reduced critical loci and shrink to the zero-critical-value
situation of \cite[Theorem 5.3]{SaitoTS}. This argument does not
infer an equality of general derived maps from rational realization.

\subsection{Global purity and proof of the relative formula}

Write $A_a=Rf_{d,a,*}\Phi_{d,a}$ before twisting by its index.
The global support map is proper, since the dualizing Quot scheme
on the finite thickening of the projective curve is projective.
At a support cycle $\sum d_ip_i$, proper base change and
\eqref{fock:coefficient-factorization}, with the fixed baseline unit,
identify its coefficient with the external product of the punctual
coefficients, summed over the compatible local indices. The punctual
result shows that every
stalk $H^j(i_x^*A_a)$ is pure of intrinsic weight $j$.
It follows that $\wt(A_a)\leq0$. More explicitly, on a smooth
stratum of dimension $s$, a lisse perverse coefficient is a variation
shifted by $[s]$ and its perverse weight is its fiber weight plus
$s$. Applying this to a stratification adapted to the weight
filtration proves the bound. The untwisted $\Phi_{d,a}$ is
self-dual, and proper pushforward preserves duality. Thus the lower
weight bound also holds:
\begin{equation}\label{fock:relative-purity}
 \wt(A_a)=0,\qquad \wt(L_{\lambda,d})=d.
\end{equation}
We have used self-duality before the twist by $\La^a$.

Stratify $\Sym^d C$ by support multiplicities. On the ordered finite
cover of a stratum, the preceding coordinate and product comparisons
give the constant punctual objects with their computed stabilizer
actions. The right-hand side of \eqref{fock:relative-series} has the
same description: it assigns box occupancies at each support point,
with total weighted multiplicity $\sum h_br_b$.
Taking finite rational invariants is exact. Equivariant tensor-power
filtrations of short exact sequences show that passage to full
$K_0$ classes preserves these projectors.
For a finite group quotient of $C^s$, the invariant direct image of
its constant object is the constant object of the quotient. Here the
quotients are products of symmetric powers. The assertion holds
including at diagonals: the unit followed by the projector is an
isomorphism on the finite orbit fibers. Therefore finite
closed/open localization on the base gives
\begin{equation}\label{fock:class-before-promotion}
 [L_{\lambda,d}]=
 \left[\bigoplus_{d(\mathbf r)=d}
  (\mu_{\mathbf r})_*\Q_{C_{\mathbf r}}
                    \otimes\Th^{E(\mathbf r)}[2A(\mathbf r)]\right].
\end{equation}

Each box on the right has weight
$e_b+2(a_b+1)=h_b$. Hence both sides of
\eqref{fock:class-before-promotion} are pure of weight $d$.
The component of weight $d+k$ in their classes is exactly
$(-1)^k[\pH^k]$. Semisimplicity identifies the corresponding
perverse objects. A term on the right has perverse degree
$R(\mathbf r)-2A(\mathbf r)$ because $\mu_{\mathbf r}$ is finite
and $C_{\mathbf r}$ is smooth of dimension $R(\mathbf r)$.
This proves Theorem~\ref{fock:relative-theorem}.

Twisting by the symmetric charge $\Th^{-d}$ changes the box
generator to
\begin{equation}\label{fock:ordinary-charge}
 v^{h_b}(\delta_{h_b})_*\Q_C(a_b+1)[2(a_b+1)].
\end{equation}
The pure perverse cohomology objects of
$\Th^{-d}L_{\lambda,d}$ are therefore isomorphic to objects
in the ordinary Hodge-module image, with trivial auxiliary
monodromy. This is the object-level conclusion just obtained
by weight separation and semisimplicity. Under proper
integration, the perverse spectral sequence has ordinary
pure terms; its differentials join different total weights
and vanish, and extensions of the same weight split in the
pure monodromic heart. Proper cohomology is consequently
ordinary as an actual Hodge object. The $H^1(C)$ and all its
exterior powers are retained throughout.

\subsection{Properness of the positive spectral map}

The positive spectral map $P_{r,\chi}(X)\to\cA_r^L$ records the characteristic
polynomial of $az+b\theta$. We will use its properness both for the
comparison endpoint and for a closed filtration of the whole nil
locus.

\begin{proposition}\label{fock:properness}
The positive spectral maps on $P_{r,\chi}(X_0)$ and
$P_{r,\chi}(X_1)$ are proper. The restriction of the latter to
$N_{r,\chi,\red}$ is
equivariant for \eqref{fock:antidiagonal} and the positive grading
on $\cA_r^L$, and admits an $H$-linearized ample line bundle.
\end{proposition}
\begin{proof}
The purely algebraic closed immersions $f_{r_i}$ of
Lemma~\ref{source:scalar-base-embedding} and the finite
spectral addition of
Lemma~\ref{source:finite-addition} show that, for each rank
partition, the map
\begin{equation}\label{fock:cycle-cover}
 \prod_i(\cA_{r_i}^{K_C}\times\A^1)\longrightarrow\cA_r^L
\end{equation}
is finite.

On every compact irreducible curve in $X$, the function $z$ is
constant, and its projection to $\Tot(K_C)$ is a spectral divisor
finite over $C$. Thus the finitely many maps
\eqref{fock:cycle-cover} parameterize all compact effective cycles
of rank $r$, with their multiplicities.
Fix $r>0$ and $\chi\in\mathbf Z$. Compactify $X$ in
$Y=\mathbf P_C(\OO_C\oplus K_C\oplus\OO_C)$, using the convention
that projective space parametrizes lines. Choose a sufficiently
positive line bundle $M$ on $C$ so that
$\mathscr H=\OO_Y(1)\otimes\pi^*M$ is ample. Since
$\mathscr H|_X=\pi^*M$, every pair in question has the same
Hilbert polynomial $r\deg(M)n+\chi$. The stable-pair moduli with
this polynomial on $Y$ are fine and projective
\cite[Proposition 2.6, Theorem 2.8 and the following remark]{ST}.
The pairs supported in $X$ form an open finite-type separated
subscheme.

Let $R_0$ be a DVR with fraction field $K$, let
$\Spec R_0\to\cA_r^L$ be given, and let a generic stable pair
lie over its generic point. First extend it uniquely in the
projective stable-pair moduli on $Y$, obtaining $F_{R_0}$.
After a finite extension $K'/K$, its generic cycle lifts to one
of the finite maps \eqref{fock:cycle-cover}. Choose a DVR
extension $R'$ of $R_0$ with fraction field $K'$; when using
the integral closure, localize at a chosen branch. The map
$R_0\to R'$ is local and faithfully flat; it need not be finite.
Properness of the finite parameter map extends the lifted
parameters over $R'$. The resulting monic canonical spectral
divisors $D_i$, at the extended scalars $z=\lambda_i$, are finite
flat over $C_{R'}$, hence proper and flat over $R'$, and lie in
$X_{R'}$. Their generic cycles, with repeated factors accounting
for multiplicities, sum to the generic cycle of
$F_{R'}=F_{R_0}\otimes_{R_0}R'$.

Write $\kappa'$ for the residue field of $R'$. In $Y_{R'}$,
specialization of cycles for a DVR-flat coherent sheaf and for
flat closed subschemes gives
\[
 [F_{\kappa'}]_1
 =\operatorname{sp}([F_{K'}]_1)
 =\sum_i\operatorname{sp}([D_{i,K'}]_1)
 =\sum_i[D_{i,\kappa'}]_1;
\]
see \cite[Tag 0H4H, Lemmas 62.4.1--62.4.3]{Stacks}.
Every irreducible support component of the pure sheaf
$F_{\kappa'}$ occurs with positive length in this cycle
\cite[Tag 02QV, Definition 42.10.2]{Stacks}. Thus every irreducible component of its special support is
contained in $X$; purity also excludes isolated zero-dimensional
boundary support. Both fibers are
supported in $X$, so $F_{R'}$ is supported in $X_{R'}$.
This condition descends by faithful flatness to $F_{R_0}$.
The positive spectral coefficients of this extension agree with
the prescribed coefficients over $K$, hence over the domain $R_0$.
The valuative criterion now proves properness of the positive
spectral map. This argument requires only a lift of the generic
cycle, not a presentation of a Chow functor over nonreduced bases.

For $X_0=\Tot_C(L\oplus A)$, the pullback of $A$ to the
normalization of any compact irreducible curve has negative degree.
Its transverse coordinate is consequently zero. Every compact cycle
lies in $\Tot_C(L)$ and is a finite spectral divisor. Use the
compactification $\mathbf P_C(\OO_C\oplus L\oplus A)$ and the
same fixed-Hilbert-polynomial DVR argument, now with the ordinary
positive spectral coefficients as the cycle parameters. This proves
properness for this row as well; no vanishing of the transverse
endomorphism on a nonreduced sheaf support is asserted.

At a geometric nil point, the commuting $\theta,z$ are
simultaneously triangularizable over the curve's generic field after
extension, and the diagonal entries of $z$ vanish. Hence
\begin{equation}\label{fock:nil-equivariance}
 \operatorname{char}(az+b\theta)=\operatorname{char}(b\theta),\quad
 \operatorname{char}(au^{-1}z+bu\theta)=\operatorname{char}(bu\theta).
\end{equation}
These are identities of regular functions on the reduced nil locus,
and give the asserted positive-base equivariance.
The $H$ action extends to $Y$, which has a very ample
$H$-linearized polarization. Let $M_P$ be the fine projective
stable-pair moduli on $Y$ with fixed Hilbert polynomial
$P(t)=\rho t+\chi$, established above. Fix a rational $c>1/\rho$.
Boundedness and purity give an integer $a_0$ such that
$H^0(F(a_0))=0$ for every pair in $M_P$. Choose $m$ uniformly
regular for the universal sheaf, with $N=P(m)>0$ and
$m+c\chi+a_0(c\rho-1)>0$, and put $R_m=H^0(\OO_Y(m))$.
In the full Quot scheme with framing space $V$ of dimension $N$,
use the open where the quotient is $m$-regular and
$V\to H^0(F(m))$ is an isomorphism. Write $q$ for projection from $Y$ times the relevant parameter
scheme. On this genuine framing open,
the relative top-Ext construction of \cite[Section 3.1]{ST} gives
a closed section-incidence subscheme of
$\mathbf P(V\otimes R_m^*)$ times the open Quot scheme.
Indeed, the locally split injection
$\OO_Y\to\OO_Y(m)\otimes R_m^*$ gives the surjection
$V^*\otimes R_m\twoheadrightarrow
\mathcal Ext_q^{\dim Y}(F,\omega_Y)$.
Here the relative top-Ext sheaf commutes with base change:
locally $Rq_*F=[E^0\to E^1]$, and that sheaf is
$\operatorname{coker}((E^1)^*\to(E^0)^*)$.
A line quotient $L$ of it is precisely a fiberwise nonzero
section of $F\otimes q^*L$.

Let $U$ be the open stable-pair locus in this incidence scheme.
Normalizing by its tautological line quotient gives the universal
pair on $M_P$, and the framing gives
$q_*F_{\mathrm{univ}}(m)\simeq V\otimes L$ after pullback to $U$.
Conversely such a projective frame recovers the incidence point by
tensoring the universal pair with $L^{-1}$. These inverse
constructions commute with arbitrary ordinary base change.
Thus $U$ is the projective frame torsor of
$q_*F_{\mathrm{univ}}(m)$, and $U/\mathrm{SL}(V)=M_P$ is a good
geometric quotient, including on nonreduced bases. The effective
framing group is $\mathrm{PGL}(V)$; the kernel of
$\mathrm{SL}(V)\to\mathrm{PGL}(V)$ is the finite group $\mu_N$.
Let $\overline U$ be the scheme-theoretic closure of $U$ in the
projective section-factor times the full Quot scheme.

We verify stability on $U$ without a converse on the boundary.
If $0\ne V'\subsetneq V$ generates $F'\subset F$, put
$w=\dim V'$ and let $\rho'>0$ be the multiplicity of $F'$.
A hyperplane avoiding its associated points gives
$w\le h^0(F'(m))\le\rho'(m-a_0)$.
For the product linearization
$\OO_{\mathbf P}(l)\boxtimes\OO_{\mathrm{Gr}}(1)^c$,
the two-step Hilbert--Mumford expression of
\cite[Lemma 3.12]{ST} is
\[
 N\bigl(cP_{F'}(l)-\delta l\bigr)-w\bigl(cP(l)-l\bigr),
 \qquad \delta=\dim\bigl(\Phi\cap(V'\otimes R_m^*)\bigr)
 \in\{0,1\},
\]
where $\Phi$ is the section line. Its coefficient of $l$ is
$N(c\rho'-\delta)-w(c\rho-1)$. For $\delta=0$ this is at least
$\rho'[m+c\chi+a_0(c\rho-1)]>0$.
For $\delta=1$ the section factors through $F'$, so stability of
the pair gives $\rho'=\rho$ and the coefficient is
$(N-w)(c\rho-1)>0$. For this fixed $m$, the generated images
and their evaluation kernels are bounded: use the finitely many
relative Grassmann bundles over $M_P$ and flatten their universal
evaluation cokernels. Hence one $l\gg m$ gives the required
cohomology vanishings, makes all full weights positive, and
supplies the Grothendieck embedding. General one-parameter-subgroup
weights are positive linear combinations of these two-step weights.
After clearing denominators the product line is ample, and
$U\subset\overline U^s$.

The locally closed $U$ is open in its scheme-theoretic closure.
As an invariant open inside the stable locus it is saturated for
the semistable good quotient. Uniqueness of good quotients therefore
identifies $M_P$ with an open subscheme of
$Q=\overline U/\!/\mathrm{SL}(V)$. This open immersion is proper,
since $M_P$ is proper and $Q$ is separated. Its image is dense
because $U$ is dense in $\overline U$ and the semistable quotient
is surjective. It is consequently a surjective open immersion,
hence an isomorphism of schemes.
The $H$ action preserves $U$ and its scheme-theoretic closure
and commutes with the framing group; the section and Pl\"ucker
lines have commuting linearizations. It therefore acts on the
invariant graded ring. A sufficiently divisible Veronese gives
an invertible ample $H$-linearized line on $Q=M_P$, also accounting
for the finite central stabilizer. Restriction gives the required
line on the nil locus.\footnote{On the full Quot scheme,
surjectivity of the dual top-Ext map implies only injectivity of
$V\to H^0(F(m))$. The argument here uses the genuine regular
framing open and its stable-pair closure; it does not use the
stronger equivalence asserted in \cite[Section 3.1]{ST} or the
boundary converse in \cite[Proposition 3.14]{ST}.}
\end{proof}

\subsection{The whole nil locus}

Proposition~\ref{fock:properness} and
Lemma~\ref{fock:closed-filtration} give a finite closed filtration
of $N_{r,\chi,\red}$ by whole attracting schemes over unions of
complete fixed components. These are the reductions of the ambient
attractors. Indeed, on an arbitrary ordinary ring the $j$th
characteristic coefficient of $z$ in an attracting family has
Laurent form $u^{-j}c_j$. Extension through zero forces $c_j=0$,
by injectivity of $R[u]\to R[u,u^{-1}]$.
On a reduced test base the orbit extension is reduced and therefore
factors through $N_{r,\chi,\red}$; the converse is immediate.
The universal reduced attractors and their limit maps consequently
agree. Hodge modules and their six operations are insensitive to
nilpotent thickenings, so \eqref{fock:compact-localization} computes
the layers with exactly the coefficient
\eqref{source:nil-coefficient}.

The baseline Euler characteristic and $H$-index are
\begin{align}
 \chi_0(\lambda)
 &=\chi\!\left(\bigoplus_{(i,j)\in\lambda}K_C^{-j}\right)
   =-h\sum_{(i,j)\in\lambda}(2j+1)
   =-h\norm{\lambda}^2,\label{fock:baseline-chi}\\
 I_0(\lambda)
 &=\sum_{b\in\lambda}\chi(K_C^{a_b+1})
   =h\sum_{b\in\lambda}(2a_b+1)
   =h\norm{\lambda}^2=-\chi_0(\lambda).
 \label{fock:baseline-index}
\end{align}
The positive transverse hook line is $K_C^{a_b+1}$, explaining
the second formula. For fixed $\lambda$, the defect is
$d=\chi-\chi_0(\lambda)$. The corresponding complete attracting
layer has compact cohomology
\begin{align}
 &R\Gamma(D_{\lambda,d,a},\Phi_{d,a}\otimes\La^{\chi+I_0+a})
       =R\Gamma(D_{\lambda,d,a},\Phi_{d,a}\otimes\La^{d+a}),
       \nonumber\\
 &\hspace{22mm}\bigoplus_aR\Gamma(D_{\lambda,d,a},
                         \Phi_{d,a}\otimes\La^{d+a})
       =R\Gamma(\Sym^dC,\Th^d[-2d]L_{\lambda,d}).
       \label{fock:whole-layer}
\end{align}
The latter is pure of complex weight zero by
\eqref{fock:relative-purity}. The symmetric charge changes each
generator of \eqref{fock:relative-series} to
\begin{equation}\label{fock:normalized-box}
 \Th^{h_b+e_b}[2(a_b+1)-2h_b]
      =\TT^{l_b}[-2l_b].
\end{equation}
The pure perverse cohomology of the normalized coefficient
is therefore ordinary, with the corresponding summands of
$(\mu_{\mathbf r})_*\Q_{C_{\mathbf r}}(-L(\mathbf r))[-2L(\mathbf r)]$.
Proper integration over $\Sym^dC$ gives a perverse spectral
sequence whose terms of total degree $j$ are ordinary and pure
of weight $j$. The differentials vanish by weights, and the
remaining extensions split in the pure monodromic heart.
Thus the proper cohomology of the actual normalized layer
is ordinary and pure in degree $j$, with trivial auxiliary
semisimple and nilpotent monodromy.

For fixed $r,\chi$ there are finitely many partitions, and each
partition fixes $d$. Each remaining projective Quot scheme has
finitely many connected components; its index and the weight of the
linearized ample line are locally constant. Every filtration layer
therefore selects an open-and-closed union of complete components.
Its proper cohomology is a direct summand of
\eqref{fock:whole-layer}, so has the same purity and ordinary
coefficient properties.
In the compact-cohomology sequences of successive closed
filtration steps, the boundary maps join weights differing by one
and vanish. The remaining extensions of a fixed weight split in
the pure polarizable heart. This gives
\eqref{fock:nil-cohomology}, including its degree and auxiliary
monodromy assertions, and proves Theorem~\ref{fock:nil-theorem}.

\begin{remark}\label{fock:grading-distinction}
The perverse degree in \eqref{fock:perverse-formula} belongs to the
defect support map to $\Sym^d C$. The Hitchin perverse degree
is extracted from the source primitive using $x$ in
Section~\ref{sec:recovery}. Theorem~\ref{fock:nil-theorem} supplies
the ordinary Hodge cohomology and its purity in each degree.
\end{remark}

\section{Hodge recovery and the character-variety formula}
\label{sec:recovery}

We combine the two calculations before taking any numerical
realization. All formal variables in this section are even.
For a bounded Hodge complex $K$, its class is
$[K]=\sum_j(-1)^j[H^j(K)]$.
Let
\begin{equation}\label{rec:curve-zeta}
 \zeta_C(y)=\sum_{m\geq0}[H^*(\Sym^mC)]\,y^m
       =\frac{\bigwedge_{-y}H^1(C)}{(1-y)(1-\TT y)}.
\end{equation}
The last identity is the symmetric-product formula for a curve
\cite{Macdonald}.  To see it directly in Hodge classes, the finite
quotient $C^m\to\Sym^m C$ identifies the constant coefficient on
the quotient with the rational invariant summand of its direct
image.  K\"unneth therefore identifies its cohomology with
$(H^*(C)^{\otimes m})^{\mathfrak S_m}$, with the derived
permutation signs.  The degree-zero and degree-two classes give
the two denominator factors in \eqref{rec:curve-zeta}; the
odd degree-one classes give its exterior numerator.

\subsection{The identity in full Hodge classes}

Define the series of the original restricted physical coefficients by
\begin{equation}\label{rec:nil-series-definition}
 Z_{\nil}(Q,x)=1+\sum_{r\geq1}\sum_\chi
       Q^rx^\chi[R\Gamma_c(N_{r,\chi},K_{r,\chi})].
\end{equation}
Theorem~\ref{fock:nil-theorem} gives
\begin{equation}\label{rec:nil-fock-series}
 Z_{\nil}(Q,x)=\sum_\lambda Q^{|\lambda|}
        x^{-h\norm{\lambda}^2}
        \prod_{b\in\lambda}\zeta_C(x^{h_b}\TT^{l_b}).
\end{equation}
The degreewise ordinariness and purity proved above place these
classes in $K_0(\MHS)$.

Choose an integer $d$ coprime to $r$ with
$\zeta=\exp(2\pi i d/r)$, and set $\chi_*=d-r(g-1)$.
Let $M_K$ be the smooth moduli space of stable $K_C$-Higgs
bundles of rank $r$ and degree $d$, equivalently of Euler
characteristic $\chi_*$. This is the degree matching the fixed
twist in \eqref{eq:character-variety}. The source formula permits
this choice of its coprime parameter. Let
$h_K:M_K\to\cA_r^{K_C}$ be its Hitchin map, and put
\begin{equation}\label{rec:hitchin-perverse-objects}
 P_i^K=\pH^i Rh_{K,*}\Q_{M_K}[2N_r],\qquad
 A_i=[R\Gamma_c(\cA_r^{K_C},P_i^K)].
\end{equation}
The scalar primitive \eqref{source:nil-primitive} is
\begin{equation}\label{rec:scalar-primitive}
 x^{i+1+u+v}P_i^K[-i-2v]\otimes\TT^{v-N_r},
 \qquad u,v\geq0.
\end{equation}
Corollary~\ref{source:nil-identity} gives
\begin{equation}\label{rec:primitive-identity}
 [Q^r]\Log Z_{\nil}(Q,x)
    =\frac{x\TT^{-N_r}}{(1-x)(1-x\TT)}
                 \sum_i(-x)^iA_i.
\end{equation}
The conclusion of that corollary for ordinary endpoints places
this identity in $K_0(\MHS)$.

Equivalently, define
\begin{equation}\label{rec:recovered-series}
 F_r(x)=x^{-1}\TT^{N_r}(1-x)(1-x\TT)
                  [Q^r]\Log Z_{\nil}(Q,x).
\end{equation}
Then
\begin{equation}\label{rec:perverse-class-identity}
 F_r(x)=\sum_i(-x)^i
            [R\Gamma_c(\cA_r^{K_C},P_i^K)].
\end{equation}
The variable $x$ records Euler characteristic; the source primitive
identifies its exponent $i$ with the Hitchin perverse coefficient in
\eqref{rec:perverse-class-identity}.

Fix the maximal rank $R$ and put $A=K_0(\MHS)\otimes\Q$.
For the intermediate plethystic operations, use the truncated ring
\[
 A\oplus\bigoplus_{1\le r\le R}Q^r x^{a_r}A[[x]]
       \pmod{Q^{R+1}}.
\]
The rank-zero term of $Z_{\nil}$ is only the vacuum $1$.
The argument of Theorem~\ref{source:target-formula} applies in this
fixed finite rank range: the positive-source coefficients and
stable-pair endpoints vanish below $a_r$, and for $r=\sum r_i$,
\begin{equation}\label{rec:lower-bound-addition}
 \sum_i a_{r_i}-a_r=\ell\sum_{i<j}r_ir_j\geq0.
\end{equation}
This proves closure under products. For Adams operations,
\[
 d a_r-a_{dr}=\frac{\ell r^2d(d-1)}2\geq0,
\]
so $\psi_d(Q)=Q^d$ and $\psi_d(x)=x^d$ preserve the same
lower bounds; terms of rank greater than $R$ are discarded.
The positive-rank ideal is nilpotent. At fixed $(r,\chi)$,
\eqref{rec:lower-bound-addition} bounds every $\chi_i$ above and below,
and only finitely many Adams indices contribute. Each primitive
has a finite perverse range and finitely many choices for a fixed
sum $u+v$. The series \eqref{rec:curve-zeta} have positive
$x$-degrees after their baseline shift, with finitely many partitions
in fixed rank. Thus every coefficient used by $\Exp$ and $\Log$
is finite. The rankwise Laurent operations in
\eqref{rec:recovered-series} are then well defined.
\subsection{Recovering perverse-graded Hodge structures}

The moduli space $M_K$ is smooth semiprojective: properness of
$h_K$ and positive scaling of its base give a limit of every scaling
orbit, and the fixed locus lies in the projective nil fiber.
Thus $H^D(M_K)$ is pure of weight $D$ by
\cite[Corollary 1.3.2]{HRVPurity}. Since $\dim_\C M_K=2N_r$,
smooth duality gives
\[
 H_c^D(M_K)\simeq H^{4N_r-D}(M_K)^\vee\otimes\TT^{2N_r},
\]
which is pure of weight $D$. This is independent of the stable-pair
purity proved in Section~\ref{sec:fock}.
The proper decomposition theorem in Hodge modules makes
$H_c^j(\cA_r^{K_C},P_i^K)$ a direct summand of
$H_c^{j+2N_r+i}(M_K)$. It is therefore pure of weight
$2N_r+i+j$. Distinct $j$ have distinct weights, so
\eqref{rec:perverse-class-identity} implies
\begin{equation}\label{rec:weight-recovery}
 [H_c^j(\cA_r^{K_C},P_i^K)]
   =(-1)^{i+j}\Gr^W_{2N_r+i+j}\bigl([x^i]F_r(x)\bigr).
\end{equation}
The right side belongs to the Grothendieck group of pure polarizable
Hodge structures of that weight. This category is semisimple, so
its class determines its isomorphism class. Formula
\eqref{rec:weight-recovery} recovers the pure Hodge structure
$H_c^j(\cA_r^{K_C},P_i^K)$ for every $i,j$.

Normalize the perverse Leray filtration by
$Rh_{K,*}\Q[N_r]$, so its index $k$ corresponds to the
perverse object $P_{k-N_r}^K$. The ordinary piece in degree $D$ is
\begin{equation}\label{rec:ordinary-piece}
 V_{D,k}=H^{D-N_r-k}(\cA_r^{K_C},P_{k-N_r}^K).
\end{equation}
Duality gives
$\mathbb D P_i^K=P_{-i}^K(2N_r)$, whence
\begin{equation}\label{rec:compact-ordinary-duality}
 V_{D,k}\simeq
  H_c^{N_r+k-D}(\cA_r^{K_C},P_{N_r-k}^K)^\vee
                                     \otimes\TT^{2N_r}.
\end{equation}
In particular the compact indices and weight corresponding to
$(D,k)$ are
\begin{equation}\label{rec:index-table}
 i_c=N_r-k,\qquad j_c=N_r+k-D,\qquad
 2N_r+i_c+j_c=4N_r-D.
\end{equation}
Write $\beta_{D,k}=\dim V_{D,k}$. Equations
\eqref{rec:nil-fock-series}, \eqref{rec:weight-recovery}, and
\eqref{rec:compact-ordinary-duality} determine these dimensions as
well as the underlying pure Hodge structures.

\subsection{The hook expression}

Apply the weight character only at this point. Write $s$ for the
character of $\Th$, so $\TT$ has character $s^2$. Since
$H^1(C)$ has weight one and dimension $2g$,
\begin{equation}\label{rec:curve-weight-character}
 \zeta_C(y;s)=\frac{(1-sy)^{2g}}{(1-y)(1-s^2y)}.
\end{equation}
Write $Z_{\nil}(Q,x;s)$ for the weight character of
$Z_{\nil}(Q,x)$. Formula \eqref{rec:nil-fock-series} gives
\begin{equation}\label{rec:weight-fock-series}
 Z_{\nil}(Q,x;s)=\sum_\lambda Q^{|\lambda|}
    x^{-h\norm{\lambda}^2}
    \prod_{b\in\lambda}
      \zeta_C(x^{h_b}s^{2l_b};s).
\end{equation}
Let $E_c(P_i^K;s)$ denote the alternating weight character of
$R\Gamma_c(\cA_r^{K_C},P_i^K)$. Then
\eqref{rec:primitive-identity} says
\begin{equation}\label{rec:weight-primitive}
 [Q^r]\Log Z_{\nil}(Q,x;s)
   =\frac{x s^{-2N_r}}{(1-x)(1-xs^2)}
                  \sum_i(-x)^iE_c(P_i^K;s).
\end{equation}
At each fixed rank all expressions are rational functions in these
variables. An identity in the indicated Laurent completion is thus
an identity of rational functions. We may now substitute
\begin{equation}\label{rec:hook-substitution}
 x=z^{-2},\qquad s=zw.
\end{equation}
The substitution is taken in the field of rational functions.

For a box with arm $a$ and leg $l$, its zeta argument is
$x^{a+l+1}s^{2l}=w^{2l}/z^{2a+2}$. Its contribution is
\begin{equation}\label{rec:box-cancellation}
 z^{-2h(2a+1)}
 \frac{(z^{2a+1}-w^{2l+1})^{2g}}
      {(z^{2a+2}-w^{2l})(z^{2a}-w^{2l+2})}.
\end{equation}
The baseline contributes $z^{2h\norm{\lambda}^2}$.
The identity $\sum_{b\in\lambda}(2a_b+1)=\norm{\lambda}^2$
cancels these powers for every partition. Hence
$Z_{\nil}(Q,z^{-2};zw)=\Omega(Q;z,w)$ from \eqref{eq:omega}. Multiplying
\eqref{rec:weight-primitive} by $(z^2-1)(1-w^2)$ gives
\begin{equation}\label{rec:barh-perverse}
 \overline H_r(z,w)=(zw)^{-2N_r}
                \sum_i(-z^{-2})^iE_c(P_i^K;zw).
\end{equation}
The signs are additive inverses in the lambda ring. The Adams
operations fix $-1$, so $\psi_d(-s)=-s^d$. The later substitution
$w=-1/(t\sqrt q)$ is applied only to the finite expression
\eqref{rec:barh-betti}, after all plethystic operations.

The compact indices in \eqref{rec:index-table} have total sign
$(-1)^{i_c+j_c}=(-1)^D$ and weight $4N_r-D$.
Substitution in \eqref{rec:barh-perverse} gives the finite formula
\begin{equation}\label{rec:barh-betti}
 \overline H_r(z,w)=
    \sum_{D,k}\beta_{D,k}(-1)^D z^{2k-D}w^{2N_r-D}.
\end{equation}
\subsection{Proof of Theorem~\ref{thm:hrv}}

Under nonabelian Hodge theory, the $P=W$ theorem
\cite[Theorem 0.2]{MSPW} identifies the normalized filtration with
\begin{equation}\label{rec:pw}
 P_kH^D(M_K,\Q)=W_{2k}H^D(\cM_{g,r},\Q)
                    =W_{2k+1}H^D(\cM_{g,r},\Q).
\end{equation}
This equality of filtrations under the cohomological
identification implies
$\dim\Gr^W_{2k}H^D(\cM_{g,r})=\beta_{D,k}$.
The Hodge--Tate assertion in \cite{HRV} now gives
$H(\cM_{g,r};q,t)=\sum_{D,k}\beta_{D,k}q^kt^D$.
For each summand of \eqref{rec:barh-betti},
\begin{align*}
 &(t\sqrt q)^{2N_r}(-1)^D
       (\sqrt q)^{2k-D}
       \left(-\frac1{t\sqrt q}\right)^{2N_r-D}
       =q^kt^D.
\end{align*}
This proves Theorem~\ref{thm:hrv}.

The argument also determines the multiplicities in the rational
Tate decomposition of \cite[Corollary 1]{Shende}.
We recall its Hodge-theoretic explanation. Shende's discussion
explicitly includes the primitive-twisted $\GL_r$ variety and its
determinant torus \cite[pp.~2--3]{Shende}. His theorem places each rational
tautological generator of weight $2k$ in
$F^k\cap\overline F^k\cap W_{2k}$. Tautological generation for
coprime Higgs moduli \cite[Theorem 7]{Markman}, including the determinant
factor for $\GL_r$, shows that products of these classes span
cohomology. They give a surjection of Hodge structures from a finite
direct sum of $\Q(-k)$ to $H^D(\cM_{g,r})$.
A quotient of this semisimple object is semisimple. Consequently
\begin{equation}\label{rec:split-tate}
 H^D(\cM_{g,r},\Q)\simeq
       \bigoplus_k\Q(-k)^{\oplus\beta_{D,k}}.
\end{equation}
Formula~\eqref{rec:weight-recovery} supplies the multiplicities
in this splitting.

\begin{corollary}\label{rec:polynomial-symmetry}
The rational function $\overline H_r(z,w)$ is a polynomial,
$\overline H_r(z,-w)$ has nonnegative integer coefficients, and
\[
 \overline H_r(z,w)=\overline H_r(w,z).
\]
\end{corollary}
\begin{proof}
The smooth affine variety $\cM_{g,r}$ has dimension $2N_r$.
Artin vanishing applied to $\Q[2N_r]$ gives $H^D=0$ for
$D>2N_r$ \cite[Section 4.1]{BBD}. The ordinary weight bound
for smooth varieties \cite[Theorem 2.1.2(5)]{HRV} gives $2k\geq D$ whenever
$\beta_{D,k}\ne0$. Both exponents in
\eqref{rec:barh-betti} are nonnegative; replacing $w$ by $-w$
cancels the displayed sign. Relative hard Lefschetz for the proper
Hitchin map gives
\[
 \beta_{D,k}=\beta_{D+2(N_r-k),\,2N_r-k}.
\]
It interchanges the two exponents in \eqref{rec:barh-betti} and
preserves the parity of $D$.
\end{proof}

\subsection{Ranks one and two}

In rank one put $m=\chi+g-1$. For $m\geq0$, a stable pair is
$\OO_C\to\OO_C(D)$ for an effective divisor $D$ of degree $m$,
together with a field in $H^0(C,K_C)$ and a scalar. Hence
\[
 P_{1,\chi}(X_1)=\A^{g+1}\times\Sym^m C,\qquad
 N_{1,\chi}=\A^g\times\Sym^m C.
\]
The smooth physical coefficient is
$\Q\otimes\La^{-(g+1+m)}$. Its normalization by $\La^\chi$
is $\TT^{-g}[2g]$. Compact integration over $\A^g$ contributes
$\TT^g[-2g]$, so
\[
 R\Gamma_c(N_{1,\chi},K_{1,\chi})
       \simeq R\Gamma(\Sym^m C,\Q).
\]
Consequently
\[
 [Q]Z_{\nil}=x^{-h}\zeta_C(x),\qquad
 F_1(x)=x^{-g}\TT^g\bigwedge_{-x}H^1(C),
\]
and the final substitution gives $(1+qt)^{2g}$.

For rank two, let $Z_j=[Q^j]Z_{\nil}$. The partitions $(2)$ and
$(1,1)$ give
\[
 Z_1=x^{-h}\zeta_C(x),\qquad
 Z_2=\zeta_C(x)\left(x^{-4h}\zeta_C(x^2)
                   +x^{-2h}\zeta_C(x^2\TT)\right).
\]
Expanding \eqref{eq:plethystic-log} through rank two yields
\[
 [Q^2]\Log Z_{\nil}
       =Z_2-\frac12Z_1^2-\frac12\psi_2(Z_1).
\]
Under the weight character,
\[
 \psi_2(\zeta_C(x;s))
      =\frac{(1-s^2x^2)^{2g}}{(1-x^2)(1-s^4x^2)}.
\]
The two partition terms and the two subtractions therefore give
\begin{align*}
 \frac{H(\cM_{g,2};q,t)}{(1+qt)^{2g}}
 ={}&\frac{(1+q^2t^3)^{2g}}{(q^2t^2-1)(q^2t^4-1)}
 +\frac{q^{2g-2}t^{4g-4}(1+q^2t)^{2g}}
        {(q^2-1)(q^2t^2-1)}\\
 &-\frac{q^{2g-2}t^{4g-4}(1+qt)^{2g}}
              {2(qt^2-1)(q-1)}
 -\frac{q^{2g-2}t^{4g-4}(qt-1)^{2g}}
              {2(q+1)(qt^2+1)}.
\end{align*}
This is the rank-two formula of \cite[Theorem 1.1.3]{HRV}.
At $g=2$ it reduces to
\begin{align*}
 H(\cM_{2,2};q,t)=(1+qt)^4\bigl(&1+q^2t^2+4q^2t^3+q^2t^4
   +q^4t^4\\
 &+4q^4t^5+q^4t^6+q^6t^6\bigr).
\end{align*}

\appendix

\section{Enhanced monodromic vanishing cycles}
\label{app:monodromic}

\subsection{Categories and normalization}

Use the stable Hodge category of \cite{Tubach} $\HH(X)=D_H(X)$.  All constructibility
claims below concern finite-type windows and cohomologically
constructible $D^+$ objects.  Let
$\BB(X)\subset\HH(X\times\A^1_u)$ be the full stable geometrically
monodromic subcategory, defined by the condition of
\cite[\S2.1]{DM}, on perverse cohomology.
For $\pi_u:X\times\A^1_u\to X$, set
\[
 J_uF=\cofib(\pi_u^*\pi_{u,*}F\longrightarrow F),
 \qquad \MM(X)=\ker(\pi_{u,*}:\BB(X)\to\HH(X)).
\]
The affine-homotopy identity $\id\simeq\pi_{u,*}\pi_u^*$ makes
$J_u$ a reflector.  Its kernel is the image of $\pi_u^*$, so this
specifies an enhanced quotient by constants.  DM's exact projector
identifies its perverse heart with $\mathrm{MMHM}(X)$.
Set
\[
 I_X(K)=J_ui_{u,*}K,\qquad i_u(x)=(x,0).
\]
No derived full-faithfulness assertion about $I_X$ will be used.

\subsection{A rational nearby-cycle model with its specified maps}
\label{app:mon:nearby-model}

We use the following rational model for the ordinary nearby-cycle
input.  This also specifies the maps used below.  A literal use of
the two-augmentation bimodule in
\cite[Definition and Lemma 2.9]{CHSnearby} would not suffice:
it sends multiplication by the nonzero odd generator of its free
module to the zero map.  The derived endomorphism action is needed.

Put $\mathcal C_0=D(\operatorname{GrVect}_{\Q})$,
$A=\Q[t]$, with $t:\Q(1)\to A$ in cohomological degree zero,
and $B=\Q\oplus\Q(-1)[-1]$.  Write $\epsilon$ for the
square-zero generator of $B$, in cohomological degree one.
We use right $B$-modules.  The complex
\[
 P=[A(1)\xrightarrow{t}A],\qquad P^{-1}=A(1),\quad P^0=A,
\]
has its usual left $A$-action and the commuting left $B$-action
$\epsilon e=1$, $\epsilon 1=0$, where $d e=t$.
Thus the action of $\epsilon$ is contraction $\kappa$.
For any presentable stable symmetric monoidal
$\mathcal C_0$-linear coefficient category $\mathcal C$ whose
tensor preserves colimits separately, set
\[
 F(M)=M\otimes_B^L P,\qquad
 R(V)=R\operatorname{Hom}_A(P,V).
\]
The $B$-action on $R(V)$ is precomposition with contraction.
All relative tensor products here are derived, for example by
the two-sided bar construction; left $B$-flatness of $P$ is
not asserted.  In particular $R(V,N)$ is the actual two-term
complex $[V\xrightarrow{-N}V(-1)]$, with its $B$-action.

Here are the unit and counit checks.  The unit on the free
module is the algebra map
\[
 B\longrightarrow R\operatorname{Hom}_A(P,P),\qquad
 1\longmapsto\id_P,\quad\epsilon\longmapsto\kappa.
\]
Composing with $P\to\Q$ identifies its two classes with the
two basis elements of $\operatorname{Hom}_A(P,\Q)$; in
particular the degree-one class is nonzero.  This is a
quasi-isomorphism of the specified complexes, not merely an
abstract calculation of their Ext groups.  Since $P$ is a
finite free $A$-complex, $R$ preserves colimits.  The unit is
therefore an equivalence on every $B$-module, by its free bar
resolution.  The counit is evaluation
$R(V)\otimes_B^L P\to V$.

Let $\mathcal N(\mathcal C)$ be the full category of
$A$-modules for which
$\operatorname*{colim}(V\xrightarrow{N}V(-1)
\xrightarrow{N}V(-2)\to\cdots)=0$.
The functor $F$ takes values there: this holds on free
$B$-modules, whose image is $P\otimes K\simeq(K,0)$,
and this subcategory is closed under colimits.  For
$V\in\mathcal N(\mathcal C)$, apply $R$ to the cofiber of
the evaluation counit.  Its image vanishes by the unit
calculation.  On a nilpotent object, $R(V)=0$ says that
$N$ is an equivalence, which together with the displayed
colimit condition implies $V=0$.  The counit is consequently
an equivalence.  This proves
\[
 \operatorname{Mod}_B(\mathcal C)\simeq\mathcal N(\mathcal C).
\]
Moreover, $\Q\to P$, $1\mapsto1$, is a quasi-isomorphism
of left $B$-modules after forgetting $A$, and is not
$A$-linear.  It gives the specified fiber comparison
\[
 U F(M)\simeq M\otimes_B^L\Q.
\]
It must not be substituted for $P$ as an $A$--$B$ bimodule.

The tensor on $A$-modules is the tensor over $\Q$ with
$\Delta(t)=t\otimes1+1\otimes t$.
The nilpotent subcategory is generated under colimits by
the $(K,0)$, so is closed under this tensor.  Its monoidal
unit is $(\Q,0)$.  The endomorphism algebra of this unit
has its actual commutative algebra structure and augmentation
induced by $U$.  Its augmentation ideal is
$\Q(-1)[-1]$.  Over $\Q$ the free commutative algebra on
this odd Tate line has only symmetric powers zero and one.
It therefore identifies the augmented algebra with $B$.
Perform this algebra comparison first in $\mathcal C_0$,
and then use compatible base extension to $\mathcal C$.
The identification sends the degree-one class to contraction.
Indeed in a minimal associative model an $n$-ary comparison
term on $\epsilon^{\otimes n}$ has internal degree $n$,
whereas the cohomology of the target has internal degrees
only zero and one; thus no higher term occurs for $n>1$.
The canonical lax symmetric monoidal
comparison for $R$ is an equivalence on $(K,0),(L,0)$,
where it is
$(B\otimes K)\otimes_B(B\otimes L)\simeq B\otimes K\otimes L$.
Both sides preserve colimits separately, so it is an
equivalence everywhere.  This proves that $F,R$ are strong
symmetric monoidal equivalences for the stated tensor
structures, including their associativity, symmetry and
higher constraints.  This is also the rational argument of
\cite[Sections 2.3--2.4, Proposition 2.32]{BGVnearby}.
Under this equivalence $U$ is scalar extension along its
induced augmentation $B\to\Q$.  Its monoidal comparison
$UF(M)\simeq M\otimes_B^L\Q$ agrees with the preceding
map induced by $\Q\to P$: on every free $B\otimes K$
it is the same unit identification, with the same module
action, and the free bar resolution gives the identification
on the full functor category.  All these constructions
commute with compatible coefficient base extension.  In
particular pullback naturality is supplied by the universal
bimodule and its bar construction, not chosen objectwise.

We next fix the geometric augmentation.  For
$p:\Gm\to\operatorname{Spec}\C$ and the section $b=1$, let
\[
 B_{\Gm}=p_*\Q,\qquad
 \varepsilon_b:B_{\Gm}\longrightarrow\Q
\]
be restriction to $b$.  Its fiber is $\Q(-1)[-1]$, with
the residue, or $d\log$, normalization for the coordinate
on $\Gm$.  The inclusion of this actual augmentation ideal
induces an equivalence of augmented commutative algebras
$B\simeq B_{\Gm}$.  Indeed the free algebra on the ideal
has no higher symmetric powers.  This construction retains
$b$ and the nullhomotopy in the augmentation ideal; no
uniqueness assertion for augmentations in Hodge coefficients
is used.

On the subcategory of $\HH(\Gm)$ generated by the constant
coefficients, the adjunction $p^*\dashv p_*$ is monadic.
The projection formula and generation by constants identify
its monad with $-\otimes B_{\Gm}$, and its inverse is
extension along the counit $p^*B_{\Gm}\to\Q_{\Gm}$.
The actual pulled-back counit gives
\[
 \Q\otimes_{B_{\Gm}}^L p_*L\longrightarrow b^*L;
\]
this is an equivalence on constants and hence on that whole
subcategory.  Thus $p_*$ corresponds to $R$, whereas $b^*$
corresponds to $U$.  The augmented and monoidal statements
are also proved in \cite[Propositions 2.56, 2.63 and
Corollary 2.64]{BGVnearby}.

For $f:X\to\A^1$, write $U=X\setminus X_0$, with
$j:U\to X$, $i:X_0\to X$.  Pulling the counit
$p^*B_{\Gm}\to\Q_{\Gm}$ along $f_\eta:U\to\Gm$
gives an algebra map $c_f:B_{\Gm,U}\to\Q_U$, where
$B_{\Gm,U}$ is the constant pullback of $B_{\Gm}$ to $U$.
Regard $M\in\HH(U)$ as a $B_{\Gm,U}$-module by this map;
denote it by $M_{c_f}$.  Define
\begin{equation}\label{app:mon:eq:nearby-module}
 \widetilde\Upsilon_f(M)=F_{\HH(X_0)}
       \bigl(i^*j_*M_{c_f}\bigr),\qquad
 \underline\Upsilon_f(M)=
       \Q\otimes_{B_{\Gm}}^L i^*j_*M_{c_f}.
\end{equation}
Here $i^*j_*$ is the module-valued functor supplied by the
projection formula for the finite dualizable coefficient
$B_{\Gm}$.  The second expression is the underlying
fiber of the first.  The action $c_f$ is part of the formula;
it is generally different from the constant augmentation.

For clarity we identify its actual logarithmic coefficient.
Let $\mathcal L$ be the inverse image of the augmentation
$B_{\Gm}$-module $\Q$ under the geometric monadic
equivalence.  Explicitly,
\[
 \mathcal L=\Q_{\Gm}\otimes_{p^*B_{\Gm}}^L p^*\Q,
\]
using the counit on the first factor and $\varepsilon_b$
on the second.  A semi-free right $B$-resolution of $\Q$
has generators $u_n$ of Tate degree $-n$ and cohomological
degree zero, with
\[
 d u_0=0,\qquad d u_n=-u_{n-1}\epsilon\quad(n>0).
\]
After tensoring with $P$ this gives $t u_n=u_{n-1}$.
After geometric extension it gives the connection
$d-N\,d\log z$.  At $b=1$ the fiber splits as
$\bigoplus_{n\ge0}\Q(-n)$, and $e_n=n!u_n$ satisfies
\[
 N e_n=n e_{n-1},\qquad e_a e_b=e_{a+b}.
\]
The finite pieces are precisely Saito's standard variations
$E_n$; their inclusions and multiplication are those of
\cite[Section 1.1]{SaitoExtension}.  Equivalently their
rank-two starting object is obtained from the two evaluation
maps at the diagonal and at $1$ in
\cite[Lemma 5.1]{SaitoFormalism}; the above resolution fixes
its residue sign.  Thus $\mathcal L=\operatorname*{colim}_nE_n$
as the specified unital commutative coefficient algebra.

There is an actual enhanced natural equivalence
\begin{equation}\label{app:mon:eq:nearby-log}
 \underline\Upsilon_f(M)
 \simeq i^*j_*(M\otimes f_\eta^*\mathcal L)
 \simeq\operatorname*{colim}_n
       i^*j_*(M\otimes f_\eta^*E_n).
\end{equation}
For the first equivalence apply $i^*j_*$ to the two-sided
bar defining the relative tensor product.  Its finite terms
commute with $j_*$ by the projection formula for the
dualizable powers of $B_{\Gm}$, and its realization commutes
with $j_*$ as follows.  On finite-type schemes, $j^*$
preserves bounded constructible compact objects; hence its
right adjoint on the Ind categories preserves filtered
colimits and, by exactness, all colimits.  The same conclusion
for this representable open immersion on stacks is checked
on each smooth chart by smooth base change.  This also
justifies the second equivalence.  These are comparisons of
the bar diagrams and their realizations, not stalkwise
identifications of the output objects.

Work first on reduced separated finite-type schemes, the
range of Saito's statements.  The general applications are
checked after reduction on separated affine refinements of
their smooth charts.  For $M$ in the perverse heart,
\cite[Proposition 1.3]{SaitoExtension} identifies
${}^pH^{-1}\underline\Upsilon_f(M)$ with Saito's
$\psi_{f,1}M$.  The finite logarithmic terms have a common
perverse amplitude, and their realized colimit is the usual
unipotent nearby-cycle complex.  Compatibility with perverse
cohomology and conservativity of realization therefore show
that $\underline\Upsilon_f(M)[-1]$ is heart-valued; the same
proposition identifies it with $\psi_{f,1}M$ naturally in $M$.
The isomorphism uses exactly the inclusions $E_n\to E_{n+1}$
in \eqref{app:mon:eq:nearby-log}.  On the local polynomial
model it is evaluation at zero on
$\ker(N_M+\partial_x)$, whose inverse is
$v\mapsto\exp(-xN_M)v$.  The nearby monodromy is
$-\partial_x$, and thus is $N_M$ under this comparison,
as in \cite[Section 1.6]{SaitoExtension}.

For every $K\in\HH(X)$ define the enhanced specialization
map $\mathrm{sp}^{\log}_{f,1}$ to be the composite
\[
 i^*K\longrightarrow i^*j_*j^*K
 \longrightarrow i^*j_*(j^*K\otimes f_\eta^*\mathcal L)
       \simeq\underline\Upsilon_f(j^*K),
\]
using the adjunction unit and $E_0\to\mathcal L$.
On bounded constructible inputs its rational realization is
usual unipotent specialization: the inclusions into the
universal-cover coefficient in
\cite[Sections 1.1--1.4]{SaitoExtension}, followed by the
same evaluation at zero, give the ordinary adjunction
specialization.  This fixes the sign of its cofiber boundary.
Set
\[
 \Phi^{\log}_{f,1}(K)=\cofib(\mathrm{sp}^{\log}_{f,1}(K)).
\]
For perverse $K$, its realization shifted by $[-1]$ is the
usual perverse unipotent vanishing-cycle object.  Hence
$\Phi^{\log}_{f,1}(K)[-1]$ is heart-valued, and
\cite[Proposition 1.5]{SaitoExtension} identifies this heart
object naturally with Saito's $\varphi_{f,1}K$.
The comparison asserted here is of the nearby and vanishing
functors separately.  The specialization morphism retained
in the manuscript is the displayed coefficient morphism,
with the verified Betti normalization.

On these schemes use $\HH^b_c=D^b\mathrm{MHM}$.
The exact-functor universal property
\[
 \operatorname{Fun}^{\mathrm{ex}}(D^b\mathcal A,\mathcal D)
 \simeq
 \operatorname{Fun}^{\mathrm{ex}}(\mathcal A,\mathcal D)
\]
for a stable $\mathcal D$
\cite[Proposition 3.22 and Corollary 3.29]{KlemencHull}
extends each of these natural heart comparisons separately
to exact enhanced functors.  Their values on the heart have
discrete mapping spaces, so ordinary naturality supplies
coherent naturality there.  This argument is not applied to
the generally non-heart-valued source $i^*K[-1]$ of
specialization.  The exchanges below are constructed from
\eqref{app:mon:eq:nearby-module} or, equivalently,
\eqref{app:mon:eq:nearby-log}, with this displayed
specialization map.  For stacks one uses smooth descent of
these constructions; the bounded Hodge category of an
arbitrary stack is not identified with the derived category
of its heart.

For total nearby cycles set $q_n:\Gm\to\Gm$, $z\mapsto z^n$,
and $K_n=(q_n)_*\Q$.  If $m=nr$, define $K_n\to K_m$
by applying $(q_n)_*$ to the adjunction unit
$\Q\to(q_r)_*\Q$.  Unit composition supplies the full
divisibility diagram.  We use
\begin{equation}\label{app:mon:eq:nearby-total}
 \Psi_f(M)=\operatorname*{colim}_{n\in\mathbb N_{\rm div}}
      \underline\Upsilon_f(M\otimes f_\eta^*K_n).
\end{equation}
Here the notation denotes the filtered poset of positive
integers with arrows $n\to m$ for $n\mid m$.
This is Saito's coefficient construction
\cite[Proposition 5.7, especially (5.7.6)]{SaitoFormalism}.
The finite-cover units are not equivalences.  Their normalized
trace retractions are $n^{-1}\operatorname{Tr}$ for $q_n$
and $r^{-1}\operatorname{Tr}$ for the transition induced by $q_r$.
Thus neither the isomorphism
marks on (5.7.4)--(5.7.5) of that preprint nor an
unnormalized trace are used.
For a bounded constructible input it stabilizes after taking
sufficiently divisible $n$, degree by degree.  The comparison
with the ramified-cover formula uses
$q_n^*\mathcal L\simeq\mathcal L$, $e_j\mapsto n^j e_j$,
and the finite-cover projection formula.  These maps respect
inclusions, multiplication and $q_m=q_nq_r$; hence the
comparison is one of the actual diagrams.  Properness of
the cover alone would not prove this comparison, since its
function changes by $z\mapsto z^n$.

These identifications retain both monodromy operators.
Write $\rho_n=\exp(2\pi i/n)$ and let
$d_{\rho_n}^*$ be the deck pullback on $K_n$.  With the
fiber basis $\delta_j$ at the points $\rho_n^j$, positive
local monodromy sends $\delta_j$ to $\delta_{j+1}$,
whereas $d_{\rho_n}^*$ sends it to $\delta_{j-1}$.
For $n$ divisible by the order of $T_s$, evaluation at
$\delta_0$ identifies the selected semisimple-invariant
factor with the original nearby fiber, by
\[
 v\longmapsto\sum_{j=0}^{n-1}T_s^jv\otimes\delta_j.
\]
Under this identification $d_{\rho_n}^*$ is $T_s$.
For $n\mid m$ the coefficient unit sends
$\delta_j$ to $\sum_{k\equiv j\ ({\rm mod}\ n)}\delta_k$,
so these identifications and the deck actions commute
with the actual transition maps.  The nilpotent operator
in the coefficient formula is $N$ from the unipotent
construction.  On a ramified cover it is $N_n=nN$, so
the same operator there is $N_n/n$.  This specifies
$T_s$ and $N:\Psi_f\to\Psi_f(-1)$ in Hodge coefficients;
their usual combination is the full monodromy after
rational realization with the fixed Tate normalization.
The underlying functor is used below, and these operators
are retained by construction rather than recovered from
an objectwise comparison.
On finite-type schemes the same coefficient units realize
the usual total specialization.  The unit lands in the
unipotent summand of Saito's decomposition in
\cite[Proposition 5.7]{SaitoFormalism}.  Thus the cofiber
shifted by $[-1]$, on a perverse input, is identified
naturally with the direct sum of Saito's unipotent vanishing
cycles and the non-unipotent nearby cycles.  It is the usual
perverse total vanishing-cycle functor.  Applying the
preceding exact-functor argument to this heart-valued functor
gives the separate bounded enhanced comparison for total
vanishing cycles used by the ordinary-input construction.

The algebras $K_n$, their unit maps and $\mathcal L$ supply
the lax symmetric monoidal constraints in these nearby-cycle
coefficient formulas.
In the unipotent target the tensor has the diagonal operator
$N\otimes1+1\otimes N$.  Only constant-factor linearity
and transport of the diagrams already specified below will
be used; no enhanced Thom--Sebastiani theorem for arbitrary
pairs of functions is inferred here.

Write $\Phi_f=\cofib(i^*\to\Psi_fj^*)$ for unshifted ordinary
vanishing cycles, with $\Psi_f$ given by
\eqref{app:mon:eq:nearby-total}.  Thus $\Phi_0K=K[1]$ and $\Phi_f[-1]$
is perverse exact.  For $f:Y\to\A^1$, the ordinary-input
monodromic construction, with new variable $v$, is
\begin{equation}\label{app:mon:eq:ordinary}
 V_f^v(K)=J_v(j_v)_!\Phi_{f/v}p_v^*K,
 \qquad p_v:Y\times{\Gm}_v\to Y.
\end{equation}
There is no additional shift in \eqref{app:mon:eq:ordinary}.
The shifts in $p_v^*[1]$ and $\Phi[-1]$ cancel.
DM (29), Example 2.11 and Remark 2.12 give
perverse exactness and $V_0^v\simeq I_Y$.
The expression before $J_v$ is already monodromic and has zero
$*$-restriction at $v=0$; the projector is consequently redundant.

\subsection{Independent monodromic parameters}

\begin{lemma}[Contraction and transverse parameters]\label{app:mon:lem:parameter}
For a geometrically monodromic constructible object
$F$ on $Z\times\A^1_u$, the natural map
$\pi_{u,*}F\to i_u^*F$ is an equivalence.
In particular, $\pi_{u,*}F=0$ is equivalent to
$i_u^*F=0$, or to $F\simeq j_{u,!}j_u^*F$.
The canonical comparison between $J$ and arbitrary base pullback is
an equivalence.

If $g:Z\to\A^1$ is independent of $u$, then ordinary vanishing cycles
along $g$ preserve $u$-monodromicity and its kernel subcategory.
Their forward exchange with restriction to a fixed nonzero value
of $u$ is an equivalence.
\end{lemma}

\begin{proof}
For the contraction statement on underlying constructible complexes,
see \cite[\S2, before (2.1)]{SaitoTS}.
Its natural map is the restriction of the adjunction counit.
Conservativity of realization on constructible Hodge objects proves
the Hodge assertion.  Comparing the two contraction maps identifies
the base-change comparison for $\pi_{u,*}$ with the identical
zero-section pullback.

Saito (2.3), (2.6), (2.7) describe monodromic complexes on the
punctured parameter as complexes on $Z$ with monodromy.
Over a small simply connected parameter open set, they are
locally products after rational realization.  The defining
nearby-cycle formula therefore commutes with restriction there.
For a kernel object, compute the nearby-cycle stalk at $u=0$ using
cofinal product neighborhoods $U\times D_u$.  On the
generic-fiber cover, contraction in $D_u$ gives zero direct image
for the monodromic extension by zero.  The nearby-cycle stalk, and
hence the vanishing-cycle stalk, is zero.  The general monodromic
case follows from the projector triangle and the constant case.
The comparison maps here are the forward Hodge exchanges; realization
is used only to prove that they are equivalences.
\end{proof}

For two independent parameters, the same description gives commuting
monodromies and product-constructible local models.  We use the term
bi-monodromic for this separately geometrically monodromic category.

\begin{lemma}[Addition on arbitrary bi-monodromic coefficients]
\label{app:mon:lem:addition}
Let $a:Z\times\A^1_u\times\A^1_v\to Z\times\A^1_s$ be
$s=u+v$.  The functor $J_sa_*$ on bi-monodromic constructible
objects is perverse exact.  If $G$ has zero $*$-restriction on both
coordinate axes, then $a_*G$ is already in the $s$-kernel.
The assertion does not require $G$ to be an external product.
\end{lemma}

\begin{proof}
First assume the two zero-axis conditions.  On $s\ne0$, the change of
variables $(s,z)\mapsto(sz,s(1-z))$ and the parameter description
show monodromicity of $a_*G$.
Furthermore,
\[
 \pi_{s,*}a_*G=\pi_{uv,*}G
             =\pi_{u,*}\pi_{v,*}G=0.
\]
The same local trivialization proves that the canonical base-change
map to $s=1$ is an equivalence.  Put
$K=G|_{u=z,v=1-z}$.  It has zero stalks at $z=0,1$ and is
locally constant in the other parameter points.  \cite[Lemma 2.3]{SaitoTS},
which permits arbitrary such $K$, gives on underlying complexes
\begin{equation}\label{app:mon:eq:midpoint}
 e_1^*a_*G[-1]\simeq i_{(1/2,1/2)}^*G[-2].
\end{equation}
The right side is perverse for perverse $G$, by its local product
description in the two nonzero parameters.  The functor
$e_1^*[-1]$ is perverse exact and conservative on the monodromic
kernel, so the assertion follows.
Equation \eqref{app:mon:eq:midpoint} is not being asserted as a comparison
of the ordinary Hodge tensor with monodromic convolution.
It is only a realization calculation of cohomological degree.

For general $G$, apply the exact projectors $J_u,J_v$.
They commute canonically.  In the coordinates $(s,v)$,
\[
 a_*\pi_u^*H=\pi_s^*\pi_{v,*}H.
\]
Thus $J_sa_*$ kills the terms constant in either input parameter,
and the projector units induce
\[
 J_sa_*G\simeq a_*J_uJ_vG.
\]
This reduces to the two-kernel case.  Finite cohomological amplitude
on finite-type windows and finite Postnikov truncations give the
same statement on constructible $D^+$.
\end{proof}

\subsection{The construction}

For $f:X\to\A^1$, regard $F\in\BB(X)$ as an ordinary Hodge
coefficient on $X\times\A^1_u$ and define
\begin{equation}\label{app:mon:eq:extension}
 \widetilde E_f(F)
   =J_sa_*V_{f\circ\mathrm{pr}_X}^v(F),
 \quad
 a:X_0\times\A^1_u\times\A^1_v\to X_0\times\A^1_s.
\end{equation}
The new parameter is monodromic by the ordinary-input DM construction;
the old one remains monodromic by Lemma \ref{app:mon:lem:parameter}.

\begin{theorem}\label{app:mon:thm:extension}
Formula \eqref{app:mon:eq:extension} descends to an enhanced exact,
perverse-exact functor
\[
 E_f:\MM(X)\longrightarrow\MM(X_0).
\]
It has natural equivalences
\[
 E_0\simeq\id,\qquad E_f I_X\simeq V_f.
\]
It preserves constructible $D^+$ on finite-type windows.
\end{theorem}

\begin{proof}
For an old constant $\pi_u^*K$, smooth exchange gives
$V_f^v(\pi_u^*K)\simeq\pi_u^*V_f^v(K)$.  The coordinate change
from the previous proof then gives
\[
 a_*V_f^v(\pi_u^*K)
 \simeq\pi_s^*\pi_{v,*}V_f^v(K)=0.
\]
Thus the old constants are killed as objects, before the last
projector.  Applying the enhanced exact functor to the projector
triangle gives
$\widetilde E_f(F)\simeq\widetilde E_f(J_uF)$ and hence descent.

For $f=0$, \eqref{app:mon:eq:ordinary} is
$F\boxtimes j_!\Q_{\Gm}[1]$.  DM's convolution formula for $J$
gives $\widetilde E_0(F)\simeq J_sJ_sF\simeq J_sF$.

For the ordinary embedding, killing constants first gives
\[
 E_f(I_XK)\simeq\widetilde E_f(i_{u,*}K).
\]
Proper exchange for the old zero section moves $V^v$ past
$i_{u,*}$.  On that support, addition is the identity on the new
variable $v$, giving $V_f(K)$.
Perverse exactness follows from that of $V^v$ and
Lemma \ref{app:mon:lem:addition}, including for its non-external-product
outputs.  The bounded-below assertion follows degreewise from finite
amplitude on the auxiliary finite-type spaces.
\end{proof}

\subsection{The specified restricted nonproper exchange}

The following lemma proves an equivalence of a particular forward
right mate, not merely an isomorphism of its source and target.

\begin{lemma}\label{app:mon:lem:restricted}
Let $F,H$ be monodromic kernel coefficients in independent
parameters $u,w$ over $Z$, and let $g:Z\to\A^1$ be independent
of these parameters.  The right mate of forward pullback exchange,
\begin{equation}\label{app:mon:eq:restricted}
 e_a:\Phi_g a_*(F\boxtimes_ZH)
      \longrightarrow a_*\Phi_g(F\boxtimes_ZH),
\end{equation}
is an equivalence.
\end{lemma}

\begin{proof}
The map is first constructed by enhanced Hodge adjunction.
Apply realization.  Both objects are in the monodromic kernel for
$t=u+w$, by Lemmas \ref{app:mon:lem:parameter} and \ref{app:mon:lem:addition},
so restriction to $t=1$ is conservative.
The canonical base-change comparison there is an equivalence by
the local product description for $t\ne0$.  Let
\[
 K=(F\boxtimes_ZH)|_{u=z,w=1-z},\quad
 I=(0,1),\quad\overline I=[0,1].
\]
The first comparison in the proof of \cite[Lemma 2.3]{SaitoTS} is the
restriction map
\[
 \alpha_K:R\mathrm{pr}_*K
      \longrightarrow
 R\mathrm{pr}_{\overline I,*}(K|_{\overline I}).
\]
It is an equivalence.  The mate composition identity, applied to
the adjunction unit of the interval inclusion, gives the commuting
square with upper horizontal arrow $e_{\mathrm{pr}}$ and lower
horizontal arrow the proper exchange
$e_{\mathrm{pr}_{\overline I}}$:
\[
\begin{array}{ccc}
 \Phi_gR\mathrm{pr}_*K
 &\longrightarrow&R\mathrm{pr}_*\Phi_gK\\
 \downarrow && \downarrow\\
 \Phi_gR\mathrm{pr}_{\overline I,*}K|_{\overline I}
 &\longrightarrow&
 R\mathrm{pr}_{\overline I,*}\Phi_g(K|_{\overline I}).
\end{array}
\]
The right vertical arrow includes the forward parameter restriction
exchange.  It is an equivalence by Lemma \ref{app:mon:lem:parameter}, also
at the endpoints where the stalks vanish.  The vertical arrows
are the same restriction maps used by Saito, not new arbitrary
identifications.  The bottom arrow is an equivalence because
$\overline I$ is compact.  On $I$, trivializing the parameter local
system identifies it with the identity tensored with
$R\Gamma_c(I,\Q)=\Q[-1]$.

Consequently the realization of the specified arrow
\eqref{app:mon:eq:restricted} is an equivalence.  Realization commutes
with the nearby-cycle coefficient construction and its adjunction
maps, so its conservativity proves the original Hodge claim.
The real interval is used only for this Betti test of an already
constructed Hodge morphism.
\end{proof}

\begin{proposition}[Constant monodromic factors]\label{app:mon:prop:linear}
For bounded constructible $M\in\MM(\mathrm{pt})$ there is a
specified natural equivalence
\[
 E_f(F\otimes_{\mon}M)\longrightarrow
 E_f(F)\otimes_{\mon}M.
\]
It is compatible with units, multiplication of constant factors,
and their enhanced associativity homotopies.
\end{proposition}

\begin{proof}
Use variables $u,w$ for $F,M$ and $v$ for the newly generated
monodromy.  Take the forward right mate
\[
 V_f^v a_{uw,*}(F\boxtimes M)
 \longrightarrow a_{uw,*}V_f^v(F\boxtimes M).
\]
On $v\ne0$ this is Lemma \ref{app:mon:lem:restricted} with $g=f/v$.
The map $a_{uw}$ is independent of $v$.  Its direct image preserves
$v$-monodromicity: on punctured simply connected parameter opens,
this follows after rational realization from the product description
and smooth base change.  The identity
$\pi_{v,*}a_{uw,*}=a_{uw,*}\pi_{v,*}$ then shows that it preserves
the new-$v$ kernel.  Both objects therefore lie in that kernel, so
the specified comparison is an equivalence before restriction as well.
This also verifies the $j_{v,!}a_*\to a_*j_{v,!}$ comparison in
this restricted situation.
Ordinary vanishing cycles commute with the independent exterior
factor $M$.  Applying total addition in $u,v,w$ gives the displayed
map.  Its structural homotopies are the mate composition homotopies,
the external-product comparisons, and the associativity of addition.
For the unit, use naturality along
$\delta_0\to j_!\Q_{\Gm}[1]$: addition on $\delta_0$ is the identity,
and the constant cofiber is killed by the projector.  This gives the
unit comparison and its homotopy from the same construction.
No uniqueness of an enhanced lift of a triangulated isomorphism is
invoked.
\end{proof}

\paragraph{The quadratic check.}
Let $\Theta=\Th$ be the perverse monodromic point object defined
by the double-cover projector in Section~\ref{sec:fock}.
For $r:\Gm\to\Gm$, $r(x)=x^2$, let $L_-$ be the
anti-invariant summand of $r_*\Q_{\Gm}$ with its induced Hodge
structure. Then $\Theta$ is represented by $j_!L_-[1]$, so
$\Theta^{\otimes2}=I\Q(-1)$ and
$\mathbb L^{1/2}=\Theta[-1]$.
For $f=x^2$ and
$F=I\Q_{\A^1_x}\otimes\Theta$ one obtains
\[
 V_{x^2}^v(F)=\Theta_u\boxtimes\Theta_v[-1],
 \qquad
 E_{x^2}(F)
   =a_*(\Theta_u\boxtimes\Theta_v)[-1]
   =I\Q(-1)[-1].
\]
Thus the Tate factor is retained. Ordinary diagonal pullback of
$\Theta_u\boxtimes\Theta_v[-1]$ instead gives
$j_!\Q_{\Gm}[1]=I\Q$, losing the Tate twist and changing the shift.

\subsection{Exchanges and their enhanced mates}

For $h:X\to Y$ over $\A^1$, the underlying open-immersion
exchange used here is the following specified mate:
\[
\begin{split}
 h^*(j_Y)_*
 &\xrightarrow{\eta_{j_X}}
 (j_X)_*j_X^*h^*(j_Y)_*\\
 &\simeq(j_X)_*h_\eta^*j_Y^*(j_Y)_*
 \xrightarrow{\epsilon_{j_Y}}(j_X)_*h_\eta^*.
\end{split}
\]
After $i_X^*$ this gives
$h_0^*i_Y^*(j_Y)_*\to i_X^*(j_X)_*h_\eta^*$.
It is $B_{\Gm}$-linear and respects $c_f$, since these
structures use the same pullback and adjunction counit.
Apply the bar functor in
\eqref{app:mon:eq:nearby-module} to obtain the forward
unipotent exchange.  Equivalently, apply the displayed mate
to each coefficient $E_k$ in
\eqref{app:mon:eq:nearby-log} and take its colimit.
The two constructions are identified by the actual natural
bar comparison used there.  Pullback identifies
$h_\eta^*f_\eta^*K_n=g_\eta^*K_n$ and commutes with the
specified units $K_n\to K_m$; hence
\eqref{app:mon:eq:nearby-total} gives the total exchange.
The specialization map is induced by the unit coefficient
$\Q\to\mathcal L\otimes K_n$.  Its square with this
exchange is the adjunction unit--counit square.  Taking its
cofiber gives the ordinary $\Phi$ exchange.

For composable $X\xrightarrow{h}Y\xrightarrow{k}Z$,
the mate of the pasted pullback square supplies the specified
homotopy
\[
 \Ex_{kh}\simeq(\Ex_h\,k^*)
                    (h_0^*\Ex_k).
\]
Indeed expansion by the displayed formula cancels the
adjacent unit--counit pairs by their triangle homotopies.
This is the mate operation on the mapping spaces of
adjunction squares; applying it to a higher simplex gives
the corresponding higher pasting simplex.  It therefore
preserves the specified composition cells in every
dimension; see \cite[Theorem 3.1.11, Proposition 3.2.7
and Theorem 5.3.5]{HHLNMates}.  The bar construction, filtered coefficient
colimits and functorial cofibers are functors on these
diagram categories, so preserve those cells as well.
No cells are chosen by lifting equalities from the
triangulated category.  The exchange is a forward lax
transformation and is not inverted for arbitrary $h$.

For $h:X\to Y$, $g=fh$, the comparisons
\[
 h_0^*J_s\simeq J_sh_0^*,\quad
 h_0^*a_*\longrightarrow a_*h_{0,uv}^*,\quad
 h_{0,u}^*V_f^v\longrightarrow V_g^vh_u^*
\]
define
\[
 \Ex_h:h_0^*E_f\longrightarrow E_gh^*.
\]
It is an equivalence for smooth $h$.
Its right mate on $K$ is precisely
\begin{equation}\label{app:mon:eq:mate}
 E_fh_*K\longrightarrow h_{0,*}h_0^*E_fh_*K
 \xrightarrow{h_{0,*}\Ex_h}
 h_{0,*}E_gh^*h_*K\longrightarrow h_{0,*}E_gK.
\end{equation}
All arrows are used in the indicated direction.
For proper $h$ within Tubach's proper-comparison range
(in particular proper representable-by-DM maps),
ordinary proper exchange and proper base change through the
$j_!$ factors identify \eqref{app:mon:eq:mate} itself as an equivalence.
The identification with the factorwise proper construction is the
Beck--Chevalley mate identity.

The exchanges and mates satisfy their composition homotopies in
enhanced functor categories.  Consequently $E_f$ acts on every
specified enhanced finite diagram, including its square homotopies,
binary composition paths and higher simplices.  This conclusion
uses the explicit enhanced construction, not ordinary models for
the vertices.

\subsection{Stacks and the bounded-below scope}

On finite-type Artin-stack windows, impose geometric monodromicity
smooth locally.  Tubach's smooth descent and the smooth equivalence
for $\Ex_h$ descend the categories, functors and natural
transformations through the full ordinary smooth nerve.
Perverse exactness is checked on an atlas using the same normalized
smooth shifts on source and target. On the existing descent data a
degeneracy has a smooth face as a left inverse. The composition cell
for forward exchange, together with the equivalence for that smooth
face, identifies its exchange with an equivalence on these pulled-back
coefficients. Thus the comparisons use the full nerve, including
degeneracies.

The three extensions of scope are separate.  First the
comparison with Saito on bounded finite-type schemes is
the exact-functor comparison in
Section~\ref{app:mon:nearby-model}.  Second its forward
exchanges and their cells are supplied by the displayed
adjunction formula, the coefficient diagram and the bar
comparison, independently of the heart comparison.
Third, on each finite-type scheme chart, a fixed output
perverse degree for a bounded-below input depends on a
finite Postnikov truncation: ordinary nearby and vanishing
cycles have the stated shifted exactness, and the finitely
many representable auxiliary maps have finite amplitude
on that chart.  Apply the bounded comparison to this
truncation and use its naturality for further truncations.
This proves the degreewise constructible $D^+$ statements
for the functors and their actual finite diagrams.  It does
not assert a uniform global upper amplitude for direct
image between arbitrary Artin stacks.

For a general finite-type stack direct image $h_*$ use
Tubach Theorem 3.8(2) in its bounded-below range, with
realization compatibility from Proposition 3.16.  On an
ordinary smooth nerve with common lower bound $b$, the
fiber of the $m$th totalization step lies in standard
degrees at least $b+m$.  Thus a fixed degree uses only a
finite partial totalization and the finitely many chartwise
truncations just considered.  Composition and mate cells
are restricted from the same enhanced diagrams before
these degreewise checks.  This is the claimed extension
to finite-type stack windows and cohomologically
constructible $D^+$.

The construction in this appendix supplies an enhanced functor and
the specified exchange maps. Its use on existing finite diagrams
does not require a fully coherent enhanced Thom--Sebastiani
equivalence for two arbitrary monodromic-input functions.

\section{Finite binary paths from a single deformation}
\label{app:binary-paths}

We record the finite comparison needed in
Section~\ref{sec:hecke}.  All deformations in this appendix are
formed in derived stacks, before classical truncation.  The enhanced
ordinary Hodge six operations are then applied to their classical
truncations.  In particular, nil invariance of the coefficient system
does not replace a derived normal deformation by the deformation of
its classical source.  We use the enhanced system of \cite{Tubach},
including localization, smooth purity, and representable proper base
change.  The coefficient categories may be presentable here; the
coefficientwise bounds required in the application are imposed in
Section~\ref{phys:mmhm-section}.

Write
\[
 \operatorname{BM}_k(Z)
   =\operatorname{Map}(\Q_Z,\omega_Z\LL^k),
 \qquad \LL=\Q(-1)[-2].
\]
These are mapping spectra, with their paths retained.  For a smooth
map $p:E\to B$ of relative dimension $e$, purity
$p^!=p^*\LL^{-e}$ gives
\[
 p^\sharp:\operatorname{BM}_k(B)
          \longrightarrow\operatorname{BM}_{k+e}(E).
\]
If $\pi:[E_1/E_0]\to B$ is a vector bundle stack, ordinary pullback
$\pi^*$ is fully faithful.  Indeed, the nerve of the vector-bundle
atlas has terms $E_1\times_BE_0^j$.  On mapping spectra, the
homotopy-invariance units on these vector bundles identify the
entire descent diagram with the constant diagram on the base.
Consequently $\id\to\pi_*\pi^*$ is an equivalence, and smooth
purity makes $\pi^\sharp$ an equivalence in the indicated grading.
This includes negative-dimensional vector bundle stacks and does
not require their projections to be proper.

For a quasi-smooth map $f:X\to Y$, let $\mathcal D_f$ and $N_f$
be its derived normal deformation and normal bundle stack.  Its
generic fiber is $Y\times\Gm$.  The localization boundary,
composed with the coordinate splitting normalized by the unit
section $t=1$, gives
\[
 \operatorname{sp}_f=\partial_f\gamma_t:
 \operatorname{BM}_k(Y)\longrightarrow\operatorname{BM}_k(N_f).
\]
We fix this order.  The identity $\partial_0\gamma_t\simeq\id$
is the splitting homotopy for the trivial divisor
$Y\times\{0\}\subset Y\times\A^1$, not an assertion that
general specialization is the identity.
This is the single-deformation construction of
\cite[Constructions 3.1, 3.4, 3.6]{Khan}; it uses no composition
theorem.  Localization triangles, the coordinate splitting, and
smooth-purity identifications are used as enhanced natural
transformations throughout.

\subsection*{Relative localization with specified boundary cells}

For a finite-type morphism $r:Z\to Y$, write $\mathcal H(Y)$ for
the enhanced ordinary Hodge category of the classical truncation of $Y$,
and set
\[
 \mathsf B_k(Z/Y)
   =\operatorname{Map}_{\mathcal H(Z)}
       (\Q_Z,r^!\Q_Y\LL^k)
   \simeq
     \operatorname{Map}_{\mathcal H(Y)}
       (r_!\Q_Z,\Q_Y\LL^k).
\]
The equivalence is the actual adjunction equivalence of mapping spectra.
All the squares below are formed in derived stacks before applying
classical truncation and the Hodge operations.

Consider a cartesian square
\[
 \begin{array}{ccc}
 Z'&\xrightarrow{v}&Z\\
 {\scriptstyle r'}\downarrow&&\downarrow{\scriptstyle r}\\
 Y'&\xrightarrow{g}&Y.
 \end{array}
\]
Define a map of spectra
\[
 \Lambda_g^Z:\mathsf B_k(Z/Y)\longrightarrow
                    \mathsf B_k(Z'/Y')
\]
by taking the left transpose, applying $g^*$, and using the
six-operation base-change equivalence for $!$-pushforward:
\[
 r'_!\Q_{Z'}\simeq g^*r_!\Q_Z
       \longrightarrow g^*(\Q_Y\LL^k)=\Q_{Y'}\LL^k.
\]
This uses the equivalence $g^*r_!\simeq r'_!v^*$ from the enhanced
six operations.  It does not invert a mixed $(*,!)$ exchange.
Under the adjunction $r'_!\dashv(r')^!$, the same map is
\[
 \Q_{Z'}\longrightarrow v^*r^!\Q_Y\LL^k
       \xrightarrow{\operatorname{Ex}^{*!}}
                    (r')^!\Q_{Y'}\LL^k,
\]
where the forward exchange is, explicitly,
\[
 v^*r^!
 \xrightarrow{\eta_{r'}}
 (r')^!r'_!v^*r^!
 \simeq (r')^!g^*r_!r^!
 \xrightarrow{\epsilon_r}
 (r')^!g^*.
\]
The identification of these two formulas is the adjunction-mate
homotopy, including the unit and counit identities.  Thus
$\Lambda_g^Z$ is the particular bivariant pullback needed in the
graph formula.

\paragraph{A relative map of localization triangles.}
Let $f:X\to Y$ be one of the quasi-smooth closed immersions under
consideration.  Write
\[
 i:N_f\hookrightarrow\mathcal D_f,
 \qquad j:Y\times\Gm\hookrightarrow\mathcal D_f,
 \qquad r_f:\mathcal D_f\to Y.
\]
The coefficient localization triangle has the direction
\[
 j_!\Q_{Y\times\Gm}\longrightarrow\Q_{\mathcal D_f}
     \longrightarrow i_*\Q_{N_f}
     \longrightarrow\Sigma j_!\Q_{Y\times\Gm}.
\]
Apply $(r_f)_!$ and then
$\operatorname{Map}_{\mathcal H(Y)}(-,\Q_Y\LL^k)$.
Because the latter is contravariantly exact, the resulting triangle
of spectra has the direction
\[
 \mathsf B_k(N_f/Y)\longrightarrow
 \mathsf B_k(\mathcal D_f/Y)\longrightarrow
 \mathsf B_k(Y\times\Gm/Y)\longrightarrow
                 \Sigma\mathsf B_k(N_f/Y).
\]
In particular its desuspended boundary is
\[
 \partial_f^{\mathrm{rel}}:
 \Sigma^{-1}\mathsf B_k(Y\times\Gm/Y)
          \longrightarrow\mathsf B_k(N_f/Y).
\]

Suppose $f':X'\to Y'$ is the derived base change of $f$ along $g$.
By \cite[Proposition 3.12]{HKR},
$\mathcal D_{f'}\simeq\mathcal D_f\times_Y Y'$ and
$N_{f'}\simeq N_f\times_Y Y'$; the same statement holds for the
generic open.  Apply $g^*$ to the pushed coefficient triangle
above.  Its three terms identify, by $!$-base change, with the
three terms of the pushed coefficient triangle for $f'$.
These are identifications of the triangle itself, not just of
its objects.  Passing to the relative mapping spectra therefore
gives the map of exact triangles whose vertical maps are the
$\Lambda_g$ just defined.  Its boundary square supplies the cell
\[
 \Lambda_g^{N_f}\partial_f^{\mathrm{rel}}
   \simeq
 \partial_{f'}^{\mathrm{rel}}
           \Sigma^{-1}\Lambda_g^{Y\times\Gm}.
\]
This construction is valid for arbitrary $g$; it does not require
a pullback map between absolute Borel--Moore spectra.

\paragraph{The coordinate map, including its shift.}
Use the splitting defined by the unit section $t=1$ in the trivial
family $Y\times\A^1$.  In the present grading it reads
\[
 \Sigma^{-1}\mathsf B_k(Y\times\Gm/Y)
 \simeq
 \mathsf B_k(Y/Y)\oplus
             \Sigma^{-1}\mathsf B_{k-1}(Y/Y).
\]
Let $\gamma_{t,Y}$ be the inclusion of the first summand.  Choose
the boundary convention of this actual localization triangle, so
that the boundary for $Y\times\{0\}\subset Y\times\A^1$
satisfies $\partial_0\gamma_{t,Y}\simeq\id$ with its splitting
homotopy.  Equivalently, if $p:Y\times\Gm\to Y$ is the projection,
then
\[
 \gamma_{t,Y}=\{t\}\cap p^\sharp,
 \qquad
 p^\sharp:\mathsf B_k(Y/Y)\to
                   \mathsf B_{k+1}(Y\times\Gm/Y),
\]
where the coordinate class is the morphism
\[
 \{t\}:\Q_{Y\times\Gm}\longrightarrow
          \Q_{Y\times\Gm}\LL^{-1}[-1].
\]
Thus multiplication by $\{t\}$ lowers the Tate index by one and
places the result in $\Sigma^{-1}\mathsf B_k(Y\times\Gm/Y)$.
The shift is essential: specialization is
\[
 \operatorname{sp}^{\mathrm{rel}}_f
   =\partial_f^{\mathrm{rel}}\gamma_{t,Y}:
 \mathsf B_k(Y/Y)\longrightarrow\mathsf B_k(N_f/Y).
\]
This is the single-deformation construction of
\cite[Construction 3.1]{Khan}, expressed in relative Hodge spectra.
The unit section, its splitting, and the coordinate $t$ are all
preserved by the base-change square.  They give the specified
homotopy
\[
 (\Sigma^{-1}\Lambda_g^{Y\times\Gm})\gamma_{t,Y}
       \simeq\gamma_{t,Y'}\Lambda_g^Y.
\]
Together with the boundary square this gives a homotopy of maps
of spectra
\[
 \Lambda_g^{N_f}\operatorname{sp}^{\mathrm{rel}}_f
       \simeq
 \operatorname{sp}^{\mathrm{rel}}_{f'}\Lambda_g^Y.
\]

\paragraph{The Thom equivalence and its base-change cell.}
Let $c$ be the codimension of $f$, and let $\pi_f:N_f\to X$
be its rank-$c$ vector bundle.  Ordinary pullback, smooth purity,
and $!$-composition give the actual equivalence
\[
 \pi_f^\sharp:\mathsf B_{k-c}(X/Y)
                 \xrightarrow{\sim}\mathsf B_k(N_f/Y).
\]
It is an equivalence because $\pi_f^*$ is fully faithful, as
proved by homotopy invariance.  The square
\[
 \begin{array}{ccc}
 N_{f'}&\longrightarrow&N_f\\
 \pi_{f'}\downarrow&&\downarrow\pi_f\\
 X'&\longrightarrow&X
 \end{array}
\]
is cartesian.  Smooth-purity base change for this square, together
with the pasting cell for the forward exchanges of $f$ and
$\pi_f$, gives a commutative square of spectra
\[
 \begin{array}{ccc}
 \mathsf B_{k-c}(X/Y)&\xrightarrow{\pi_f^\sharp}&
                         \mathsf B_k(N_f/Y)\\
 \Lambda_g^X\downarrow&&\downarrow\Lambda_g^{N_f}\\
 \mathsf B_{k-c}(X'/Y')&\xrightarrow{\pi_{f'}^\sharp}&
                         \mathsf B_k(N_{f'}/Y').
 \end{array}
\]
Here the mixed exchange for $f$ is used only forwards.  Only the
smooth-purity exchange for the cartesian vector-bundle square is
an equivalence.  Invert the Thom natural equivalence in the
category of these diagrams; its inverse data there are
contractible.  We have consequently constructed, rather than
assumed, the path
\[
 \beta_g:\Lambda_g^X(\eta_f^{\mathrm{rel}})
                \simeq\eta_{f'}^{\mathrm{rel}},
 \qquad
 \eta_f^{\mathrm{rel}}
  =(\pi_f^\sharp)^{-1}
        \operatorname{sp}^{\mathrm{rel}}_f(1_Y)
       \in\mathsf B_{-c}(X/Y).
\]
The path is the pasting of the displayed boundary, coordinate,
and inverse-Thom cells.  No quasi-smooth composition theorem is
used in this construction.

\paragraph{Comparison with the absolute grading.}
If $Y$ is smooth of dimension $a$, its positive complex purity
equivalence $\Q_Y\simeq\omega_Y\LL^a$ and $!$-composition
give, for every $Z\to Y$, an equivalence of mapping spectra
\[
 \Theta_{Y,Z}:\mathsf B_k(Z/Y)
       \xrightarrow{\sim}\operatorname{BM}_{a+k}(Z),
 \qquad
 r^!\Q_Y\LL^k\simeq\omega_Z\LL^{a+k}.
\]
This is an equivalence of the relative and absolute localization
triangles, with their boundary cells.  It also identifies the
coordinate maps and the Thom maps: the coefficient identification
is applied to the whole enhanced diagram.  In particular,
\[
 \Theta_{Y,Y}(1_Y)=\eta_Y^{\mathrm{sm}},\qquad
 \Theta_{Y,X}(\eta_f^{\mathrm{rel}})
   \simeq
 (\pi_f^\sharp)^{-1}
             \operatorname{sp}^{\mathrm{abs}}_f
                    (\eta_Y^{\mathrm{sm}})
       \in\operatorname{BM}_{a-c}(X).
\]

\begin{lemma}[Finite binary comparison]\label{app:finite-binary}
Let
\[
 X_0\xleftarrow{a_1}U\xrightarrow{b_1}M,
 \qquad M\xleftarrow{a_2}V\xrightarrow{b_2}X_2
\]
be correspondences of smooth, pure-dimensional finite-type
algebraic spaces over $\C$, with $M$ separated and the right
arms proper.  The statement is applied componentwise when dimensions
are only locally constant.  Put
\[
 A=V\times_{\C}U,\qquad D=U\times_M^{\mathbf R}V,
 \qquad q:D\to A,
 \qquad n=\dim U+\dim V-\dim M.
\]
There is a specified path in $\operatorname{BM}_n(D)$ from the
literal unpushed convolution of the two smooth fundamental
correspondences to a class $\eta_D^{\mathrm{abs}}$ defined from
$D\to\operatorname{pt}$ alone.  The path is natural for open
restrictions, derived equivalences of the diagrams, and smooth
changes of common retained parameters.  On common-frame nerves it
descends, with the smooth-purity factors, to the unframed class
and path.
\end{lemma}

\begin{proof}
Set $u=\dim U$, $v=\dim V$, $m=\dim M$, $a=u+v$, so $n=a-m$.
Write $p_1:D\to U$ and $p_2:D\to V$.  The mixed mate used in the
literal convolution is
\begin{equation}\label{app:mixed-mate}
 \begin{split}
 p_1^*b_1^!K
 &\longrightarrow p_2^!p_{2,!}p_1^*b_1^!K\\
 &\simeq p_2^!a_2^*b_{1,!}b_1^!K
 \longrightarrow p_2^!a_2^*K.
 \end{split}
\end{equation}
The arrows are the adjunction unit, proper base change, and the
counit.  Since $p_2$ is the proper base change of $b_1$, their
$!$-pushforwards here are their $*$-pushforwards.  No mixed mate
is asserted to be invertible.  If $d_0=\dim X_0$, the two smooth
fundamental maps and \eqref{app:mixed-mate} give
\[
 \begin{split}
 (a_1p_1)^*\omega_{X_0}
 &\longrightarrow p_1^*b_1^!\omega_M\LL^{u-d_0}\\
 &\longrightarrow p_2^!a_2^*\omega_M\LL^{u-d_0}\\
 &\longrightarrow (b_2p_2)^!\omega_{X_2}\LL^{n-d_0}.
 \end{split}
\]
Purity at the smooth source identifies this with a point of
$\operatorname{BM}_n(D)$.  Proper adjunction and the same
base-change square identify its pushforward with the actual
composed operators, including the adjunction homotopy.

First consider a closed section $s:B_0\to E$ of a smooth map
$p:E\to B_0$.  Its single deformation is smooth over
$B_0\times\A^1$, as is checked in an \'etale smooth-section chart.
Its generic and special maps are $p$ and $N_s\to B_0$.
Smooth pullback of the localization triangle for
$B_0\times\{0\}\subset B_0\times\A^1$, applied to
$\gamma_t(1)$, gives the boundary homotopy identifying the
section deformation class followed by smooth purity with the
identity.  Cancelling the normal-bundle equivalence fixes the
positive complex normalization.  This is precisely the preceding
single-deformation argument of
\cite[\S3.2.14, Lemma 3.2.15, Corollary 3.2.17]{DJK};
the double-deformation argument of \S3.2.19 is not used.

Factor $b_1$ as its graph $\gamma:U\hookrightarrow B=M\times U$
and the smooth projection $B\to M$.  Pasting the two mixed
mates gives \eqref{app:mixed-mate} by the adjunction triangle
identities; for the projection one retains $!$-pushforward in
this pasting.  Its factor is smooth purity.  The graph is a
closed section of the other projection $B\to U$, so the previous
paragraph supplies its normalization and its path.  Let
$g=a_2\times\id_U:A\to B$.  The derived graph square is cartesian.
The pulled graph class is the morphism
\begin{equation}\label{app:graph-pullback}
 \Q_D\longrightarrow
 p_1^*\gamma^!\Q_B\LL^{-m}
 \xrightarrow{\operatorname{Ex}^{*!}}
 q^!\Q_A\LL^{-m}.
\end{equation}
Under $q_!\dashv q^!$, its transpose is the pullback of the
same graph counit, preceded by proper base change.  This
identifies the actual bivariant map, not just its class name.

We now apply the relative construction to $\gamma:U\hookrightarrow B=M\times U$,
$g=a_2\times\id_U:A\to B$, and its derived base change
$q:D\to A$.  Both quasi-smooth closed immersions have virtual
codimension $m$.
The smooth-section normalization gives a path
\[
 \sigma_\gamma:\alpha_\gamma\simeq
        \eta_\gamma^{\mathrm{rel}}
       \quad\hbox{in }\mathsf B_{-m}(U/B),
\]
where $\alpha_\gamma:\Q_U\to\gamma^!\Q_B\LL^{-m}$ is the
smooth graph orientation.  It is the single-deformation section
path, transported to this relative spectrum by $\Theta_{B,U}$;
it is not merely an equality of orientation classes.

Under $q_!\dashv q^!$, the left transpose of
$\Lambda_g^U(\alpha_\gamma)$ is
\[
 q_!\Q_D\simeq g^*\gamma_!\Q_U
      \longrightarrow g^*\Q_B\LL^{-m}
                     =\Q_A\LL^{-m}.
\]
Thus its right transpose is exactly
\[
 \Q_D\longrightarrow p_1^*\gamma^!\Q_B\LL^{-m}
      \xrightarrow{\operatorname{Ex}^{*!}}
                         q^!\Q_A\LL^{-m}.
\]
By the graph/projection adjunction pasting in the binary proof,
applying $\Theta_{A,D}$ to this map is the literal unpushed
convolution.  Its path to the relative specialization class is
the following specified concatenation:
\[
 \begin{split}
 \text{literal convolution}
 &\simeq\Theta_{A,D}\Lambda_g^U(\alpha_\gamma)\\
 &\xrightarrow{\Theta_{A,D}\Lambda_g^U(\sigma_\gamma)}
       \Theta_{A,D}\Lambda_g^U(\eta_\gamma^{\mathrm{rel}})\\
 &\xrightarrow{\Theta_{A,D}(\beta_g)}
       \Theta_{A,D}(\eta_q^{\mathrm{rel}})\\
 &\simeq(\pi_q^\sharp)^{-1}
                    \operatorname{sp}^{\mathrm{abs}}_q
                         (\eta_A^{\mathrm{sm}}).
 \end{split}
\]
All five vertices lie in $\operatorname{BM}_{a-m}(D)$, where
$a=\dim A$.  The last equivalence is the comparison of entire
localization and Thom diagrams established above.  This is the
relative-to-absolute cell needed before the subsequent comparison
with the intrinsic absolute deformation of $D\to\operatorname{pt}$.

For subsequent use, denote this endpoint by
\begin{equation}\label{app:relative-class}
 q^\dagger\eta_A^{\mathrm{sm}}
   =(\pi_q^\sharp)^{-1}\operatorname{sp}_q(\eta_A^{\mathrm{sm}}),
 \qquad \pi_q:N_q\to D.
\end{equation}
Here $\pi_q$ has relative dimension $m$.

Independently define, for $d:D\to\operatorname{pt}$,
\[
 \eta_D^{\mathrm{abs}}
   =(\pi_d^\sharp)^{-1}\operatorname{sp}_d(1),
 \qquad N_d=[N_q/q^*T_A],
 \qquad \operatorname{reldim}(\pi_d)=-n.
\]
The deformation and its normal stack are intrinsic to $d$;
the displayed quotient is their description in the embedding $q$.
For $a_A:A\to\operatorname{pt}$,
\cite[Corollary 3.13]{HKR} gives the cartesian square
\[
 \begin{array}{ccc}
 \mathcal D_q&\xrightarrow{h}&\mathcal D_d\\
 \downarrow&&\downarrow\\
 A\times\A^1&\xrightarrow{u_A}&\mathcal D_{a_A}.
 \end{array}
\]
The bottom arrow comes from
$(A\xrightarrow{\id}A)\to(A\to\operatorname{pt})$.
Its two components are smooth, so $u_A$ and $h$ are smooth of
relative dimension $a$ by
\cite[Proposition 3.26, Remark 3.27]{HKR}.  These deformations
are Artin by \cite[Theorem 3.23]{HKR}.  The generic map of $h$
is $A\times\Gm\to\Gm$; its special map is
$h_0:N_q\to[N_q/q^*T_A]=N_d$.

The generic tangent identification includes its $t$-dependence.
In affine smooth coordinates the model for $\mathcal D_{a_A}$
is $[\A^a\times\A^1/\mathbb G_a^a]$, with action
$z\mapsto z+t\xi$.  Complex smooth purity is natural under
multiplication by $t$ on the bundle over $\Gm$: the commuting
triangle for a bundle automorphism and its projection gives
this identification by smooth-purity composition.  No path from
$t$ to $1$, or logarithm, is chosen.

Smooth pullback along $h$ gives a map of localization triangles,
hence the specified homotopy
$\operatorname{sp}_q(\eta_A^{\mathrm{sm}})
 \simeq h_0^\sharp\operatorname{sp}_d(1)$.
The actual smooth maps satisfy $\pi_q=\pi_dh_0$, with the
2-simplex supplied by the normal construction.  Their relative
dimensions are $m,-n,a$, respectively.  Smooth-purity transitivity
therefore gives the following path in $\operatorname{BM}_a(N_q)$:
\[
 \begin{split}
 \pi_q^\sharp(q^\dagger\eta_A^{\mathrm{sm}})
 &\simeq\operatorname{sp}_q(\eta_A^{\mathrm{sm}})
 \simeq h_0^\sharp\operatorname{sp}_d(1)\\
 &\simeq h_0^\sharp\pi_d^\sharp\eta_D^{\mathrm{abs}}
 \simeq\pi_q^\sharp\eta_D^{\mathrm{abs}}.
 \end{split}
\]
Cancel the actual equivalence $\pi_q^\sharp$, whose inverse
data are contractible.  Concatenating with
\eqref{app:relative-class} gives the required binary path.

\paragraph{Compatibility with the noncartesian parameter squares.}
Suppose the diagram is over $T$ and $T'\to T$ is smooth of
relative dimension $e$.  Then $U',V',M',D'$ gain relative
dimension $e$, while the absolute products
$A'=V'\times_{\C}U'$ and $B'=M'\times_{\C}U'$ gain $2e$.
In particular $m'=m+e$, $a'=a+2e$, and $n'=n+e$.
The squares for $q'/q$ and $\gamma'/\gamma$ are generally
not cartesian.  We use purity pasting, rather than a
base-change equivalence for these two squares.

For any commutative square
\[
 \begin{array}{ccc}
 X'&\xrightarrow{f'}&Y'\\
 c_X\downarrow&&\downarrow c_Y\\
 X&\xrightarrow{f}&Y
 \end{array}
\]
with $c_X,c_Y$ smooth of relative dimensions $d_X,d_Y$, define
\[
 \Phi_c:\mathsf B_k(X/Y)\longrightarrow
                    \mathsf B_{k+d_X-d_Y}(X'/Y')
\]
by the ordinary pullback of the morphism on $X$, followed by
\[
 c_X^*f^!\simeq c_X^!f^!\LL^{d_X}
       \simeq(f')^!c_Y^!\LL^{d_X}
       \simeq(f')^!c_Y^*\LL^{d_X-d_Y}.
\]
No cartesianness is claimed for this square.  Equivalently, on
left transposes use the canonical mate
\[
 \mathsf M_c:f'_!c_X^!\longrightarrow c_Y^!f_!
\]
of $c_X^!f^!\simeq(f')^!c_Y^!$, then the pullback $c_Y^!$ of
the original transpose, and finally smooth purity.  Explicitly,
$\mathsf M_c$ is the composite
\[
 f'_!c_X^!
 \longrightarrow f'_!c_X^!f^!f_!
 \simeq f'_!(f')^!c_Y^!f_!
 \longrightarrow c_Y^!f_!.
\]
It is used in this forward direction and is not asserted to be
invertible.

For the graph cube associated with $T'\to T$, the two side
squares
\[
 D'=D\times_U U',\qquad A'=A\times_B B'
\]
are cartesian.  Hence smooth base change gives the equivalences
\[
 c_D^!p_1^*\simeq(p_1')^*c_U^!,\qquad
 c_A^!g^*\simeq(g')^*c_B^!.
\]
Use these two equivalences in the transposes just displayed.
Naturality of the adjunction unit and counit supplies the
interchange homotopy between $\Phi_c\Lambda_g$ and
$\Lambda_{g'}\Phi_c$.  This is a mate-pasting cell for the
same graph counit, without inverting $\mathsf M_c$ or any
non-smooth mixed exchange.

The square in the arrow category
\[
 \begin{array}{ccc}
 (D'\to A')&\longrightarrow&(U'\to B')\\
 \downarrow&&\downarrow\\
 (D\to A)&\longrightarrow&(U\to B)
 \end{array}
\]
is cartesian, since its component squares are the two displayed
side squares.  Normal deformation preserves this limit by
\cite[Corollaries 3.10--3.11]{HKR}.  The corresponding square
of deformations, and its generic and special squares, are
therefore cartesian.
Its smooth vertical maps on deformation spaces and on normal
spaces have relative dimension $2e$, whereas $c_D,c_U$ have
relative dimension $e$ and $c_A,c_B$ have relative dimension
$2e$.  Thus $\Phi_c$ has grading change zero on the relative
deformation and normal terms and grading change $-e$ on the
relative graph terms.  The Thom rank changes from $m$ to $m+e$,
exactly accounting for that difference.

Apply the actual relative localization-triangle construction to
this cube.  It gives the compatibility cell for the boundary
homotopies; the common unit section gives the compatibility cell
for $\gamma_t$.  For the Thom maps under a vertical parameter
change, the square of the normal-bundle projections need not be
cartesian: the rank changes from $m$ to $m+e$.  Its compatibility
instead uses the actual equality
$\pi_q c_N=c_D\pi_{q'}$ and ordinary pullback composition,
together with smooth-purity composition.  Both compositions of
smooth maps have relative dimension $m+2e$:
$\operatorname{reldim}(c_N)=2e$ and
$\operatorname{reldim}(c_D)=e$.
This supplies a natural square from
$\mathsf B_{k-m}(D/A)\to\mathsf B_k(N_q/A)$ to
$\mathsf B_{k-m-e}(D'/A')\to\mathsf B_k(N_{q'}/A')$.
The analogous square for $\gamma$ has the same indices.
The horizontal graph-pullback squares remain cartesian, as used
in the earlier definition of $\beta_g$.
The pasting of these specified cells is
the compatibility of $\beta_g$, and hence of the graph path,
under the common-parameter change.  The section-normalization
diagram is treated by the same smooth-purity and localization
operations.  All maps and cells here are formed as enhanced
natural transformations of diagrams, and the inverses are taken
as natural equivalences.  Their coherences under compositions
and higher simplices are therefore those of these functorial
diagrams, rather than separately chosen pointwise homotopies.

The map $\mathcal D_{D'/\operatorname{pt}}\to
\mathcal D_{D/\operatorname{pt}}$ is smooth of relative
dimension zero.  Its generic map is the identity of $\Gm$;
write $v_0:N_{d'}\to N_d$ for its special map.  Localization
and smooth-purity composition give
\[
 v_0^\sharp\operatorname{sp}_d(1)
   \simeq\operatorname{sp}_{d'}(1),\qquad
 \pi_{d'}^\sharp c_D^\sharp
   \simeq v_0^\sharp\pi_d^\sharp.
\]
The same diagrams applied to $h,h'$ give naturality of the
relative-to-absolute path.  All these constructions are
enhanced natural transformations, so the resulting homotopies
are coherent under composition and higher simplices of
parameter changes.  Open restriction and derived equivalence
are treated by the same functorial diagrams.

Finally let $G\to T$ be the smooth common full-frame group,
of relative dimension $g$.  Write $W$ for the unframed word
and $W_0\to W$ for its common frame atlas.  At level $k$ of
its nerve, $\rho_k:W_k\to W$ has relative dimension $(k+1)g$.
For any integer $\ell$, smooth purity gives
\[
 \rho_k^*(\omega_W\LL^\ell)
   \simeq\omega_{W_k}\LL^{\ell+(k+1)g}.
\]
All face maps are smooth: projections, multiplication, and
action maps become projections after an isomorphism.  The
parameter construction therefore supplies coherent classes
and paths on these faces.  Degeneracies need not be smooth;
they are handled by the following limit argument.

The inclusion $j:\Delta_{\mathrm{inj}}\to\Delta$ is initial.
Indeed, an object of $(j\downarrow[n])$ is a monotone map
$f:[k]\to[n]$, and a morphism is an injection $\alpha$ with
$f'\alpha=f$.  Define $F(f)$ by adding one new point at the
end of each label block, including empty blocks.  Send new
points to new points under every morphism.  The inclusions
of the old points and of the new points give natural
transformations
$\id\to F\leftarrow\operatorname{const}(\id_{[n]})$.
Thus this comma category has contractible nerve, proving the
initiality criterion for limits.  Restricting the existing
cosimplicial Hodge descent mapping spectra to all faces
therefore leaves their limit unchanged.  The coherent face
classes and paths determine elements of the full descent
limit; its degeneracy coherences are recovered there.
This uses the whole nerve, not full faithfulness of pullback
to a single frame atlas.  It completes the descent and the proof.
\end{proof}

For a smooth $D$, apply the relative-to-absolute comparison to
$q=\id_D$; its relative specialization is the identity.
Thus $\eta_D^{\mathrm{abs}}$ agrees with the smooth purity class,
with positive complex multiplicity.

For the two words in Section~\ref{sec:hecke}, an equivalence
of derived words away from the diagonal identifies their
intrinsic absolute classes.  Concatenate the first path of
Lemma~\ref{app:finite-binary}, this intrinsic identification,
and the reverse of the second path.  Borel--Moore localization
then gives the supported class used there.  Discreteness is
invoked only on the smooth graph in its dimension, where
purity reduces the mapping space to
$\operatorname{Map}(\Q,R\Gamma(\mathfrak D,\Q))$ and negative
cohomology vanishes.  General derived-word mapping spaces
need not be discrete; equality of their classes alone is
not used to choose a path.

\section{Applications of the enhanced coefficient functor}
\label{app:application}

\subsection{The exact input that is used}

Use the enhanced kernel model
\[
 \MM(X)=\ker(\pi_{u,*}:\HH(X\times\A^1_u)_{\mon}\to\HH(X)),
 \qquad I_XK=J_ui_{u,*}K,
\]
with $J_uF=\cofib(\pi_u^*\pi_{u,*}F\to F)$.
The ordinary-input functor is
\[
 V_f^v(K)=J_vj_{v,!}\Phi_{f/v}p_v^*K.
\]
Here $\Phi$ is unshifted; thus no additional shift occurs in $V$.

The package \textbf{(E)} consists of the following conclusions
of Appendix~\ref{app:monodromic}: the construction
\[
 E_f(F)=J_sa_{uv,*}V_f^v(F),\qquad s=u+v,
\]
is enhanced exact and perverse exact, preserves cohomologically
constructible $D^+$ on finite-type windows, and satisfies
$E_fI\simeq V_f$ and $E_0\simeq\id$. Its constant-monodromic-factor
linearity, smooth exchanges, proper exchanges in the stated
representable range, and their mate composition homotopies are
the specified ones. We also use the \emph{restricted}
addition mate of Lemma~\ref{app:mon:lem:restricted} for an external product of independent old kernel
coefficients. No unrestricted nonproper exchange is assumed.

When convenient, extend $E_f$ and $V_f$ by the closed zero-fiber
inclusion and regard their values as objects on the original base.
Write $g_r$ for the trace potential $g_{\cA}$ on $\cA_r^L$.
All finite spectral addition maps below are representable and
proper. This is within the proper-exchange range of (E).

\subsection{Object-level Thom--Sebastiani is sufficient for closed terms}

\begin{lemma}[Four independent parameters]\label{app:application:lem:four}
Let $X_i$ be separated reduced schemes of finite type over $\C$, and let
$K_i\in\MM(X_i)$ have old kernel representatives
$F_i$ on $X_i\times\A^1_{u_i}$, and let $f_i:X_i\to\A^1$.
Assume, for these ordinary representatives, that
\[
 \Phi_{f_i-c}F_i=0\qquad(c\ne0).
\]
For bounded constructible inputs there is an isomorphism of objects
\[
 E_{f_1+f_2}(K_1\boxtimes_{\mon}K_2)
 \simeq E_{f_1}(K_1)\boxtimes_{\mon}E_{f_2}(K_2).
 \tag{C.1}\label{app:application:eq:1}
\]
For bounded-below inputs the assertion needed here holds in each
fixed perverse degree after finite Postnikov truncation.
Neither assertion includes an enhanced natural TS transformation.
\end{lemma}

\begin{proof}
Keep $u_1,u_2$ independent and introduce independent new parameters
$v_1,v_2$. If $a_u$ adds $u_1,u_2$, the first comparison, on the
punctured new parameter $v$, is exactly the restricted forward mate
from (E), with base
$Z=X_1\times X_2\times{\Gm}_v$ and function $(f_1+f_2)/v$:
\[
 V_{f_1+f_2}^v a_{u,*}(F_1\boxtimes F_2)
 \longrightarrow
 a_{u,*}V_{f_1+f_2}^v(F_1\boxtimes F_2).
 \tag{C.2}\label{app:application:eq:2}
\]
The two old factors are pulled back to $Z$ separately. Thus this
use is in the relative external-product range of that lemma.
The independent-parameter argument in
Proposition~\ref{app:mon:prop:linear} shows that $a_{u,*}$ preserves
the new-$v$ kernel.  Both sides are therefore in that kernel.
Extension by zero extends this particular equivalence across $v=0$;
it is not an appeal to arbitrary nonproper vanishing-cycle exchange.

Now $F_i$ are \emph{ordinary} Hodge complexes on the enlarged spaces
$X_i\times\A^1_{u_i}$. Apply ordinary-input monodromic TS
(\cite[Proposition 2.13(6)]{DM}, or \cite[Theorem 5.3]{SaitoTS}) to them. The
nonzero-value hypothesis ensures that there are no additional
summands supported at $f_1=c,\ f_2=-c$, $c\ne0$. This replaces the
right side of \eqref{app:application:eq:2}, at the level of objects, by new-parameter
addition of
\[
 V_{f_1}^{v_1}(F_1)\boxtimes V_{f_2}^{v_2}(F_2).
 \tag{C.3}\label{app:application:eq:3}
\]
Apply total addition
$s=u_1+u_2+v_1+v_2$ and $J_s$.
Regrouping as $(u_1+v_1)+(u_2+v_2)$ gives the right side of \eqref{app:application:eq:1}.
Kernel projectors may be inserted using their canonical
equivalences; old constants are killed as in (E).
At no point are an old and a new parameter identified before
addition.

For $D^+$ inputs, perverse exactness of $E$ and biexactness of
monodromic external product imply that a fixed output degree
depends on finitely many input degrees: if the factors have lower bounds $a_j$, a degree-$q$
contribution of factor $k$ can occur only for
$q\le n-\sum_{j\ne k}a_j$ in fixed output degree $n$.
Equivalently each factor is truncated above by the output degree
minus the sum of the lower bounds of the remaining factors.
Finite addition is
perverse exact. Apply the bounded argument to these truncations.
We require only existence of the resulting perverse-object
isomorphism, not compatible choices over an infinite tower.
\end{proof}

\begin{lemma}[The nonzero-value condition]\label{app:application:lem:hom}
The split factors occurring in the closed flag terms,
and the ordinary positive-source perverse factors,
satisfy the nonzero-value condition of Lemma \ref{app:application:lem:four}.
\end{lemma}

\begin{proof}
Use the actual normal dilation, not just an assertion about the
critical set of a function. On the split meromorphic critical
charts the fields can be given the weights used in the physical
model: $\Theta,X,s,\varepsilon$ have weight one after the indicated
central gauge adjustment, and the residue potential and the
trace potential have weight two. The cutoffs, good-factor
conditions, and flag conditions are invariant. The determinant
orientation supplies the same action on coefficients, allowing
the usual Kummer local system in the normalization.

More explicitly, on $f\ne0$ the cover $c=t^2$ identifies the
pullback of the space with $f^{-1}(1)\times{\Gm}_t$ by dilation.
In a kernel representative, the old monodromy parameter may be
scaled at the same time. Its geometric monodromicity makes the
coefficient locally a product in this nonzero parameter, including
its extension by zero at the old zero section. Thus on the cover
the coefficient is locally external in the $t$ direction.
It need not have trivial global monodromy in $t$.
Projection to $c=t^2$ is locally acyclic for that coefficient.
Consequently $\Phi_{f-c}=0$ for every $c\ne0$.
Equivariant direct image and perverse cohomology retain this
property. For the positive-source factors this also follows
directly from proper equivariant Hitchin pushforward.
\end{proof}

\begin{proposition}[Only the generators that occur]\label{app:application:prop:generators}
Let $D_\tau$ be a split closed-factor direct image occurring
before source vanishing cycles in the finite restriction proof.
After removal of the single rank-$r$ vacuum contribution, it is
of the form
\[
 D_\tau=\add_*(K_1\boxtimes_{\mon}\cdots
                 \boxtimes_{\mon}K_s)\otimes M_\tau,
 \quad s\ge2,\quad 0<r_i<r,
 \tag{C.4}\label{app:application:eq:4}
\]
or a summand of such an object; $M_\tau$ is the indicated
constant shift and Tate factor. Under (E),
$E_{g_r}(D_\tau)\in D_{\cI_r}$.
\end{proposition}

\begin{proof}
Proper exchange for finite spectral addition, Lemmas
\ref{app:application:lem:four}--\ref{app:application:lem:hom}, and constant-factor linearity
identify the object with
\[
 \add_*(E_{g_{r_1}}K_1\boxtimes_{\mon}\cdots
                 \boxtimes_{\mon}E_{g_{r_s}}K_s)\otimes M_\tau.
 \tag{C.5}\label{app:application:eq:5}
\]
These are precisely the lower-rank source-image factors specified
in the definition of $\cI_r$, with source images now
interpreted by $E$. Perverse exactness deals with the indicated
shifts and the bounded-below scope. A rational finite-group
projector, if present, makes $E(D_\tau)$ a retract of the full
object \eqref{app:application:eq:5}; Serre membership is inherited by such a retract.
No equivariant choice of the object isomorphism \eqref{app:application:eq:1} is required
for this retract argument.

Allowed constant half-Tate twists do not enlarge the source-factor
range: Proposition~\ref{app:mon:prop:linear} gives
\[
 E_{g_r}(D_\tau\otimes\Th^m[k])
 \simeq E_{g_r}(D_\tau)\otimes\Th^m[k]
\]
for every fixed pair of integers $m,k$. Tensoring with $\Th^m$
is perverse exact, so the fixed-degree Postnikov bounds are
unchanged; a fixed shift only reindexes that finite range.
For an already constructed finite-group action, the constant twist
transports the same idempotent, and exactness identifies
$\operatorname{im}(e_G\otimes\mathrm{id})$ with
$\operatorname{im}(e_G)\otimes\Th^m$. The even self-symmetry of
$\Th$ introduces no additional character. Shifts retain their
usual derived Koszul characters. No summation over all twists,
and no iteration of $E$ on arbitrary source-image objects, is used.
\end{proof}

\begin{remark}
There is no assertion $E_{g_r}(D_{\cI_r})\subset
D_{\cI_r}$. The category $\cI_r$ already includes
source images. Applying the source functor to those generators
again would be a different assertion, unnecessary here.
\end{remark}

Apply the enhanced functor $E_{g_r}$ to the \emph{already
constructed} split flag/costalk/restriction diagram. This preserves
its counits, cofibers, square homotopies, and all higher simplices.
Use \eqref{app:application:eq:5} solely to prove Serre membership of a closed-term
\emph{object}. It need not replace any map, or any cell, of that
diagram. The finite three-by-three and octahedral arguments now
give the source restriction assertions required in the comparison
proof. In particular this does not require enhanced TS cells
inside the flag paths.

\subsection{Dimensional reduction only on the surface window}

\begin{lemma}[The small descent calculation]\label{app:application:lem:constant}
For a finite-type scheme $Z$ the mapping space
$\operatorname{Map}_{\MM(Z)}(I_Z\Q_Z,I_Z\Q_Z)$ is discrete, and
its components are $H^0(Z,\Q)$. Rational realization is faithful
on these components. The same holds after a common shift and an
invertible constant monodromic twist.
\end{lemma}

\begin{proof}
Use the actual representative
$I_Z\Q_Z=j_!\Q_{Z\times\Gm}[1]$. Full faithfulness of the open
extension $j_!$ identifies its endomorphism spectrum with
$\operatorname{Map}_{\HH(Z\times\Gm)}(\Q,\Q)$.
For $i>0$, the $i$th homotopy group of the mapping space is
$\operatorname{Hom}(\Q,\Q[-i])=0$ by the vanishing of negative
absolute Hodge cohomology. This does not assert that the entire
mapping spectrum has no positive Ext groups. Degree zero is
$H^0(Z\times\Gm,\Q)=H^0(Z,\Q)$, detected by rational realization.
This is a special constant-object calculation. It is not derived
full faithfulness of the ordinary embedding $I$.
\end{proof}

\begin{proposition}[Normalized window dimensional reduction]
\label{app:application:prop:dr}
Let $\cP$ be a finite-type quasi-smooth surface-pair
window of virtual dimension $d$, with the cotangent orientation
identified with the physical one. For
$\pi:t_0T^*[-1]\cP\to t_0\cP$,
\[
 \pi_!\Phi\simeq I\Q_{t_0\cP}\LL^{-d/2},
 \qquad
 \pi_*\Phi\simeq I\omega_{t_0\cP}\LL^{d/2}.
 \tag{C.6}\label{app:application:eq:6}
\]
A single enhanced representative of the second isomorphism can
be chosen on a window and restricted functorially to all its
surface-base opens.
\end{proposition}

\begin{proof}
We spell out the Hodge and enhancement points. On a Kuranishi
chart $\cP=Z^{\rm der}(s:U\to E)$, put
$m=\dim U$, $e=\operatorname{rk}E$, so $d=m-e$, and let
$\bar s$ be the linear function on $\operatorname{Tot}(E^\vee)$.
The ordinary enhanced vanishing-cycle triangle, restricted to
$\pi_E^{-1}(Z)$, gives a genuine Hodge morphism
\[
 V_{\bar s}\Q\longrightarrow I\Q_{\pi_E^{-1}(Z)}.
 \tag{C.7}\label{app:application:eq:7}
\]
Equivalently it is the forward restriction exchange to the
zero function. Apply $\pi_{E,!}$ and the compact vector-bundle
trace to obtain
\[
 \pi_{E,!}V_{\bar s}\Q\longrightarrow I\Q_Z\LL^e.
 \tag{C.8}\label{app:application:eq:8}
\]
At auxiliary parameter $v=1$, apply $e_1^*[-1]$ to the
unshifted vanishing-cycle boundary defining the map. Its rational
realization is the common shift
$\bar\gamma_{\bar s}[-(m+e)]$ of the map in
\cite[Theorem 2.18]{Kinjo}: the latter uses
$\Q_{\operatorname{Tot}(E^\vee)}[m+e]$ and has target
$\Q_Z[m-e]$, whereas the map here has target $\Q_Z[-2e]$.
That theorem and conservativity prove that \eqref{app:application:eq:8} is an
isomorphism. This proves the monodromic assertion, not just
an equality of Betti objects or of weights. Multiplying by
$\LL^{-(m+e)/2}$ gives the first formula of \eqref{app:application:eq:6}.
The Tate exponent is fixed by the actual compact trace
$R\Gamma_c(\A^e,\Q)=\LL^e$.

The Hodge orientation comparisons are those of the physical
coefficient, using the mixed-Hodge-module stabilization and
gluing maps of \cite[\S6.4 and Appendix A]{BBDJS}. \cite[Theorems 3.1 and 4.14, Remark 3.6, and (4.24)]{Kinjo} give the Betti compatibility of these
local maps, including the cotangent orientation signs.
For two resulting Hodge isomorphisms on an overlap, compose
one with the inverse of the other. After \eqref{app:application:eq:8} and its
normalization, this is an endomorphism of the same shifted,
constant-twisted object. Lemma \ref{app:application:lem:constant} detects its
equality to the identity and gives unique higher compatibilities.
The same calculation on every level of a smooth atlas nerve,
with normalized smooth pullback, gives descent in the enhanced
Hodge category. This uses only constant-target mapping spaces,
not a purported faithful realization on general derived Hom.

The normalized coefficient is monodromically Verdier self-dual.
Duality exchanges $\pi_!$ and $\pi_*$ and sends
$I\Q\,\LL^{-d/2}$ to $I\omega\,\LL^{d/2}$, proving the
second formula. Finally an isomorphism in the homotopy category
has an enhanced representative which is an equivalence. Choose
one global representative and apply ordinary open pullback to
it. This gives all the required restriction cells automatically.
\end{proof}

For the nonzero-section window $\cP_\chi(c)$, $d=\chi+B_r$.
Multiplying the second formula of \eqref{app:application:eq:6} by $\La^\chi=\LL^{\chi/2}$
and then applying the spectral direct image yields
\[
 \alpha_\chi(c):
 W_{0,r,\chi}^{\times}(c)\simeq I A_\chi^\times(c),
 \qquad
 A_\chi^\times(c)=Rh_*\omega_{t_0\cP_\chi(c)}
                          \LL^{\chi+B_r/2}.
 \tag{C.9}\label{app:application:eq:9}
\]
This last coefficient is ordinary: $B_r=\ell r^2$ is even.
The analogous formula with the zero section retained gives
the full ordinary source \eqref{cmp:ordinary-source}.

Cutoffs and the nonzero-section condition depend only on
$(E,\Theta,s)$. They are surface-base opens, and their inverse
images under $\pi$ are precisely the physical windows in use.
For an open $j:\cP'\to\cP$,
\[
 j^*R\pi_*\Phi\simeq R\pi'_*j'^*\Phi,\qquad
 j^*\omega_{\cP}=\omega_{\cP'}.
 \tag{C.10}\label{app:application:eq:10}
\]
This is open base change, so no properness of $\pi$ or $h$ is
being assumed. The unit $K\to Rj_*j^*K$ is natural in $K$.
Choosing \eqref{app:application:eq:9} once on the smallest cutoff in a finite proof
therefore makes it compatible with the actual restriction maps
and their composites.

\begin{remark}[The stable-pair open is not a surface-base open]
For rank two take
$E=\mathcal O_C\oplus A^{-1}$, $\Theta=0$, $s=(1,0)$, and
$\varepsilon=0$. The transverse field whose only nonzero block is
$\mathcal O_C\to A^{-1}\otimes A=\mathcal O_C$, the identity,
gives the structure sheaf of the doubled zero section in the
$A$ direction, cyclically generated by $s$. It is a physical
stable pair. With transverse field zero, the same surface pair
is not cyclic at the generic point. Both have
$\mu_{\min}=-h>c_2$. Thus the two points above the same surface
pair have different stable-pair behavior. No ordinary lift of
the stable-pair coefficient follows from \eqref{app:application:eq:9}, and none is used.
\end{remark}

\paragraph{The full-source support induction.}
For the ordinary-source support argument, apply \eqref{app:application:eq:9} to the
full surface window with $s=0$ retained. Work thereafter in
$\mathrm{MMHM}/\cS_r$. Chamber and wall coefficients,
including the reflection coefficients $\mathcal B^t_{r,\chi}$,
remain the actual physical coefficients. Their restrictions
are the physical costalk restrictions, and their closed terms
are handled by smaller framed rank and the independent
rank-$r$ unframed support theorem. The ordinary-source Hecke
relation is carried through the actual exact functor $I$ and
the window equivalence; its cutoff compatibility is given by
\eqref{app:application:eq:10}. Reflection is applied directly to the physical
$\mathcal B^t_{r,\chi}$. No assertion that every chamber or wall
is an ordinary object or the inverse image of a surface open
is required for this support induction.

\subsection{The original comparison arrow and its actual zigzag}

The source of $\Sigma_\chi(c)$ is
\[
 \bigl(E_{g_{\cA}}Rh_*\Omega_{\cP}\bigr)
                    \LL^{\chi/2}
 \simeq E_{g_{\cA}}I A_\chi^\times
 \simeq V_{g_{\cA}}A_\chi^\times.
 \tag{C.11}\label{app:application:eq:11}
\]
The first equivalence is the specified constant-factor linearity
in (E); it must not be replaced by tensoring old and new
monodromies on one auxiliary line.

There is also a direct definition using only ordinary input.
In the meromorphic presentation \eqref{cmp:ambient}, the coefficient
$\mathscr D_\chi=\omega_V\LL^\chi$ is ordinary. Apply $V_F$
to its actual support counit
$i_*i^!\mathscr D_\chi\to\mathscr D_\chi$. Push down the
dual-residue bundle and multiply by
$\LL^{B_r/2+e}$. The source becomes
$V_g\omega_{\cP}\LL^{\chi+B_r/2}$ and the target
becomes $R\pi_{g,*}\Phi_{\Crit(\cP,g)}\LL^{\chi/2}$.
The forward mate along $h$ gives precisely the normalized
arrow $\Sigma_\chi(c)$. All multipliers
in this ambient construction are integral Tate complexes.
This keeps the original counit and its two square homotopies.

Apply $E$ to \eqref{app:application:eq:9}, and use $EI\simeq V$, to identify
\[
 \theta_\chi(c):E W_0^\times(c)\simeq V A_\chi^\times(c).
\]
Precompose the actual $\Sigma_\chi(c)$ with this equivalence.
Its cofiber is the same comparison cofiber. The equivalences
$\theta_\chi(c)$ are compatible with cutoff restriction by
\eqref{app:application:eq:10}. This does not require a dimensional-reduction comparison
for every flag or every Hecke correspondence.

\begin{theorem}[The bounded endpoint zigzag]\label{app:application:thm:zigzag}
For $c\leq c_r$, using (E), the physical restriction theorem,
and the Hecke
comparison theorem, the actual arrows
\[
 E R_{0,r,\chi}\ \longleftarrow\
 E W_{0,r,\chi}^{\times}(c)\
 \longrightarrow W_{1,r,\chi}^{\times}(c)\
 \longrightarrow R_{1,r,\chi}
 \tag{C.12}\label{app:application:eq:12}
\]
are isomorphisms in every perverse quotient by $\cI_r$.
Consequently
\[
 [R_{1,r,\chi}]-[E R_{0,r,\chi}]\in K_0(\cI_r).
 \tag{C.13}\label{app:application:eq:13}
\]
\end{theorem}

\begin{proof}
The first arrow is $E$ of the actual physical stable-pair
restriction. Its cofiber is controlled by
Proposition \ref{app:application:prop:generators}, applied to the finite
closed-term proof, not by preservation of all of $\cI_r$.
The middle arrow is the original normalized comparison just
identified; its finite-band proof uses the same cutoff
restrictions and unchanged Hecke relation. The last arrow is
the physical target restriction. Thus all three cofibers lie
in $D_{\cI_r}$. The stable-pair endpoints are bounded;
$E$ is perverse exact, hence $ER_0$ is bounded as well.
The Serre localization sequence gives \eqref{app:application:eq:13}.
There is no need to identify $R_0$ with a surface-base
restriction or to choose an ordinary lift of its flag diagram.
\end{proof}

\subsection{Positive-series and finite permutation projectors}

\begin{proposition}[The precise heart-level symmetry needed]
\label{app:application:prop:sym}
On the ordinary homogeneous perverse factors in the positive
source identity, $V_g$ commutes with finite-addition products
and with their actual rational symmetric-group projectors.
This assertion induces the required identities on $K_0$,
including shifts and virtual classes. It is not an assertion
of derived full faithfulness or of enhanced monoidal structure
on $E$.
\end{proposition}

\begin{proof}
Finite addition, ordinary-input $V$, and external product are
perverse exact. The ordinary TS isomorphisms between their
heart values therefore lie in the heart. \cite[Proposition 3.11]{DM}
applies its exact faithful functor $\operatorname{forg}^{\mon}$
precisely at this point. Its proof is structural: after proper
exchange for the finite addition map, the underlying TS arrow
is induced by
\[
 \prod_i f_i^{-1}(\mathbb R_{\le0})
       \ \subset\
       \left(\sum_i f_i\right)^{-1}(\mathbb R_{\le0}).
 \tag{C.14}\label{app:application:eq:14}
\]
Permuting the factors commutes with this actual
support-inclusion morphism. Nested support inclusions give
the same $n$-ary map for each bracketing. Faithfulness in the
heart proves the symmetric and associativity identities there.
The nonzero-value condition is supplied by Lemma \ref{app:application:lem:hom}.
This extends the proof of \cite[Proposition 3.11]{DM} from its quiver
monoid to the present finite spectral-addition monoid.

Thus the projector
$|G|^{-1}\sum_{\sigma\in G}\sigma$ is intertwined, not merely
the underlying nonequivariant object. Exactness preserves its
image. Tensor powers of a short exact sequence have the
finite equivariant filtration by the number of subobject
factors. Taking the exact rational invariant projector shows
that symmetric operations descend to $K_0$.
For bounded complexes the Postnikov tensor filtration gives
the same rule; odd shifts carry the sign representation.
Equivalently one extends the heart identity by the
group-completion identity for symmetric powers.
No comparison of arbitrary derived morphisms is made.
\end{proof}

The application to the ordinary perverse cohomology of $R^L_{r,\chi}$
is carried out in the proof of Theorem~\ref{source:target-formula},
giving \eqref{source:candidate-error} with its actual projectors.
Only that homogeneous subcollection is used; no ring-homomorphism
claim is made for $V$ on arbitrary coefficients with nonzero
critical values.

For the subsequent physical packet and punctual permutation
arguments, form local products before closed-stratum restriction and
pushforward, on the raw perverse DT coefficients. For punctual products
retain the point factors in \eqref{fock:coefficient-factorization}
until applying their fixed units. Their TS comparisons are between
heart objects; after normalization they are between a common
shift of heart objects. Their mapping spaces are discrete.
The determinant/orientation sign calculations and the
heart-level TS permutation identities therefore supply actual
finite actions and their group relations. Pushforward then
carries these actions. The argument does not detect a
derived equality by applying a nonfaithful derived
realization functor. The even self-symmetry of $\Th$ and
odd self-symmetry of $\La=\Th[-1]$ are still required.

All operations are coefficientwise finite in the chosen rank
range and Euler characteristic. The target error-detection
argument retains its hypotheses: scalar translation preserves
$g$, and the smooth exchange in (E) transports this equivariance
to each source-image factor. Thus the independent translations
of at least two positive-rank factors still make every allowed
simple support meet the separated-scalar open.

\section{Finite stabilization of the supported comparison}
\label{app:stabilization}

\paragraph{Inputs and exact scope.}
Use the enhanced ordinary six operations of \cite{Tubach} and
the monodromic-input construction $E_f$ of
Appendix~\ref{app:monodromic}.  In particular we use its
ordinary-input identification with the DM functor, its linearity for
bounded constant monodromic factors, arbitrary forward pullback exchange,
and its actual proper right mate.  We do not add a general enhanced
Thom--Sebastiani theorem to those inputs.  Appendix~\ref{app:binary-paths} supplies the finite ordinary
binary paths at a fixed presentation; it is not invoked as a
divisor-change theorem.  This construction transports a supplied finite path.
It does not assert equality with a path obtained by independently running
the binary construction again after changing the divisor.

Put $\LL=\Q(-1)[-2]$, so smooth purity is
$p^!=p^*\LL^{-\dim(p)}$.  On ordinary inputs write $V_f=E_f I$.
All vanishing-cycle objects below are regarded, by closed pushforward,
as objects on the ambient zero fiber.  The notation $i,p,a,b$ on zero
fibers means their actual restrictions, with a subscript $0$ inserted
when needed.  No arbitrary exchange is inverted.

\subsection{The geometric comparison datum}

Work first on a common full $D'$-frame presentation, where $D'=D+A$ and
$A$ avoids the active Hecke mark.  It may meet $D$ and may be nonreduced.
For $\mathcal F_E=\mathcal End(E)L\oplus E$, use the principal-parts
description $\mathcal R_D=\pi_*(\mathcal F_E(D)/\mathcal F_E)$.  Uniform vanishing
on the fixed finite bounded system gives the two exact sequences
\begin{equation}\label{app:stab:sequences}
\begin{split}
0&\longrightarrow V_D\longrightarrow V_{D'}
       \longrightarrow W\longrightarrow0,\\
0&\longrightarrow \mathcal R_D\longrightarrow \mathcal R_{D'}
       \longrightarrow W\longrightarrow0,
\qquad W=\pi_*(\mathcal F_E(D')|_A).
\end{split}
\end{equation}
The quotient of the residue differentials is $\id_W$, and
\begin{equation}\label{app:stab:rank}
 k=\rk W=\deg(A)r(r+1).
\end{equation}
The identical assertion on a Hecke flag follows by using the
field-preserving sheaf and its section sheaf.  Near $A$ the modification
is an isomorphism, so their quotients in \eqref{app:stab:sequences} are the
same $W$, identified with both endpoint quotients.  Uniform $H^1$
vanishing is imposed for these finitely many flag families as well.

Let $c$ be this additional residue coordinate.  There are actual
smooth closed subspaces and affine bundles
\begin{equation}\label{app:stab:normal-data}
 i_X:C_X=(c=0)\hookrightarrow X',\qquad
 p_X:C_X\longrightarrow X,
\end{equation}
where $X'=X_{D'}$, $X=X_D$, $i_X$ has codimension $k$, and $p_X$ is
a torsor under $W^\vee$ of rank $k$.  In particular no splitting is
needed to define either map.  For a one-step correspondence there is
$C_H\hookrightarrow H'$ and $p_H:C_H\to H$; both squares for each
arm are cartesian:
\begin{equation}\label{app:stab:cartesian}
\begin{array}{ccccc}
 C_X&\xleftarrow{a_C}&C_H&\xrightarrow{b_C}&C_Y\\
 i_X\downarrow&&i_H\downarrow&&\downarrow i_Y\\
 X'&\xleftarrow{a'}&H'&\xrightarrow{b'}&Y'
\end{array}
\qquad
\begin{array}{ccccc}
 C_X&\xleftarrow{a_C}&C_H&\xrightarrow{b_C}&C_Y\\
 p_X\downarrow&&p_H\downarrow&&\downarrow p_Y\\
 X&\xleftarrow a&H&\xrightarrow b&Y.
\end{array}
\end{equation}
The right arms stay proper.  The first squares are transverse regular
squares: their normal bundles are the pullbacks of the same $W$.
The maps to the $c$ coordinates are smooth.  The assertion concerns
the actual one-step stack: its cofiber obstruction is computed at the
active mark, where $D\subset D'$ is invertible.  Imposing $c=0$ restores
the old fields and sections on every base and retains the same
quotient-truncation map at that mark.
Both Hecke orientations have the needed proper arm: over a fixed
upper endpoint the flags are invariant hyperplanes containing the
section value, a closed locus in a projective bundle; over a fixed
lower endpoint they are invariant lines, again a closed projective
locus, with the section transported by the inclusion.  Residues and
frames are then determined.  The prescribed windows take the full
inverse image of the chosen proper target in either orientation.

Choose $\beta_{D'}$ extending $\beta_D$.  Then
\begin{equation}\label{app:stab:function-restriction}
 F'|_{C_X}=p_X^*f,
 \qquad S'=i_X(p_X^{-1}S),
\end{equation}
where $S,S'$ are the full residue-zero supports.  Locally on a splitting
torsor for \eqref{app:stab:sequences}, $X'$ has the model
\begin{equation}\label{app:stab:model}
 P:V=\Tot_X(W\oplus W^\vee)\longrightarrow X,
 \quad F'=P^*f+\langle c,\zeta\rangle,
 \quad C_X=\Tot_X(W^\vee).
\end{equation}
Indeed choose a splitting of $V_{D'}\to W$ and use its image under
the residue differential as the splitting of $\mathcal R_{D'}\to W$.
The residue matrix becomes $d_D\oplus\id_W$.  The remaining difference
of potentials vanishes at $c=0$, hence is $\sum c_jR_j$; translating
$\zeta_j$ by $R_j$ removes it.  This translation is triangular and is
the identity on the old data in \eqref{app:stab:normal-data}.

The normal form is used to test an intrinsic map below, not to identify
the entire correspondence with a product correspondence.  Such a
simultaneous product splitting of both arms is not assumed.  Window
opens are handled by an intersection, not by assuming that an arbitrary
open containing $C_X$ contains a whole product bundle.  Form the split
model first before taking windows, and restrict its old base to $X$.
Its intersection with the actual new window contains the entire
$C_X=p_X^{-1}X$, because the old and new window conditions agree at
$c=0$.  Restriction to this common open compares both support counits
and vanishing cycles by open base change.  Their complete supports lie
on $C_X$, so this tests the same morphism on the actual window and on
the full split model.  All proper correspondences are restricted by
full target inverse image.

\subsection{The normal counit is an existing enhanced morphism}

Write $K' =\omega_{X'}\LL^\chi$ and $K=\omega_X\LL^\chi$; a
bounded constant monodromic factor may be tensored throughout.
Define $\Gamma_C=i_{X,*}i_X^!$ and $\Gamma_{S'}$ on $X'$.
Since $S'\subset C_X$, closed adjunction gives the actual diagram
\begin{equation}\label{app:stab:tower}
 \Gamma_{S'}K'\longrightarrow\Gamma_CK'\longrightarrow K',
\end{equation}
including its composition $2$-simplex.  It is the counit composition
for the composite closed inclusion $S'\hookrightarrow C_X\hookrightarrow
X'$.  Apply $E_{F'}$ to this entire diagram.

On objects supported on $C_{X,0}$ set
\begin{equation}\label{app:stab:reduction}
 \Red_X=\LL^k(p_{X,0})_*(i_{X,0})^*.
\end{equation}
This is an actual enhanced exact functor.  Its occurrence on
correspondences will be specified below.  Proper exchange for $i_X$,
the identity $i_X^!\omega_{X'}=\omega_{C_X}$, smooth exchange for $p_X$,
and the affine-bundle unit give a specified equivalence
\begin{equation}\label{app:stab:lambda}
 \lambda_X:\Red_X E_{F'}\Gamma_CK'
 \simeq\LL^k(p_{X,0})_*E_{p_X^*f}(\omega_{C_X}\LL^\chi)
 \simeq(p_{X,0})_*p_{X,0}^*E_fK\simeq E_fK.
\end{equation}
The last inverse is the inverse of the homotopy-invariance unit in the
enhanced functor category.  It is not applied to an arbitrary object
on the affine bundle.  The identical construction with the extra
closed support $S$ gives
\begin{equation}\label{app:stab:lambda-S}
 \lambda_{X,S}:\Red_XE_{F'}\Gamma_{S'}K'
                    \simeq E_f\Gamma_SK.
\end{equation}
These are equivalences of the first two vertices and their arrow in
\eqref{app:stab:tower}, because closed and smooth base change compare the
actual counits.  Define
\begin{equation}\label{app:stab:nu}
 \nu_X:E_fK\xrightarrow{\lambda_X^{-1}}
 \Red_X E_{F'}\Gamma_CK'
 \xrightarrow{\Red_XE_{F'}(\epsilon_C)}
 \Red_X E_{F'}K'.
\end{equation}
Thus $\nu_X$ exists before any dimensional-reduction or
Thom--Sebastiani theorem is used.

\begin{lemma}[The particular normal counit is invertible]
\label{app:stab:nu-equivalence}
For the hyperbolic model \eqref{app:stab:model}, and hence for the comparison
datum above, the morphism \eqref{app:stab:nu} is an equivalence.
This assertion is required only for dualizing coefficients with the
stated constant monodromic factors.
\end{lemma}

\begin{proof}
It suffices to check the already constructed map after a local splitting.
Take in \cite[Proposition 2.13(7)]{DM}
\[
 V_+=W^\vee_{\zeta},\qquad V_-=W_c,
 \qquad t(c,\zeta)=(t^{-1}c,t\zeta).
\]
The potential $f+\langle c,\zeta\rangle$ is invariant.  Put $i:C=V_+
\hookrightarrow V$ and $p:C\to X$.
The old base has trivial action for this normal torus.
The ordinary constant and dualizing inputs, the invariant
closed support \(C\), and the prescribed constant monodromic
factors are consequently geometrically equivariant; so are
their \(V_{F'}\) and \(E_{F'}\) images. This check is on the
full split model used to test the intrinsic map, before the
possibly noninvariant window restriction described above.
DM states that the particular map
\begin{equation}\label{app:stab:DM-map}
 p_!i_0^*V_{F'}(\Q_V\longrightarrow i_*\Q_C)
\end{equation}
is an isomorphism.  The displayed arrow inside $V_{F'}$ is the
restriction unit.  Applying Verdier duality in the homotopy category,
using \cite[Proposition 2.13(1)]{DM}, gives the isomorphism
\begin{equation}\label{app:stab:dual-DM}
 p_*i_0^!V_{F'}(i_*\omega_C\longrightarrow\omega_V).
\end{equation}
The arrow inside $V_{F'}$ is exactly the support counit.  This follows
by dualizing $i^*\dashv i_*$; the proper exchange for $i$ is the same
mate on both sides.  This identifies the arrow, and not merely its
source and target, with the $i_0^!$ version of \eqref{app:stab:nu}.

For constant coefficients, $V_{F'}\omega_V$ is supported on
\[
 \Crit(F')\cap F'^{-1}(0)
       =(\Crit(f)\cap f^{-1}(0))\times\{c=0,\zeta=0\}.
\]
Consequently the canonical map $i_0^!V_{F'}\omega_V\to
i_0^*V_{F'}\omega_V$, obtained by applying $i_0^*$ to the support
counit, is an equivalence.  The source of \eqref{app:stab:dual-DM} is
already supported on $C$.  After this specified replacement and the
source equivalence \eqref{app:stab:lambda}, \eqref{app:stab:dual-DM} is precisely
\eqref{app:stab:nu}.  Tate normalization gives the displayed $\LL^k$.

This use of DM tests invertibility of a morphism already defined
in the enhanced category.  A morphism is an equivalence if and only if
its image in the homotopy category is an isomorphism.  The separate
bounded functor comparison in Appendix~\ref{app:monodromic}, followed by
$j_!(-)p_v^*$, identifies $V_{F'}$ with DM's ordinary-input functor
naturally in the coefficient on the fixed ambient space.  Apply that
naturality to the actual coefficient counit
$i_*\omega_C\to\omega_V$, and then apply the ordinary functors
$i_0^!$ and $p_*$.  This compares the arrow in
\eqref{app:stab:dual-DM} with the new model's arrow.
The proper and smooth exchanges already constructed in
Appendix~\ref{app:monodromic} independently give the source equivalence
\eqref{app:stab:lambda}.  Thus the argument uses no enhanced comparison
of Saito's entire specialization triangle or of all its exchange maps.
Constant monodromic factors follow from the specified linearity of
Proposition~\ref{app:mon:prop:linear} and the projection formula.
The map was intrinsic before splitting, so local equivalence proves
its equivalence globally.
\end{proof}

\begin{proposition}[The enhanced arrow equivalence]\label{app:stab:sigma}
Let $\mathcal C'= (E_{F'}\Gamma_{S'}K'\to E_{F'}K')$ and
$\mathcal C=(E_f\Gamma_SK\to E_fK)$.  There is a specified equivalence
\begin{equation}\label{app:stab:sigma-eq}
 \sigma_X:\Red_X(\mathcal C')\xrightarrow{\sim}\mathcal C
                     \quad\hbox{in }\Arr(\MM(X_0)).
\end{equation}
Its source map is $\lambda_{X,S}$ and its target map is $\nu_X^{-1}$.
Its square homotopy is the image of the composition $2$-simplex in
\eqref{app:stab:tower}, followed by the inverse data for $\nu_X$.
\end{proposition}

\begin{proof}
After \eqref{app:stab:lambda} and \eqref{app:stab:lambda-S}, the reduced tower is
\[
 E_f\Gamma_SK\longrightarrow E_fK
                   \xrightarrow{\nu_X}\Red_XE_{F'}K'.
\]
Its first arrow is the old support counit after $E_f$.  Its composite
is the reduced new comparison arrow, with the specified composition
cell.  Invert the natural equivalence at the last edge.  Inversion is
performed in the category of these diagrams; the space of inverse
data for an equivalence there is contractible.
\end{proof}

\subsection{The actual Hecke naturality cell}

\begin{lemma}[The ordinary supported part, including its mate cell]
\label{app:stab:ordinary}
For the smooth one-step spaces in \eqref{app:stab:cartesian}, the
$C$-supported coreflector lift of the smooth fundamental correspondence
on $H'$ is the smooth fundamental correspondence on $C_H$.  Under the
affine-bundle squares in \eqref{app:stab:cartesian}, the latter, with its
proper adjunction, is the smooth pullback of the old correspondence.
These comparisons are specified homotopies of morphisms.
\end{lemma}

\begin{proof}
Write $x'=\dim X'$ and $h'=\dim H'$.  The ordinary map is the proper
transpose of
\[
 (a')^*\omega_{X'}\longrightarrow
                (b')^!\omega_{Y'}\LL^{h'-x'},
\]
given by positive smooth purity on $X',H',Y'$.  Transposing its
$C$-supported coreflector square gives
\begin{equation}\label{app:stab:transverse-map}
 a_C^*i_X^!\omega_{X'}
 \xrightarrow{\Ex^{*!}}i_H^!(a')^*\omega_{X'}
 \longrightarrow b_C^!i_Y^!\omega_{Y'}\LL^{h'-x'}.
\end{equation}
The first map is used in its forward direction.  It is the mate
formed explicitly as
\[
 a_C^*i_X^!\xrightarrow{\eta_{i_H}}
 i_H^!i_{H,!}a_C^*i_X^!
 \simeq i_H^!(a')^*i_{X,!}i_X^!
 \xrightarrow{i_H^!(a')^*\epsilon_{i_X}}i_H^!(a')^*.
\]
In this particular transverse square it identifies the two Thom
classes of the same rank-$k$ normal bundle $W$.  To specify the
comparison cell, use the localization triangle of the deformation to
the zero section for $c$, the coordinate splitting at $1$, and the
normal-bundle Thom equivalence.  Locally the deformation is the
actual scheme $c=tv$; its pullback to $H'$ is the identical model
for $i_H$.  Thus the square of deformation spaces and its generic
and special squares are cartesian.  Pullback of the pushed
localization triangle supplies the boundary cell; the unit section
$t=1$ supplies the coordinate cell, and the normal bundle map is
the identity on $W$ and supplies the Thom cell.  Taking left
transposes identifies the resulting pulled Thom morphism with the
pullback of the same closed-inclusion counit.  Its right transpose
is exactly the displayed mate.  Their pasting identifies the first map of
\eqref{app:stab:transverse-map} with positive normal purity.  This is the
single transverse zero-section construction; no quasi-smooth
composition theorem or base-change theorem for absolute BM paths is
required.

In local coordinates it is the equality of the complex Thom class
for the same ordered $c_1,\ldots,c_k$ on $X'$ and $H'$.  Smooth purity
identifies both first terms with $\Q_{C_H}\LL^{k-x'}$, and the
remaining map becomes smooth purity on $C_H$, whose dimension is
$h'-k$.  Thus \eqref{app:stab:transverse-map} is the fundamental map for
$C_H$, with the same twist $h'-x'$.  The transpose identifies its
proper counit with the supported lift, by the mate-pasting cell.

For $p_X,p_H,p_Y$, all relative dimensions are $k$ and both arm
squares are cartesian.  Smooth purity, proper base change on the
right, and the projection formula give the comparison with the old
map, including the proper counit.  Since both $h'$ and $x'$ exceed
their old dimensions by $2k$, the correspondence twist is unchanged.
The extra coefficient on $C_X$ is $\LL^{-k}$, exactly canceled by
\eqref{app:stab:reduction}.
\end{proof}

\paragraph{Why the reduction is a functor on these correspondences.}
For an object $L$ on $C_{X,0}$ the base-change arrow
\begin{equation}\label{app:stab:pBC}
 a_0^*(p_{X,0})_*L\longrightarrow(p_{H,0})_*a_{C,0}^*L
\end{equation}
is not generally invertible.  Here it is inverted only for the
following objects and their finite exact diagrams.  For the first two
vertices of \eqref{app:stab:tower} after $E$, $L$ is $p_X^*$ of the
corresponding old coefficient, times $\LL^{-k}$, so the affine-bundle
unit proves that \eqref{app:stab:pBC} is an equivalence.  For the last
vertex, its support is proper over $X_0$: locally in
\eqref{app:stab:model} it is contained in the zero section over
$\Crit(f)\cap f^{-1}(0)$.  These local descriptions descend to a
closed support proper over $X_0$, since the projection of this
critical locus is an isomorphism onto the old critical locus.
Proper base change on that support proves the assertion.  The property
is preserved by finite cofibers.  More explicitly, before any $p_*$
is applied the first two coefficients are
\[
 i_0^*E_{F'}\Gamma_{S'}K'
   \simeq p_0^*E_f\Gamma_SK\,\LL^{-k},
 \qquad
 i_0^*E_{F'}\Gamma_CK'
   \simeq p_0^*E_fK\,\LL^{-k}.
\]
These follow from proper exchange for the closed supports and smooth
exchange for $p$, not from the target critical-support assertion.
Both generating classes are stable under the operations in an actual
Hecke step.  Pullback along $a_C$ preserves the first class by
$a_C^*p_X^*=p_H^*a^*$, and preserves the second by base change of its
proper support.  Proper $b_C$ sends $p_H^*M$ to $p_Y^*b_*M$ by proper
base change.  It sends a $p_H$-proper support to a $p_Y$-proper support
because $p_Yb_C=bp_H$ and $b$ is proper.  Hence the stable class
generated by these two types is preserved through every finite word.
This argument works with either Hecke orientation: both actual right
arms are proper and both sets of arm squares in
\eqref{app:stab:cartesian} hold in either direction.
Thus closed/proper base change in the
first diagram of \eqref{app:stab:cartesian}, proper composition
$p_Yb_C=bp_H$, and \eqref{app:stab:pBC} give the actual reduction of the
critical correspondence.  No general nonproper base-change
equivalence is being assumed.

\begin{theorem}[The required enhanced cell]\label{app:stab:naturality}
Let $u',u$ be the actual new and old one-step actions on the local
comparison arrows.  The above construction supplies the specified cell
\begin{equation}\label{app:stab:main-cell}
 \sigma_Y\,\Red(u')\simeq u\,\sigma_X
\end{equation}
in the enhanced arrow category, with the conventional correspondence
pullback and proper pushforward understood.  The cell includes the
ordinary proper adjunction, the coreflector square, the forward
vanishing-cycle exchange, the proper exchange, and the normal Thom
comparison.  It is natural on any supplied finite diagram of these
steps and their open restrictions.
\end{theorem}

\begin{proof}
The equalities of residue supports on $H'$ give equal inverse images
of both $C_X,C_Y$ and $S'_X,S'_Y$.  Apply the coreflector construction
to the whole nested tower \eqref{app:stab:tower}.  More explicitly, for
each supported source $A$, the map
$\Map(A,\Gamma_CK')\to\Map(A,K')$ is an equivalence; the same holds
for $S'$.  The two coreflectors and their counits are already functors,
and the identity $\Gamma_{S'}\Gamma_C=\Gamma_{S'}$ supplies their
composition cell.  This constructs a morphism of three-vertex
diagrams, including the square homotopies, from the ordinary
fundamental correspondence.

Apply the enhanced $E$ to that complete diagram.  For its left arm
precompose with the arbitrary forward exchange
$a_0^*E\to Ea^*$.  For its right arm use the inverse of the actual
proper mate $Eb_*\xrightarrow{\sim}b_{0,*}E$.  The composition and
naturality cells of Appendix~\ref{app:monodromic} make this a morphism of the entire tower.
Apply \eqref{app:stab:reduction}, with precisely the base changes justified
above.  Lemma \ref{app:stab:ordinary}, proper exchange for $i$, smooth
exchange for $p$, and the adjunction triangle identities identify its
first two vertices and their arrow with the old support-counit
correspondence.  In particular this identification is for the
particular forward exchange along $a$, not for an unspecified map
between isomorphic objects.

The remaining edge of the tower is, by definition, $\nu$.
Consequently the reduced tower gives its naturality square with
the critical correspondence.  Invert that natural equivalence and
use the composition simplex of the tower.  This is
\eqref{app:stab:main-cell}.  Every step was a transformation of enhanced
functors, a mate, or inversion of a natural equivalence.  If $J$ is
the shape of a finite input diagram, use the displayed pullbacks and
proper pushforwards to place each comparison in the coefficient
category of its target.  Equivalently these are diagrams in the
six-operation coefficient system over the finite geometric diagram.
After the common $h_*$ of the application all entries literally lie
in $\MM(B_0)$.  With this understood the construction takes place in
$\Fun(J,\Fun([2],\MM))$, then in $\Fun(J,\Arr(\MM))$.  It therefore
acts on the given paths and higher simplices, with no separate choice
of a homotopy for each edge.
\end{proof}

\paragraph{The nonproper $e_h$ is the same mate.}
For the final pushdown, the right mate of the forward exchange is
the map in \eqref{app:mon:eq:mate}, namely
\[
 E_gh_*K\xrightarrow{\eta_{h_0}}
 h_{0,*}h_0^*E_gh_*K\xrightarrow{h_{0,*}\Ex_h}
 h_{0,*}E_{gh}h^*h_*K\xrightarrow{h_{0,*}E_{gh}(\epsilon_h)}
 h_{0,*}E_{gh}K.
\]
Paste the tower comparison with these three factors.  Naturality of
the unit, the forward-exchange composition cell, and naturality of
the counit give its commutative square.  The resulting square is
therefore the square for the actual $e_h$, whether or not it is an
equivalence.  After the source pushdown, the intrinsic $h$ and its
source object are the same for both divisors.  Composing the row and
taking its cofiber are enhanced exact functors, so the construction
also compares the complete $\Delta$ arrows and their cofibers.

\Needspace{5\baselineskip}
\subsection{Orientation, refinements, and the scope of path transport}

\paragraph{Calibration against the prescribed Thom orientation.}
Invertibility and all cells above have already been constructed.
It remains to compare their normalization with the fixed orientation
of Section~\ref{sec:physical}.
For one pair put
\[
 c=z_2+\mathrm i z_1,\qquad \zeta=z_2-\mathrm i z_1.
\]
The positive real thimble is oriented by $(z_1,z_2)$.  Its projection
to the $\zeta$ axis has determinant $+1$, while its projection to
the $c$ axis has determinant $-1$.  The compact map tested in \cite{Kinjo}
Lemma 3.4 is the first projection.  The support-counit map is the
dual normal Thom map and uses the second projection.  Equivalently
the corrected vanishing-cycle self-duality contributes
$(-1)^{\binom{2k}{2}}=(-1)^k$; compare \cite{Kinjo}, the discussion preceding
Theorem 2.18 and Lemma 3.4.  Thus the already constructed raw $\nu$
is $(-1)^k$ times the prescribed quadratic Thom identification.
For $k$ pairs the grouped form is
\[
 (-1)^{k(k-1)/2}(-\mathrm i/2)^k
 dc_1\cdots dc_k\,d\zeta_1\cdots d\zeta_k.
\]
For the same coefficient check with an arbitrary old $f$, fix a
local trivialization of $W$ over $U$, put $N=W\oplus W^\vee$
for the constant normal space, and write $q=\langle c,\zeta\rangle$,
$i:C=\{c=0\}\hookrightarrow N$.  Set $U_0=f^{-1}(0)$, $N_0=q^{-1}(0)$,
and $j:U_0\times N_0\hookrightarrow(f\boxplus q)^{-1}(0)$.
The actual bifunctors
\[
 (M,B)\longmapsto V_f(M)\boxtimes_{\mon}V_q(B),\qquad
 (M,B)\longmapsto j^*V_{f\boxplus q}(M\boxtimes B)
\]
are exact in each bounded ordinary coefficient variable.  The
coefficient-natural ordinary-input comparison in
Appendix~\ref{app:monodromic} and
\cite[Proposition 2.13(6)]{DM} identify their restrictions to the two
perverse hearts.  These values are heart-valued, with discrete
mapping spaces.  Apply the exact-functor equivalence of
\cite[Proposition 3.22 and Corollary 3.29]{KlemencHull} first in $M$
and then in $B$, using the stable category of exact functors in $M$
as the target of the second application.  This extends the specified
heart comparison, including its naturality, to bounded ordinary
coefficients for this fixed function pair.  It therefore applies to
the actual counit $i_*\omega_C\to\omega_N$.  In fact, with heart
objects $A=i_*\Q_C[k](k)$ and $B=\Q_N[2k](2k)$, this arrow is
$A[k]\to B[2k]$, of Ext degree $k$; heart naturality alone would
not suffice.

The source comparison is the one used in $\lambda_X$.
For an ordinary coefficient $T$ on $C$, write
$z_C:C\to C\times\A^1_v$ for the zero section,
$j_C:C\times\Gm\hookrightarrow C\times\A^1_v$ for its complement,
and $p_C:C\times\Gm\to C$ for the projection.
By \cite[(29) and Example 2.11]{DM}, $V_0(T)$ is represented by
$(z_C)_*T$ in the monodromic quotient.  The comparison is the
localization boundary $(z_C)_*T\to(j_C)_!p_C^*T[1]$;
in our kernel model apply $J$ to this boundary, whose constant
cofiber is killed by $J$.  Addition along
the auxiliary zero coordinate is the identity, so the canonical TS
zero-factor map is the independent-product unit.  This fixed source
square can be checked on $M\in\mathrm{MHM}(U)$ and
$i_*\Q_C[k](k)\in\mathrm{MHM}(N)$ using the relative K\"unneth
unit and the faithful heart realization of \cite[(28)]{DM};
the same exact extension and shifts give its bounded version.
Put $\iota_U=\id_U\times i$ and $p:U\times C\to U$.
Closed proper exchange and $\iota_{U,0}^*(\iota_{U,0})_*=\id$ identify the
source with $V_{p^*f}(\omega_{U\times C})$.  Smooth purity
$\omega_{U\times C}=p^*\omega_U\LL^{-k}$, followed by
$\LL^k p_{0,*}$ and the inverse affine-bundle unit, gives exactly
the three maps in \eqref{app:stab:lambda}, with the common Tate
factor restored.  No faithfulness of derived realization is used.

The two coefficients after vanishing cycles are supported on
$U_0\times C$ and $(\operatorname{Crit}(f)\cap U_0)\times\{0\}$,
respectively.  Thus both lie in the closed-support category of $j$,
on which $j^*$ and $j_*$ are inverse.  The zero-fiber restriction
in the cited TS statement loses no information about this arrow.
Taking the homotopy class and applying $\Red$ consequently identifies
\eqref{app:stab:nu} with the identity on $V_f$ tensored with the fixed
normal map.  These local checks detect the global map: on a smooth
chart of pure dimension $d$, $E_f(\omega_X\LL^\chi)$ is a heart
object shifted by $d-2\chi$.  The reduced target has the same shift:
the new chart dimension is $d+2k$, $\Red$ contributes $[-2k]$, and
its critical support maps isomorphically to the old critical support.
Smooth-atlas pullback, shifted by its relative dimension, is exact
and conservative on the heart, hence faithful.  This tests equality
before adding constant factors.  Bounded constant monodromic factors
then use the specified natural equivalence of
Proposition~\ref{app:mon:prop:linear} on this same map.
Only this fixed-function coefficient comparison is used for calibration;
no compatibility of TS with varying functions or enhanced Hecke diagrams
is asserted.  All square homotopies of
Theorem~\ref{app:stab:naturality} were constructed independently.

For \eqref{app:stab:rank}, $k$ is even.  The scalar is consequently $+1$.
The source normalization also agrees: $e'=e+k$, so the old common
factor $\LL^{-B_r/2-e}$ changes by $\LL^{-k}$, canceled by $\Red$.
On a common $D'$-frame the frame dimension is the same on both
sides and is not part of $k$.  Frame descent has its separate usual
smooth-purity factors.  A frame change acts inversely on the two
normal halves, preserves their paired orientation, and acts
naturally on the intrinsic counit construction.

\paragraph{Successive enlargements.}
For $D\subset D'\subset D''$, the normal supports form nested closed
inclusions.  The zero-coordinate affine bundles compose, and their
ranks add.  Closed-counit composition, smooth-purity transitivity,
and the affine-bundle units identify
\[
 \Red_{D''/D}\simeq\Red_{D'/D}\Red_{D''/D'},
\]
on the finite diagrams under consideration. The crossed base
changes involving a nonproper $p_*$ are inverted only on the two
classes and their finite exact closure established above: pullbacks
from the base and coefficients with proper support over that base.
Their base-change proof applies also to the closed pullbacks in
these nested reductions. The same composition
simplex identifies the total $\nu$ with the composite of the two
$\nu$ maps.  These assertions are made before taking inverses, so
inversion gives the coherence for $\sigma$.  Longer flags use the
existing associativity simplices of these adjunctions.  The grouped
orientation above is compatible with direct sums; its regrouping
sign cancels the interchange of the two normal halves.

\paragraph{Splittings, extensions, and frames.}
The map \eqref{app:stab:nu} does not use a splitting.  Changes of splitting
and of potential extension give function-preserving triangular
isomorphisms of the relevant data, so act on its actual defining
diagram. To make a change of $\beta$ explicit, use common finite
Laurent jets along $D$, extending the local frames to higher jets
when necessary. The principal-part expansion writes
$\tfrac12(\beta_2-\beta_1)\operatorname{Tr}(\Theta^2)$ as a
linear combination of residue coordinates. Translate their dual
coordinates by those coefficients. Hecke modification is an
isomorphism near $D$, so the same transported jets and the same
expression work on the relevant correspondence. The difference
between two expressions is a residue syzygy; linear interpolation
of its coefficients gives a function-preserving triangular family.
The comparison is formed on this family, retaining the counit
diagram and its cells.  On fixed intrinsic endpoint objects, an affine torsor has
fully faithful pullback by $\id\simeq p_*p^*$ and the projection
formula; this applies to complete mapping spectra and their finite
diagram categories.  Frames are treated by the entire smooth action
nerve, not by full faithfulness of one frame atlas.  All face maps
are smooth maps or frame isomorphisms, so the above natural cells and
purity factors give a coherent face diagram.  The full-nerve limit argument in Appendix~\ref{app:binary-paths} recovers the degeneracy data.  This includes
nonreduced divisors and the unipotent part of their frame groups.

\paragraph{Open and cutoff refinements.}
Restrict the proper target and take its full inverse image.  If an
extra source open is needed, remove the proper image of its bad
closed inverse image from the target; that image misses the residue
support.  The construction commutes with these open pullbacks and
proper base changes, including the supported square and the $\nu$
cell.  The same argument treats any finite list of cutoff restriction
squares.  It never replaces a proper correspondence by an arbitrary
source open.

\paragraph{What is transported.}
Start with the finite enhanced relation diagram at a common divisor,
including the particular binary paths supplied by Appendix~\ref{app:binary-paths}.  Apply the
natural arrow equivalences and the one-step cells of
Theorem \ref{app:stab:naturality}; retain the transported paths.
The step maps become the fixed intrinsic operators, and the graph
becomes the intrinsic restriction map.  This is sufficient to
transport their relation and its cofiber relation.  No claim is made
that independently reconstructed ordinary BM binary paths at two
different divisors coincide.

To compare a one-point divisor to the common two-point family, first
use their sum for that one operator; it need only avoid that operator's
active mark.  Do this for each step, then compose the intrinsic steps.
Afterwards the parameter torsor over $C\times C$ pulls back fixed
intrinsic endpoint objects.  Its fully faithful pullback descends the
one supplied enhanced relation path.  This is the finite stabilization
needed for the intrinsic Weyl relation; it imposes no new all-functions
enhanced TS hypothesis.

\noindent\textit{Reference versions.}
Unless stated otherwise, numbered citations to references with an
explicitly versioned arXiv link use that arXiv version.

\end{document}